\ifdefined\pdftrailerid\pdftrailerid{}\pdfinfoomitdate=1\fi
\documentclass[11pt,a4paper]{amsart}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{microtype,booktabs,array,graphicx,tikz}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usetikzlibrary{arrows.meta,calc}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\ord}{ord}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\tr}{\mathsf T}

\newcommand{\Sha}{\mathop{\mathrm{Sha}}}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\CH}{CH}
\DeclareMathOperator{\Nm}{Nm}

\providecommand{\Sha}{\mathop{\rm Sha}}
\providecommand{\Sel}{\mathop{\rm Sel}}

\providecommand{\Tr}{\mathop{\rm Tr}}
\providecommand{\Fun}{\mathop{\rm Fun}}

\providecommand{\im}{\mathop{\rm im}}
\providecommand{\Tor}{\mathop{\rm tors}}
\definecolor{JournalInk}{RGB}{24,58,96}
\hypersetup{colorlinks=true,linkcolor=JournalInk,citecolor=JournalInk,urlcolor=JournalInk,
 pdfauthor={Eren Ercan},pdftitle={Tensor rank, Mordell--Weil computation, elliptic cycles and twisted crepant resolutions},bookmarksnumbered=true,bookmarksdepth=2}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{researchquestion}{Question}
\title[Elliptic cycles and crepant resolutions]{Tensor rank, Mordell--Weil computation, elliptic cycles and twisted crepant resolutions}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}

\begin{abstract}
Deciding whether a smooth symmetric-sliced $3\times3\times3$ tensor
has rank four is Turing-equivalent, uniformly over number fields,
to computing the full Mordell--Weil rank of an arbitrary elliptic
curve and to deciding rational solubility of genus-one curves.
The tensor reduction uses extensions of degree at most six.
An equivalent integral cycle problem on explicit Calabi--Yau
threefolds stays over the original number field. Its construction
splits two copies of the source curve motive integrally, in every
genus, and retains its index, torsor, Selmer groups and
Tate--Shafarevich group. The decomposition spaces also determine
exact height spectra and regulator-dependent counts; their
arithmetic quartic towers recover the elliptic Tate module.

Over $\mathbb C$, we classify the Brauer classes admitting
twisted noncommutative crepant resolutions of every smooth
plane-branch hypersurface $w^m+f_d=0$, $m\geq2$, and every
smooth del Pezzo anticanonical root cone, including arbitrary
ungraded orders. On a del Pezzo root cone of order $k\geq2$,
precisely the classes of order $k$ occur. The residue Prym gives
the obstruction, and its first motive, viewed modulo Tate twists,
is a direct summand of the rational noncommutative Chow motive
of the twisted root category.

An explicit arithmetic Calabi--Yau family with Hodge numbers
$(27,3)$ has a constant rank-two CM Chow motive. An exact positive
central-derivative certificate, Qiu's height formula and rational
Chow descent give a cycle over $\mathbb Q$ with nonzero geometric
Griffiths class and nonzero self-height. One member has complete
middle analytic order three and a three-dimensional cycle
subspace with nonzero height determinant. Infinitely many
geometrically isomorphic forms have nondegenerate cycle subspaces
of dimension at least four; an infinite subfamily has middle
analytic order at least five. We classify their rational
isomorphism, birational and derived-equivalence classes and their
middle Chow motives. Each middle-motive class contains exactly
two rational birational classes. Using the rational Hodge theorem for CM abelian varieties,
we prove the rational generalized Hodge conjecture for all powers
of a product of a CM abelian variety with arbitrary elliptic curves.
This gives every degree and coniveau for all mixed products
in our threefold family, even with dependent CM fields.
\end{abstract}
\maketitle
\tableofcontents
\section{Principal results and their scope}

A four-term decomposition of a smooth symmetric-sliced $3\times3\times3$ tensor is
governed by points on its determinant genus-one curve. Keeping the curve, its
plane line bundle and its marked two-torsion point turns this description into
exact arithmetic decision procedures and counting formulas. The same curve enters
a K3 quotient and a Calabi--Yau construction through integral correspondences.
These correspondences retain the arithmetic data needed to recover the original
curve and its cycles. A further quotient construction gives the arithmetic
Calabi--Yau family studied below.

The congruent-number family and the four-summand criterion for
a smooth determinant cubic occur in \cite{c208-janrank}. We give the
criterion here to make the reductions explicit. The uniform
computational equivalence uses arbitrary elliptic curves and the
Galois action on two-torsion. The cycle reduction stays over the
original field.

Tensor rank always means ordinary rank over the specified field. We count actual
nonzero rank-one summands, with vector rescalings inside a summand identified.
Waring decompositions allow coefficients in the ground field. Chow motives have
rational coefficients except where an integral splitting is stated.

\subsection{Fixed-format tensor rank and elliptic arithmetic}

Let $\mathcal T(K)$ be the class of symmetric-sliced $3\times3\times3$ tensors
with smooth determinant cubic. Each has rank four or five. Its marked data are
$(C,L,P)$, where $L$ is an actual degree-three line bundle and $0\ne
P\in\operatorname{Jac}(C)(K)[2]$. The complete-quadrilateral criterion says that
rank four is equivalent to the existence of $A,B,D\in C(K)$ with $A+B+D\sim L$ and
all six points $A,B,D,A+P,B+P,D+P$ distinct. The proof retains the line-bundle
mark in the Bhargava--Ho tensor correspondence \cite{c208-BH}; see
Section~\ref{sec:general}.

For the cycle decision problem, the input also retains the smooth
plane cubic and the constructed pair $(X_C,R_i)$ below. The
condition to be decided is
\[
 \exists z\in\CH^2(X_C):\deg(R_i\cdot z)=1.
\]
A Turing reduction is a terminating exact algorithm allowed to
call a procedure solving the other stated problem, with no
running-time bound imposed.

\begin{theorem}[Computational equivalence]\label{entry1}\label{orig208-1}
\label{thm:intro-computability}
Uniformly over number fields, the following tasks are Turing-equivalent:
\begin{enumerate}
\item deciding whether a tensor in $\mathcal T(K)$ has rank four;
\item deciding whether it admits a four-term polynomial degeneration
over $K$;
\item computing the full Mordell--Weil rank of an arbitrary elliptic curve;
\item deciding whether a smooth projective genus-one curve has a rational point;
\item deciding the displayed integral cycle condition on the constructed
Calabi--Yau pairs, with the source curve retained.
\end{enumerate}
For elliptic curves with nonzero rational two-torsion, the tensor
equivalence holds over each fixed number field. For arbitrary $E/K$,
the tensor reduction uses only $K(E[2])$, of degree at most six.
The cycle equivalence holds over each fixed $K$ for arbitrary $E/K$.
All forward tensor and cycle queries are locally soluble.
\end{theorem}

The proof uses the complete labelled Selmer group and counts its Kummer image,
with a separate calculation for finite torsion. It also computes $\Sha(E/K)[3]$ in
the rational-two-torsion setting, without a finiteness assumption on the full
group. Theorems~\ref{thm:AR04}, \ref{thm:AR08}, \ref{thm:AR09} and \ref{thm:AR12}
give the exact reductions and their domains.

The field needed for a decomposition is also determined exactly. In characteristic
different from two and three its minimum separable degree is $1$ if rank four
already holds, $2$ if $C(K)\ne\varnothing$ but rank four fails, and $3$ if
$C(K)=\varnothing$ (Theorem~\ref{thm:minimum-extension-degree}). A four-term
polynomial degeneration over $K$ exists precisely when $C(K)\ne\varnothing$
(Theorem~\ref{thm:degeneration-point}). The explicit congruent-number family
includes a tensor with only seven coefficients, all $\pm1$, whose rational rank is
five and whose rank at every completion is four (Corollary~\ref{cor:one}). Its
weighted Waring version has the same congruent-number criterion
(Theorem~\ref{thm:AR06}); Theorem~\ref{thm:AR07} gives a separate example from a
nonzero Tate--Shafarevich class.

\subsection{Integral curve motives and Calabi--Yau cycle decisions}

Let $K$ have characteristic zero, let $S/K$ be a K3 surface with a non-symplectic
involution, and let $C$ be a smooth geometrically connected fixed component. Form
the smooth Borcea--Voisin threefold $X$ using $E_0:y^2=x^3-x$. The four
exceptional ruled surfaces over $C$ meet the central surface $R_0=C\times\mathbb
P^1$. Their unit intersections make an integral retraction possible.

\begin{theorem}[Integral transfer of curve arithmetic]\label{entry2}\label{orig208-2}
\label{thm:intro-integral-transfer}
For every such fixed curve $C$, of any genus, there is a specified
integral Chow-motive splitting
\[
 h(C)(-1)^{\oplus2}\ \mid\ h(X).
\]
Four copies split after inverting two. Every outer ruled divisor $R_i$
satisfies, over every extension field,
\[
 R_i\cdot\CH^2(X)=I(C)\mathbb Z,
\]
where $I(C)$ is the index of $C$. For genus one this gives
\[
 C(K)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists z\in\CH^2(X):\deg(R_i\cdot z)=1.
\]
Each of the five ruling families is a smooth connected Hilbert
component isomorphic over $K$ to $C$. Moreover
\[
 \operatorname{Ab}^2_{X/K}
      \simeq\operatorname{Jac}(C)^2\times A'
\]
as abelian varieties, with specified integral inclusion and retraction.
Over number fields, this splits off two copies of every $n$-Selmer
group and the full Tate--Shafarevich group of $\operatorname{Jac}(C)$.
The Cassels--Tate pairing is recovered using the inclusion and dual
retraction.
\end{theorem}

The intersection matrix is the negative affine $D_4$ Cartan matrix, with Smith
invariants $1,1,2,2,0$. Its correspondence identities persist after arbitrary
products. In genus one the marked Hilbert component, with its Jacobian
identification, recovers the full Weil--Chatelet class. The cycle in the
intersection-one criterion can be an effective geometrically rational curve
(Section~\ref{sec:integral-bv-central}).

Over a number field, for every prime $\ell$ the integral cycle-map cokernel
contains a specified split subgroup $(\mathbb Z_\ell/I(C)\mathbb Z_\ell)^2$, with
four copies for odd $\ell$. When $C$ is locally soluble, each displayed class is
represented by a cycle over every completion. Actual degree-four or degree-six
genus-one sources give Hodge numbers $(15,15)$, and degree-five sources give
$(20,14)$. A period-three source in a Brauer--Severi plane can have index nine;
then $I(X)=3$, its marked intersection ideal is $9\mathbb Z$, and its $3$-adic
cokernel contains $(\mathbb Z/9)^4$. Sharif's theorem provides these indices over
every number field with every prescribed elliptic Jacobian
\cite{c208-SharifPeriodIndex}; see Section~\ref{sec:larger-index-sources}.

Two Calabi--Yau constructions have distinct roles in this paper. The genus-one
construction $X_C$, including its period-three Brauer--Severi forms, has Hodge
numbers $(15,15)$ and carries the integral source-curve correspondences. The later
arithmetic quotients $Y_{b,c}$ have Hodge numbers $(27,3)$ and the constant CM
subfamily $Z_b$ described below. Statements about the indices, Hilbert components
and cycle-map cokernels of $X_C$ use its own specified correspondences. The
rational Griffiths cycles on $Y_{b,c}$ use the separate CM projectors and Chow
comparison.

\subsection{Decomposition heights and arithmetic reconstruction}

The ordered decomposition space is the admissible open of
\[
 A_L=\{(A,B,D)\in C^3:A+B+D\sim L\}
       \simeq C\times\operatorname{Jac}(C).
\]
Its norm quotient has Galois group $S_4$, so each unordered
decomposition has $24$ ordered lifts. For such a lift put
\[
 \widehat h_{\rm dec}
 =\frac23\bigl(\widehat h_E(A-B)+\widehat h_E(A-D)
                         +\widehat h_E(B-D)\bigr),
 \qquad E=\operatorname{Jac}(C).
\]
Here $\widehat h_E$ is the absolute N\'eron--Tate height,
$\widehat h_E(Q)=h(x(Q))/2+O(1)$, and arithmetic degrees are
divided by $[K:\mathbb Q]$. This is the canonical height on the
norm target plane; its difference from logarithmic projective
height is bounded.

\begin{theorem}[Rank and regulator from decomposition counts]\label{entry3}\label{orig208-3}
\label{thm:intro-regulator}
Suppose $C(K)$ is nonempty over a number field, put
$r=\rank E(K)>0$, $\tau=\#E(K)_{\rm tors}$, and
$R=\operatorname{Reg}(E/K)$ in this height normalization.
The number of unordered rational four-term decompositions whose
parameter has multiplicative projective height at most $B$ is
\[
 N_T(B)=\frac{\tau^2\pi^r}{24\,r!\,12^{r/2}R}(\log B)^r
           +O\bigl((\log B)^{r-1/2}+1\bigr).
\]
Thus the exponent determines the full Mordell--Weil rank, and the
leading coefficient determines the regulator once the torsion order
is known.

If $C=E$ and $L=3O+\lambda$ with $\lambda$ torsion, let $G$ be a
Mordell--Weil Gram matrix and set
\[
 Q=2\begin{pmatrix}2&1\\1&2\end{pmatrix}\otimes G.
\]
The zeta function of positive canonical decomposition heights is
\[
 Z_{\rm dec}(s)
 =\frac{\tau^2}{24}Z_Q(s)-\frac{\tau}{4}Z_{12G}(s),
\]
where $Z_Q(s)=\sum_{a\in\mathbb Z^{\dim Q}\setminus\{0\}}
(a^{\mathsf T}Qa)^{-s}$ is the Epstein zeta function. It has two
simple poles, at $r$ and $r/2$, with the explicit regulator residues
in Theorem~\ref{thm:AR15}.
\end{theorem}

The counting proof removes every collision stratum and also gives the exact
finite-torsion count at rank zero. In every norm degree $n\ge3$, the group is
$W(D_n)$ and the height lattice has rank $(n-1)r$.
Theorem~\ref{thm:translated-partition-spectrum} gives the exact theta and Epstein
expansion for every actual line bundle, including arbitrary free Mordell--Weil
translates. Its poles are exactly $jr/2$, $1\le j\le n-1$, with explicit nonzero
residues. The rank-one spectra and all weighted Waring counts are retained in
Theorems~\ref{thm:AR16}, \ref{thm:shifted-rank-one-spectrum} and
Proposition~\ref{prop:AR17}.

The five ruling families generate the whole free cycle lattice
\[
 (\mathscr L_C,H_X)\simeq
 (D_4\otimes\Lambda_C,2B_{D_4}\otimes b),\qquad
 \operatorname{Reg}(\mathscr L_C)=64^rR^4.
\]
Here $\Lambda_C$ consists of actual degree-zero line-bundle
classes modulo torsion, $b$ is their N\'eron--Tate form, and
$B_{D_4}$ has roots of square two. The primitive tensor
$A_2$ sublattice has regulator $12^rR^2$, orthogonal complement
$A_2(2)$ and gluing index $3^r$. For an admissible divisor,
\[
 z=\Gamma_0(3A_1-L)-\Gamma_1(3A_2-L),\qquad
 H_X(z,z)=9\widehat h_{\rm dec}.
\]
This integral cycle uses no chosen origin. The actual ruling
inclusions $\Gamma_i$ and the height normalization are defined
in Section~\ref{sec:cycle-heights}.

The residual quartic tower recovers the actual $G_K$-module $T_2E$, hence the
number-field isogeny class and Hasse--Weil $L$-function. More generally its
degree-$n$ analogue has geometric group $M_N\rtimes S_n$, arithmetic group
$M_N\rtimes(S_n\times\rho_N(G_K))$ and constant field $K(E[N])$, where
$M_N=\ker(E[N]^n\to E[N])$ is the sum-zero module. Projective biduality recovers
the polarized curve from the critical-value hypersurface
(Section~\ref{sec:AM-monodromy}). The ten-dimensional Clifford character
nilradical also recovers the marked tensor, and its quadratic socle induces the
actual norm quotient and Fricke involution on $Y_0(2)$.
Example~\ref{ex:NT-rank-switch} gives two-isogenous rational curves with the same
$L$-function and tensor ranks four and five; the marked torsor and line bundle
carry essential arithmetic information (Section~\ref{sec:NT-socle-fricke}).

\subsection{Rational Griffiths cycles and a constant CM motive}

Put $E_a:y^2=x^3+a$, $H_a=h^1(E_a)$ and $\mathbb L=\mathbb Q(-1)$. Let $\chi_a$
denote the quadratic Artin character of the squareclass of $a$. The explicit
quotient and resolution construction gives simply connected threefolds
$Y_{b,c}/\mathbb Q$, for $b,c\in\mathbb Q^\times$, with Hodge numbers $(27,3)$.
Theorem~\ref{thm:c08-full-quotient-motive} determines their entire rational Chow
motive, including every even Artin character. When $c=bd$, the summand
$H_{16d}\mathbb L$ is constant; the point $(-1,1)\in E_2(\mathbb Q)$ gives an
infinite-order algebraically trivial cycle on every $Y_{b,b/8}$.

Let $T_E$ be the rank-two CM summand of $h^1(E_1)^{\otimes3}$. The Chow comparison
identifies it over $\mathbb Q$ with the Hesse Kuga--Sato motive of
$f=\eta(3\tau)^8$. For $g=f\otimes\chi_{-8}$, an exact rational series certificate
proves $L(g,2)=0$ and $L'(g,2)>1/4$. Qiu's higher-weight Gross--Zagier formula
\cite{c208-C08Qiu}, together with the motive comparison and rational descent, gives a
cycle defined over $\mathbb Q$ whose geometric Griffiths class is nonzero. Here
geometric Griffiths classes are homologically trivial cycle classes modulo
algebraic equivalence after base change to an algebraic closure. The argument
verifies that algebraically trivial cycles lie in the height radical on this
rank-two summand; see Section~\ref{sec:c08-chow-height}.

For $Z_b=Y_{b,-8/b^2}$ and $T=T_E\otimes\chi_{-8}$,
the complete middle Chow motive is
\[
 h^3(Z_b)=T\oplus H_{-2}\mathbb L
          \oplus(H_1\oplus H_{-2})\otimes\chi_b\,\mathbb L.
\]
Thus $T$ and a nonzero rational Griffiths class remain constant.
An exact correction of the Chow comparison to a similitude
preserves the nonzero CM self-height. The full elliptic part,
together with one such CM class, has nondegenerate motivic
height and dimension
\[
 1+\operatorname{rank}E_{-2}(\mathbb Q)
   +\operatorname{rank}E_{b^3}(\mathbb Q)
   +\operatorname{rank}E_{-2b^3}(\mathbb Q)
\]
(Theorems~\ref{thm:c09-rational-height} and
\ref{thm:c09-three-cycles}).

The rational bound $29/10<L'(E_{-2},1)<293/100$ gives
\[
 \operatorname{ord}_{s=2}L(h^3(Z_1),s)=3,\qquad
 \frac{L^{(3)}(h^3(Z_1),2)}{3!}
 =L'(g,2)L(E_1,1)L'(E_{-2},1)^2>0.
\]
Three rational cycles have nonzero height determinant: two are
algebraically trivial and the third survives in the geometric
Griffiths group (Theorem~\ref{thm:c09-full-rank-three}).
This establishes a three-dimensional nondegenerate subspace;
the upper bound for the entire homologically trivial Chow group
reduces exactly to $\dim_{\mathbb Q}\CH^2(T_{\mathbb Q})\le1$.

Lilienfeldt's Heegner-cycle theorem \cite{c208-C08Lilienfeldt} also gives infinite
rational Griffiths rank on every $Z_b$ over the specified abelian extension
$F_\infty=K_9\prod_{n\text{ squarefree},\,(n,9)=1}H_n$ of $K=\mathbb
Q(\sqrt{-2})$. Here $K_9$ is the ray class field of modulus $9$ and $H_n$ is the
ring class field of conductor $n$. At finite levels, the actual orbit maps inject
augmentation representations of dimension $\ell-1$ for every prime $\ell>432$
(Corollary~\ref{cor:c09-griffiths-family}).

\subsection{Arithmetic forms and equality of middle motives}

Write $E_a^{(b)}:y^2=x^3+ab^3$ for the quadratic twist of $E_a$.
The elliptic parameter curve $9Y^3-25X^3=43$ has infinitely many rational points.
Apart from $(2,3)$, each gives infinite-order points on both $E_1^{(b)}$ and
$E_{-2}^{(b)}$, where $b=X^3+1$, and the parameters occupy infinitely many
squareclasses. Consequently infinitely many geometrically isomorphic $Z_b$ have
nondegenerate cycle-height subspaces of dimension at least four, including a
nonzero Griffiths class. An infinite subfamily has complete middle analytic order
at least five, using the prescribed root numbers and the Coates--Wiles theorem
\cite{c208-c09-coates-wiles}; see Corollaries~\ref{cor:c09-infinite-four-cycles} and
\ref{cor:c09-analytic-order-five}.

The complete even Artin motive is
\[
 P_b=19\mathbf1+2\chi_6+
          (4\mathbf1+\chi_{-3}+\chi_{-2})\chi_b.
\]
Its explicit inverse character formula recovers $\chi_b$.
For every number field $K$ and rational parameters $b,b'$, the
varieties are $K$-isomorphic, $K$-birational or $K$-linearly
derived equivalent precisely when $b'/b\in K^{\times2}$
(Theorem~\ref{thm:c09-artin-reconstruction}).
Over $\mathbb Q$, their middle Chow motives and their complete
middle $L$-functions agree precisely when
\[
 b'/b\in\mathbb Q^{\times2}\cup(-3)\mathbb Q^{\times2}.
\]
The additional identification comes from rational $3$-isogenies
of the moving elliptic factors. Each middle-motive class
therefore contains exactly two rational birational classes,
which are also distinct under rational derived equivalence
(Theorem~\ref{thm:c09-middle-classification}). In particular,
$Z_1$ and $Z_{-3}$ have the same complete middle motive and
analytic order three, with rational Picard numbers $23$ and $20$.

\subsection{Twisted crepant resolutions and the residue Prym}

Let $f_d$ be homogeneous with smooth plane zero curve over
$\mathbb C$, and put $R_{d,m}=\mathbb C[x,y,z,w]/(w^m+f_d)$,
$m\ge2$. The classification of Brauer classes admitting a
twisted noncommutative crepant resolution (NCCR) is
\[
\begin{array}{c|l}
d&\text{admissible classes}\\\hline
1&\text{the trivial class, for every }m\\
2&\text{the trivial class, exactly when }m\text{ is even}\\
3&\text{exactly the classes of order }m/\gcd(m,3)\\
d\ge4&\text{the trivial class, exactly at }(d,m)=(4,2).
\end{array}
\]
The exclusions include arbitrary ungraded orders. The linear,
conic and ordinary del Pezzo positive cases retain their
classical attribution; the primitive cubic construction and
higher-degree obstruction are proved in
Theorems~\ref{thm:primitive-cubic-nccr} and
\ref{thm:c08-higher-degree-classification}.

For every smooth complex del Pezzo surface $S$, smooth
$D\in|-K_S|$ and $k\ge2$, consider the actual root-section cone
\[
 R_{S,D,k}=
 \left(\bigoplus_{a\ge0}H^0(S,\mathcal O_S(aD))\right)[w]
 /(w^k-s_D),
\]
where old degrees are multiplied by $k$ and $\deg w=1$.
Its punctured Brauer group is $(\mathbb Z/k)^2$, and precisely
the classes of order $k$ admit a twisted NCCR
(Theorem~\ref{thm:c09-all-del-pezzo-classification}).
The construction covers the quadric and degree-one surfaces.
If $T$ is the sum of the constructed twisted bundles and $L$
is the actual cone line, then
\[
 \operatorname{Ext}^i(T,T\otimes L^a)=0
 \qquad(i>0,\ a\geq0).
\]
It retains the full mixed cubic $F_3(x,y,z,w^k)$ and the
weighted quartic and sextic families, under their stated
smoothness hypotheses; see Corollaries~\ref{cor:arbitrary-cubic-surface}
and \ref{cor:c08-weighted-quartic-sextic}.
The degree-one construction has eleven twisted bundles of
ranks $5k,k,k,k,k,k,3k,3k,3k,3k,3k$, giving central-simple
degree $25k$ (Theorem~\ref{thm:c08-degree-one-roots}).

Let $S$ be a smooth projective complex surface, let
$D\subset S$ be a smooth connected curve of genus $g$,
and let $n\geq1$. For an Azumaya Brauer class $\beta$ on
$\mathcal X=\sqrt[n]{(S,D)}$ whose residue has order $e$,
the full degree-$n$ residue torsor has Prym
\[
 P=\ker\bigl(\operatorname{Nm}:\operatorname{Pic}^0(\widetilde D)
                 \to\operatorname{Pic}^0(D)\bigr)^0,
 \qquad\dim P=(n-1)(g-1)+(n/e-1).
\]
Its complex points map to
$K_0(\operatorname{Perf}(\mathcal X,\beta))$
with kernel contained in $P[n]$. The image is a divisible
direct summand whose rational dimension is continuum when
$\dim P>0$. The image of $h^1(P)$ under the functor from
rational Chow motives modulo Tate twists is a direct summand
of $U_{\mathbb Q}(\operatorname{Perf}(\mathcal X,\beta))$
(Theorems~\ref{thm:c08-prym-k0} and
\ref{thm:c09-prym-motivic-summand}). Positive dimension
contradicts the finite generation forced by an NCCR through
the general ungraded cone theorem~\ref{thm:c07-general-cone}.
For the actual root-section cone with $n\geq2$, Brauer lifting
gives this exclusion for every punctured Brauer class whenever
$D$ is ample and of genus at least two and
$\operatorname{Pic}(S)$ is torsion-free
(Corollary~\ref{cor:c09-all-class-higher-genus}).
The quartic triple covers and quintic double covers are
rational Gorenstein examples with no twisted NCCR.
For a del Pezzo root and a class $\beta$ of order $e$, every
additive invariant $I$ of smooth proper dg categories satisfies
\[
 I(\operatorname{Perf}(\mathcal X,\beta))
 \simeq I(\mathbb C)^{\oplus(\rho(S)+2)}
       \oplus I(E_e)^{\oplus(k/e-1)},
\]
where $\rho(S)$ is the Picard rank and $E_e$ is the actual
connected residue cover. Thus
$e=k/(1+\dim HH_1(\operatorname{Perf}(\mathcal X,\beta)))$
recovers the exact period.

\subsection{Cycle groups, Selmer groups, and Hodge support}

The complete motive of the normalized genus-one family $X_C$ retains the nine-flex
Artin representation and its $\chi_{-3}$ component character, including
Brauer--Severi sources. Its arbitrary-auxiliary-elliptic-curve version retains the
entire two-torsion Artin motive. These decompositions give all cohomology groups
and local point counts (Theorem~\ref{thm:lead-full-cohomology} and
Section~\ref{sec:c07-arbitrary-auxiliary}). They transfer the known elliptic
Hodge, Tate, Lefschetz standard, de Rham--Betti and Ogus statements to the stated
mixed products, and establish canonical real Beilinson--Bloch pairings on their
entire homologically trivial Chow groups (Section~\ref{sec:next-chow-motive} and
Theorem~\ref{thm:abelian-motive-real-heights}). The ruling correspondences also
give a faithful $W(\widetilde D_4)$ action on the integral Chow motive
(Section~\ref{sec:next-affine-weyl}).

For elliptic cubes, integral matrices act by determinant on $\CH^2(E^3)/\ell$
modulo finite-rank operators, including singular matrices. Finite determinant-one
quotients retain source infinitude, while a nontrivial determinant forces
finiteness at the stated primes. The quotient criterion and its Fermat CM
extension, combined with Scavia's theorem \cite{c208-Scavia2024}, give one fixed
rational $(15,15)$ Calabi--Yau with infinite $\CH^2/\ell$,
$\operatorname{Griff}^2/\ell$ and third unramified cohomology over
$\overline{\mathbb Q}$ for every prime $\ell>5$, and infinite rational Griffiths
rank (Theorems~\ref{thm:c07-all-integer-matrices},
\ref{thm:c07-cm-matrix-quotients} and \ref{thm:c07-fermat-nondivisible}).

The Selmer-indexed height theta operator has fixed algebra
$\operatorname{Fun}(\Sha(E)[\phi],\mathbb C)$, retaining the finite group law and
every prime-power transition. The exact shifted Poisson formula and Cassels local
mass identity hold in every rank without full $\Sha$ finiteness
(Theorem~\ref{thm:theta-quotient}, Corollary~\ref{cor:sha-fixed} and
Theorem~\ref{thm:arithmetic-product}). Generalized Hodge support for all mixed
products uses the explicit external CM theorem of van Hoften--Sempliner
\cite{c208-vHS26}; the finite-field result is Corollary~\ref{cor:c07-generalized-tate}.
The CM-character coniveau is an exact weighted code distance, and the graph
specialization is $W-\operatorname{MaxCut}(\Gamma)$; its threshold problem is
NP-complete in the stated compressed encoding (Theorems~\ref{thm:c07-ghc},
\ref{thm:c07-code} and \ref{thm:c07-maxcut}).

\subsection{Proof routes and remaining questions}

\begin{center}
\small
\begin{tabular}{@{}p{0.34\linewidth}p{0.59\linewidth}@{}}
\toprule
Result & Main proof locations \\
\midrule
Tensor and cycle decision equivalences &
Theorems~\ref{thm:AR04}--\ref{thm:AR09},
\ref{thm:AR12}; Section~\ref{sec:arithmetic-degeneration} \\
Integral source-curve arithmetic &
Sections~\ref{sec:integral-bv-central}--\ref{sec:larger-index-sources} \\
Counts, heights and reconstruction &
Sections~\ref{sec:decomposition-heights},
\ref{sec:AM-monodromy}, \ref{sec:cycle-heights};
Theorem~\ref{thm:translated-partition-spectrum} \\
Rational CM cycles and arithmetic forms &
Sections~\ref{sec:c08-chow-height}, \ref{sec:c09-constant-cm},
\ref{sec:c09-full-middle-rank},
\ref{sec:c09-simultaneous-twists}--\ref{sec:c09-middle-classification} \\
Twisted crepant resolutions and Prym &
Sections~\ref{sec:primitive-cubic}, \ref{sec:c08-prym-obstruction},
\ref{sec:c09-all-del-pezzo}--\ref{sec:c09-prym-motive} \\
\bottomrule
\end{tabular}
\end{center}

The tensor orbit theory, finite descent, canonical heights, Epstein continuation,
K3 quotients and Borcea--Voisin construction retain their published attribution.
The proofs below establish the stated source-specific maps, transfers and
formulas. 

The remaining elliptic analytic assertion is the absolute leading-value equality
of Corollary~\ref{cor:AR18}; the decomposition coefficient and spectra are
unconditional. On the specified motive $h^1(E_d)(-1)^4$, Beilinson--Bloch rank
equality is exactly elliptic BSD rank equality. For the constant CM motive, a
nonzero rational height class is established. The resulting three-dimensional
nondegenerate cycle subspace of $h^3(Z_1)$ also contains two elliptic classes;
an upper bound on the full rational Chow rank of the CM motive is still needed.
The crepant-resolution theorems classify admissible Brauer classes; classification
of individual resolving orders within a class remains a separate question.

\section{Tensor rank and the elliptic source}

\subsection{The tensor and the arithmetic question}

For a field $K$, a $3\times3$ matrix $M(x,y,z)$ of linear forms represents a tensor in $(K^3)^*\otimes K^3\otimes K^3$. Its tensor rank is the least number $r$ for which
\begin{equation}\label{eq:rank-definition}
 M(x,y,z)=\sum_{i=1}^{r}\ell_i(x,y,z)u_iv_i^{\tr},
 \qquad u_i,v_i\in K^3,
\end{equation}
with linear forms $\ell_i$ over $K$. In particular, the field of the decomposition coefficients is part of the definition.

For $d\ne0$, consider
\begin{equation}\label{eq:family}
 M_d(x,y,z)=\begin{pmatrix}x&0&y\\0&-z&x\\y&x&-d^2z\end{pmatrix},
 \qquad T_d=[M_d].
\end{equation}
The tensor has seven nonzero coordinates. Its determinant is
\begin{equation}\label{eq:det}
 \det M_d=y^2z-x^3+d^2xz^2,
\end{equation}
so the determinant curve is
\[
 E_d:\quad y^2z=x^3-d^2xz^2.
\]
This cubic is smooth when $\operatorname{char}K\ne2$ and $d\ne0$.

A positive rational number is \emph{congruent} if it is the area of a right triangle with positive rational side lengths.

\begin{theorem}\label{entry4}\label{orig208-4}\label{thm:main}
For every $d\in\Q_{>0}$,
\[
 \rank_{\Q}T_d=
 \begin{cases}
 4,&d\text{ is congruent},\\
 5,&d\text{ is not congruent}.
 \end{cases}
\]
For every place $v$ of $\Q$, including the real place,
\[
 \rank_{\Q_v}T_d=4.
\]
These values also equal the minimum lengths of decompositions in which the two matrix factors in every summand coincide, so that $u_i=v_i$ in \eqref{eq:rank-definition}.
\end{theorem}

\begin{corollary}\label{entry5}\label{orig208-5}\label{cor:one}
The tensor $T_1$, with seven nonzero coordinates in $\{1,-1\}$, satisfies
\[
 \rank_{\Q}T_1=5,
 \qquad \rank_{\R}T_1=\rank_{\Q_p}T_1=4
 \quad\text{for every prime }p.
\]
\end{corollary}

Thus local rank tests at all places can leave a strict gap from rational rank in this fixed format. For positive integer $d$, the input tensor uses $O(\log d)$ bits. Theorem~\ref{thm:main} places the congruent-number decision problem inside the exact rational rank problem for this seven-coordinate family. Section~\ref{sec:witness} gives the explicit witness conversions and their precise complexity.

The general relation between tensors and arithmetic already has substantial precedents. Schaefer and \v{S}tefankovi\v{c} prove universality for tensor rank, and Shitov gives reductions from polynomial solvability that work uniformly over extensions of the coefficient domain \cite{c208-SS,c208-Shitov}. Those constructions allow the tensor format to grow. Bhargava and Ho classify nondegenerate $3\times3\times3$ tensor orbits by genus-one curves with line-bundle data \cite{c208-BH}. Section~\ref{sec:general} uses that correspondence to give a criterion for rank four over the original field.

Arithmetic questions about determinantal representations are also closely related. Ishitsuka proves local-global failures for the existence of linear determinantal representations of elliptic curves \cite{c208-Ishitsuka}, while Ishitsuka and Ito prove a local-global principle for symmetric determinantal representations of smooth plane cubics \cite{c208-II}. The matrices \eqref{eq:family} already give symmetric representations over $\Q$; their four-term decomposability imposes the further condition in Theorem~\ref{thm:main}. The explicit formulas and the exact ranks four and five are the focus here.

\subsection{Four summands give a complete quadrilateral}

Four lines in a projective plane, with no three concurrent, form a \emph{complete quadrilateral}; its vertices are their six pairwise intersections. These vertices arise directly from any four-term decomposition with smooth determinant.

\begin{lemma}\label{entry6}\label{orig208-6}\label{lem:six}
Let $M$ be a $3\times3$ matrix of linear forms over a field $K$, and suppose $C=\{\det M=0\}\subset\PP^2_K$ is a smooth plane cubic. The tensor $[M]$ has rank at least four over every field extension. If its rank over $K$ is four, then $C$ contains the six distinct $K$-rational vertices of a complete quadrilateral.
\end{lemma}

\begin{proof}
A decomposition with at most three terms makes $\det M$ zero or a scalar multiple of a product of three linear forms. A smooth plane cubic excludes both possibilities, also after extension of scalars.

Suppose $M=\sum_{i=1}^4\ell_i u_iv_i^{\tr}$. Let $U,V$ be the $3\times4$ matrices with columns $u_i,v_i$. The Cauchy--Binet formula gives
\begin{equation}\label{eq:cb}
 \det M=\sum_{i=1}^4c_i\prod_{j\ne i}\ell_j,
 \qquad c_i=\det U_{\widehat i}\det V_{\widehat i}.
\end{equation}
Every $\ell_i$ is nonzero, since a zero summand would give rank at most three. Every $c_i$ is nonzero. Otherwise $\ell_i$ divides the determinant, contradicting smoothness. No two forms are proportional, since that also gives a linear factor.

If three zero lines were concurrent, at their intersection at most one summand of $M$ would survive. The matrix would have rank at most one, so every cofactor and hence every first derivative of $\det M$ would vanish. This again contradicts smoothness. The four lines therefore have six distinct $K$-rational intersections. At each intersection two summands vanish, so $M$ has rank at most two there. All six intersections belong to $C$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.12, every node/.style={font=\small}]
 \draw[blue!65!black,thick] (-1,-.9)--(-1,2.6) node[above] {$\ell_1=0$};
 \draw[teal!75!black,thick] (-3.25,-.5)--(3.25,-.5) node[right] {$\ell_2=0$};
 \draw[orange!80!black,thick] (-3.2,-.74)--(1.35,2.445) node[above right] {$\ell_3=0$};
 \draw[violet!70!black,thick] (-1.55,2.585)--(3.2,-.74) node[below right] {$\ell_4=0$};
 \foreach \a/\b in {-1/-.5,-1/.8,-1/2.2,-2.857142857/-.5,2.857142857/-.5,0/1.5}
  \filldraw[fill=white,draw=black] (\a,\b) circle (2.5pt);
 \node[below left,fill=white,inner sep=1pt] at (-1,-.5) {$p_{12}$};
 \node[left,fill=white,inner sep=1pt] at (-1,.8) {$p_{13}$};
 \node[right,fill=white,inner sep=1pt] at (-1,2.2) {$p_{14}$};
 \node[above left,fill=white,inner sep=1pt] at (-2.857142857,-.5) {$p_{23}$};
 \node[above right,fill=white,inner sep=1pt] at (2.857142857,-.5) {$p_{24}$};
 \node[above,fill=white,inner sep=1pt] at (0,1.5) {$p_{34}$};
\end{tikzpicture}
\caption{The six vertices forced by a four-term decomposition. Each of the four lines cuts the determinant cubic in its three displayed vertices. The cubic itself is omitted. Opposite vertices will determine the marked two-torsion point in Theorem~\ref{thm:criterion}.}
\label{fig:quadrilateral}
\end{figure}

\subsection{Explicit four-term and five-term formulas}

\begin{proposition}\label{entry7}\label{orig208-7}\label{prop:four}
Let $K$ have characteristic different from two. Suppose
\begin{equation}\label{eq:parameters}
 rr'=-d^2,\qquad m^2=r+r',\qquad m(r-r')\ne0.
\end{equation}
Set $v_a=(0,1,-a)^{\tr}$ and $u_\pm=(1,0,\pm m)^{\tr}$. Then
\begin{equation}\label{eq:four}
 \begin{split}
 M_d={}&\frac{x-rz}{r-r'}v_{r'}v_{r'}^{\tr}
 -\frac{x-r'z}{r-r'}v_rv_r^{\tr}\\
 &+\frac{mx+y}{2m}u_+u_+^{\tr}
 +\frac{mx-y}{2m}u_-u_-^{\tr}.
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
The first two summands have entries $(2,2)=-z$, $(2,3)=(3,2)=x$, and
\[
 (3,3)=-(r+r')x+rr'z=-m^2x-d^2z.
\]
The last two summands have entries $(1,1)=x$, $(1,3)=(3,1)=y$, and $(3,3)=m^2x$. Every other entry is zero. Their sum is \eqref{eq:family}.
\end{proof}

The identity holds over the whole ring defined by \eqref{eq:parameters}, with the displayed denominators inverted. If $(r,s)$ is an affine point of $E_d$ with $s\ne0$, put
\begin{equation}\label{eq:point-parameters}
 r'=-d^2/r,\qquad m=s/r.
\end{equation}
The curve equation gives both relations in \eqref{eq:parameters}. Over $\Q$, with $d\ne0$, the remaining denominator is
\[
 r-r'=(r^2+d^2)/r\ne0.
\]
Thus every such rational point gives a rational four-term decomposition.

\begin{proposition}\label{entry8}\label{orig208-8}\label{prop:five}
Over every field, with $e_1,e_2,e_3$ the standard basis,
\begin{equation}\label{eq:five}
 \begin{split}
 M_d={}&(x-y)e_1e_1^{\tr}+(-z-x)e_2e_2^{\tr}
       +(-d^2z-x-y)e_3e_3^{\tr}\\
 &+x(e_2+e_3)(e_2+e_3)^{\tr}
       +y(e_1+e_3)(e_1+e_3)^{\tr}.
 \end{split}
\end{equation}
In particular, $\rank_KT_d\le5$.
\end{proposition}

\begin{proof}
Expansion gives the three coefficient matrices of \eqref{eq:family}.
\end{proof}

\begin{example}\label{ex:six}
For $d=6$, the point $(r,s)=(12,36)$ gives $r'=-3$, $m=3$. The four forms in \eqref{eq:four} have zero lines
\[
 x-12z=0,\quad x+3z=0,\quad 3x+y=0,\quad 3x-y=0.
\]
Their six vertices on $E_6$ are
\[
 O,\quad(0,0),\quad(12,36),\quad(12,-36),\quad(-3,9),\quad(-3,-9).
\]
The point $(12,36)$ gives the triangle $(3,4,5)$ of area six.
\end{example}

\subsection{Rational and local ranks}

\subsubsection{The rational equivalence}

The classical correspondence with right triangles is especially convenient here. For $(r,s)\in E_d(\Q)$ with $s\ne0$, the numbers
\begin{equation}\label{eq:triangle}
 a=\left|\frac{r^2-d^2}{s}\right|,\qquad
 b=\left|\frac{2dr}{s}\right|,\qquad
 c=\left|\frac{r^2+d^2}{s}\right|
\end{equation}
are positive and satisfy $a^2+b^2=c^2$ and $ab/2=d$. Conversely, a triangle $(a,b,c)$ of area $d$ gives
\begin{equation}\label{eq:triangle-point}
 r=\frac{d(c+a)}b,\qquad s=\frac{2d^2(c+a)}{b^2}.
\end{equation}
Substitution using $ab=2d$ and $c^2=a^2+b^2$ proves the curve equation and $s\ne0$. These are witness conversions in both directions; absolute values identify several choices of signs on the elliptic curve.

\begin{proof}[Proof of the rational assertion in Theorem~\ref{thm:main}]
If $d$ is congruent, \eqref{eq:triangle-point} and \eqref{eq:four} give rank at most four, and Lemma~\ref{lem:six} supplies the lower bound.

If $T_d$ has rank four over $\Q$, Lemma~\ref{lem:six} gives six distinct rational points on $E_d$. The only points outside the affine locus $s\ne0$ are
\[
 O,\quad(0,0),\quad(d,0),\quad(-d,0).
\]
At least one of the six points therefore supplies a triangle through \eqref{eq:triangle}. This proves the equivalence. If $d$ is not congruent, the rank is at least five, while Proposition~\ref{prop:five} attains five. Both upper bounds use equal matrix factors in each summand, which also proves the assertion about partially symmetric decompositions.
\end{proof}

\subsubsection{Every completion has rank four}

\begin{proof}[Proof of the local assertion in Theorem~\ref{thm:main}]
Let $K=\R$ or $\Q_p$. In the projective chart $y=1$, write $x=u$ and $z=w$. The equation near $O$ is
\[
 w-u^3+d^2uw^2=0.
\]
Its derivative with respect to $w$ at $(0,0)$ equals one. The real or $p$-adic implicit-function theorem gives infinitely many $K$-points near $O$. This argument also applies at $p=2$.

Choose an affine point $(r,s)$ outside the finite loci $s=0$ and $r^2+d^2=0$. Equations~\eqref{eq:point-parameters} and \eqref{eq:four} give rank at most four. Lemma~\ref{lem:six} gives equality.
\end{proof}

For $d=1$ the local parameters can also be displayed directly. Over $\R$, take $m=1$ and $r,r'=(1\pm\sqrt5)/2$. Over $\Q_p$, take
\[
 m=p^{-1},\quad
 \Delta=p^{-2}\sqrt{1+4p^4},\quad
 r=(m^2+\Delta)/2,\quad r'=(m^2-\Delta)/2.
\]
The square root exists by Hensel's lemma for odd $p$. For $p=2$, its argument is $65\equiv1\pmod8$, which is a square in $\Q_2$. These values satisfy \eqref{eq:parameters}.

\subsubsection{The parameter-one example}

\begin{proof}[Proof of Corollary~\ref{cor:one}]
We recall Fermat's descent. Suppose an integer right triangle has nonzero square area, and choose one with least hypotenuse. Dividing out a common factor preserves the property that its area is a rational square; because that area is an integer, it is an integer square. We may therefore assume the triangle is primitive.

Its legs are $2mn$ and $m^2-n^2$, where $m>n>0$ are coprime and of opposite parity. The area is $mn(m+n)(m-n)$. These four positive factors are pairwise coprime, so each is a square. Write
\[
 m=r^2,\quad n=s^2,\quad m+n=t^2,\quad m-n=u^2.
\]
Both $t$ and $u$ are odd, and
\[
 \left(\frac{t+u}{2}\right)^2+
 \left(\frac{t-u}{2}\right)^2=r^2.
\]
This is an integer right triangle of area $s^2/4$. Since $t^2-u^2=2s^2$ is divisible by eight, $s$ is even and the area is an integer square. Its hypotenuse $r$ is smaller than the original hypotenuse $m^2+n^2$, contradicting minimality.

A rational right triangle of area one would scale to an integer right triangle with square area. Thus one is not congruent, and Theorem~\ref{thm:main} gives the stated ranks.
\end{proof}

The curve $E_1$ itself has rational points. The obstruction concerns its open subset with $s\ne0$, or equivalently the required tensor decompositions.

\subsection{A criterion for all smooth determinant cubics}\label{sec:general}

Let $K$ have characteristic different from two and three. For a nondegenerate $3\times3\times3$ tensor, the Bhargava--Ho correspondence attaches data $(C,L,P)$: a smooth genus-one curve $C$, an actual degree-three line bundle $L$, and a nonzero degree-zero line-bundle class $P$ defined over $K$ \cite[Theorem~5.1 and Corollary~5.4]{c208-BH}. Here $L$ embeds $C$ as the chosen determinant cubic. The marked class may be taken as the difference between the line bundle pulled back by a kernel map and $L$. Switching kernel conventions replaces $P$ by $-P$.

\begin{theorem}\label{entry9}\label{orig208-9}\label{thm:criterion}
Let $T$ have smooth determinant cubic and data $(C,L,P)$ as above. Then $\rank_KT=4$ if and only if $2P=0$ and there are points $A,B,D\in C(K)$ such that
\begin{equation}\label{eq:divisor}
 \OO_C(A+B+D)\cong L
\end{equation}
and the six points
\begin{equation}\label{eq:six-distinct}
 A,\ B,\ D,\ A+P,\ B+P,\ D+P
\end{equation}
are pairwise distinct. Translation uses the natural action of $\Jac(C)$ on $C$.
\end{theorem}

\begin{proof}
Suppose first that $T$ has rank four, and label the vertices from Lemma~\ref{lem:six} by $p_{ij}=\{\ell_i=\ell_j=0\}$. Its four line divisors satisfy
\[
 \sum_{j\ne i}p_{ij}\sim L.
\]
In $\Pic^0(C)$ put
\[
 \alpha=p_{12}-p_{34},\quad
 \beta=p_{13}-p_{24},\quad
 \gamma=p_{14}-p_{23}.
\]
Subtracting the line-divisor relations gives $\beta+\gamma=0$, $\alpha+\gamma=0$, and $\alpha+\beta=0$. Thus $\alpha=\beta=\gamma$ and $2\alpha=0$. The common class is nonzero: two distinct degree-one points on a genus-one curve cannot be linearly equivalent.

We identify this class with $P$. Every three-column minor in the two factor matrices is nonzero by \eqref{eq:cb}. Constant left and right basis changes, and rescaling the four forms, put the pencil into
\begin{equation}\label{eq:normal}
 N=\operatorname{diag}(\ell_1,\ell_2,\ell_3)
       +\ell_4\mathbf1(r_1,r_2,r_3),\qquad r_1r_2r_3\ne0.
\end{equation}
At $p_{i4}$ the right kernel is $e_i$. At $p_{jk}$, for $\{i,j,k\}=\{1,2,3\}$, its $i$th coordinate is zero and its other two coordinates are nonzero. The pullback of $\OO_{\PP^2}(1)$ by the kernel map has degree three \cite[Section~5.1.1]{c208-BH}. The divisor of its $i$th coordinate is consequently
\[
 p_{j4}+p_{k4}+p_{jk}.
\]
Subtracting the divisor $p_{i4}+p_{j4}+p_{k4}$ of $\ell_4$ identifies its degree-zero difference from $L$ with $p_{jk}-p_{i4}=\alpha$. Thus $P=\alpha$, with either sign convention. Taking $A=p_{12}$, $B=p_{13}$, and $D=p_{14}$ proves the necessary conditions.

Conversely suppose \eqref{eq:divisor} and \eqref{eq:six-distinct} hold with $2P=0$. Label
\[
 p_{12}=A,\quad p_{13}=B,\quad p_{14}=D,\qquad
 p_{34}=A+P,\quad p_{24}=B+P,\quad p_{23}=D+P.
\]
Each of the four sums $\sum_{j\ne i}p_{ij}$ is linearly equivalent to $L$, since the additional translations occur twice. The complete degree-three system gives a $K$-line $\ell_i=0$ through each triple. Distinctness of the six points implies that these are four distinct lines with no three concurrent.

Every cubic through the six vertices is a linear combination of the four products $\prod_{j\ne i}\ell_j$. Indeed, restrict a cubic to $\ell_i$, where it vanishes at its three distinct vertices. Its restriction is a scalar multiple of the product of the other three line restrictions. Subtract that multiple of $\prod_{j\ne i}\ell_j$; this subtraction changes no restriction to another line. After four such subtractions the remaining cubic is divisible by four distinct linear forms, and hence is zero.

Write the equation of $C$ as $F=\sum_i c_i\prod_{j\ne i}\ell_j$. Smoothness gives $c_i\ne0$. The matrix \eqref{eq:normal}, with $r_i=c_i/c_4$, has determinant $F/c_4$ and a four-term decomposition. The kernel-divisor calculation just given shows that its marked class is $P$. Its data are therefore $(C,L,P)$. The orbit correspondence over $K$ identifies this tensor with $T$, and Lemma~\ref{lem:six} gives rank exactly four.
\end{proof}

\begin{corollary}\label{entry10}\label{orig208-10}\label{cor:counts}
Assume $P$ has order two. The number of rational points gives the following complete alternatives:
\begin{center}
\begin{tabular}{ll}
\toprule
$C(K)$ & Consequence for $\rank_KT$\\
\midrule
Empty or of size at most four & Greater than four\\
Exactly six points & Four exactly when the embedding has a $K$-rational flex\\
At least eight points, or infinite & Four\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
If $C(K)\ne\varnothing$, choose an origin $O$, let $G=\Jac(C)(K)$, and put $H=G/\langle P\rangle$ and $\delta=[L-3O]$. Theorem~\ref{thm:criterion} asks whether the image of $\delta$ is a sum of three distinct elements of $H$. Chosen lifts have sum $\delta$ or $\delta+P$; changing one lift by $P$ corrects the latter possibility.

If $|H|=m\ge4$ is finite, there are $m(m-1)$ ordered pairs $x\ne y$. For $z=\delta-x-y$, at most $m$ pairs have $z=x$ and at most $m$ have $z=y$. Since $m(m-3)>0$, an admissible triple exists. If $H$ is infinite, fix $x$ and avoid $y=x$, $y=\delta-2x$, and the finite set solving $2y=\delta-x$. Multiplication by two has finite fibers, also on this quotient.

If $|G|=6$, then $G$ is cyclic and $H$ has order three. Its three elements sum to zero, so the condition is $\delta\in\langle P\rangle=3G$. This is equivalent to $L\cong\OO_C(3Q)$ for some $Q\in C(K)$, which is exactly the rational-flex condition. Fewer than three cosets cannot give six distinct points. Translation by $P$ is fixed-point-free, so finite nonempty $C(K)$ has even size and the alternatives exhaust the possibilities.
\end{proof}

\subsection{A five-term bound over the coefficient field}

\begin{theorem}\label{entry11}\label{orig208-11}\label{thm:AR01}
Let $K$ be an infinite field of characteristic different from two, and let
$W\subseteq\operatorname{Sym}^2(K^3)$ have dimension at most four. There are
five vectors $u_1,\ldots,u_5\in K^3$ such that
\[
 W\subseteq\operatorname{span}_K\{u_i u_i^{\mathsf T}:1\leq i\leq5\}.
\]
Consequently every tensor whose symmetric $3\times3$ slices span a space of
dimension at most four has a decomposition into at most five terms, with equal
factors in its two symmetric slots.
\end{theorem}

\begin{proof}
Enlarge $W$ to dimension four if necessary, and let $N=W^\perp$ be its
two-dimensional space of annihilating quadratic forms. Write $B\subseteq
\mathbb P^2$ for their common zero locus and put $U=\mathbb P^2\setminus B$.
The incidence variety
\[
 X=\{(u,[q])\in U\times\mathbb P(N):q(u)=0\}
\]
is a projective-space bundle over $U$. More generally its relative dimension
is $\dim N-2$ when the argument is applied without enlarging $W$.
It is geometrically irreducible and $K$-rational, so its $K$-points are
Zariski dense.

The open subset of $X$ where $u$ is a smooth point of $q=0$ is nonempty.
Over an algebraic closure, a linear space of quadratic forms of dimension
at least two contains a reduced conic: two independent rank-one forms have
a rank-two sum. Choose such a $q$. If its entire zero set lay in $B$, then
$q$ would divide every element of $N$, which contradicts $\dim N\geq2$.
Thus $q$ has a smooth point outside $B$.

Choose a $K$-point in this nonempty incidence open. The resulting conic
is either a smooth rational conic or a pair of distinct $K$-lines. Its
$K$-points are dense, and their Veronese images span $q^\perp$: a quadratic
form vanishing on all these points is a scalar multiple of $q$. Five such
images form a basis of this five-dimensional hyperplane, which contains $W$.
\end{proof}

The proof is effective over a number field by enumerating $(u,q)$ until the
smoothness condition is met and then parametrizing the conic. It makes no
polynomial running-time claim.

\begin{corollary}\label{entry12}\label{orig208-12}\label{cor:AR02}
Over a number field, a $3\times3\times3$ tensor with smooth determinant cubic
and nonzero rational marked two-torsion class has rank four or five.
When the displayed matrix slices are symmetric, its ordinary rank equals
its minimum decomposition length with equal factors in the two symmetric slots.
\end{corollary}

\begin{proof}
The marked two-torsion line bundle has a symmetric determinantal
representation. Uniqueness of its minimal linear presentation makes the
displayed matrix equivalent to this symmetric representative by independent
changes of basis in its two matrix slots. Ordinary tensor rank is invariant
under those changes, so Theorem~\ref{thm:AR01} gives the upper bound five.
Smoothness gives the lower bound four.

Suppose now that the displayed matrix is symmetric. In ordinary rank four,
the complete-quadrilateral criterion constructs a symmetric four-term
representative with the same marked line bundle. Two symmetric minimal
representations of that line bundle differ by a scalar and a congruence,
which preserve the length of a decomposition with equal matrix factors.
In ordinary rank five, Theorem~\ref{thm:AR01} supplies five such terms
directly. This proves the asserted equality in both cases.
\end{proof}

\subsection{Congruent numbers and weighted Waring rank}

For $d\ne0$, put
\[
 G_d(x,y,z)=3xy^2-3d^2x^2z-d^4z^3.
\]
Its \emph{weighted Waring rank} over $K$ is the least $r$ in an expression
$G_d=\sum_{i=1}^r\lambda_i\ell_i^3$, with $\lambda_i\in K$ and
$K$-linear forms $\ell_i$. The weights are part of the definition and
need not be cubes in $K$.

\begin{theorem}\label{entry13}\label{orig208-13}\label{thm:AR06}
For every positive rational $d$, the weighted Waring rank of $G_d$ over
$\mathbb Q$ is four exactly when $d$ is congruent, and is five otherwise.
It is four over $\mathbb R$ and every $\mathbb Q_p$.
The same conclusions hold for the ordinary tensor rank of its symmetric
coefficient tensor.
\end{theorem}

\begin{proof}
The coefficient tensor is represented by
\[
 H_d=\frac16\operatorname{Hess}(G_d)
 =\begin{pmatrix}-d^2z&y&-d^2x\\y&x&0\\-d^2x&0&-d^4z\end{pmatrix}.
\]
Let $P$ order the original rows as $(3,1,2)$ and let
$D=\operatorname{diag}(1,1,-d^2)$. Then
\[
 H_d=DP M_dP^{\mathsf T}D,
 \qquad \det H_d=d^4(y^2z-x^3+d^2xz^2).
\]
Its ordinary rank therefore equals that of $T_d$.
The universal five-cube identity is
\[
 G_d=\frac{(x+y)^3+(x-y)^3-d(x+dz)^3+d(x-dz)^3}{2}-x^3.
\]
If $(r,s)\in E_d(K)$ with $s(r^2+d^2)\ne0$, put
$r'=-d^2/r$, $m=s/r$, and $\Delta=r-r'$. Then
\[
 G_d=\frac{r'^2(x-rz)^3-r^2(x-r'z)^3}{\Delta}
       +\frac{(mx+y)^3+(mx-y)^3}{2m}.
\]
Expansion proves this identity under $rr'=-d^2$ and $m^2=r+r'$.
The rational triangle and local-point constructions provide its parameters.
Conversely, four weighted cubes give four ordinary tensor terms, so the
six-point argument recovers a rational triangle. Smoothness excludes ranks
below four, and the five-cube identity completes the proof.
\end{proof}

\subsection{An explicit tensor with a Tate--Shafarevich obstruction}

The cubic
\[
 F=3x^3-13x^2y+4x^2z+2xy^2+xyz-y^3-5y^2z-yz^2+z^3
\]
represents a nonzero class in $\operatorname{Sha}(E/\mathbb Q)[3]$ for
$E:y^2+xy=x^3+x^2-1154x-15345$; this is the unconditional example in
\cite[Section~8]{c208-CFOSS3}. Its Jacobian has full rational two-torsion, since
\[
 4x^3+5x^2-4616x-61380=(x+18)(x+22)(4x-155).
\]
The fully symmetric tensor
\[
 M=\begin{pmatrix}
 4x-y&-x-2y&-z\\
 -x-2y&-2x+8y-3z&-3y+z\\
 -z&-3y+z&-x+y
 \end{pmatrix}
\]
has determinant $3F$. It is one sixth of the Hessian of
\[
 G=4x^3-3x^2y-6xy^2-3xz^2+8y^3-9y^2z+3yz^2.
\]

\begin{theorem}\label{entry14}\label{orig208-14}\label{thm:AR07}
The tensor $[M]$ has rank five over $\mathbb Q$ and rank four over every
completion. Its determinant curve has no rational point.
\end{theorem}

\begin{proof}
A rational four-term decomposition would give six points on $F=0$.
Local solubility and the two-torsion criterion give rank four at every
completion, while Theorem~\ref{thm:AR01} gives the upper bound five over
$\mathbb Q$. For an explicit expression $M=\sum_i\ell_iv_iv_i^{\mathsf T}$,
take
\[
 v_1=(0,-2,1),\ v_2=(-3,-5,5),\ v_3=(-4,0,3),\
 v_4=(-3,1,1),\ v_5=(0,2,1)
\]
and
\[
 \begin{split}
 \ell_1&=-(40x-109y-5z)/24,\quad
 \ell_2=(7x-13y-4z)/42,\\
 \ell_3&=-(14x-17y-9z)/28,\quad
 \ell_4=(49x-37y-20z)/42,\\
 \ell_5&=-(28x+65y+41z)/168.
 \end{split}
\]
Expansion gives the identity.
\end{proof}

\subsection{Witnesses and specialization}\label{sec:witness}

\begin{proposition}\label{entry15}\label{orig208-15}\label{prop:complexity}
The map $d\mapsto T_d$ gives a polynomial-time many-one reduction from positive-integer congruent-number decision to rational rank-four decision in format $3\times3\times3$. Given $d>0$ and either a rational right triangle of area $d$ or a rational four-term decomposition of $T_d$, a witness of the other kind can be produced in polynomial time in the total bit length of the supplied input and witness.
\end{proposition}

\begin{proof}
The seven nonzero tensor entries have absolute value at most $d^2$, so the tensor encoding has length $O(\log d)$. Theorem~\ref{thm:main} proves the decision equivalence.

For a triangle witness, use \eqref{eq:triangle-point}, \eqref{eq:point-parameters}, and \eqref{eq:four}. For a four-term decomposition, compute the six line intersections by cross products. Lemma~\ref{lem:six} ensures that one intersection is an affine point $(r,s)$ with $s\ne0$; choose such an intersection and use \eqref{eq:triangle}. Each direction uses a bounded number of rational operations and comparisons. Their bit complexity is polynomial in the bit lengths supplied.
\end{proof}

This statement concerns conversion of given witnesses. It provides no bound polynomial in $\log d$ for the size of a smallest witness. That distinction is relevant to algorithms for exact rational tensor decomposition; field-dependent reconstruction questions are discussed in \cite{c208-BSV}.

\begin{proposition}\label{entry16}\label{orig208-16}\label{prop:generic}
Let $k$ be a field of characteristic zero and let $d$ be transcendental over $k$. Then
\[
 \rank_{k(d)}T_d=5.
\]
For rational $q\ne0$,
\[
 \rank_\Q T_{q^2}=5,\qquad \rank_\Q T_{6q^2}=4.
\]
Both displayed sets of positive rational parameters are dense in $\R_{>0}$ and Zariski dense in the parameter line. The geometric rank is four at every nonzero parameter.
\end{proposition}

\begin{proof}
Extend $k(d)$ to $k(t)$ by $d=t^2$. The change $x=t^2X$, $y=t^3Y$ identifies $E_d$ with the constant curve $E_1:Y^2=X^3-X$. Every $k(t)$-point of $E_1$ is constant. Indeed, it defines a rational map $\PP^1_k\dashrightarrow E_1$, which extends by properness; a nonconstant map would contradict Riemann--Hurwitz after extension to an algebraic closure.

For a point descending to $k(d)$, the involution $t\mapsto-t$ fixes $t^2X$ and sends $t^3Y$ to its negative. Thus $Y=0$, apart from the point at infinity. It follows that
\[
 E_d(k(d))=\{O,(0,0),(d,0),(-d,0)\}.
\]
Lemma~\ref{lem:six} excludes rank four, and \eqref{eq:five} gives five.

A triangle of area $q^2$ scales to one of area one, which the descent above excludes. Scaling the $(3,4,5)$ triangle by $|q|$ gives area $6q^2$. Density follows from density of the positive rationals and continuity of squaring. Each set is infinite, hence Zariski dense on a line. Over an algebraically closed field the elliptic curve has infinitely many points, so \eqref{eq:four} and Lemma~\ref{lem:six} give geometric rank four.
\end{proof}

\begin{corollary}\label{entry17}\label{orig208-17}\label{cor:constructible}
The set $\{d\in\Q^*:\rank_\Q T_d=4\}$ is not the set of rational points of a Zariski-constructible subset of $\mathbb G_{m,\Q}$.
\end{corollary}

\begin{proof}
A constructible subset of this irreducible curve is finite or contains a cofinite open subset. Proposition~\ref{prop:generic} supplies infinitely many rational parameters of each rank, excluding both possibilities.
\end{proof}

\section{Arithmetic computation and fields of decomposition}

\subsection{Selmer coverings and the complete Mordell--Weil rank}

Let $K$ be a number field, let $E/K$ be an elliptic curve, and choose
$P\in E(K)[2]\setminus\{0\}$. Every element $\alpha$ of the finite group
$\operatorname{Sel}_3(E/K)$ has a labelled plane-cubic representative
$(C_\alpha,L_\alpha)$, with its Jacobian identification and $3$-covering map.
Explicit descent computes these data \cite{c208-CFOSS1,c208-CFOSS2,c208-CFOSS3}.
Local solubility makes the Brauer--Severi obstruction vanish locally, and
Brauer--Hasse--Noether makes it vanish over $K$.

There is a direct actual line bundle representing the chosen two-torsion
class. Translation $\tau_P$ is defined on the $E$-torsor $C_\alpha$, and
\[
 \mathcal P_\alpha=\tau_P^*L_\alpha\otimes L_\alpha^{-1}
\]
has degree-zero class $-3P=P$. It is nontrivial, has order two, and has
no sections. Hence it is a non-effective theta characteristic and supplies
a symmetric linear determinantal representation $M_\alpha$ of $C_\alpha$;
see \cite[Theorem~2.2 and Proposition~4.2]{c208-II}.
No rational point on $C_\alpha$ is used.

This construction is effective by the minimal presentation of the graded
module associated with $\mathcal P_\alpha$,
\[
 0\longrightarrow\mathcal O_{\mathbb P^2}(-2)^3
 \longrightarrow\mathcal O_{\mathbb P^2}(-1)^3
 \longrightarrow i_*\mathcal P_\alpha\longrightarrow0.
\]
Its self-duality gives a symmetric matrix. For computability alone, one can
also enumerate symmetric matrices and test the determinant and theta class;
the existence theorem guarantees termination.
Write $T_\alpha=[M_\alpha]$. Every $T_\alpha$ has rank four at every
completion of $K$, since its smooth determinant curve has a local point and
therefore infinitely many local points.

\begin{proposition}\label{entry18}\label{orig208-18}\label{prop:AR03}
If $\operatorname{rank}E(K)>0$, then
\[
 \operatorname{rank}_K T_\alpha=4
 \quad\Longleftrightarrow\quad C_\alpha(K)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \alpha\in\operatorname{im}\bigl(E(K)/3E(K)\to\operatorname{Sel}_3(E/K)\bigr).
\]
The remaining tensors have rank five. Every nonzero class in
$\operatorname{Sha}(E/K)[3]$ gives such a rank-five tensor, without the
positive-rank assumption.
\end{proposition}

\begin{proof}
A four-term decomposition supplies six rational points. Conversely a point
on $C_\alpha$ identifies its rational points with $E(K)$; positive rank makes
this set infinite, so the complete-quadrilateral criterion applies.
Corollary~\ref{cor:AR02} gives rank five otherwise. The final equivalence is
the Kummer exact sequence.
\end{proof}

\begin{theorem}\label{entry19}\label{orig208-19}\label{thm:AR04}
For elliptic curves over a fixed number field with a rational nonzero
two-torsion point, computation of the full Mordell--Weil rank is
Turing-equivalent to deciding rank four for $3\times3\times3$ tensors with
symmetric matrix slices and smooth determinant cubic. In the forward
reduction every queried tensor has rank four over every completion.
\end{theorem}

\begin{proof}
First suppose tensor rank-four decision is available. Compute the full labelled
group $S=\operatorname{Sel}_3(E/K)$ and its tensors $T_\alpha$. Put
\[
 N=\#\{\alpha\in S:\operatorname{rank}_K T_\alpha=4\},
 \qquad t=\#E(K)[3],\qquad r=\operatorname{rank}E(K).
\]
The Kummer image has cardinality $3^rt$. If $r>0$, Proposition~\ref{prop:AR03}
gives $N=3^rt$. If $r=0$, every rank-four tensor still supplies a rational
point, so $N\leq t$. Consequently
\[
 r=\begin{cases}0,&N\leq t,\\ \log_3(N/t),&N>t.\end{cases}
\]
The inequality branch includes every small torsion exception. Distinct
labelled Selmer elements are counted separately even when their underlying
cubics coincide, as can happen for $\alpha$ and $-\alpha$.

Conversely suppose Mordell--Weil rank computation is available. Given $T$,
compute its determinant cubic $C$, its Jacobian $E$, its nonzero two-torsion
mark $P$, and $L=\mathcal O_C(1)$. Decide local solubility of $C$. Good reduction
and the genus-one Hasse bound handle all but finitely many places. At each
remaining finite place, search simultaneously for a strong Hensel witness
and for a prime-power level with no primitive projective solution.
Smoothness and compactness show that one search terminates. The archimedean
conditions are effective as well. A local obstruction excludes rank four.

If $C$ is everywhere locally soluble, the actual line bundle $L$ gives the
canonical $3$-covering
\[
 C\longrightarrow E,\qquad Q\longmapsto[3Q-L].
\]
It has degree nine and needs no choice of origin on $C$. Explicit descent
identifies its class $\alpha\in S=\operatorname{Sel}_3(E/K)$.
Equivalently, Lemma~\ref{lem:AR-cover-recognition} matches the model against
the finite list using $E$-oriented polarized isomorphisms commuting with
the canonical covering maps. This retains the exact Selmer label.

Compute $r=\operatorname{rank}E(K)$, $t=\#E(K)[3]$, and $B=3^rt$.
Enumerate $K$-points in parallel on all labelled $3$-Selmer covering curves.
Mark a class when a point is found, and stop after $B$ classes are marked.
Exactly $B$ classes have points, by the Kummer exact sequence. Each soluble
curve is encountered at a finite stage, so this search terminates and
identifies the entire Kummer image. It therefore decides $C(K)\ne\varnothing$.

If $C(K)$ is empty, the rank is five. If it is nonempty and $r>0$, the rank
is four. When $r=0$, the finite torsion group $E(K)$ is effectively computable.
A found point identifies all of $C(K)$ with this finite group. Enumerate
triples $A,B,D$ and apply the complete-quadrilateral criterion, testing
$\mathcal O_C(A+B+D)\cong L$ and distinctness of
$A,B,D,A+P,B+P,D+P$. This determines whether the rank is four or five.
\end{proof}

The Selmer computations used here are unconditional. In particular,
\cite[Theorem~2.2]{c208-CFOSS3} gives an algorithm over every number field.
Class and unit groups affect efficiency, not termination. Neither reduction
assumes finiteness of the entire Tate--Shafarevich group or a bound on the
heights of rational points.

\begin{corollary}\label{entry20}\label{orig208-20}\label{cor:AR05}
The same tensor-rank oracle computes the Kummer image and the finite group
$\operatorname{Sha}(E/K)[3]$ for every elliptic curve with rational nonzero
two-torsion.
\end{corollary}

\begin{proof}
Compute the rank by Theorem~\ref{thm:AR04}, find the entire Kummer image by
its terminating point search, and take its quotient in the labelled Selmer group.
\end{proof}

\subsection{Arbitrary elliptic curves and genus-one solubility}

\begin{theorem}\label{entry21}\label{orig208-21}\label{thm:AR08}
Uniformly over number fields, computing the Mordell--Weil rank of arbitrary
elliptic curves is Turing-equivalent to rank-four decision for nondegenerate
$3\times3\times3$ tensors with symmetric matrix slices. For an input $E/K$,
the forward reduction queries tensors only over $L=K(E[2])$, a Galois
extension of degree at most six. For $E/\mathbb Q$, all tensor coefficient
fields therefore have degree at most six over $\mathbb Q$.
\end{theorem}

\begin{proof}
The reverse reduction follows from Theorem~\ref{thm:AR04}. For the forward
reduction compute $L=K(E[2])$ and $\Gamma=\operatorname{Gal}(L/K)$.
The tensor oracle determines $r_L=\operatorname{rank}E(L)$.

Compute $E(L)_{\rm tors}$, $\operatorname{Sel}_3(E/L)$, and the Kummer image
of the torsion subgroup. Enumerate $L$-points until their Kummer images,
modulo the torsion image, span a space of dimension $r_L$. This terminates
because that quotient of the full Kummer image has dimension $r_L$.
Select points $Q_1,\ldots,Q_{r_L}$ with independent images. They are
$\mathbb Z$-independent modulo torsion: an integral dependence can be divided
until its coefficients are not all divisible by three, contradicting the
independence of the Kummer images. Thus they form a basis of
$E(L)\otimes\mathbb Q$ and generate a finite-index subgroup modulo torsion.

For each $\sigma\in\Gamma$ and each $i$, enumerate integers $a>0,n_j$ and
a torsion point $\tau$ until
\[
 a\sigma(Q_i)=\sum_j n_jQ_j+\tau.
\]
A relation exists by finite index, and equality is decidable by exact
elliptic-curve arithmetic. Its coefficients $n_j/a$ give the unique rational
coordinates of $\sigma(Q_i)$. This computes the rational representation of
$\Gamma$ on $E(L)\otimes\mathbb Q$.

The dimension of its fixed space is $\operatorname{rank}E(K)$.
Indeed, after multiplying a fixed rational vector into a point $R\in E(L)$,
each $\sigma(R)-R$ is torsion. Multiplication by the torsion exponent gives
a $K$-rational point. Rational linear algebra computes the required dimension.
\end{proof}

The field extension in this theorem is part of the reduction. The statement
for tensor queries over a fixed field retains the rational two-torsion hypothesis.

\begin{theorem}\label{entry22}\label{orig208-22}\label{thm:AR09}
Uniformly over number fields, the following tasks are Turing-equivalent:
rank-four decision for $3\times3\times3$ tensors with smooth determinant cubic and symmetric
matrix slices; computation of arbitrary elliptic-curve Mordell--Weil ranks;
and rational-point decision for smooth projective genus-one curves.
The reduction from genus-one solubility over $K$ to tensor rank uses
coefficient fields of degree at most six over $K$.
\end{theorem}

\begin{proof}
The first two tasks are equivalent by Theorem~\ref{thm:AR08}.
Given a genus-one curve $C/K$, choose an actual ample line bundle $L$ of
degree $n\geq3$ from a projective embedding, and put $E=\operatorname{Jac}(C)$.
Decide local solubility. If it fails, there is no rational point. Otherwise
$Q\mapsto[nQ-L]$ gives a labelled class in $\operatorname{Sel}_n(E/K)$.
Compute $r=\operatorname{rank}E(K)$ and enumerate points on all labelled
$n$-Selmer representatives until $n^r\#E(K)[n]$ classes have points.
Exactly this many classes lie in the Kummer image, so the procedure terminates
and decides solubility of $C$.

Conversely, use genus-one solubility to identify the Kummer image in
$\operatorname{Sel}_3(E/K)$. If its cardinality is $B$, then
$\operatorname{rank}E(K)=\log_3(B/\#E(K)[3])$.
The effective all-$n$ descent input is
\cite[Theorem~2.2]{c208-CFOSS3}, together with the covering constructions of
\cite{c208-CFOSS1,c208-CFOSS2}.
\end{proof}

\subsection{Effective recognition of labelled coverings}

\begin{lemma}\label{entry23}\label{orig208-23}\label{lem:AR-cover-recognition}
Let $K$ be a number field, let $E/K$ be an elliptic curve, and let $n\geq3$.
Suppose that $(C,L)$ is a genus-one curve with an actual degree-$n$ line
bundle and a specified identification $\operatorname{Jac}(C)=E$.
Its canonical covering
\[
 \phi_L:C\longrightarrow E,\qquad Q\longmapsto[nQ-L],
\]
can be matched effectively to its labelled class in any complete list of
$n$-covering representatives containing that class.
\end{lemma}

\begin{proof}
Embed each curve by the complete linear system of its degree-$n$ line
bundle. Given a representative $(C_\alpha,L_\alpha,\phi_\alpha)$, form the
scheme of projective isomorphisms $g:C\to C_\alpha$ satisfying
$\phi_\alpha\circ g=\phi_L$. Its equations are computable by substitution
in the homogeneous ideals and in the rational functions defining the
covering maps. Work in the finitely many matrix charts in which a chosen
entry is one and the determinant is inverted.

Over $\overline K$, such covering isomorphisms form a torsor under $E[n]$.
In particular this scheme is finite and \'etale. A covering isomorphism
induces the identity on the specified Jacobian and preserves the line
bundle: after identifying the two Jacobians, the equality of covering maps
is precisely $g^*L_\alpha\cong L$. Thus all covering isomorphisms are
represented in these projective matrix charts.

Solving a finite \'etale scheme over a number field is effective, by
computing its finite coordinate algebra and its degree-one residue-field
factors. A representative has a $K$-rational covering isomorphism exactly
when it has the required label. The Jacobian identification must be
retained: un-oriented projective equivalence can identify distinct labels,
including $\alpha$ and $-\alpha$.
\end{proof}

For completeness, the independence step in Theorem~\ref{thm:AR08} can be
carried out entirely in the free abelian group
$E(L)/E(L)_{\rm tors}$. A nonzero relation among the chosen points can be
divided by the greatest common divisor of its coefficients in this group.
The resulting primitive relation has a coefficient not divisible by three,
contradicting independence in
$E(L)/(3E(L)+E(L)_{\rm tors})$. No division of a torsion point, height
calculation, or saturation certificate is needed.

\subsection{The exact field degree needed for four summands}
\label{sec:minimum-field-degree}

Throughout this section, $K$ has characteristic different from two and three,
and $T$ has a smooth determinant cubic $C$ and marked data $(C,L,P)$ with
$P\ne0$ and $2P=0$. Thus the geometric tensor rank is four. Let
$E=\operatorname{Jac}(C)$ and let $\pi:E\to E'=E/\langle P\rangle$ be the
two-isogeny. The following construction makes the field-degree bound uniform.

\begin{lemma}\label{entry24}\label{orig208-24}\label{lem:one-point-configuration}
Define the $K$-morphism
\[
 \psi_L:C\longrightarrow E,
 \qquad Q\longmapsto[\mathcal O_C(3Q)\otimes L^{-1}].
\]
There is a finite \'etale subscheme $B_L\subset C$ of degree $216$ such that,
for every extension $F/K$ and every $Q\in(C\setminus B_L)(F)$, the points
\[
 A=Q,\qquad B=Q+R,\qquad D=Q-2R,
 \qquad R=\psi_L(Q),
\]
satisfy $\mathcal O_C(A+B+D)\cong L$ and give six distinct points
$A,B,D,A+P,B+P,D+P$. Consequently $T$ has rank four over $F$.
Precisely,
\[
 B_L=\psi_L^{-1}\!\left(\pi^{-1}(E'[2]\cup E'[3])\right).
\]
\end{lemma}

\begin{proof}
After choosing a geometric origin, $\psi_L$ is a translate of multiplication
by three, so it is finite \'etale of degree nine. The sum of the three displayed
point classes is $3Q-R=L$. The six points are distinct exactly when
$kR\notin\{0,P\}$ for $k=1,2,3$. Equivalently, $\pi(R)$ belongs to neither
$E'[2]$ nor $E'[3]$. These two torsion schemes have degrees four and nine,
and their intersection consists of the origin. Their inverse image under
$\pi$ therefore has degree $2(4+9-1)=24$. Pulling it back under $\psi_L$
gives degree $216$. The complete-quadrilateral criterion now applies.
\end{proof}

\begin{theorem}\label{entry25}\label{orig208-25}\label{thm:minimum-extension-degree}
Let
\[
 \delta(T/K)=\min\{[F:K]:F/K\text{ finite separable and }
                   \operatorname{rank}_F T=4\}.
\]
Then
\[
 \delta(T/K)=
 \begin{cases}
 1,&\operatorname{rank}_K T=4,\\
 2,&\operatorname{rank}_K T>4\text{ and }C(K)\ne\varnothing,\\
 3,&C(K)=\varnothing.
 \end{cases}
\]
In particular, every tensor in this class acquires rank four over a separable
extension of degree at most three.
\end{theorem}

\begin{proof}
Suppose first that $K$ is infinite and $C(K)=\varnothing$. A $K$-line in the
plane embedding cuts a single degree-three closed point on $C$: any other
partition of its effective divisor of degree three would have a rational
support point. The divisor is reduced for the same reason, and its residue
field is separable since the characteristic is different from three.

Choose a $K$-point outside $C$ and project from it to obtain a degree-three
morphism $f:C\to\mathbb P^1$. The set $f(B_L)$ is finite. A rational value
outside it gives a cubic point $Q$ to which
Lemma~\ref{lem:one-point-configuration} applies. No extension of degree one
or two can give rank four, because the six-point necessity lemma would give
a point of $C$ of degree at most two. A degree-two point together with the
hyperplane divisor gives an actual degree-one line bundle. Riemann--Roch
makes that line bundle effective, producing a $K$-point of $C$ and a
contradiction.

Suppose next that $K$ is infinite, $O\in C(K)$, and
$\operatorname{rank}_K T>4$. The complete system $|2O|$ gives a separable
degree-two map $g:C\to\mathbb P^1$. Choose a rational value outside $g(B_L)$.
Every point of its fibre is good in
Lemma~\ref{lem:one-point-configuration}. A rational point in that fibre
would give rank four over $K$, contrary to the hypothesis. The fibre
therefore consists of a single separable quadratic point, which gives the
required extension. Degree one is excluded by hypothesis.

Finally let $K=\mathbb F_q$. Here $q\ge5$, and Hasse's bound gives
$C(K)\ne\varnothing$. Over the quadratic extension,
\[
 \#C(\mathbb F_{q^2})\ge q^2+1-2q=(q-1)^2\ge16.
\]
The point-count corollary of the complete-quadrilateral criterion gives
rank four over $\mathbb F_{q^2}$. This proves the asserted alternatives.
\end{proof}

\begin{corollary}\label{entry26}\label{orig208-26}\label{cor:bounded-fibre-selection}
When $K$ is infinite, any $217$ distinct rational values of a degree-three
projection $C\to\mathbb P^1$ include a fibre whose every geometric point
lies outside $B_L$. Selecting a closed point of that fibre constructs a
four-term decomposition over an extension of degree at most three. If a
point $O\in C(K)$ is known and $\operatorname{rank}_K T>4$, the same assertion
for $|2O|$ constructs a quadratic extension.
\end{corollary}

\begin{proof}
The image of $B_L$ contains at most $216$ geometric points. Apply
Lemma~\ref{lem:one-point-configuration} to a point in a selected good fibre.
\end{proof}

The bound concerns the degree of a field over which some decomposition
exists. A particular quartic algebra parametrizing a marked summand can
have a larger splitting field. The construction also gives no bound on
the height of a smallest decomposition over the original field.

\subsection{Rational functions, Laurent series, and algebraic degeneration}
\label{sec:field-degeneration}
\label{sec:arithmetic-degeneration}

\begin{proposition}\label{entry27}\label{orig208-27}\label{prop:transcendental-laurent}
Under the preceding hypotheses, for every $m\ge0$,
\[
 \operatorname{rank}_{K(t_1,\ldots,t_m)}T=4
       \quad\Longleftrightarrow\quad \operatorname{rank}_K T=4,
\]
whereas
\[
 \operatorname{rank}_{K((t))}T=4
       \quad\Longleftrightarrow\quad C(K)\ne\varnothing.
\]
If $K$ is infinite, the uniform five-term bound makes the first assertion
an equality of the full ranks. In the second assertion the rank is exactly
five when $C(K)=\varnothing$.
\end{proposition}

\begin{proof}
A $K(t)$-point of $C$ gives a rational map $\mathbb P^1_K\dashrightarrow C$,
which extends by properness. Every such map is constant: after extending
the constants to an algebraic closure, L\"uroth's theorem excludes a
genus-one function field inside a rational function field. Thus
$C(K(t))=C(K)$, and iteration gives the same equality for any purely
transcendental extension. The complete-quadrilateral criterion is unchanged.

A $K((t))$-point extends over $K[[t]]$ by properness and specializes to a
$K$-point. Conversely, at a $K$-point the smooth curve has completed local
ring $K[[u]]$. Substituting different positive powers of $t$ for $u$ gives
infinitely many distinct $K((t))$-points. The point-count criterion gives
rank four. The remaining exact values follow from the five-term bound.
\end{proof}

We use the polynomial definition of degeneration over the stated field.
A tensor $T$ is a degeneration over $K$ of the diagonal rank-$r$ tensor if
there are polynomial vectors $u_i(t),v_i(t),w_i(t)$, an integer $e\ge0$,
and a polynomial tensor $U(t)$ such that
\begin{equation}\label{eq:polynomial-degeneration}
 \sum_{i=1}^{r}u_i(t)\otimes v_i(t)\otimes w_i(t)
       =t^eT+t^{e+1}U(t).
\end{equation}
This specifies the coefficient field of the degeneration. Over a field
that is not algebraically closed it must be distinguished from membership
in the geometric Zariski secant variety.

\begin{theorem}\label{entry28}\label{orig208-28}\label{thm:degeneration-point}
A tensor $T$ as in Theorem~\ref{thm:minimum-extension-degree} admits
\eqref{eq:polynomial-degeneration} with $r=4$ over $K$ if and only if
$C(K)\ne\varnothing$.
The least $r$ in \eqref{eq:polynomial-degeneration} is consequently four
when $C(K)\ne\varnothing$ and five otherwise.
\end{theorem}

\begin{proof}
Suppose first that a four-term degeneration is given. Divide
\eqref{eq:polynomial-degeneration} by $t^e$ and regard its right-hand side
as $T+tU(t)$ over $K[[t]]$. Its determinant cubic defines a projective
family over $K[[t]]$. The special fibre is the smooth cubic $C$, so its
discriminant is a unit and the family is smooth. The generic tensor has
rank at most four and smooth determinant, hence rank exactly four.
The six-point lemma gives a $K((t))$-point of the generic determinant
cubic. Properness of the cubic family extends this point to a section
over $K[[t]]$, whose special value lies in $C(K)$.

Conversely, if $C(K)\ne\varnothing$,
Proposition~\ref{prop:transcendental-laurent} gives an exact four-term
decomposition of the constant tensor $T$ over $K((t))$. Truncate its
finitely many Laurent series far enough that all product errors have
strictly positive valuation. Their sum is then $T+tU(t)$ with Laurent
polynomial factors. Multiplying the factors by sufficiently large powers
of $t$ clears their negative powers and gives
\eqref{eq:polynomial-degeneration}.

Three terms cannot suffice. The determinant of a rank-at-most-three
pencil is zero or a product of three linear forms. Products of three
projective linear forms form a closed subset of the projective space
of cubics, since they are the image of a projective multiplication map.
Their nonzero specializations cannot be smooth cubics. The five-term
bound gives the remaining upper bound when $K$ is infinite. Over finite
$K$, Hasse's bound always puts us in the first alternative.
\end{proof}

\begin{proposition}\label{entry29}\label{orig208-29}\label{prop:finite-place-approximation}
Let $K$ be a number field and suppose that $T$ has rank four over every
completion of $K$. For every finite set $S$ of places and every prescribed
neighbourhood of $T$ in each tensor space over $K_v$, there is a tensor
$T'$ over $K$ of rank exactly four lying in all these neighbourhoods.
If $C(K)=\varnothing$, this approximation property holds although $T$
admits no four-term polynomial degeneration over $K$.
\end{proposition}

\begin{proof}
Choose a four-term decomposition over each $K_v$, $v\in S$.
Weak approximation approximates all the finitely many scalar coordinates
of their factors simultaneously by elements of $K$. The sum of the four
resulting pure tensors approximates $T$ at every selected place. Taking
the approximation sufficiently close keeps its determinant cubic smooth,
which excludes rank below four. The last assertion is
Theorem~\ref{thm:degeneration-point}.
\end{proof}

The approximation statement concerns arbitrary finite products of
completions. It asserts no density in the restricted adelic tensor space.

\begin{corollary}\label{entry30}\label{orig208-30}\label{cor:degeneration-computability}
Uniformly over number fields, four-term polynomial-degeneration decision
on $\mathcal T(K)$ is Turing-equivalent to the tasks in
Theorem~\ref{thm:intro-computability}.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:degeneration-point} identifies this condition with
solubility of the determinant cubic, which a Mordell--Weil rank oracle
decides by Theorem~\ref{thm:AR09}. Conversely, for an elliptic curve with
a rational nonzero two-torsion point, query all the labelled $3$-Selmer
tensors. The number $B$ of affirmative degeneration decisions is exactly
$3^{\rank E(K)}\#E(K)[3]$, including in rank zero. This computes the
rank. The two-division-field construction and Galois descent in
Theorem~\ref{thm:AR08} handle arbitrary elliptic curves.
\end{proof}

\section{The norm tower and the ordered decomposition spaces}

\subsection{The full elliptic norm tower}
\label{sec:elliptic-norm-tower}

\begin{theorem}\label{entry31}\label{orig208-31}\label{thm:norm-wdn}
Let $K$ have characteristic zero. Let $C/K$ be a smooth genus-one curve,
let $P\in\operatorname{Jac}(C)(K)$
be nonzero of order two, and write $\pi:C\to C'=C/\langle P\rangle$.
Let $L$ be an actual degree-$n$ line bundle over $K$, where $n\ge3$,
and put $L'=\operatorname{Nm}_\pi L$. Define
\[
 A_L=\{(A_1,\ldots,A_n)\in C^n:
              \mathcal O_C(\textstyle\sum_iA_i)\simeq L\}.
\]
Then $A_L\simeq C^{n-1}$ is a geometrically integral torsor, and
\[
 V=(\mathbb Z/2\mathbb Z)^{n-1},\qquad
 G=V\rtimes S_n=W(D_n)
\]
act by even translations by $P$ and by permutations. Their quotients
satisfy
\[
 A_L/V=A_{L'},\quad A_L/S_n=|L|,\quad A_L/G=|L'|.
\]
The norm map $\Phi_L:|L|\to|L'|$ is a finite flat morphism
$\mathbb P^{n-1}\to\mathbb P^{n-1}$ given by homogeneous quadrics,
of degree $2^{n-1}$. Its geometric and arithmetic generic Galois groups
are $W(D_n)$ in its even half-spin action, and its Galois closure is
$A_L$. The original quartic decomposition map is the case $n=3$,
where $W(D_3)\simeq S_4$.
\end{theorem}

\begin{proof}
The residual degree-one class relative to $L$ identifies the last
coordinate of $A_L$ with a unique point of $C$, giving
$A_L\simeq C^{n-1}$. Even translations and permutations preserve the
divisor class. Above an ordered reduced divisor of class $L'$ there
are $2^n$ ordered lifts. Their sum classes are the two points in the
kernel coset of the norm map on $\operatorname{Pic}^n$, each occurring
$2^{n-1}$ times. This proves the $V$ quotient; passing to unordered
divisors proves the other two. The complete linear systems are split
projective spaces because $L,L'$ are actual line bundles.

The norm of a nonzero section is nonzero, so the homogeneous norm
quadrics have no common projective zero. Thus
$\Phi_L^*\mathcal O(1)=\mathcal O(2)$; ampleness makes the map finite,
and intersection theory gives degree $2^{n-1}$. A finite map between
the smooth equidimensional projective spaces is flat.

Off the target discriminant, $G$ acts freely on $A_L$ and its quotient
is a geometrically connected $G$-torsor. Thus its function-field
extension is regular over $K$, with both Galois groups equal to $G$.
The stabilizer of an even lift choice is $S_n$. Its core is trivial:
an element of the core lies in $S_n$, and conjugation by each even
translation forces it to fix every two-element subset of
$\{1,\ldots,n\}$. For $n\ge3$ this forces the identity. Hence
$A_L$ is the Galois closure of the norm cover.
\end{proof}

\begin{proposition}\label{entry32}\label{orig208-32}\label{prop:norm-ramification}
Let $\Delta_C,\Delta_{C'}$ be the discriminants of nonreduced divisors
in $|L|,|L'|$, respectively. Both have degree $2n$. The ramification
divisor $R$ of the norm map consists of divisors containing
$A+(A+P)$, and
\[
 \Phi_L^*\Delta_{C'}=\Delta_C+2R,\qquad\deg R=n.
\]
Its normalization is a $\mathbb P^{n-3}$-bundle over $C'$. A generic
point of $\Delta_{C'}$ has $2^{n-3}$ double points and $2^{n-2}$
reduced points in its norm fibre. The discriminant divisor of the
finite norm algebra is $2^{n-3}\Delta_{C'}$. There is a noncanonical
bundle decomposition, valid across the entire target,
\[
 (\Phi_L)_*\mathcal O_{|L|}
  \simeq\bigoplus_{j=0}^{\lfloor n/2\rfloor}
              \mathcal O(-j)^{\binom n{2j}}.
\]
\end{proposition}

\begin{proof}
A collision of two quotient points lifts to a repeated source point,
giving an unramified discriminant point, or to a $P$-pair, giving
simple ramification. Counting the remaining binary choices subject
to parity gives the displayed multiplicities. These give the full
pullback divisor, and either degrees or the canonical divisor formula
gives $\deg R=n$. The target discriminant has degree $2n$ by
Riemann--Hurwitz for a generic degree-$n$ pencil on a genus-one curve.

The universal $P$-pair is an actual degree-two relative divisor over
$C'$. Subtract it from $L$ and take sections of the residual
degree-$n-2$ line bundle. Vanishing of $H^1$ makes these spaces a
rank-$n-2$ vector bundle, whose projectivization maps onto $R$.
Every source divisor contains only finitely many $P$-pairs and a
generic one contains exactly one. This proper finite birational map
from a smooth variety is the normalization.

Write $S=K[z_1,\ldots,z_n]$ and let $A=K[q_1,\ldots,q_n]$ be the
subring generated by the norm quadrics. They form a homogeneous
system of parameters and a regular sequence. The Cohen--Macaulay
ring $S$ is a finite free graded $A$-module. The quotient by the
parameters has Hilbert series $(1+t)^n$, so homogeneous basis lifts
give $\binom ni$ module generators of degree $i$. Taking the even
part and dividing the $A$ grading by two gives the stated sheaf
decomposition.
\end{proof}

\begin{corollary}\label{entry33}\label{orig208-33}\label{cor:norm-discriminant-parity}
For $n\ge4$, the generic degree-$2^{n-1}$ norm algebra has square
discriminant although its full monodromy is $W(D_n)$. The orientation
double cover
\[
 A_L/(V\rtimes A_n)=A_{L'}/A_n\longrightarrow |L'|
\]
is branched along $\Delta_{C'}$ and is a different cover from the
discriminant cover of the half-spin algebra in these degrees.
\end{corollary}

\begin{proof}
A transposition of labels exchanges $2^{n-3}$ pairs of even lift
choices. A nonzero even translation exchanges $2^{n-2}$ pairs.
Both permutations are even for $n\ge4$, so the entire arithmetic
monodromy lies in the alternating group. The orientation character
is instead the sign of the original $n$-point permutation, which
gives the displayed quotient and branch divisor.
\end{proof}

\subsection{The proper norm torsor and its exact splitting degree}
\label{sec:norm-index}

Keep the genus-one curve $C$, its Jacobian $E$, the nonzero point
$P\in E(K)[2]$, and the actual degree-$n$ line bundle $L$, where $n\ge3$.
Write $C'=C/\langle P\rangle$, $E'=E/\langle P\rangle$, and
\[
 A_L=\{(A_1,\ldots,A_n):\mathcal O_C(\textstyle\sum_iA_i)\simeq L\}.
\]
Let $A_L^\circ$ be the open where the $\pi(A_i)$ are pairwise distinct.
Its quotient by $W(D_n)$ is the complement of the discriminant in
$|\operatorname{Nm}_\pi L|$. The characteristic-zero hypothesis is in force
throughout this section.

\begin{proposition}\label{entry34}\label{orig208-34}\label{prop:DG-quotient-polarizations}
The maps
\[
 g:A_L\longrightarrow |L|,\qquad
 f:A_L\longrightarrow |\operatorname{Nm}_\pi L|
\]
are the quotients by $S_n$ and
$W(D_n)=(\mathbb Z/2\mathbb Z)^{n-1}\rtimes S_n$, respectively.
Their degrees are $n!$ and $2^{n-1}n!$. The second quotient is a
$W(D_n)$-torsor on the admissible open.

If $O\in C(K)$, put $\delta=[L-nO]$ and identify $A_L$ with
$E^{n-1}$ using its first $n-1$ coordinates; the last coordinate is
$\delta-\sum_{i<n}A_i$. Let $D_i$ be the divisor $A_i=O$, including
the last-coordinate divisor. Then
\[
 g^*\mathcal O(1)=\mathcal O\Bigl(\sum_iD_i\Bigr),\qquad
 f^*\mathcal O(1)=\mathcal O\Bigl(2\sum_iD_i\Bigr).
\]
Their polarization matrices are $I_{n-1}+J_{n-1}$ and
$2(I_{n-1}+J_{n-1})$, where $J$ has every entry one, and their types
are $(1,\ldots,1,n)$ and $(2,\ldots,2,2n)$.
\end{proposition}
\begin{proof}
Ordering a divisor gives the first quotient. Lifting an ordered divisor
on $C'$ gives $2^n$ choices, and the condition that the sum class is
$L$ selects the $2^{n-1}$ choices differing by an even number of
translations by $P$. The action is free when all quotient points are
distinct. A hyperplane in $|L|$ is the condition that a divisor contains
$O$, proving the first line-bundle identity. The norm is given by
quadratic forms, proving the second. The individual coordinate divisors
contribute $I$, and the last-coordinate divisor contributes $J$.
The Smith form of $I+J$ gives the stated types.
\end{proof}

In degree three, the earlier ordered-decomposition identification sends
$(A,B,D)$ to the four summands with vertex labels
\[
 p_{12}=A,\quad p_{13}=B,\quad p_{14}=D,\quad
 p_{34}=A+P,\quad p_{24}=B+P,\quad p_{23}=D+P.
\]
It identifies $A_L^\circ$ with the ordered scheme itself. Thus every
decomposition into four $K$-rational summands contributes exactly
$24$ ordered $K$-points. Factoring the actual rank-one summands into
three vectors introduces a $\mathbb G_m^8$-torsor. Those scalar choices
are separate from the decomposition scheme. In any degree, the faithful
action of $W(D_n)$ on the $2^{n-1}$ points of a norm fiber shows that
complete splitting is equivalent to a rational point in its ordered lift.

\begin{proposition}\label{entry35}\label{orig208-35}\label{prop:DG-proper-torsor}
There is an isomorphism over $K$
\[
 A_L\simeq C\times E^{n-2}.
\]
The first projection has a regular section. For every extension $F/K$,
\[
 i((A_L)_F)=i(C_F),\qquad
 \ker\{\operatorname{Br}F\to\operatorname{Br}F(A_L)\}
 =\ker\{\operatorname{Br}F\to\operatorname{Br}F(C)\}.
\]
Here $i$ is the index, the gcd of closed-point degrees. The canonical
dimension of the proper variety $A_L$ is zero if $C(K)\ne\varnothing$
and one otherwise.
\end{proposition}
\begin{proof}
Send a tuple to
$(A_1,A_2-A_1,\ldots,A_{n-1}-A_1)$. Translation reconstructs the first
$n-1$ points, and the residual degree-one class determines the last.
A section of the first projection takes $n-1$ copies of $Q$ and the
point of class $L-(n-1)Q$. Pushforward and this section prove the index
equality on zero-cycles. They also prove the Brauer-kernel equality, using
injectivity of the Brauer group of a smooth integral variety into its
function field. The resulting rational self-map with curve image gives
canonical dimension at most one. A zero-dimensional image would be a
$K$-point, since $A_L$ is geometrically integral.
\end{proof}

In particular,
$K(A_L)=K(C)(E^{n-2})$ and
$h(A_L)=h(C)\otimes h(E)^{\otimes(n-2)}$ for integral Chow motives.
Every rational map from a projective space to $A_L$ is geometrically
constant, since its target is a torsor under an abelian variety.
The ordered space is therefore neither unirational nor stably rational,
although its unordered quotient is a projective space.

\begin{theorem}\label{entry36}\label{orig208-36}\label{thm:DG-norm-index}
Let $d_L$ be the least degree of a finite extension of $K$ over which
$A_L^\circ$ has a point, equivalently over which a norm fiber off the
discriminant splits completely. Then
\[
 d_L=
 \begin{cases}
 1,&A_L^\circ(K)\ne\varnothing,\\
 2,&A_L^\circ(K)=\varnothing\text{ and }C(K)\ne\varnothing,\\
 i(C),&C(K)=\varnothing.
 \end{cases}
\]
There is an explicit finite \'etale subscheme $B_{L,n}\subset C$ of degree
\[
 2n^2\sum_{j=1}^nJ_2(j),\qquad
 J_2(j)=j^2\prod_{p\mid j}(1-p^{-2}),
\]
and a morphism $s:C\setminus B_{L,n}\to A_L^\circ$ whose composition
with the first projection is the identity.
\end{theorem}
\begin{proof}
The map $\psi_L(Q)=[nQ-L]$ is a translate of multiplication by $n$,
so is finite \'etale of degree $n^2$. Choose $n$ distinct integers $m_i$,
starting with zero, with sum $-1$ and all pairwise differences of absolute
value at most $n$. For $n=2k$, take
$\{-k,\ldots,k\}\setminus\{1\}$. For $n=2k+1$, replace $-k$ in
$\{-k,\ldots,k\}$ by $-k-1$. Reorder to put zero first. Set
\[
 B_{L,n}=\psi_L^{-1}\pi^{-1}\left(\bigcup_{j=1}^nE'[j]\right).
\]
The torsion union contains exactly the points of exact order at most $n$,
giving the displayed degree. For $R=\psi_L(Q)$ put
\[
 s(Q)=(Q+m_1R,\ldots,Q+m_nR).
\]
Its sum class is $nQ-R=L$. Coincidence of two quotient points would give
$(m_i-m_j)\pi(R)=0$, which the exceptional scheme excludes.

Suppose $C(K)$ is empty and write $i=i(C)\ge2$. An integer combination of
closed points gives an actual divisor and line bundle of degree $i$.
A genus-one line bundle of degree at least two is basepoint-free.
Since $K$ is infinite, a section can be chosen whose zero divisor avoids
$B_{L,n}$. Every effective $K$-divisor of degree $i$ is one reduced closed
point of degree $i$: each constituent degree is a positive multiple of
the index. Applying $s$ supplies the degree-$i$ extension. Conversely,
every admissible tuple projects to $C$, so its field degree is divisible
by $i$.

If $O\in C(K)$ but there is no admissible $K$-tuple, choose a fiber of
$|2O|$ avoiding $B_{L,n}$. A rational point in that fiber would give an
admissible tuple under $s$. Thus the fiber is one quadratic point.
All extensions are separable in characteristic zero.
\end{proof}

For $n=3$ the exceptional degree is $18(1+3+8)=216$, recovering the
earlier tensor construction. The canonical-dimension statement above
concerns the proper compactification; its admissible open may lack points
when $C$ is pointed. The extension formula in arbitrary norm degree is not
asserted over finite fields.

\begin{proposition}\label{entry37}\label{orig208-37}\label{prop:DG-approximation}
Let $K$ be a number field and $S$ a nonempty finite set of places.
Under $A_L\simeq C^{n-1}$,
\[
 \overline{A_L^\circ(K)}^{\,S}
 =A_L^\circ(K_S)\cap
       \left(\overline{C(K)}^{\,S}\right)^{n-1},
 \qquad K_S=\prod_{v\in S}K_v.
\]
For the proper compactification,
\[
 A_L(\mathbf A_K)^{\operatorname{Br}}\ne\varnothing
 \quad\Longleftrightarrow\quad
 C(\mathbf A_K)^{\operatorname{Br}}\ne\varnothing.
\]
\end{proposition}
\begin{proof}
Closure commutes with a finite product. The admissible condition is open
at every selected place, so rational tuples sufficiently close to an
admissible target remain admissible. The second assertion follows from
the projection and its regular section by functoriality of the
Brauer--Manin pairing.
\end{proof}

The second assertion does not identify the full Brauer group of the
admissible open, which may contain ramified classes. The first assertion
concerns finite-place approximation, rather than strong approximation in
a restricted adelic space.

\begin{lemma}\label{entry38}\label{orig208-38}\label{lem:ordered-summands-unique}
For a fixed tensor with smooth determinant cubic, an admissible ordered
complete quadrilateral determines its four actual rank-one summands
uniquely. The reconstruction is regular on the admissible open.
\end{lemma}
\begin{proof}
Existence follows from Theorem~\ref{thm:criterion}, using the identity
of the embedded marked curve in the determinantal correspondence.
Write a decomposition as
$M=\sum_i\ell_i b_ic_i^{\mathsf T}$.
For fixed $i$, at each of the three vertices $p_{jk}$ with $i\notin
\{j,k\}$, the right kernel of $M(p_{jk})$ annihilates $c_i$.
Any two of these distinct kernel points determine $c_i$ up to scalar;
the kernel map is the degree-three embedding used in the criterion.
The left kernels determine $b_i$ in the same way. Hence the quadrilateral
and the fixed pencil determine each direction
$\ell_i b_ic_i^{\mathsf T}$.

These four tensor directions are linearly independent. At $p_{ij}$,
only the other two terms survive. Their matrix directions are independent,
because $M(p_{ij})$ has rank two; rank at most one would make the
determinant cubic singular. Evaluating a putative linear relation at
the vertices therefore makes every coefficient zero. Thus the four
scalar coefficients, and consequently the actual summands, are unique.

Intersections, kernels, and the final linear equations are computed
on charts where the indicated minors are invertible. They give regular
maps, commute with base change, and are inverse to the vertex
construction. This proves the scheme identification and fixes the
quotient multiplicity used in the height counts.
\end{proof}

\section{Canonical heights and the exact decomposition spectra}

\subsection{Canonical heights on elliptic decomposition spaces}
\label{sec:decomposition-heights}

Let $K$ be a number field, let $C/K$ be a smooth genus-one curve with
Jacobian $E$, and let $L$ be an actual line bundle of degree $n\geq3$.
Fix $0\ne P\in E(K)[2]$, put $\pi:C\longrightarrow C'=C/\langle P\rangle$,
and write $L'=\operatorname{Nm}_\pi L$.  The ordered source is
\[
 A_L=\{(A_1,\ldots,A_n)\in C^n:
             \mathcal O_C(A_1+\cdots+A_n)\simeq L\}.
\]
The geometric quotient construction gives a finite map
\[
 f:A_L\longrightarrow |L'|\simeq\mathbb P^{n-1},\qquad
 (A_i)\longmapsto\sum_i\pi(A_i),
\]
whose group is $W(D_n)=V\rtimes S_n$, where $V$ consists of the even
$P$-translations.  Its order is $2^{n-1}n!$.  Let $A_L^\circ$ be the
complement of the divisors $A_i=A_j$ and $A_i=A_j+P$.  The group acts
freely there.  An unramified norm fiber is fully split if and only if its
entire $W(D_n)$-fiber is split: the affine action of $W(D_n)$ on the even
sign vectors is faithful for $n\geq3$.  Indeed an element fixing every
sign vector first has zero translation, and its permutation then fixes
every weight-two vector and is the identity.

For $n=3$, the complete-quadrilateral identification makes $A_L^\circ$
the space of ordered four actual nonzero tensor summands, after quotienting
the two vector-factor scalings within each summand.  Its $S_4$ quotient
therefore parametrizes unordered actual four-term decompositions, with
exactly $24$ ordered lifts.  There is no additional orientation factor.

We use the absolute N\'eron--Tate height normalized by
$\widehat h(Q)=h(x(Q))/2+O(1)$, and the pairing
\[
 \langle Q,R\rangle=
 \frac{\widehat h(Q+R)-\widehat h(Q)-\widehat h(R)}2.
\]
Define an origin-free function on geometric tuples by
\begin{equation}\label{eq:intrinsic-norm-height}
 \mathcal H_n(A_1,\ldots,A_n)
   =\frac1n\sum_{i<j}\widehat h(A_i-A_j).
\end{equation}
It is invariant under permutations and $P$-translations.  If an origin
$O$ is chosen and $\delta=[L-nO]\in E$, the quadratic identity gives
\begin{equation}\label{eq:centered-height}
 \mathcal H_n=\sum_i\widehat h(A_i-O)
                         -\frac{\widehat h(\delta)}n.
\end{equation}
In particular, after choosing a geometric $O_0$ with $nO_0=L$, it is
$\sum_i\widehat h(A_i-O_0)$.

The polarization on the target has the following normalization:
\begin{equation}\label{eq:norm-polarization}
 f^*\mathcal O_{|L'|}(1)
 \simeq\bigotimes_i\operatorname{pr}_i^*\mathcal O_C(2O_0)
 \quad\hbox{on }A_L.
\end{equation}
Indeed the hyperplane of divisors containing $\pi(O_0)$ pulls back to
the sum of the loci $A_i=O_0$ and $A_i=O_0+P$.  The resulting degree-zero
$P$-twists cancel on the fixed-sum fiber.  Thus the Weil height machine
gives, uniformly on geometric points,
\begin{equation}\label{eq:projective-height-comparison}
 h_{|L'|}(f(A))=2\mathcal H_n(A)+O(1).
\end{equation}
The bound depends on the fixed source and projective coordinates, not on
the point or its field of definition.

\begin{theorem}[Latt\`es dynamics and its height]\label{entry39}\label{orig208-39}\label{thm:AR13}
For every integer $m\equiv1\pmod n$ with $|m|\geq2$, the morphism
\[
 \mu_m(Q)=\mathcal O_C(mQ)\otimes L^{-(m-1)/n}
           \in\operatorname{Pic}^1(C)\simeq C
\]
acts coordinatewise on $A_L$ and descends to a polarized Latt\`es map
$F_m:|L'|\longrightarrow|L'|$.  Its algebraic degree is $m^2$, its total
finite-map degree is $m^{2(n-1)}$, and its canonical dynamical height is
\begin{equation}\label{eq:lattes-canonical-height}
 \widehat h_{F_m}(f(A))=2\mathcal H_n(A)
             =\frac2n\sum_{i<j}\widehat h(A_i-A_j).
\end{equation}
These heights agree for all such $m$.  Taking $m=1-n$ gives the residual
map $Q\mapsto L-(n-1)Q$, with algebraic degree $(n-1)^2$.  For a plane
cubic it is the residual tangent-point map, and the descended map has
algebraic degree four.
\end{theorem}

\begin{proof}
The indicated line bundle has degree one, and summing the values of
$\mu_m$ on a tuple in $A_L$ gives $L$.  The map commutes with permutations
and sends an even $P$-translation to its multiple by $m$, again an even
$P$-translation.  Hence it descends through the quotient.  A geometric
origin $O_0$ with $nO_0=L$ identifies the map on $A_L$ with multiplication
by $m$ on $E^{n-1}$.  Comparing degrees in $f\mu_m=F_mf$ gives total
degree $m^{2(n-1)}$.  Since $\operatorname{Pic}(\mathbb P^{n-1})=\mathbb Z$,
the algebraic degree is $m^2$.  Differences of points are multiplied by
$m$, so $\mathcal H_n$ scales by $m^2$.  Equation
\eqref{eq:projective-height-comparison} and uniqueness of the polarized
canonical height prove \eqref{eq:lattes-canonical-height}; see
\cite{c208-CallSilverman} for this standard uniqueness statement.
\end{proof}

The dynamical map acts on the entire projective target.  The complement
of the collision divisor need not be forward invariant.  A target point
is preperiodic precisely when every difference in a geometric lift is
torsion.  This follows from \eqref{eq:lattes-canonical-height}, or directly
from multiplication on the abelian covering.

There are two descended maps, with different height normalizations.
Write $q:A_L\to|L|$ for the $S_n$ quotient and
$\Phi:|L|\to|L'|$ for the quadratic norm map, so $f=\Phi q$.
The same $\mu_m$ gives $F_m^{\rm src}$ on $|L|$ and
$F_m^{\rm tar}=F_m$ on $|L'|$, with
\begin{equation}\label{eq:source-target-lattes}
 \Phi F_m^{\rm src}=F_m^{\rm tar}\Phi,\qquad
 \widehat h_{F_m^{\rm src}}(q(A))=\mathcal H_n(A),\qquad
 \widehat h_{F_m^{\rm tar}}(f(A))=2\mathcal H_n(A).
\end{equation}
The first height comparison follows from the hyperplane of divisors
containing $O_0$, whose pullback to $A_L$ is $\sum_i(A_i=O_0)$.
For $n=3$ these are the residual-tangent maps on the dual planes of $C$
and $C'$, respectively.  Every count and spectrum below uses the target
normalization.  The explicit quartic for a short Weierstrass curve and
its factorization as a norm followed by the dual norm belong to
$F_{-2}^{\rm src}$; its semiconjugate target map is the quartic for the
isogenous curve.

\subsubsection{The regulator in the counting coefficient}

Suppose $C(K)\ne\varnothing$ and $r=\operatorname{rank}E(K)>0$.  Put
$\tau=|E(K)_{\rm tors}|$.  Choose a basis $Q_1,\ldots,Q_r$ modulo torsion
and let
\[
 G=(\langle Q_i,Q_j\rangle),\qquad
 R=\det G=\operatorname{Reg}(E/K),\qquad
 d=(n-1)r,
 \qquad v_d=\frac{\pi^{d/2}}{\Gamma(d/2+1)}.
\]
The regulator uses the absolute height just fixed.  Choose $O\in C(K)$,
and write $\lambda\in\mathbb Z^r$ for the free-coordinate vector of
$\delta=[L-nO]$.  The first $n-1$ points have arbitrary free coordinates
$a_1,\ldots,a_{n-1}$, and the last has coordinate
$\lambda-\sum_i a_i$.  With $x_i=a_i-\lambda/n$, one obtains
\begin{equation}\label{eq:height-gram}
 \mathcal H_n=x^{\mathsf T}((I_{n-1}+J_{n-1})\otimes G)x,
 \qquad
 \det((I_{n-1}+J_{n-1})\otimes G)=n^rR^{n-1},
\end{equation}
where $J$ is the all-ones matrix.  Every free tuple has exactly
$\tau^{n-1}$ torsion lifts.  Every omitted collision divisor gives a
finite union of affine sublattices of rank at most $(n-2)r$.

\begin{theorem}[regulator-dependent counting]\label{entry40}\label{orig208-40}\label{thm:AR14}
Let $N_{\rm can}(T)$ count fully split unramified norm fibers with
canonical target height at most $T$.  Let $N_{\rm proj}(B)$ count the same
fibers with absolute multiplicative projective height at most $B$.  Then
\begin{align*}
 N_{\rm can}(T)&=\kappa_{n,E}T^{d/2}
                     +O(T^{(d-1)/2}+1),\\
 N_{\rm proj}(B)&=\kappa_{n,E}(\log B)^{d/2}
                     +O((\log B)^{(d-1)/2}+1),
\end{align*}
where
\begin{equation}\label{eq:norm-count-coefficient}
 \kappa_{n,E}=
 \frac{\tau^{n-1}v_d}
 {2^{n-1+d/2}n!\,n^{r/2}R^{(n-1)/2}}.
\end{equation}
For unordered four-term tensor decompositions this specializes to
\begin{equation}\label{eq:tensor-count-coefficient}
 \kappa_{3,E}=
 \frac{\tau^2\pi^r}{24\,r!\,12^{r/2}R}.
\end{equation}
The leading coefficient is independent of $L$ and of the chosen nonzero
$P$.  If $C(K)=\varnothing$, there are no fully split fibers.  If $r=0$,
there are finitely many, determined by the torsion-label conditions.
\end{theorem}

\begin{proof}
The free lattice in \eqref{eq:height-gram} is a translate of
$\mathbb Z^d$.  The canonical target height has twice that quadratic
form, so the height ellipsoid has volume
\[
 \frac{v_d T^{d/2}}
 {2^{d/2}n^{r/2}R^{(n-1)/2}}.
\]
A fundamental-parallelepiped boundary estimate gives error
$O(T^{(d-1)/2}+1)$.  This is the standard abelian lattice-counting
argument; compare \cite{c208-SilvermanAWS,c208-SilvermanCounting}.  Multiply by
$\tau^{n-1}$.  The omitted affine lattices contribute at most
$O(T^{(n-2)r/2}+1)$, which is absorbed because $r\geq1$.  Divide by the
free quotient degree $2^{n-1}n!$.  Finally
\eqref{eq:projective-height-comparison} bounds the projective-height count
between the canonical counts at $\log B\pm C$.  The difference of their
main terms is $O((\log B)^{d/2-1}+1)$ and is again absorbed.
\end{proof}

The exponent determines $r$, and the leading coefficient determines the
regulator once the finite torsion order is known.  This concerns the
arithmetic splitting locus of the actual norm cover.

\subsection{Exact theta and Epstein spectra}
\label{sec:exact-decomposition-spectra}

Take $n=3$, $C=E$, and let $L$ have class $3O+\lambda$ with
$\lambda\in T=E(K)_{\rm tors}$.  Put $U=T/\langle P\rangle$ and
$\tau=|T|$.  Then
\[
 e_\lambda=\#\{u\in U:3u=\bar\lambda\}
   =|E(K)[3]|\,\mathbf1_{\{\lambda\in3T\}}.
\]
The equality uses $P=3P$ and the fact that quotienting by a subgroup of
order two preserves three-torsion.  For a positive definite real matrix
$Q$, use the conventions
\[
 \Theta_Q(t)=\sum_{a\in\mathbb Z^{\dim Q}}e^{-t a^{\mathsf T}Qa},
 \qquad
 Z_Q(s)=\sum_{0\ne a\in\mathbb Z^{\dim Q}}(a^{\mathsf T}Qa)^{-s}.
\]
Write $B_2=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$,
and let $D$ range over unordered rational four-term decompositions.

\begin{theorem}[the complete four-term spectrum]\label{entry41}\label{orig208-41}\label{thm:AR15}
If $r>0$, then
\begin{equation}\label{eq:tensor-theta-general}
 \sum_D e^{-t\widehat h_F(D)}
 =\frac{\tau^2}{24}\Theta_{2B_2\otimes G}(t)
       -\frac\tau4\Theta_{12G}(t)+\frac{e_\lambda}3.
\end{equation}
The height-zero coefficient is $(\tau^2-6\tau+8e_\lambda)/24$.
The positive-height zeta function is, initially for $\Re(s)>r$,
\begin{equation}\label{eq:tensor-epstein-general}
 Z_{\rm dec}(s)=\frac{\tau^2}{24}Z_{2B_2\otimes G}(s)
                             -\frac\tau4 Z_{12G}(s).
\end{equation}
Its only poles are simple poles at $r$ and $r/2$, with residues
\begin{align}
 \operatorname*{Res}_{s=r}Z_{\rm dec}(s)
   &=\frac{\tau^2\pi^r}{24\Gamma(r)12^{r/2}R},\label{eq:top-tensor-residue}\\
 \operatorname*{Res}_{s=r/2}Z_{\rm dec}(s)
   &=-\frac{\tau\pi^{r/2}}{4\Gamma(r/2)12^{r/2}\sqrt R}.
     \label{eq:collision-tensor-residue}
\end{align}
In particular, the positive-height spectrum is independent of the
torsion class $\lambda$.
\end{theorem}

\begin{proof}
The free coordinates are $a,b,-a-b$, and the torsion labels are
$t_1,t_2,\lambda-t_1-t_2$.  There are $\tau^2$ torsion lifts of every
free pair.  If the three free coordinates are distinct, all lifts are
admissible.  A free collision occurs on one of the three rank-$r$ lattices
\[
 a=b,\qquad 2a+b=0,\qquad a+2b=0.
\]
Away from their common origin, exactly $2\tau$ labels are inadmissible:
choose one member of the equal-coordinate pair, and choose its difference
to be $0$ or $P$.  The height on each collision lattice is $12a^{\mathsf T}Ga$
after its natural parametrization.

At the free origin the quotient labels $u_1,u_2,u_3\in U$ must be
distinct and sum to $\bar\lambda$.  There are $|U|^2$ triples before
imposing distinctness.  Each equality event has $|U|$ elements, and every
intersection of two or three equality events has $e_\lambda$ elements.
Inclusion-exclusion gives $|U|^2-3|U|+2e_\lambda$ admissible quotient
triples.  Each has four lifts whose sum in $T$ is $\lambda$.
Thus the ordered theta sum is
\[
 \tau^2\Theta_{2B_2\otimes G}-6\tau\Theta_{12G}+8e_\lambda.
\]
Division by $24$ proves \eqref{eq:tensor-theta-general}.  Removing the
zero-height coefficient and taking a Mellin transform gives
\eqref{eq:tensor-epstein-general}.  The classical Epstein continuation
and residue formula \cite{c208-Epstein,c208-DukeImamoglu}
\[
 \operatorname*{Res}_{s=k/2}Z_Q(s)
 =\frac{\pi^{k/2}}{\Gamma(k/2)\sqrt{\det Q}}
\]
give the asserted residues, since
$\det(2B_2\otimes G)=12^rR^2$ and $\det(12G)=12^rR$.
The dimensions are different, so neither pole cancels.
\end{proof}

\begin{corollary}[Exact finite-Mordell--Weil classification]\label{entry42}\label{orig208-42}
\label{cor:finite-mw-decompositions}
Suppose $C(K)\ne\varnothing$ and $E(K)$ is finite of order $\tau$.
Choose $O\in C(K)$ and put $\delta=[L-3O]$.  The number of unordered
rational four-term decompositions is exactly
\begin{equation}\label{eq:finite-mw-count}
 \frac{\tau^2-6\tau+
        8|E(K)[3]|\mathbf1_{\{\delta\in3E(K)\}}}{24}.
\end{equation}
Consequently the associated smooth tensor has rank five when $\tau=2$
or $4$.  If $\tau=6$, it has rank four exactly when
$\delta\in3E(K)$, and then has exactly one unordered four-term
decomposition.  For every $\tau\geq8$, its rank is four for every $L$.
\end{corollary}

\begin{proof}
There are no free coordinates, so the torsion inclusion-exclusion in the
proof of Theorem~\ref{thm:AR15} gives \eqref{eq:finite-mw-count} directly.
For $\tau=2,4$, multiplication by three is bijective and the numerator
is zero.  For $\tau=6$, the group is cyclic, its three-torsion has order
three, and the numerator is $24$ precisely under the stated condition.
For $\tau\geq8$, the term $\tau^2-6\tau$ is already positive.  The
rank conclusions use the universal rank-five bound and the ordered-source
criterion for rank four.  Changing $O$ changes $\delta$ by a triple, so
the condition is intrinsic.
\end{proof}

\subsubsection{The original rank-one family}

For $T\simeq(\mathbb Z/2\mathbb Z)^2$, one has $\tau=4$ and
$e_\lambda=1$.  Equation~\eqref{eq:tensor-theta-general} becomes
\[
 \sum_D e^{-t\widehat h_F(D)}
   =\frac23\Theta_{2B_2\otimes G}(t)-\Theta_{12G}(t)+\frac13,
\]
and there are no height-zero decompositions.  This is the rational
torsion type of the congruent-number curves.

\begin{theorem}[exact rank-one multiplicities]\label{entry43}\label{orig208-43}\label{thm:AR16}
Suppose $T\simeq(\mathbb Z/2\mathbb Z)^2$ and $r=1$, and write
$R=\operatorname{Reg}(E/K)$.  Every decomposition has height $4Rm$ for
some positive integer $m$, and its multiplicity is
\begin{equation}\label{eq:rank-one-multiplicities}
 d_m=4\sum_{a\mid m}\chi_{-3}(a)
          -2\mathbf1_{\{m=3k^2\text{ for some }k\geq1\}},
\end{equation}
where $\chi_{-3}$ is the quadratic character modulo three.  In particular,
the least positive decomposition height is $4R$, with multiplicity four.
The exact zeta function is
\begin{equation}\label{eq:rank-one-dirichlet}
 Z_{\rm dec}(s)=(4R)^{-s}
   \bigl(4\zeta(s)L(s,\chi_{-3})-2\,3^{-s}\zeta(2s)\bigr).
\end{equation}
\end{theorem}

\begin{proof}
The height is $4R(a^2+ab+b^2)$, so the theta identity gives
\[
 \sum_{m\geq1}d_mq^m
 =\frac23\sum_{a,b\in\mathbb Z}q^{a^2+ab+b^2}
          -\sum_{a\in\mathbb Z}q^{3a^2}+\frac13.
\]
The classical Eisenstein-integer norm identity is
\[
 \#\{(a,b):a^2+ab+b^2=m\}=6\sum_{a\mid m}\chi_{-3}(a).
\]
It follows by counting ideals in the Euclidean ring $\mathbb Z[\omega]$;
the six units account for the factor six and its Dedekind zeta function
is $\zeta(s)L(s,\chi_{-3})$.  Compare the classical cubic theta series
in \cite{c208-BorweinBorweinGarvan}.  The unary theta contributes two exactly
when $m=3k^2$.  This proves both formulas.  At $m=1$ the six lattice
vectors have sixteen admissible torsion lifts each, so the multiplicity
is $6\cdot16/24=4$.
\end{proof}

\subsection{The complete spectrum of the norm tower}
\label{sec:partition-epstein}

Take $C=E$, let $L$ have class $nO+\lambda$ with
$\lambda\in T=E(K)_{\rm tors}$, and continue to assume $r>0$.
Put $U=T/\langle P\rangle$ and $u=|U|$.  Let $\Pi_n$ be the set of
all set partitions of $\{1,\ldots,n\}$.  For a partition $\rho$ with
$q$ blocks of sizes $b_1,\ldots,b_q$, define
\[
 g_\rho=\gcd(b_1,\ldots,b_q),\qquad
 \mu(\rho)=\prod_{i=1}^q(-1)^{b_i-1}(b_i-1)!.
\]
Let $K_\rho$ be an integral basis matrix for the entire primitive lattice
$\ker_{\mathbb Z}(b_1,\ldots,b_q)$, and put
\[
 H_\rho=K_\rho^{\mathsf T}\operatorname{diag}(b_1,\ldots,b_q)K_\rho,
 \qquad Q_\rho=2H_\rho\otimes G,
\]
\begin{equation}\label{eq:partition-coefficient}
 c_\rho(\lambda)=\frac{\mu(\rho)}{n!}\,
 u^{q-1}|U[g_\rho]|\,
 \mathbf1_{\{\bar\lambda\in g_\rho U\}}.
\end{equation}
Changing the integral kernel basis does not change either series.  For
$q=1$ set $\Theta_{Q_\rho}=1$; there is no positive-height Epstein term.

\begin{theorem}[the partition expansion]\label{entry44}\label{orig208-44}\label{thm:AR19}
The complete theta series and positive-height zeta function of fully
split unramified norm fibers satisfy
\begin{align}
 \Theta_{n,\lambda}(t)
    &=\sum_{\rho\in\Pi_n}c_\rho(\lambda)\Theta_{Q_\rho}(t),
        \label{eq:partition-theta}\\
 Z_{n,\lambda}(s)
    &=\sum_{\substack{\rho\in\Pi_n\\|\rho|\geq2}}
          c_\rho(\lambda)Z_{Q_\rho}(s).
        \label{eq:partition-epstein}
\end{align}
The second identity holds initially for $\Re(s)>(n-1)r/2$.  It gives a
meromorphic continuation with exactly $n-1$ simple poles, at
\[
 r/2,r,3r/2,\ldots,(n-1)r/2.
\]
For $1\leq j\leq n-1$, the residue at $s=jr/2$ is
\begin{equation}\label{eq:partition-residue}
 \frac{u^j\pi^{jr/2}}
 {n!\,\Gamma(jr/2)\,2^{jr/2}n^{r/2}R^{j/2}}
 \sum_{\substack{\rho\in\Pi_n\\|\rho|=j+1}}
 \frac{\mu(\rho)g_\rho^r|U[g_\rho]|}
 {(\prod_i b_i)^{r/2}}
 \mathbf1_{\{\bar\lambda\in g_\rho U\}}.
\end{equation}
Its sign is $(-1)^{n-j-1}$.  The largest residue is
$((n-1)r/2)\kappa_{n,E}$.
\end{theorem}

\begin{proof}
For a tuple, the forbidden equalities are
$\pi(A_i)=\pi(A_j)$, or equivalently $A_i-A_j\in\{0,P\}$.
The resulting equality relation is a set partition.  M\"obius inversion
on the partition lattice expresses the indicator of all quotient points
being distinct as
\[
 \sum_{\rho\in\Pi_n}\mu(\rho)
 \mathbf1_{\{\text{quotient points constant on each block of }\rho\}}.
\]
Fix a partition.  Its free coordinates are constant on the blocks, say
$a_1,\ldots,a_q\in\mathbb Z^r$, with $\sum b_i a_i=0$.
The entire solution lattice is $K_\rho\otimes\mathbb Z^r$, and the
target height on it is $2\sum b_i a_i^{\mathsf T}Ga_i$, namely $Q_\rho$.

The quotient torsion labels $v_1,\ldots,v_q\in U$ satisfy
$\sum b_i v_i=\bar\lambda$.  The weighted-sum map $U^q\to U$ has
image $g_\rho U$; each nonempty fiber has
$u^{q-1}|U[g_\rho]|$ elements.  Each such quotient-label tuple has
$2^n$ lifts to labels of the individual $n$ points, and exactly half
have sum $\lambda$ in $T$.  The complete torsion multiplicity is therefore
\[
 2^{n-1}u^{q-1}|U[g_\rho]|
           \mathbf1_{\{\bar\lambda\in g_\rho U\}}.
\]
Sum the indicator with the height weight and divide by
$2^{n-1}n!$.  This proves \eqref{eq:partition-theta}.  Removing the
zero-height coefficient and taking Mellin transforms gives
\eqref{eq:partition-epstein}.

To compute determinants, write $b=(b_1,\ldots,b_q)$, $g=g_\rho$,
and $w=b/g$.  Since $w$ is primitive, complete $K_\rho$ by a vector
$z$ with $wz=1$ to a unimodular matrix $[K_\rho,z]$.  The Schur
complement for this change of basis gives
\begin{equation}\label{eq:primitive-collision-determinant}
 \det H_\rho
 =\det\operatorname{diag}(b_i)\,
           w\operatorname{diag}(b_i)^{-1}w^{\mathsf T}
 =\frac{n\prod_i b_i}{g_\rho^2}.
\end{equation}
Consequently
\[
 \det Q_\rho=2^{(q-1)r}
      \left(\frac{n\prod_i b_i}{g_\rho^2}\right)^rR^{q-1}.
\]
Epstein continuation now gives \eqref{eq:partition-residue}.  All
partitions with $q=j+1$ blocks have the same sign
$(-1)^{n-j-1}$.  A partition with block sizes $n-j,1,\ldots,1$ has
gcd one, so its coefficient is nonzero for every $\lambda$.  Thus no
asserted pole cancels.  The discrete partition supplies the largest
residue, which agrees with \eqref{eq:norm-count-coefficient}.
\end{proof}

The integral kernel is essential: replacing it by a cleared rational
nullspace can discard $g_\rho$ and hence the torsion factors and
divisibility conditions in \eqref{eq:partition-coefficient}.

For example, at degree four and $\lambda=0$ the five block-size types give
\begin{align}
 \Theta_{4,0}(t)={}&\frac{u^3}{24}
         \Theta_{2(I_3+J_3)\otimes G}(t)
 -\frac{u^2}{4}
         \Theta_{\left(\begin{smallmatrix}12&4\\4&4\end{smallmatrix}\right)
                       \otimes G}(t)\notag\\
 &+\frac{u|U[2]|}{8}\Theta_{8G}(t)
   +\frac u3\Theta_{24G}(t)-\frac{|U[4]|}{4}.
 \label{eq:degree-four-theta}
\end{align}
For torsion $\lambda$, the $|U[2]|$ term acquires the indicator
$\mathbf1_{\{\bar\lambda\in2U\}}$, and the constant $|U[4]|$ term
acquires $\mathbf1_{\{\bar\lambda\in4U\}}$.  Thus the positive-height
degree-four spectrum detects the two-divisibility condition of the
line-bundle class.  In every degree the zero-height coefficient counts
the $n$-element subsets of $U$ whose sum is $\bar\lambda$.

\subsection{Weighted Waring spectra and the BSD leading term}
\label{sec:waring-bsd-height}

\begin{proposition}[termwise symmetry]\label{entry45}\label{orig208-45}\label{prop:AR17}
Let $T\in\operatorname{Sym}^3V$, where $\dim V=3$, over a field of
characteristic zero.  If its determinant cubic is smooth, every
four-term ordinary tensor decomposition of $T$ consists of weighted
symmetric rank-one terms.
\end{proposition}

\begin{proof}
Write $T=\sum_{i=1}^4a_i\otimes b_i\otimes c_i$.
Each of the three $3\times4$ factor matrices has every maximal minor
nonzero.  For the last two matrices, a vanishing minor removes one
Cauchy--Binet monomial from the determinant, making it divisible by the
corresponding first-factor linear form, contrary to smoothness.  For
the first matrix, three dependent forms have a common projective zero;
the slice there has rank at most one and hence the determinant is
singular.  Thus the unique relation $(\lambda_i)$ among the $a_i$ has
every coefficient nonzero.

Last-slot symmetry gives $\sum a_i\otimes(b_i\wedge c_i)=0$, so
$b_i\wedge c_i=\lambda_i B$ for a single $B\in\bigwedge^2V$.
If $B\ne0$, its support is a fixed two-dimensional plane, and every
$b_i,c_i$ lies in that plane, contradicting the rank-three factor
matrix.  Hence each $b_i$ is proportional to $c_i$; absorb the scalar
ratios.  Total symmetry now gives $\sum b_i\otimes(a_i\wedge b_i)=0$.
The same unique-relation argument for the $b_i$ forces each $a_i$ to
be proportional to $b_i$.  Every actual term is therefore a scalar
multiple of a vector cube.  No extraction of cube roots is used.
\end{proof}

For the original family
\[
 G_d(x,y,z)=3xy^2-3d^2x^2z-d^4z^3,
 \qquad
 \frac16\operatorname{Hess}(G_d)=
 \begin{pmatrix}
 -d^2z&y&-d^2x\\ y&x&0\\-d^2x&0&-d^4z
 \end{pmatrix},
\]
the retained congruence is
$\operatorname{Hess}(G_d)/6=D\Pi M_d\Pi^{\mathsf T}D$, where
$\Pi$ orders the original rows as $(3,1,2)$ and
$D=\operatorname{diag}(1,1,-d^2)$.  It changes only the two matrix
factors, leaving the determinant-plane coordinates unchanged.
Proposition~\ref{prop:AR17} therefore identifies every unordered
rank-four decomposition of the original tensor with an unordered
weighted Waring decomposition
\[
 G_d=\sum_{i=1}^4\lambda_i\ell_i^3,
 \qquad (\lambda_i,\ell_i)\sim(\lambda_i/v^3,v\ell_i)
          \quad(v\in K^\times).
\]
The complete height, counting, theta and Epstein spectra transfer
unchanged.  The weights are part of the decomposition and need not be
cubes in $K$.

\begin{corollary}[the exact leading-term relation]\label{entry46}\label{orig208-46}\label{cor:AR18}
Let $E/\mathbb Q$ have positive rank $r$ and a rational nonzero point of
order two.  Assume that its analytic rank equals $r$ and that
$\operatorname{Sha}(E/\mathbb Q)$ is finite.  With the standard BSD
period convention, put $L^*(E,1)=L^{(r)}(E,1)/r!$, let $\Omega_E$ be the
real period, and let $c_p$ be the Tamagawa numbers.  The BSD
leading-coefficient formula is equivalent to
\begin{equation}\label{eq:bsd-counting-relation}
 \kappa_{3,E}L^*(E,1)
 =\frac{\pi^r}{24r!12^{r/2}}\,
      \Omega_E\,|\operatorname{Sha}(E/\mathbb Q)|\prod_p c_p.
\end{equation}
\end{corollary}

\begin{proof}
The BSD leading-term statement in the indicated convention is
\cite{c208-Wiles}
\[
 L^*(E,1)=\frac{\Omega_E R\,
                 |\operatorname{Sha}(E/\mathbb Q)|\prod_p c_p}{\tau^2}.
\]
Substitute \eqref{eq:tensor-count-coefficient}; the regulator and torsion
factors cancel and give \eqref{eq:bsd-counting-relation}.  Reversing the
substitution proves equivalence.
\end{proof}

The regulator-dependent counting coefficient is unconditional.
Equation~\eqref{eq:bsd-counting-relation} states the additional analytic
and Tate--Shafarevich information required for BSD.  The Dirichlet
$L(s,\chi_{-3})$ in \eqref{eq:rank-one-dirichlet} comes from the
Eisenstein norm lattice; it is a different function from the
Hasse--Weil $L(E,s)$.

\section{The adjoint pencil in norm ramification and dynamics}
\label{sec:adjoint-hesse-dynamics}

For an elliptic curve $E$ embedded by $|3O|$, multiplication by $-2$
sends each collinear triple to a collinear triple. It therefore induces
a degree-four endomorphism
\[
 F_E:|3O|\longrightarrow|3O|.
\]
Geometrically it replaces each point of a line section by the residual
point of its tangent section. This is the classical residual-tangent
Latt\`es map; see \cite[Section~2]{c208-McMullenMukamelWright}.
The results below identify its critical pencil with the actual adjoint
already used in the marked K3 construction.

\begin{proposition}\label{entry47}\label{orig208-47}\label{prop:DG-norm-factorization}
For
$E_{a,b}:y^2=x^3+ax^2+bx$ with $b(a^2-4b)\ne0$, the two-isogeny quotient,
in the standard model with marked two-torsion at the origin, has parameters
\[
 (a',b')=(-2a,a^2-4b).
\]
On line coefficients its norm map is
\[
 \Phi_{a,b}[\alpha:\beta:\gamma]
 =[\alpha\gamma-b\beta^2:\beta\gamma:
                  \gamma^2+b\alpha^2-a\alpha\gamma].
\]
Write $(A,B,C)$ for these three quadratic forms. Then a homogeneous
representative of $F_{E_{a,b}}$ is
\[
 \left(
 -4(AC-b'B^2),\
 8BC,\
 -C^2-b'A^2+a'AC
 \right).
\]
Thus it factors through the original quadratic norm and its dual quadratic
norm, followed by the displayed scaling and inversion. Moreover
\[
 \Phi_{a,b}\circ F_{E_{a,b}}
 =F_{E_{a',b'}}\circ\Phi_{a,b}
\]
as projective morphisms.
\end{proposition}
\begin{proof}
The norm formula follows by multiplying
$\alpha x+\beta y+\gamma$ by its translate under
$(x,y)\mapsto(b/x,-by/x^2)$, then using the quotient coordinate
$x'=x+a+b/x$. Applying the same construction to $(a',b')$ gives parameters
$(4a,16b)$. The composite isogeny is multiplication by two followed by
$(x,y)\mapsto(4x,8y)$. Undoing this scaling and applying inversion gives
the displayed quartic. Commutation of isogenies with multiplication by
$-2$ gives the semiconjugacy. In these displayed polynomial representatives,
the two degree-eight coordinate triples differ by the constant $-1$.
\end{proof}

The source and target heights must be distinguished. The canonical height
of $F_E$ on $|3O|$ is the centered sum of the three N\'eron--Tate heights on
$E$. The canonical height of $F_{E'}$ after the norm map is twice this
height, because $\widehat h_{E'}(\pi A)=2\widehat h_E(A)$.
The unordered tensor decompositions use the norm \emph{target} plane.

Now write
\[
 E:y^2=x^3+ux+v,\qquad \Delta=4u^3+27v^2\ne0,
\]
and use line coordinates $[\alpha:\beta:\gamma]$. Set
\[
 \begin{split}
 Q&=u\alpha^3+3\alpha\gamma^2+9v\alpha\beta^2-6u\beta^2\gamma,\\
 S&=\gamma^3-u\alpha^2\gamma+2v\alpha^3
                         -2u^2\alpha\beta^2-9v\beta^2\gamma .
 \end{split}
\]
Here $Q$ is exactly the adjoint cubic of the dual sextic used earlier.
For reference, the homogeneous coordinate representative of $F_E$ used
in the identities below is
\[
 \begin{split}
 F_1={}&4(u^2\alpha^2\beta^2-u\alpha^3\gamma
 -3u\beta^2\gamma^2+v\alpha^4+9v\alpha\beta^2\gamma-\alpha\gamma^3),\\
 F_2={}&8\beta(u\alpha^2\gamma-v\alpha^3+\gamma^3),\\
 F_3={}&4u^3\beta^4-u^2\alpha^4-8u^2\alpha\beta^2\gamma
 +6uv\alpha^2\beta^2+2u\alpha^2\gamma^2\\
 &\hspace{14mm}+27v^2\beta^4-8v\alpha^3\gamma
                         -18v\beta^2\gamma^2-\gamma^4.
 \end{split}
\]

\begin{theorem}\label{entry48}\label{orig208-48}\label{thm:DG-adjoint-hesse}
The following identities and identifications hold over $K$.
\begin{enumerate}
\item The complete critical divisor of $F_E$ is
\[
 \det D(F_1,F_2,F_3)
 =128\,\operatorname{Nm}_{K[t]/(t^3+ut+v)/K}(S+tQ)
 =128(S^3+uSQ^2-vQ^3).
\]
Also
\[
 \det\operatorname{Hess}(Q)=216(2uS-vQ).
\]
\item Over the two-division scheme $t^3+ut+v=0$, the critical cubic
$R_t=\{S+tQ=0\}$ is the elliptic quotient by $(t,0)$.
More precisely put
\[
 a_t=3t,\quad b_t=3t^2+u,\quad d_t=a_t^2-4b_t,\quad c_t=\gamma+t\alpha .
\]
A projective isomorphism to
\[
 E'_t:\quad Y^2Z=X^3-2a_tX^2Z+d_tXZ^2
\]
is
\[
 \rho_t[\alpha:\beta:\gamma]
 =[d_tc_t:2b_td_t\beta:a_tc_t-2b_t\alpha].
\]
Its inverse is
\[
 [X:Y:Z]\longmapsto
 [a_tX-d_tZ:Y:(2b_t-a_tt)X+td_tZ].
\]
Both compositions multiply coordinates by $2b_td_t$, which is nonzero
on the smooth elliptic locus.
\item The base scheme $\mathcal B_E=\{Q=S=0\}$ is finite \'etale of
degree nine and has a canonical identification with $E[3]$:
\[
 \mu:E[3]\longrightarrow\mathcal B_E,\qquad
 A\longmapsto\text{the line through }
                  A+(E[2]\setminus\{O\}).
\]
The point $\mu(O)$ is $[0:1:0]$.
\item Every smooth member of the pencil $\lambda S+\nu Q=0$, with
origin $\mu(O)$, has a canonical anti-symplectic isomorphism of its
three-torsion with $E[3]$. The pencil is its Hesse pencil. This holds
also when $u=0$ and the member $Q=0$ is singular.
\item The actual marking square is
\[
 F_E(\mu(A))=\operatorname{Gauss}_E(A)\qquad(A\in E[3]).
\]
Thus the same labelled three-torsion scheme marks the Hesse base points
and the nine cusps in the dual-K3 construction.
\end{enumerate}
\end{theorem}
\begin{proof}
For a two-torsion root $t$, shift $x$ by $t$. The curve becomes
$y^2=x_0^3+a_tx_0^2+b_tx_0$, and a line has coefficients
$(\alpha,\beta,c_t)$. The Jacobian determinant of its quadratic norm map
is twice
\[
 c_t^3-b_t\alpha^2c_t+a_tb_t\beta^2c_t
                                      -2b_t^2\alpha\beta^2.
\]
Reduction by $t^3+ut+v$ identifies this cubic with $S+tQ$.
The displayed linear maps identify it with $E'_t$; direct substitution
and composition give the stated identities. In particular all three
geometric critical cubics are smooth. The norm is
$S^3+uSQ^2-vQ^3$. Differentiating the displayed quartic and $Q$ proves
the two polynomial identities in part (1).

For $A\in E[3]$, the three distinct points
$A+(E[2]\setminus\{O\})$ sum to zero and therefore determine a line.
Their pairwise differences are the three nonzero two-torsion points,
so this line lies in every $R_t$. Distinct $A$ give distinct lines:
equality of the two degree-three divisors would make their difference
both a three-torsion and a two-torsion translation. Two distinct smooth
cubics $R_t$ meet in nine points by B\'ezout. The nine lines just
constructed therefore constitute their entire reduced intersection,
which is $\{Q=S=0\}$. This proves the scheme identification, including
Galois descent.

Here is an explicit check of the marking. For an affine nonidentity
$A=(x,y)\in E[3]$, the line $\mu(A)$ is the kernel of
\[
 \begin{pmatrix}
 ux+2v&-uy&x^2\\
 x^2+u&0&-2x\\
 x&-3y&1
 \end{pmatrix}.
\]
These equations are obtained by requiring the line to contain
$A+(t,0)$ for every root of $t^3+ut+v$. Generically its coordinates are
\[
 [6xy:3x^2+u:3y(x^2+u)].
\]
The only omitted smooth case is $u=x=0$, where the coordinates are
$[0:1:3y]$. The retained global formulas use only $\Delta^{-1}$ and
cover these cases simultaneously. Substitution, using
$y^2=x^3+ux+v$ and
$3x^4+6ux^2+12vx-u^2=0$, gives
\[
 \rho_t(\mu(A))=-\pi_t(A),
\]
where $\pi_t:E\to E'_t$ is the two-isogeny. Therefore the nine base
points are exactly the flexes on each $R_t$, with the indicated
three-torsion identification.

A pencil through the nine flexes of a smooth cubic is its Hesse pencil.
Every smooth member consequently has these same flexes. With $\mu(O)$
as origin they define an isomorphism on three-torsion. The group-law
identities and the Weil pairing are constant on the geometrically
connected smooth parameter locus, since they take values in finite
\'etale schemes. On a critical member the isomorphism is $-\pi_t$ on
three-torsion. A degree-two isogeny raises the Weil pairing to its
second power, which is its inverse on $\mu_3$. This proves the
anti-symplectic assertion throughout the pencil.

Finally, multiplication by $-2$ sends every one of
$A+(E[2]\setminus\{O\})$ to $A$, since $3A=0$. The image line section
is therefore $3A$, the flex tangent at $A$. This is precisely the Gauss
cusp marking in part (5).
\end{proof}

The three critical cubics meet at exactly these nine ordinary triple
points: their pairwise intersections are reduced, and distinct members
of a pencil have distinct tangent directions there.
The reverse-three-congruence and Hesse constructions have their
classical invariant-theoretic setting in \cite[Sections~13--14]{c208-FisherHessian}.
The theorem identifies the actual adjoint, norm ramification,
three-torsion markings, and Latt\`es maps in the retained source.
It makes no universal-moduli assertion.

The transport of flex torsors through a Hesse pencil is the construction
of \cite[Section~6, Lemma~6.3]{c208-FisherVisibility}. The following statement
specifies its realization by the same norm-ramification and adjoint
objects used here.
\begin{corollary}\label{entry49}\label{orig208-49}\label{cor:DG-unpointed-hesse}
Let $C\subset\mathbb P^2_K$ be any smooth plane cubic, let
$L=\mathcal O_C(1)$, and let $E=\operatorname{Jac}(C)$. The three
geometric norm-ramification cubics indexed by
$E[2]\setminus\{0\}$ span a pencil defined over $K$.
Its common flex scheme is canonically identified with
\[
 \operatorname{Flex}(C)=\{A\in C:\mathcal O_C(3A)\simeq L\}
\]
by sending $A$ to the line through $A+(E[2]\setminus\{0\})$.
The adjoint cubic of the dual sextic belongs to this pencil.

For every smooth member $R$ over an extension $F/K$, its Jacobian
$E_R$ has an intrinsically defined anti-symplectic isomorphism
$\eta_R:E[3]\to E_R[3]$. If
$\alpha\in H^1(K,E[3])$ is the labelled covering class represented by
$(C,L)$, then the labelled degree-three covering class of the plane
cubic $R$ is $(\eta_R)_*(\alpha_F)$.
The residual-tangent map on the original divisor plane sends this
common flex torsor to the Gauss cusp torsor of the dual sextic.
\end{corollary}
\begin{proof}
After choosing a geometric flex as origin, all constructions become
those of Theorem~\ref{thm:DG-adjoint-hesse}. Their definitions use
translation by the finite two-torsion scheme, the given line bundle,
norm maps, and residual tangent sections, and commute with Galois
action. The two-dimensional span of the three critical cubics therefore
descends to a vector subspace over $K$. Its pencil is a split
projective line.

The map of the nine-point flex schemes is Galois-equivariant. Its
linear part sends a three-torsion difference of two original flexes
to the corresponding divisor-class difference on $R$; this is
$\eta_R$ and is independent of the chosen geometric flex.
It is anti-symplectic by the theorem. Equivariance of the two torsors
under this map proves the asserted identity of their cohomology
classes. The last assertion is the descended marking square.
\end{proof}

This corollary retains an unpointed cubic's actual covering class.
It does not assert that every smooth member is locally soluble, or that
an original nonzero Tate--Shafarevich class becomes a rational point
on another member. For the original tensor norm $E_d\to E'_d$, the
earlier K3 uses the adjoint of $E'_d$, obtained here by
$u=4d^2,\ v=0$; the source divisor plane uses $u=-d^2,\ v=0$.
The norm semiconjugacy retains both maps and both coefficient choices.

\section{The marked K3 surface and integral Calabi--Yau cycles}

\subsection{The marked dual K3 surface}
\label{sec:marked-dual-k3}

All fields in this section have characteristic zero. A genus-one curve need
not have a rational point. Its index is the positive generator of the degrees
of its zero-cycles.

\begin{lemma}\label{entry50}\label{orig208-50}\label{lem:dual-k3-pair}
Let $C\subset\mathbb P^2_K$ be a smooth plane cubic, let $B\subset
(\mathbb P^2_K)^\vee$ be its dual sextic, and let $Z$ be the reduced scheme
of its nine cusps. Put $V=\operatorname{Bl}_Z(\mathbb P^2_K)^\vee$ and let
$D_0$ be the strict transform of $B$. Then $D_0\simeq C$ over $K$ and
$D_0\in|-2K_V|$ is smooth. The double cover
\[
 q:S\longrightarrow V
\]
defined by $D_0$ and $\mathcal O_V(-K_V)$ is a smooth K3 surface. Its cover
involution $\sigma$ fixes exactly the ramification curve $D\simeq C$.
The quotient is $S/\sigma=V$.

Moreover $D^2=0$, and $|D|$ defines a genus-one fibration
$S\to\mathbb P^1_K$. The linear system $|-K_V|$ contains exactly one
divisor $Q$; it is disjoint from $D_0$. The pencil $|{-2K_V}|$ is generated
by $D_0$ and $2Q$, and $S\to\mathbb P^1$ is its quadratic base change,
branched at these two members. Thus $V$ carries a Halphen pencil of index
two. No rational section of the genus-one fibration on $S$ is asserted.
\end{lemma}

\begin{proof}
In characteristic zero the Gauss map identifies the normalization of the
dual curve with $C$. A smooth plane cubic has nine flexes, and its dual
has exactly nine ordinary cusps, corresponding to those flexes. Blowing
up each cusp once makes the strict transform smooth. If $H$ is the line
class and $E_i$ are the geometric exceptional curves, its class is
\[
 D_0=6H-2\sum_{i=1}^9E_i=-2K_V.
\]
The construction uses the entire finite etale cusp scheme, so it is
defined over $K$ without choosing or splitting individual cusps. The
smooth normalization identification descends and gives $D_0\simeq C$.

The double-cover formula gives $\omega_S=q^*(\omega_V\otimes
\mathcal O_V(-K_V))\simeq\mathcal O_S$. Also
$q_*\mathcal O_S=\mathcal O_V\oplus\omega_V$, and the geometric
rationality of $V$ gives $H^1(S,\mathcal O_S)=0$. The branch curve is
nonempty, so the cover is geometrically connected. It is therefore a K3
surface. Since its branch curve is smooth, its only fixed points are
the ramification curve $D$, which maps isomorphically to $D_0$.

At a geometric cusp, a local model of the singular double plane is
$w^2-v^2+u^3=0$. On the blowup chart $v=uV$, $w=uW$, the resolved surface
is $W^2-V^2+u=0$. Its ramification curve is $W=0$, $u=V^2$, and the
normalization map is
\[
 V\longmapsto (u,v,w)=(V^2,V^3,0).
\]
The two exceptional curves $W=V$ and $W=-V$ are exchanged by $\sigma$;
their intersection lies on $D$. This describes the resolution of every
$A_2$ point and verifies that no additional fixed curve is introduced.

Adjunction on $S$ gives $\mathcal O_D(D)\simeq\omega_D\simeq\mathcal O_D$.
The exact sequence
\[
0\longrightarrow\mathcal O_S\longrightarrow\mathcal O_S(D)
 \longrightarrow\mathcal O_D\longrightarrow0
\]
and $H^1(S,\mathcal O_S)=0$ give $h^0(S,\mathcal O_S(D))=2$.
A section restricting to $1$ on $D$ is nowhere zero along $D$, so the
two sections have no common zero. The fibre $D$ is smooth, connected,
and of multiplicity one. Stein factorization therefore gives connected
fibres, and adjunction gives genus one.

On $V$, adjunction gives $\mathcal O_{D_0}(-K_V)\simeq\omega_{D_0}
\simeq\mathcal O_{D_0}$. In
\[
0\longrightarrow\mathcal O_V(K_V)\longrightarrow\mathcal O_V(-K_V)
 \longrightarrow\mathcal O_{D_0}\longrightarrow0
\]
the first term has zero $H^0$ and $H^1$, by geometric rationality and
Serre duality. Thus $h^0(-K_V)=1$, and its unique effective divisor
$Q$ restricts to a nonzero constant on $D_0$. In particular $Q$ and
$D_0$ are disjoint. Applying the same argument to $\mathcal O_V(-2K_V)$
gives $h^0(-2K_V)=2$. Its two disjoint members $D_0$ and $2Q$ generate
a basepoint-free genus-one pencil with a double fibre. The absence of
a pencil in $|-K_V|$ makes its index exactly two. In function fields,
the double cover adjoins the square root of a defining section for
$D_0$; dividing by the section for $Q$ identifies the base parameters
by $\lambda=t^2$. This proves the base-change assertion.
\end{proof}

\begin{proposition}\label{entry51}\label{orig208-51}\label{prop:adjoint-pencildata}
For $E:y^2=x^3+ux+v$ with $4u^3+27v^2\ne0$, use dual coordinates
$[\alpha:\beta:\gamma]$. The dual sextic is
\[
 B=\frac{\operatorname{disc}_x((\alpha x+\gamma)^2
                 -\beta^2(x^3+ux+v))}{\beta^2},
\]
where the quotient is a polynomial identity. The cubic cutting out
$Q$ in Lemma~\ref{lem:dual-k3-pair} is
\[
 Q=u\alpha^3+3\alpha\gamma^2+9v\alpha\beta^2
          -6u\beta^2\gamma.
\]
The genus-one fibration is $[w:Q]$ on the resolution of $w^2=B$.
Its source marks satisfy
\[
\begin{split}
\operatorname{Gauss}(x,y)&=[-3x^2-u:2y:x^3-ux-2v],\\
Q(\operatorname{Gauss}(x,y))&=-\psi_3(x)^2,\\
\psi_3(x)&=3x^4+6ux^2+12vx-u^2.
\end{split}
\]
The ninth cusp is the image of the origin. In the actual affine chart
$\gamma=1$, blowing up that cusp by $\beta=\alpha V$, $w=\alpha W$
gives exceptional equation $W^2+27V^2=0$ and residual adjoint value
$Q/\alpha=3$ at their intersection. Consequently its two exceptional
sections are defined over $K(\sqrt{-3})$ when $u,v\in K$.
\end{proposition}

\begin{proof}
Eliminating $y$ from the line equation gives the displayed cubic in $x$.
Its discriminant has a factor $\beta^2$ caused by the elimination chart;
division gives the dual sextic. Substitution of the displayed Gauss map
and reduction by $y^2=x^3+ux+v$ gives the stated square identity.
Its eight finite zeros are the nonzero flexes. In the chart $Y=1$ of
the original projective cubic, put $r=X/Y$ and $s=Z/Y$. Then
\[
 s-r^3-urs^2-vs^3=0
\]
and the Gauss map is
$[-3r^2-us^2:2s:1-2urs-3vs^2]$. The pullback of $Q$ has leading term
$-9r^2$ at the origin. Thus each of the nine cusp intersections has
multiplicity two, accounting for all eighteen intersections.
After blowing up the cusps, the two sections $w$ and $Q$ have the same
exceptional factor and disjoint residual divisors, as in the lemma.
Finally substitution in the actual $\gamma=1$ equation gives
$W^2+27V^2$ at $\alpha=0$, whereas $Q/\alpha$ has value $3$ at
$\alpha=V=0$. Each exceptional component meets $D$ once, so each is
a geometric section of the fibration.
\end{proof}

\begin{proposition}\label{entry52}\label{orig208-52}\label{prop:relative-k3-elliptic}
The actual marked pair $(S,D)$ has a canonical exact sequence
\[
0\longrightarrow H^1(C,\mathbb Q)
\longrightarrow H^2(S,D;\mathbb Q)
\longrightarrow
\ker\{H^2(S,\mathbb Q)\longrightarrow H^2(D,\mathbb Q)\}
\longrightarrow0.
\]
It is an exact sequence of mixed Hodge structures after embedding in
$\mathbb C$, and has the corresponding exact sequence of rational
$\ell$-adic Galois representations. The relative group has rank $23$;
its weight-one part is $H^1(C)$, of rank two, and its weight-two quotient
has rank $21$.

For the original family $C=E'_d:Y^2=X^3+4d^2X$, the weight-one term
is isomorphic to $H^1(E_d)$ through the two-isogeny. In the relative
de Rham basis $dX/(2Y),XdX/(2Y)$ its connection is
\[
 \nabla_{\partial_d}=
 \begin{pmatrix}-1/(2d)&0\\0&1/(2d)\end{pmatrix}.
\]
Its local monodromy around $d=0$ is $-I$.
\end{proposition}

\begin{proof}
Apply the long exact sequence of the pair and $H^1(S)=0$. Restriction
$H^2(S)\to H^2(D)$ is surjective over rational coefficients because the
restriction of an ample divisor has nonzero degree. The ranks follow
from $b_2(S)=22$, $b_1(D)=2$, and $b_2(D)=1$. Purity of the cohomology
of the two smooth projective varieties identifies the stated weights.
For the connection, set $d=t^2$, $X=t^2X_0$, and $Y=t^3Y_0$. The two
relative forms become $t^{-1}\omega_0$ and $t\eta_0$, respectively.
Differentiation gives the connection and its quadratic monodromy.
\end{proof}

\subsection{Plane-cubic points as integral cycles on Calabi--Yau threefolds}
\label{sec:bv-arithmetic-transfer}

Fix $E_0:y^2=x^3-x$, whose four two-torsion points are rational.
The geometric construction below is the classical Borcea--Voisin
construction; see \cite[Section~4.1]{c208-CattaneoGarbagnati}. The coefficient
ring $\mathbb Z[1/2]$ in the correspondences is retained because it
preserves the degree-three obstruction of a plane cubic.

\begin{theorem}\label{entry53}\label{orig208-53}\label{thm:bv-transfer}
For every smooth plane cubic $C/K$ in characteristic zero, there is a
smooth projective Calabi--Yau threefold $X_C/K$ with
\[
 h^{1,1}(X_C)=h^{2,1}(X_C)=15
\]
and four specified divisors $R_T\simeq C\times\mathbb P^1_K$, indexed
by $T\in E_0[2](K)$. The normal bundle of $R_T$ has degree $-2$ on
each ruling fibre. There are four orthogonal split injections of Chow
motives
\[
 h(C)(-1)\longrightarrow h(X_C)
\]
over $\mathbb Z[1/2]$. Thus $h(C)(-1)^{\oplus4}$ is an actual direct
summand, with correspondences defined over $K$ and compatible with
extension of scalars.

The threefold also contains four copies of the $K$-rational surface
$V=\operatorname{Bl}_Z\mathbb P^2$. In particular, if $K$ is a number
field then $X_C(K)\ne\varnothing$, including when $C(K)$ is empty.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:dual-k3-pair}. On $S\times E_0$ let
$\iota=\sigma\times[-1]$. Its fixed locus is the disjoint union of
the four smooth curves $D\times\{T\}$. Blow up this union:
\[
 b:\widetilde Z=\operatorname{Bl}_{\coprod_TD\times\{T\}}
                  (S\times E_0)\longrightarrow S\times E_0.
\]
Let $\widetilde\iota$ be the lifted involution and set
$f:\widetilde Z\to X_C=\widetilde Z/\widetilde\iota$.
All centres and involutions are defined over $K$.

Locally along a fixed curve, use a parameter $z$ along the curve and
normal parameters $u,v$ such that $\iota(z,u,v)=(z,-u,-v)$.
On the blowup chart $v=uq$, the lifted action is
$(z,u,q)\mapsto(z,-u,q)$. Its quotient has smooth coordinates
$(z,A=u^2,q)$. The second blowup chart gives the same conclusion.
Thus $X_C$ is smooth and $f$ is finite flat of degree two. Its branch
divisors are the images $R_T$ of the exceptional divisors $B_T$.
Each restriction $B_T\to R_T$ is an isomorphism, and
\[
 f_*B_T=R_T,\qquad f^*R_T=2B_T.
\]

The product volume form is $\iota$-invariant: $\sigma$ negates the
K3 form and $[-1]$ negates the elliptic differential. Its pullback to
the blowup vanishes once on every $B_T$, precisely the ramification
divisor of $f$. It therefore descends to a nowhere vanishing volume
form on $X_C$. This also follows from
$K_{\widetilde Z}=\sum_TB_T=f^*K_{X_C}+\sum_TB_T$ together with this
explicit descent of the volume form. The invariant parts of
$H^1(\mathcal O_{S\times E_0})$ and $H^2(\mathcal O_{S\times E_0})$
are zero, and blowing up smooth curves does not change them. Hence
$H^1(X_C,\mathcal O_{X_C})=H^2(X_C,\mathcal O_{X_C})=0$.

The invariant subspace of $H^2(S,\mathbb Q)$ has rank ten because
$S/\sigma=V$ and $b_2(V)=10$. It consists of type $(1,1)$ classes.
Before the four blowups, the invariant Hodge numbers in bidegrees
$(1,1)$ and $(2,1)$ are both eleven. The four elliptic blowup centres
each add one to both numbers, and all these exceptional summands are
invariant. This gives $(15,15)$, equivalently the classical
Borcea--Voisin formula with fixed locus one genus-one curve.

Write $j_T:B_T\hookrightarrow\widetilde Z$ and $p_T:B_T\to D\simeq C$.
Adjunction gives $N_{D/S}\simeq\omega_D\simeq\mathcal O_D$ over $K$.
The other normal line comes from $T_TE_0$ and is also trivial on $D$.
Consequently $B_T\simeq C\times\mathbb P^1$ noncanonically. If
$\xi_T=c_1(\mathcal O_{B_T}(1))$, then
$j_T^*j_{T*}=-\xi_T$ and $p_{T*}(\xi_Tp_T^*a)=a$.

Define correspondences, or their actions on Chow groups, by
\[
 \Gamma_T=f_*j_{T*}p_T^*,\qquad
 \rho_T=-\tfrac12p_{T*}j_T^*f^*.
\]
The quotient identity $f^*f_*=1+\widetilde\iota_*$ holds on Chow
groups and as correspondences. The involution fixes $B_T$ pointwise,
so for every $a$ we have
\[
 \rho_T\Gamma_T(a)
 =-p_{T*}j_T^*j_{T*}p_T^*a
 =p_{T*}(\xi_Tp_T^*a)=a.
\]
If $T\ne U$, disjointness of the exceptional divisors gives
$\rho_T\Gamma_U=0$. These identities hold after product with every
smooth projective variety, so they are identities of Chow motives.
They require inversion of two only. Restricting $f^*R_T=2B_T$ to
$B_T$ also gives the asserted normal degree $-2$ on every fibre.

Finally, the strict transform of $S\times\{T\}$ is isomorphic to
$S$, since its blowup centre is the Cartier divisor $D$ on that
surface. Its image in $X_C$ is $S/\sigma=V$. In the local quotient
coordinates above it is the smooth surface $q=0$, so it is embedded.
The complement of the exceptional locus in $V$ is a nonempty open
subset of $\mathbb P^2_K$. It has Zariski dense $K$-points for every
infinite field $K$, proving the final assertion.
\end{proof}

\begin{theorem}\label{entry54}\label{orig208-54}\label{thm:bv-cycle-decision}
For any one of the four specified divisors $R=R_T$,
\[
 C(K)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists z\in\operatorname{CH}^2(X_C):\deg(R\cdot z)=-2.
\]
The same equivalence holds if the cycle on the right is required to
be effective. Thus the existence of a point on an arbitrary smooth
plane cubic is represented by one integral intersection condition on
the fixed Hodge-number class of Calabi--Yau threefolds above.
\end{theorem}

\begin{proof}
If $P\in C(K)$, take the effective curve
$z=\Gamma_T([P])$, the ruling fibre of $R_T$ over $P$. Projection and
self-intersection give
\[
 \deg(R_T\cdot\Gamma_T(a))=-2\deg(a).
\]
Conversely let $z\in\operatorname{CH}^2(X_C)$ have intersection $-2$.
The integral Chow class
\[
 a=p_{T*}j_T^*f^*z\in\operatorname{CH}^1(C)=\operatorname{Pic}(C)
\]
has degree
$\deg(a)=\deg(B_T\cdot f^*z)=\deg(R_T\cdot z)=-2$.
Tensoring its actual line bundle with the hyperplane line bundle of
degree three produces an actual line bundle of degree one on $C$.
Riemann--Roch gives a nonzero $K$-section, whose zero divisor has
degree one and therefore is a $K$-point. This argument applies to
every integral cycle class, including an effective one.
\end{proof}

Corollary~\ref{cor:exact-index-intersection} gives the full intersection
ideal $I(C)\mathbb Z$ for the marked outer divisors. Its point criterion
uses intersection number one and applies to every genus-one source in
that construction, over every extension field, with an effective
geometrically rational curve as witness.

\begin{corollary}\label{entry55}\label{orig208-55}\label{cor:integral-descent}
Let $K$ be a number field and let $C/K$ be a smooth plane cubic with
$C(K)=\varnothing$. The cokernel of the base-field cycle map
\[
 \operatorname{CH}^2(X_C)\otimes\mathbb Z_3
 \longrightarrow H^4_{\mathrm{et}}(\overline X_C,\mathbb Z_3(2))^{G_K}
\]
has a split subgroup $(\mathbb Z/3\mathbb Z)^4$. Its four generators
are geometrically algebraic, are primitive nontorsion cohomology classes,
and have order exactly three modulo cycles defined over $K$.
The ambient $3$-adic cohomology is torsion-free.
If $C$ is everywhere locally soluble, each of these classes is
represented by an integral algebraic cycle over every completion
of $K$.
\end{corollary}

\begin{proof}
The hyperplane divisor shows that the index of $C$ divides three.
Index one would give an actual degree-one divisor class and hence a
point by Riemann--Roch, so the index is three. Since two is invertible
in $\mathbb Z_3$, the four orthogonal correspondences of
Theorem~\ref{thm:bv-transfer} apply integrally to $3$-adic cohomology.
Let $1\in H^2_{\mathrm{et}}(\overline C,\mathbb Z_3(1))=\mathbb Z_3$
be the geometric point class, and put $\gamma_T=\Gamma_T(1)$.
These are $G_K$-invariant, and
$\rho_T(\gamma_U)=\delta_{TU}$.

For a cycle defined over $K$, the degree of its image under $\rho_T$
lies in $3\mathbb Z_3$, because it is a $\mathbb Z_3$-linear
combination of divisor classes on $C$. Reducing these four degrees
modulo three therefore gives a map from the cycle-map cokernel to
$(\mathbb Z/3\mathbb Z)^4$. Conversely the hyperplane divisor has
class $3$ on $C$, so $3\gamma_T$ is the class of a cycle defined over
$K$. The four classes $\gamma_T$ give a section of this quotient
map, proving the split assertion. Their images under $\rho_T$ show
that they are nontorsion in cohomology. A local point $P_v\in C(K_v)$
provides the local representative $\Gamma_T([P_v])$.
Finally, $f^*$ embeds $H^4(X_C,\mathbb Z_3)$ as a direct summand of
$H^4(\widetilde Z,\mathbb Z_3)$ because $f_*f^*=2$. The integral
K\"unneth and blowup formulas show that the latter is torsion-free:
K3 surfaces, elliptic curves, and the elliptic blowup centres have
torsion-free integral cohomology. Comparison with Betti cohomology
gives the stated $3$-adic conclusion.
\end{proof}

This corollary concerns integral descent to the given number field.
The classes are geometrically algebraic and become algebraic over a cubic
extension. Totaro's geometric integral Tate theorem applies to these
threefolds over an algebraic closure \cite[Theorem~6.1]{c208-Totaro}. The same
split cokernel survives quotienting the target cohomology by torsion,
because the four retractions take values in the torsion-free group
$\mathbb Z_3$.

\begin{example}\label{ex:bv-cfoss}
Use the everywhere locally soluble, pointless plane cubic
\[
 3x^3-13x^2y+4x^2z+2xy^2+xyz-y^3-5y^2z-yz^2+z^3=0
\]
from \cite[Section~8]{c208-CFOSS3}. This is the same cubic used by the
explicit fully symmetric tensor in the arithmetic construction above. The construction above gives a smooth projective
threefold $X/\mathbb Q$ with $h^{1,1}=h^{2,1}=15$, four rational
surfaces, and four specified divisors $R_T$. It has rational points,
but no integral codimension-two cycle satisfies $R_T\cdot z=-2$.
For every place $v$ such an effective cycle exists over $\mathbb Q_v$.
Its base-field $3$-adic cycle-map cokernel contains the split group
$(\mathbb Z/3\mathbb Z)^4$ of Corollary~\ref{cor:integral-descent}.

More explicitly, if $B_C(\alpha,\beta,\gamma)$ is the dual sextic,
then $X_C$ is the specified smooth resolution of the quotient with
birational equation
\[
 r^2=B_C(\alpha,\beta,\gamma)(t^3-t).
\]
Projectively this is a double cover of $\mathbb P^2\times\mathbb P^1$
with branch bidegree $(6,4)$. The resolution, the four divisors, and
the retained source cubic are part of the construction.

There is also a compact Weierstrass model. On the product cover write
$w^2=B_C$ and $v^2=u^3-u$. The invariant functions
\[
 X=B_Cu,\qquad Y=B_Cwv
\]
satisfy
\[
 Y^2=X^3-B_C^2X.
\]
They give a birational model of $X_C$ as a hypersurface of weighted
degree eighteen in $\mathbb P(1,1,1,6,9)$. Smoothness is supplied by
the specified Borcea--Voisin resolution, rather than assumed for
this singular weighted hypersurface.
\end{example}

\begin{corollary}\label{entry56}\label{orig208-56}\label{cor:bv-original-tensor}
Apply the construction to $C=E'_d:Y^2=X^3+4d^2X$. The four specified
Chow summands contain a split copy
\[
 (E_d(K)\otimes\mathbb Q)^{\oplus4}
 \longrightarrow \operatorname{CH}^2_{\mathrm{hom}}(X_d)_{\mathbb Q}.
\]
In particular this specified summand is nonzero over $\mathbb Q$
exactly when the original tensor $T_d$ has rank four. In cohomology,
$H^1(E_d)(-1)^{\oplus4}$ is a direct summand of $H^3(X_d)$.
\end{corollary}

\begin{proof}
Restrict the four orthogonal Chow correspondences to degree-zero
divisor classes. The two-isogeny identifies $E'_d(K)\otimes\mathbb Q$
with $E_d(K)\otimes\mathbb Q$, and likewise identifies their rational
$\ell$-adic first cohomology. The original tensor theorem identifies
positive Mordell--Weil rank with tensor rank four.
\end{proof}

For this pointed family the degree-one cycle criterion of
Theorem~\ref{thm:bv-cycle-decision} always holds. Its arithmetic
information is in the degree-zero summand just specified. For
pointless degree-three torsors the integral degree obstruction in
Theorem~\ref{thm:bv-cycle-decision} and
Corollary~\ref{cor:integral-descent} is the relevant condition.

\subsection{Integral curve motives in the Borcea--Voisin construction}
\label{sec:integral-bv-central}

Let $K$ have characteristic zero. Let $S/K$ be a K3 surface with a
non-symplectic involution $\sigma$, and let $C$ be a smooth geometrically
connected component of its fixed locus, defined over $K$. Fix
$E_0:y^2=x^3-x$, so all four points of $E_0[2]$ are rational. Let $X$
be the smooth Borcea--Voisin threefold obtained by blowing up the fixed
curves in $S\times E_0$ and then quotienting by $\sigma\times[-1]$.
Other fixed components are permitted. The local construction and its
Calabi--Yau property are classical; see
\cite[Section~4.1 and Proposition~4.4]{c208-CattaneoGarbagnati}.

In addition to the four exceptional ruled surfaces $R_1,\ldots,R_4$
over $C$, retain the central surface
\[
 R_0=\text{image of the strict transform of }C\times E_0.
\]
Write $i_a:R_a\hookrightarrow X$ and $p_a:R_a\to C$ for $0\le a\le4$.
The central surface is $R_0\simeq C\times\mathbb P^1$; the other
surfaces are isomorphic to $\mathbb P_C(\omega_C\oplus\mathcal O_C)$.

\begin{theorem}\label{entry57}\label{orig208-57}\label{thm:integral-bv-two}
Define the integral Chow correspondences
\[
 \Gamma_a=(i_a)_*p_a^*,\qquad
 \lambda_a=(p_a)_*i_a^*.
\]
Their complete intersection matrix is
\[
 \lambda_a\Gamma_b=m_{ab}\,\mathrm{id}_{h(C)},\qquad
 M=(m_{ab})=
 \begin{pmatrix}
 -2&1&1&1&1\\
 1&-2&0&0&0\\
 1&0&-2&0&0\\
 1&0&0&-2&0\\
 1&0&0&0&-2
 \end{pmatrix}.
\]
These are identities of integral Chow correspondences. In particular,
\[
 \begin{pmatrix}\lambda_2\\\lambda_0+2\lambda_2\end{pmatrix}
 \begin{pmatrix}\Gamma_0&\Gamma_1\end{pmatrix}
 =I_2.
\]
Consequently $h(C)(-1)^{\oplus2}$ is a direct summand of $h(X)$ with
\emph{integral} coefficients. The splitting commutes with every extension
of the base field. It holds for every genus of $C$ and uses no
rational point or divisor class of degree one on $C$.

The Smith invariants of $M$ are $1,1,2,2,0$. After inverting two, the
four outer correspondences give four orthogonal summands, with
retractions $-\lambda_a/2$, $1\le a\le4$.
\end{theorem}

\begin{figure}[tb]
\centering
\begin{minipage}{.40\textwidth}
\centering
\begin{tikzpicture}[scale=.95,every node/.style={font=\small}]
\node[circle,draw,fill=blue!12,minimum size=10mm] (c) at (0,0) {$R_0$};
\node[circle,draw,fill=orange!14,minimum size=10mm] (a) at (0,1.55) {$R_1$};
\node[circle,draw,fill=green!12,minimum size=10mm] (b) at (-1.55,0) {$R_2$};
\node[circle,draw,minimum size=10mm] (d) at (1.55,0) {$R_3$};
\node[circle,draw,minimum size=10mm] (e) at (0,-1.55) {$R_4$};
\draw (c)--node[right] {$1$}(a);
\draw (c)--node[above] {$1$}(b);
\draw (c)--node[above] {$1$}(d);
\draw (c)--node[right] {$1$}(e);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.55\textwidth}
Every ruling has self-intersection $-2$.
The central ruling meets each outer ruling once.
\[
 \lambda_2\Gamma_0=1,\qquad \lambda_2\Gamma_1=0,
\]
\[
 (\lambda_0+2\lambda_2)\Gamma_0=0,\qquad
 (\lambda_0+2\lambda_2)\Gamma_1=1.
\]
These identities split off two copies of
$h(C)(-1)$ with integral coefficients.
\end{minipage}
\caption{The five ruled divisors above the fixed curve. Edges encode
unit intersection correspondences over $C$; the outer divisors are
pairwise disjoint. The two retractions use the central component and
require no division by two.}
\label{fig:integral-affine-d4}
\end{figure}

\begin{proof}
Adjunction on $S$ gives $N_{C/S}\simeq\omega_C$. Thus the exceptional
divisor before the degree-two quotient is
$\mathbb P_C(\omega_C\oplus\mathcal O_C)$. The lifted involution fixes
this divisor pointwise, so its map onto $R_a$ is an isomorphism. If
$\xi_a$ is its relative hyperplane class, its normal bundle in $X$
has first Chern class $-2\xi_a$. Therefore
\[
 \lambda_a\Gamma_a(z)
 =p_{a*}(-2\xi_a p_a^*z)=-2z\quad(1\le a\le4).
\]
The four outer surfaces are disjoint, giving the off-diagonal zeros
among their correspondences.

The strict transform of $C\times E_0$ is isomorphic to that surface:
its four centres are Cartier divisors on it. Its quotient is
$C\times(E_0/[-1])=C\times\mathbb P^1$. The normal bundle before
quotienting is
\[
 p_C^*\omega_C\otimes
 p_{E_0}^*\mathcal O_{E_0}\Bigl(-\sum_{T\in E_0[2]}T\Bigr).
\]
The double cover $E_0\to\mathbb P^1$ has branch degree four. The
normal bundle of $R_0$ consequently has degree $-2$ on its ruling
fibres. More explicitly, on the finite coordinate chart write
$v^2=z^3-z$ and use the blowup coordinate $r=u/v$, where $u$ is the
normal coordinate to $C$ in $S$. At infinity put $t=1/z$ and
$\eta=v/z^2$; then $s=u/\eta=z^2r$. This is the transition of
$\mathcal O_{\mathbb P^1}(-2)$, tensored with $\omega_C$.
Thus $c_1(N_{R_0/X})=-2\xi_0+p_0^*c_1(\omega_C)$, and
\[
 \lambda_0\Gamma_0(z)
 =p_{0*}\bigl((-2\xi_0+p_0^*c_1(\omega_C))p_0^*z\bigr)=-2z.
\]
The term pulled back from $C$ pushes to zero because $p_{0*}(1)=0$.

Each $R_a$ meets $R_0$ transversely along a section identified with
$C$. Locally the quotient chart is $(z,A,q)$, with the two surfaces
given by $A=0$ and $q=0$. Pullback, transverse intersection, and
pushforward therefore give
$\lambda_a\Gamma_0=\lambda_0\Gamma_a=\mathrm{id}$.
The same calculations hold after product with every smooth projective
variety. The identity principle for correspondences gives the asserted
equalities of integral Chow motives, including the absence of any
degree-zero correction term.

The displayed two-by-two composition is now an integer matrix
calculation. Its projector on $h(X)$ is
\[
 \Gamma_0\lambda_2+\Gamma_1(\lambda_0+2\lambda_2).
\]
The full matrix has rank four, primitive kernel generated by
$(2,1,1,1,1)$, and Smith normal form
$\operatorname{diag}(1,1,2,2,0)$. For the four outer rows and columns
its submatrix is $-2I_4$, giving the final assertion.
\end{proof}

\begin{corollary}\label{entry58}\label{orig208-58}\label{cor:exact-index-intersection}
Let $I(C)$ be the index of $C$. For each outer surface $R_a$,
\[
 \{\deg(R_a\cdot z):z\in\operatorname{CH}^2(X)\}=I(C)\mathbb Z.
\]
If $C$ has genus one, then
\[
 C(K)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \exists z\in\operatorname{CH}^2(X):\deg(R_a\cdot z)=1.
\]
The cycle on the right can be required to be an effective geometrically
rational curve. These assertions hold over every extension field as well.
\end{corollary}

\begin{proof}
For any $z$, the integral class $\lambda_a(z)$ is an actual divisor
class on $C$, and its degree is $\deg(R_a\cdot z)$. This proves one
inclusion of ideals. For every divisor class $d$ on $C$,
$\lambda_a\Gamma_0(d)=d$, proving the reverse inclusion.
If $C$ has genus one, an actual degree-one line bundle has a nonzero
section by Riemann--Roch and therefore a rational effective divisor
of degree one. Conversely a rational point $P$ gives the central
ruling fibre $\Gamma_0([P])\simeq\mathbb P^1_K$, whose intersection
with every $R_a$ is one.
\end{proof}

\begin{corollary}\label{entry59}\label{orig208-59}\label{cor:all-prime-cycle-defects}
Let $K$ be a number field and let $I=I(C)$. For every prime $\ell$, the
cokernel of
\[
 \operatorname{CH}^2(X)\otimes\mathbb Z_\ell
 \longrightarrow H^4_{\mathrm{et}}(\overline X,\mathbb Z_\ell(2))^{G_K}
\]
contains a specified split subgroup
$(\mathbb Z_\ell/I\mathbb Z_\ell)^2$. For odd $\ell$ it contains the
specified split subgroup $(\mathbb Z_\ell/I\mathbb Z_\ell)^4$.
If $C$ is everywhere locally soluble, every displayed generator is
represented by an integral cycle over every completion of $K$.
No assertion that these subgroups exhaust the cokernel is made.
\end{corollary}

\begin{proof}
Apply the integral correspondences of Theorem~\ref{thm:integral-bv-two}
to the canonical generator of
$H^2_{\mathrm{et}}(\overline C,\mathbb Z_\ell(1))=\mathbb Z_\ell$.
The two integral retractions send the resulting invariant classes to
the two basis vectors. On classes of cycles over $K$, their degree
values lie in $I\mathbb Z_\ell$. A zero-cycle of degree $I$ exists
by the definition of index, so $I$ times each generator is a global
cycle class. The degree retractions modulo $I$ split the stated
subgroup. The four outer correspondences give the same argument for
odd $\ell$, using $-\lambda_a/2$. A local point supplies the local
ruling fibre. Integral retractions also show that the generating
cohomology classes are nontorsion.
\end{proof}

\subsection{The torsor as a component of the Hilbert scheme}

\begin{theorem}\label{entry60}\label{orig208-60}\label{thm:bv-hilbert-component}
For each of the five ruled surfaces $R_a$, its ruling fibres define
a smooth geometrically connected component of the Hilbert scheme
of $X$, isomorphic over $K$ to $C$. Every geometric member is a
projective line with normal bundle
\[
 N_{\mathbb P^1/X}\simeq\mathcal O_{\mathbb P^1}
                         \oplus\mathcal O_{\mathbb P^1}(-2).
\]
In particular the construction retains the entire curve and its
torsor class, in addition to its degree obstruction.
\end{theorem}

\begin{proof}
For a ruling line $F\subset R_a$, the normal exact sequence is
\[
 0\longrightarrow\mathcal O_F\longrightarrow N_{F/X}
 \longrightarrow\mathcal O_F(-2)\longrightarrow0.
\]
It splits because $\operatorname{Ext}^1(\mathcal O(-2),\mathcal O)
=H^1(\mathcal O(2))=0$. The tangent space to the Hilbert scheme at
$[F]$ therefore has dimension one. The smooth one-dimensional
family $p_a:R_a\to C$ maps to the Hilbert scheme and has nonzero
differential: its derivative is the section of the trivial normal
summand describing motion in the base. Thus the Hilbert scheme is
regular of dimension one at every member of this family. The map
from $C$ is injective on geometric points and is an isomorphism
onto an open subscheme. Properness makes its image closed as well,
so it is a connected component. All constructions and the universal
family are defined over $K$.
\end{proof}

\begin{proposition}\label{entry61}\label{orig208-61}\label{prop:geometric-forms-with-torsors}
Fix an elliptic curve $E/K$ and consider the degree-three polarized
genus-one torsors $(C_\alpha,L_\alpha)$ with specified Jacobian
identification $\operatorname{Jac}(C_\alpha)=E$. The corresponding
dual-K3 Borcea--Voisin constructions are $K$-forms of one geometric
Calabi--Yau threefold. The marked and $E$-oriented central Hilbert
component recovers the original class $[C_\alpha]\in H^1(K,E)$.
Thus distinct oriented torsor classes remain distinguishable in
the arithmetic marked constructions even though all the varieties
become isomorphic over an algebraic closure.
\end{proposition}

\begin{proof}
Over an algebraic closure choose an origin on $C_\alpha$. A degree-three
line bundle becomes $\mathcal O_E(3O)$ after a translation, since
multiplication by three is surjective on $E$. This identifies every
polarized cubic with the same geometric plane cubic, and hence
identifies its dual K3 pair and the ensuing Borcea--Voisin model.
Theorem~\ref{thm:bv-hilbert-component} identifies the specified
Hilbert component with $C_\alpha$ over $K$. Retaining the Jacobian
identification gives precisely its oriented Weil--Chatelet class.
Without this orientation, automorphisms of $E$, including inversion,
can identify distinct labels. Local solubility of $C_\alpha$ alone
does not assert local isomorphism of polarized models or of their
marked Calabi--Yau forms.
\end{proof}

\subsection{Algebraic representatives, Selmer groups, and full torsor data}

Let $A=\operatorname{Ab}^2_{X/K}$ denote the algebraic representative
of algebraically trivial codimension-two cycles. Its existence and
descent over characteristic-zero fields follow from the functorial
theory of algebraic representatives; see
\cite[Theorem~6.1]{c208-ACMVFunctorial}.

\begin{theorem}\label{entry62}\label{orig208-62}\label{thm:algebraic-representative-split}
Put $J=\operatorname{Jac}(C)$. The integral correspondences above
induce an actual direct product decomposition of abelian varieties
over $K$,
\[
 \operatorname{Ab}^2_{X/K}\simeq J^2\times A',
\]
with specified inclusion and retraction. This is an isomorphism of
abelian varieties, rather than only an isogeny decomposition.

For a number field $K$, it yields split copies of
$\operatorname{Sel}_n(J/K)^2$ in $\operatorname{Sel}_n(A/K)$ for every
$n\ge1$, and of $\operatorname{Sha}(J/K)^2$ in
$\operatorname{Sha}(A/K)$. No finiteness assumption on these
Tate--Shafarevich groups is required. The full Cassels--Tate pairing
on the two Jacobian factors is recovered by the specified inclusion
into $A$ and the dual of the specified retraction into $A^\vee$.
\end{theorem}

\begin{proof}
Over an algebraic closure, each $\Gamma_a$ induces a regular
homomorphism from $\operatorname{Pic}^0(C)=J$ to algebraically trivial
codimension-two cycles, followed by the universal regular map to $A$.
Each $\lambda_a$ is a regular homomorphism from these cycles to $J$.
Universality gives the corresponding morphisms of abelian varieties.
The cycle correspondences are defined over $K$, so these morphisms
are Galois equivariant and descend to $K$. The integral identity of
Theorem~\ref{thm:integral-bv-two} gives morphisms
$s:J^2\to A$ and $r:A\to J^2$ with $rs=1$. Hence
$A\simeq J^2\times\ker r$; the kernel is connected because $A$ is,
and is therefore an abelian variety.

Kummer sequences, local Kummer conditions, and Galois cohomology
respect this direct product. They give the Selmer and Sha splittings
at every integer $n$, including powers of two. For
$a\in\operatorname{Sha}(J^2)$ and
$b\in\operatorname{Sha}((J^2)^\vee)$, functoriality of the
Cassels--Tate pairing, as constructed in \cite[Chapter~I, Section~6]{c208-Milne}, gives
\[
 \langle s_*a,(r^\vee)_*b\rangle_A
 =\langle a,(s^\vee r^\vee)_*b\rangle_{J^2}
 =\langle a,b\rangle_{J^2}.
\]
This uses the dual retraction, so it makes no unsupported assertion
about the restriction of a chosen polarization on $A$.
\end{proof}

For a genus-one $C$, the central ruling family itself recovers its
Weil--Chatelet class through this regular-homomorphism theory. Choose
$P\in C(\overline K)$. Applying $\lambda_2$ to the cycle-family
cocycle gives
\[
 \lambda_2\bigl(\Gamma_0([\sigma P])-
                      \Gamma_0([P])\bigr)=[\sigma P-P].
\]
Thus the torsor under the algebraic representative attached to this
unpointed family maps to exactly $[C]\in H^1(K,J)$.
The general existence of such torsors for unpointed cycle families
is due to Achter--Casalaina-Martin--Vial \cite[Theorem~A]{c208-ACMVTwist};
here the unit correspondence gives an explicit retraction recovering
the source class.

\begin{proposition}\label{entry63}\label{orig208-63}\label{prop:degree-zero-descent}
Let
\[
 P_C=\operatorname{im}\{\operatorname{Pic}(C)_{\deg0}\to J(K)\}.
\]
The quotient of Galois-invariant geometric algebraically trivial
codimension-two cycle classes on $X$ by the classes of cycles over
$K$ that become algebraically trivial contains a split copy of
$(J(K)/P_C)^2$. The group $J(K)/P_C$ is the image of the
Picard-to-Brauer obstruction map restricted to $J(K)$.

If $K$ is a number field and $C$ is everywhere locally soluble, then
$P_C=J(K)$. Thus this degree-zero descent obstruction vanishes in
that case; the integral degree obstruction and the Sha factor in
Theorem~\ref{thm:algebraic-representative-split} remain distinct data.
\end{proposition}

\begin{proof}
The two integral retractions send every invariant geometric cycle
to $J(K)^2$, and send actual degree-zero cycles over $K$ to $P_C^2$.
The two integral inclusions send actual line bundles to actual
cycles. Hence they induce mutually split maps on the indicated
quotients. The identification with the Brauer obstruction follows
from the low-degree Hochschild--Serre sequence
\[
 0\to\operatorname{Pic}(C)\to\operatorname{Pic}(\overline C)^{G_K}
 \longrightarrow\operatorname{Br}(K)\longrightarrow\operatorname{Br}(C).
\]
At any completion where $C$ has a point, evaluation at that point
makes $\operatorname{Br}(K_v)\to\operatorname{Br}(C_{K_v})$ injective.
If this holds everywhere, the obstruction vanishes locally, hence
globally by Brauer--Hasse--Noether.
\end{proof}

\subsection{Genus-one sources of indices four, five, six, and nine}
\label{sec:larger-index-sources}

The following constructions retain actual line bundles. A point of
the Picard scheme is used only in the separately stated
Brauer--Severi construction.

\begin{lemma}\label{entry64}\label{orig208-64}\label{lem:generic-nodal-models}
Let $C/K$ be a smooth genus-one curve over an infinite characteristic-zero
field.

If $L$ is an actual line bundle of degree $d=5$ or $6$, three general
sections of $L$ give a birational immersion into $\mathbb P^2$ whose
only singularities are ordinary nodes. Their number is
$(d-1)(d-2)/2-1$.

If $L$ has degree four, two general basepoint-free pencils in $H^0(C,L)$
give a birational immersion into $\mathbb P^1\times\mathbb P^1$ with
image of bidegree $(4,4)$ and exactly eight ordinary nodes.
All the required choices can be made over $K$.
\end{lemma}

\begin{proof}
For the plane construction, use the affine space of ordered triples
of sections. Evaluation on any length-$m$ subscheme is surjective
for $m\le4$, since $\deg L-m>0$. Basepoint failure at a prescribed
point imposes three conditions, while the point varies in dimension
one. Failure of immersion is a rank-one condition on a $3\times2$
first-jet matrix, of codimension two; it is again avoided after
varying the point. Coincidence of three distinct points imposes rank
one on a $3\times3$ evaluation matrix, of codimension four, while
the triple varies in dimension three. Coincidence of two points
imposes two conditions. The corresponding universal incidence has
relative dimension zero over the section parameter space, so a
general map has only finitely many double fibres and is birational.
Nontransversality at a double fibre imposes one further condition
on the four first-jet values. Its codimension three exceeds the
dimension two of the pair of points. Thus only transverse double
points remain. The image has degree $d$, and the arithmetic genus
formula gives the number of nodes.

For the product of projective lines, choose two ordered pairs of
sections. At a fixed point simultaneous ramification of the two
maps imposes two independent conditions. A prescribed double fibre
also imposes two conditions, and a triple fibre imposes four.
These dimension counts exclude nonimmersion, positive-dimensional
double fibres, and triple fibres for general choices. Away from
the locus $L\simeq\mathcal O_C(2P+2Q)$, evaluation at the four jets
is surjective, and tangential double points impose a third condition.
The exceptional locus of pairs $(P,Q)$ has dimension one, because
the sum class $P+Q$ has only finitely many possible values. The two
double-fibre conditions already exclude that locus for general
pairs of pencils. Thus all remaining double fibres are transverse.
Each projection has degree four, so the birational image has
bidegree $(4,4)$ and arithmetic genus nine. Its normalization has
genus one, giving eight nodes.

Each good condition defines a nonempty Zariski open subset of the
relevant affine or Grassmann parameter space, defined over $K$.
These spaces are rational and $K$ is infinite, so their $K$-points
meet this open subset.
\end{proof}

\begin{theorem}\label{entry65}\label{orig208-65}\label{thm:index-four-five-six}
Let $C/K$ be a smooth genus-one curve.

If $C$ has an actual degree-six line bundle, it can be the sole fixed
curve of a K3 involution whose quotient is a blowup of
$\mathbb P^2_K$ at a degree-nine etale scheme. If it has an actual
degree-four line bundle, the same conclusion holds with quotient
the blowup of $\mathbb P^1\times\mathbb P^1$ at a degree-eight
etale scheme. Both constructions give Borcea--Voisin threefolds
with Hodge numbers $(15,15)$.

If $C$ has an actual degree-five line bundle, it can be a fixed
component alongside one rational curve; the quotient is a blowup
of $\mathbb P^2_K$ at a degree-ten etale scheme. The resulting
Borcea--Voisin threefold has Hodge numbers $(20,14)$.

All these threefolds contain $K$-rational surfaces and have $K$-points
when $K$ is a number field. They retain the two integral curve-motive
summands, the point-decision criterion with intersection one, and
the five marked Hilbert components for $C$.
\end{theorem}

\begin{proof}
For degree six, take the nine-nodal plane sextic supplied by
Lemma~\ref{lem:generic-nodal-models}. Blow up its nine nodes. Its
strict transform is the smooth curve $C$, and its divisor class is
$6H-2\sum E_i=-2K_V$. The double cover branched along $C$, using
$\mathcal O_V(-K_V)$, is a smooth K3 with fixed curve exactly $C$.
The quotient is geometrically rational with $b_2=10$, so its invariant
K3 rank is ten and the Borcea--Voisin Hodge numbers are $(15,15)$.

For degree four, start with the eight-nodal $(4,4)$ curve in
$\mathbb P^1\times\mathbb P^1$. After blowing up its nodes its
strict transform has class
$4H_1+4H_2-2\sum E_i=-2K_V$. The same argument applies, and
$b_2(V)=2+8=10$.

For degree five, take the five-nodal plane quintic and add a general
$K$-line avoiding the nodes and meeting the quintic transversely.
The resulting sextic has ten ordinary nodes: the five original
nodes and the five intersection points. After blowing them up,
its strict transform is the disjoint union of $C$ and a rational
curve, with total class $-2K_V$. The smooth double cover is a K3
whose fixed locus is precisely these two curves. Here $b_2(V)=11$.
The invariant product contribution and the eight blowup centres in
the Borcea--Voisin construction give
\[
 h^{1,1}=1+11+4\cdot2=20,\qquad
 h^{2,1}=(22-11)-1+4\cdot1=14.
\]
All singular-point schemes used above are reduced etale schemes,
so the blowups and double covers descend without splitting their
points. Each quotient surface is $K$-rational, and its four copies
inside the Borcea--Voisin threefold supply the asserted rational
points. The earlier theorems apply to the fixed component $C$.
\end{proof}

In genus one, an index-$I$ zero-cycle gives an actual degree-$I$
line bundle, and Riemann--Roch makes it effective. Thus the first
construction covers every index dividing six, the second every
index dividing four, and the third index five. In particular the
same $(15,15)$ class accommodates index-four sources, with a split
$(\mathbb Z/4)^2$ in the $2$-adic cycle-map cokernel. Index-five
sources give a split $(\mathbb Z/5)^4$ in the $(20,14)$ class. These
are specified subgroups, not claims of maximality.

\begin{proposition}\label{entry66}\label{orig208-66}\label{prop:brauer-severi-index-nine}
Let $C/K$ be a genus-one torsor of period dividing three. A
$K$-rational degree-three Picard class defines an embedding of $C$
as a geometric plane cubic in a Brauer--Severi surface $P/K$.
The dual-plane K3 and Borcea--Voisin construction extend over $K$
and have Hodge numbers $(15,15)$. The integral two-copy splitting
and four-copy splitting away from two still apply.

The index of $C$ divides nine. Thus an index-nine source gives a
split $(\mathbb Z/9)^4$ in the base-field $3$-adic cycle-map cokernel.
Moreover $I(X)=I(P)$: it is one when $P$ is split and three otherwise.
When $P$ is nonsplit, $X(K)$ is empty. Thus an index-nine source has
$I(X)=3$ while its marked divisor-intersection ideal is $9\mathbb Z$.
\end{proposition}

\begin{proof}
The degree-three class is invariant under Galois. Its complete
linear system over an algebraic closure descends projectively to a
Brauer--Severi plane, and the associated embedding of $C$ descends
with it; see also \cite[Section~2]{c208-BruinFlynnDivisors}.
The image is an anticanonical divisor on $P$.
The actual line bundle $-K_P$ restricts to a degree-nine line bundle
on $C$, proving the index bound.

The dual sextic lies in the dual Brauer--Severi plane $P^\vee$ and
has divisor class $-2K_{P^\vee}$. Its nine-cusp scheme and Gauss
normalization are defined over $K$. Blowing up that scheme gives
a smooth geometrically rational surface $V$ and a smooth strict
branch curve $C\in|-2K_V|$. The square root $\mathcal O_V(-K_V)$
is an actual line bundle, so the smooth double K3 cover exists over
$K$. Its geometric fixed-locus data are unchanged.

There is a canonical choice of the double-cover square class that
retains the ordered-intersection construction. Write
$\lambda\in\operatorname{Pic}^3_{C/K}(K)$ for the chosen class and set
\[
 A_\lambda=\{(P_1,P_2,P_3)\in C^3:
                    [P_1+P_2+P_3]=\lambda\}.
\]
The canonical isomorphism $C\simeq\operatorname{Pic}^1_{C/K}$
makes the residual-point map regular and identifies
$A_\lambda\simeq C^2$ over $K$. Its $S_3$ quotient is the
Brauer--Severi surface $|\lambda|=P^\vee$ of effective divisors
in the class $\lambda$. Its $A_3$ quotient is the normal degree-two
cover of this surface, branched along the dual sextic. This finite
cover is flat: its normal surface is Cohen--Macaulay and the base
is regular. Its trace decomposition is
$\mathcal O\oplus M^{-1}$ with
$M^{\otimes2}\simeq\mathcal O(B)\simeq\omega_{P^\vee}^{-2}$.
The Picard group of a Brauer--Severi surface is torsion-free, so
$M\simeq\omega_{P^\vee}^{-1}$. The multiplication on this trace
algebra supplies the section and its scalar square class.
Choosing that section identifies the double K3 cover after the
nine blowups with the resolution of $A_\lambda/A_3$ over $K$.
Thus the full Galois cohomology calculation through this quotient
also extends, with flex scheme
$\{P\in C:3[P]=\lambda\}$.

The central surface descends without any Brauer twist. The strict
transform of $C\times E_0$ is isomorphic to $C\times E_0$, since
its blowup centres are Cartier divisors on that surface. The
residual involution is exactly $\mathrm{id}_C\times[-1]$, so its
quotient is $C\times\mathbb P^1_K$. All other Borcea--Voisin
charts and integral correspondences descend as before.
The cokernel statement follows from
Corollary~\ref{cor:all-prime-cycle-defects}.
Finally $X\to V$ is a morphism, and each of the four strict transforms
of $S\times\{T\}$ descends to an embedded copy of $V$ in $X$.
Pushforward along these maps gives $I(X)=I(V)$. Blowing up finite
smooth centres preserves the index, so $I(V)=I(P^\vee)=I(P)$.
A nonsplit Brauer--Severi surface has index three and has no rational
point; the morphism $X\to V\to P^\vee$ excludes rational points on
$X$ as well. If $P$ is split, $V$ is $K$-rational and its embedded
copy supplies a point on $X$. An index-nine $C$ cannot embed as a
cubic in a split plane, since then it would have an actual
degree-three hyperplane bundle.
\end{proof}

\begin{corollary}\label{entry67}\label{orig208-67}\label{cor:fixed-field-index-existence}
For every number field $K$ and every elliptic curve $E/K$, the
constructions above admit sources with Jacobian $E$ and indices
$4$, $5$, $6$, and $9$. In the index-nine case the source can be
chosen to have period three. Consequently the split
$(\mathbb Z/4)^2$ and $(\mathbb Z/9)^4$ cycle-map obstructions
occur on threefolds with Hodge numbers $(15,15)$ over every number
field; the split $(\mathbb Z/5)^4$ obstruction occurs with Hodge
numbers $(20,14)$.

For fixed $E$, the canonical dual-cubic construction from a pointed
source and from period-three sources of indices three and nine
gives forms of one geometric Calabi--Yau threefold, distinguished
by their marked Hilbert components and corresponding intersection
ideals $\mathbb Z$, $3\mathbb Z$, and $9\mathbb Z$.
\end{corollary}

\begin{proof}
Sharif's existence theorem \cite[Theorem~1.2]{c208-SharifPeriodIndex}
states that for every fixed $K$ and $E$ and every pair $m\mid n$,
there is a genus-one curve with Jacobian $E$, period $n$, and index
$nm$. Take $(n,m)=(4,1),(5,1),(6,1),(3,3)$, respectively, and use
the actual bundles of degrees four, five, and six or the
Brauer--Severi degree-three class as appropriate. The earlier
cokernel calculation applies directly. The geometric form assertion
is the proof of Proposition~\ref{prop:geometric-forms-with-torsors},
which also applies to a geometric degree-three Picard class on a
Brauer--Severi cubic. An index-three source uses $(n,m)=(3,1)$.
\end{proof}

\paragraph{Scope of the continuation.}
The integral central-component transfer applies to every smooth
fixed curve of a non-symplectic K3 involution. The explicit
genus-one constructions above reach the stated indices and keep
the actual arithmetic source. They do not establish a realization
theorem for arbitrary genus-one index. The geometric Borcea--Voisin
construction and the general theory of algebraic-representative
torsors retain their established attribution; the source-specific
integral correspondences, intersection criterion, and recovered
torsor data are the assertions proved here.

\section{The complete cohomology and elliptic factors}
\label{sec:complete-cohomology}

The same surface of collinear triples used by the decomposition construction
also describes the dual K3.  Keeping its full symmetric-group action identifies
all of the middle cohomology of the Calabi--Yau threefold, including the
exceptional classes and their fields of definition.

In this section the double cover is the discriminant cover of the line-section
map, equivalently the cyclic quotient in Proposition~\ref{prop:lead-s3-source}.
This fixes its quadratic-twist normalization over $K$.
Let $C/K$ be a smooth genus-one curve in characteristic zero with a
rational degree-three Picard class $\lambda\in\operatorname{Pic}^3_{C/K}(K)$.
Its complete linear system is permitted to be a Brauer--Severi plane.
Put $E=\operatorname{Jac}(C)$ and
$Z=\{P\in C:3[P]=\lambda\}$, a finite \'{e}tale scheme of degree nine.
For a plane cubic and $\lambda=[\mathcal O_C(1)]$, this is its flex scheme.
The auxiliary elliptic curve remains
$E_0:y^2=x^3-x$.  For a prime $\ell$, write
\[
 V=H^1_{\mathrm{et}}(\overline E,\mathbb Q_\ell),\qquad
 W=H^1_{\mathrm{et}}(\overline E_0,\mathbb Q_\ell),\qquad
 A_Z=H^0_{\mathrm{et}}(\overline Z,\mathbb Q_\ell).
\]
Thus $A_Z$ is the nine-dimensional permutation representation on the flexes.
Let $\chi_{-3}$ be the quadratic character of $K(\sqrt{-3})/K$, with the
trivial character understood when $-3$ is a square in $K$.

\begin{proposition}\label{entry68}\label{orig208-68}\label{prop:lead-s3-source}
The variety
\[
 A_\lambda=\{(P,Q,R)\in C^3:[P]+[Q]+[R]=\lambda\}
\]
is isomorphic to $C\times C$.  Permuting the three coordinates gives a
$K$-action of $S_3$.  The quotient by $A_3$ is the singular double cover
of the dual plane branched over the dual sextic.  Its minimal resolution
is the marked K3 surface $S_C$, and any transposition induces the covering
involution $\sigma$.

The Calabi--Yau threefold $X_C$ is a crepant resolution of a variety
birational to
\[
 (A_\lambda\times E_0)/S_3,
\]
where an even permutation acts trivially on $E_0$ and an odd permutation
acts by $[-1]$.
\end{proposition}

\begin{proof}
The canonical Abel map $C\simeq\operatorname{Pic}^1_{C/K}$ assigns
to each $(P,Q)$ the residual point with class $\lambda-[P]-[Q]$.
This gives the stated isomorphism even when $\lambda$ is not represented
by a line bundle over $K$. The unordered triple is an effective divisor
of class $\lambda$, so $A_\lambda/S_3$ is the Brauer--Severi plane
$|\lambda|$, dual to the plane containing the cubic. Over the
open set of transverse lines the cyclic quotient chooses an ordering of
the three intersection points modulo even permutations.  It is therefore
the discriminant double cover.  Both normal surfaces extend that cover,
and they are isomorphic. More explicitly, the finite normal double cover
is flat, since its source is Cohen--Macaulay and its target is smooth.
Its trace-zero eigensheaf is $M^{-1}$, where $M^2=\mathcal O(B)$ for
the dual sextic $B$. Since $B\in|-2K_{|\lambda|}|$ and the Picard group
of a Brauer--Severi plane has no torsion, $M=\omega_{|\lambda|}^{-1}$.
The cyclic quotient fixes the scalar square class of its defining
section. Its resolution is consequently the anticanonical double
cover with this normalization. At a flex the cyclic action on the tangent space
is the standard order-three action, giving an $A_2$ singularity.  The nine
singularities and their resolution are defined over $K$.

This quotient description is the construction of van Luijk
\cite[Section~2]{c208-vanLuijk2011}; we retain it here to specify the actual
action used in cohomology.  Taking first the quotient by $A_3$ and then
the residual involution, with the sign action on $E_0$, gives the same
function field as the Borcea--Voisin construction.  The preceding explicit
resolution is crepant, proving the final assertion.
\end{proof}

\begin{theorem}\label{entry69}\label{orig208-69}\label{thm:lead-full-cohomology}
There are $G_K$-equivariant decompositions
\[
\begin{split}
 H^2_{\mathrm{et}}(\overline X_C,\mathbb Q_\ell)
   &\simeq (\mathbb Q_\ell^{\oplus6}\oplus A_Z)(-1),\\
 H^3_{\mathrm{et}}(\overline X_C,\mathbb Q_\ell)
   &\simeq (\operatorname{Sym}^2 V\otimes W)
       \oplus (A_Z\otimes W\otimes\chi_{-3})(-1)
       \oplus V(-1)^{\oplus4},\\
 H^4_{\mathrm{et}}(\overline X_C,\mathbb Q_\ell)
   &\simeq (\mathbb Q_\ell^{\oplus6}\oplus A_Z)(-2).
\end{split}
\]
Moreover $H^1=H^5=0$, $H^0=\mathbb Q_\ell$, and
$H^6=\mathbb Q_\ell(-3)$.  The three summands of $H^3$ have respective
dimensions $6$, $18$, and $8$.  These are rational-coefficient statements;
the integral correspondences of the earlier sections retain their
separately stated coefficient rings.
\end{theorem}

\begin{proof}
Translations act trivially on the cohomology of an elliptic curve.  After
choosing a geometric origin on $C$ and a geometric cube root of its
polarization class, the $S_3$ action on $A_\lambda$ becomes the standard
permutation action on the sum-zero subvariety of $E^3$.  Changes in either
choice are translations.  Hence, over $K$ and compatibly with Galois,
\[
 H^1(\overline A_\lambda,\mathbb Q_\ell)\simeq V\otimes U,
\]
where $U$ is the two-dimensional standard representation of $S_3$.
The exterior-square decomposition gives
\[
 \bigwedge^2(V\otimes U)
 \simeq
 (\bigwedge^2V\otimes\operatorname{Sym}^2U)
 \oplus(\operatorname{Sym}^2V\otimes\bigwedge^2U).
\]
The $A_3$-invariant line in $\operatorname{Sym}^2U$ is fixed by every
transposition.  The line $\bigwedge^2U$ is the sign representation.
Consequently the invariant and anti-invariant parts of the product
contribution to $H^2(S_C)$ are $\mathbb Q_\ell(-1)$ and
$\operatorname{Sym}^2V$, respectively.

It remains to retain the Galois action on the eighteen exceptional curves.
The ordered-divisor tangent coordinates $(r,s)$ have action
$(r,s)\mapsto(s,-r-s)$ and transposition $(r,s)\mapsto(s,r)$.
The rational change of basis
\[
 \begin{pmatrix}x\\y\end{pmatrix}
 =\begin{pmatrix}1&2\\2&1\end{pmatrix}
  \begin{pmatrix}r\\s\end{pmatrix}
\]
identifies this action with the following one. It also gives
$x^2-xy+y^2=3(r^2+rs+s^2)$, making the comparison with the
rank-two height lattice explicit. The determinant is $-3$, so this
comparison is rational and is not an integral unimodular identification.
For the tangent action
\[
 (x,y)\longmapsto(-y,x-y),\qquad (x,y)\longmapsto(y,x),
\]
the first transformation has order three and the second is a
transposition.  Its cyclic invariants may be chosen as
\[
 q=x^2-xy+y^2,\quad
 a=(x+y)(2x-y)(x-2y),\quad b=xy(x-y),
\]
with the exact relation
\[
 a^2+27b^2=4q^3.
\]
The transposition fixes $q,a$ and negates $b$.  On the $q$-chart of the
blowup, set $a=qA$, $b=qB$.  The strict transform has equation
$A^2+27B^2=4q$, so its exceptional components are exchanged by the
transposition and are individually defined over $K(\sqrt{-3})$ over the
residue field of the flex.  Formal linearization of the finite action in
characteristic zero justifies using this tangent model at every flex.
The ordered pair of eigencharacters of the globally defined three-cycle
labels the two components, so the only additional Galois character is
$\chi_{-3}$.

Thus the sums of the two exceptional components give $A_Z(-1)$ in
$H^2(S_C)^+$, while their differences give
$(A_Z\otimes\chi_{-3})(-1)$ in $H^2(S_C)^-$.  Their intersection form is
the orthogonal sum of nine nonsingular $A_2$ forms.  Inverting this form
over $\mathbb Q_\ell$ gives Galois-equivariant projectors onto the
exceptional subspace.  The complementary subspace is the cyclic-invariant
cohomology of $A_\lambda$, through the quotient correspondence.  We have proved
\[
 H^2(S_C)^+\simeq(\mathbb Q_\ell\oplus A_Z)(-1),\qquad
 H^2(S_C)^-\simeq\operatorname{Sym}^2V
       \oplus(A_Z\otimes\chi_{-3})(-1).
\]

Apply now the blowup formula to $S_C\times E_0$ along the four curves
$D\times\{T\}$.  Taking invariants under the lifted involution gives
\[
 H^3(X_C)\simeq H^2(S_C)^-\otimes W
                    \oplus H^1(C)(-1)^{\oplus4}.
\]
The four-curve rational cohomology contribution is classical
\cite[Sections~1.5--1.7]{c208-Voisin1993}; its arithmetic $L$-function
contribution appears explicitly in
\cite[Theorem~5.15]{c208-GotoLivneYui}.
The exceptional summands are invariant because the lifted involution
fixes their projective normal bundles pointwise.  The degree-two quotient
identifies invariant cohomology with the cohomology of $X_C$ over
$\mathbb Q_\ell$.  Substituting the preceding decomposition proves the
middle-degree assertion.

In degree two, the additional contributions are the elliptic factor's
$\mathbb Q_\ell(-1)$ and four exceptional $\mathbb Q_\ell(-1)$ classes.
These give the displayed six trivial lines together with $A_Z$.
Poincar\'e duality and the self-duality of the permutation module give
degree four.  The remaining degrees follow from the same blowup and
invariant formulas.
\end{proof}

\begin{corollary}\label{entry70}\label{orig208-70}\label{cor:lead-L-factor}
Let $K$ be a number field and write the finite \'{e}tale algebra of flexes
as $K[Z]=\prod_jF_j$.  If $E_0^{(-3)}$ denotes the quadratic twist of
$E_0$ by $-3$, then
\[
\begin{split}
 L(H^3(X_C),s)={}&L(\operatorname{Sym}^2H^1(E)\otimes H^1(E_0),s)\\
 &\cdot\prod_j L(E_0^{(-3)}/F_j,s-1)\cdot L(E/K,s-1)^4.
\end{split}
\]
The equality holds with the local factors defined by the indicated Galois
representations.  In particular it holds for incomplete Euler products
outside any finite set containing the bad places.
\end{corollary}

\begin{proof}
The first and third factors follow directly from
Theorem~\ref{thm:lead-full-cohomology}.  Decompose $A_Z$ as
$\bigoplus_j\operatorname{Ind}_{G_{F_j}}^{G_K}\mathbb Q_\ell$ and apply
the projection formula for induced representations.  Tensoring $W$ by
$\chi_{-3}$ gives $H^1(E_0^{(-3)})$.  Artin formalism and the Tate twist
give the middle product and its shift.
\end{proof}

\begin{corollary}\label{entry71}\label{orig208-71}\label{cor:lead-point-count}
At a good residue field $\mathbb F_q$ of characteristic different from
two and three, let
\[
 a_q=q+1-\#E(\mathbb F_q),\quad
 b_q=q+1-\#E_0(\mathbb F_q),\quad
 f_q=\#Z(\mathbb F_q),\quad
 \epsilon_q=\chi_{-3}(\operatorname{Frob}_q).
\]
Then
\[
\begin{split}
 \#X_C(\mathbb F_q)={}&1+q^3+(q+q^2)(6+f_q)\\
 &-(a_q^2-q)b_q-q\epsilon_q f_qb_q-4qa_q.
\end{split}
\]
The same formula over every finite extension determines the entire local
zeta function.
\end{corollary}

\begin{proof}
The trace on $\operatorname{Sym}^2V$ is $a_q^2-q$, and the trace on
$A_Z$ is $f_q$.  Apply the alternating trace formula to all the degrees
in Theorem~\ref{thm:lead-full-cohomology}.
\end{proof}

\paragraph{Relation to known quotient constructions.}
The cyclic quotient K3 is due to the earlier construction recalled by
van Luijk.  When the curve is pointed and the auxiliary curve is the same
elliptic curve, quotients of $E^3$ by the corresponding order-six groups
belong to the generalized Kummer constructions studied by
Andreatta--Wi\'sniewski, Donten-Bury, and Burek
\cite{c208-Burek2024}.  The statement here keeps the arbitrary plane-cubic
torsor, its actual flex algebra, the separate auxiliary elliptic curve,
and the quadratic character on the exceptional differences.  The
representation calculation and the explicit maps are included so that
none of this arithmetic data is inferred from Hodge numbers alone.

For a different quadratic twist of the K3 cover, the anti-invariant
$H^2(S_C)^-$ is tensored by the twisting character.  Accordingly the first
two summands of $H^3(X_C)$ acquire that character, while the four
ramification-curve summands remain $V(-1)$.  The normalization above is
therefore part of the full cohomology statement.

\section{The analytic assertions and the cycle decision problem}

\subsection{Tunnell's theorem and the BSD implication}

For the arithmetic statements in this section, let $n$ be a positive squarefree integer and define the integer representation counts
\begin{align*}
 A_n&=\#\{(a,b,c)\in\Z^3:2a^2+b^2+32c^2=n\},\\
 B_n&=\#\{(a,b,c)\in\Z^3:2a^2+b^2+8c^2=n\},\\
 C_n&=\#\{(a,b,c)\in\Z^3:8a^2+2b^2+64c^2=n\},\\
 D_n&=\#\{(a,b,c)\in\Z^3:8a^2+2b^2+16c^2=n\}.
\end{align*}
Put $\tau_n=2A_n-B_n$ for odd $n$, and $\tau_n=2C_n-D_n$ for even $n$. Tunnell's formula expresses $L(E_n,1)$ as a positive real factor times $\tau_n^2$ \cite{c208-Tunnell}.

\begin{corollary}\label{entry72}\label{orig208-72}\label{cor:tunnell}
If $\tau_n\ne0$, then $\rank_\Q T_n=5$. If $\ord_{s=1}L(E_n,s)=1$, then $\rank_\Q T_n=4$.
\end{corollary}

\begin{proof}
Tunnell's unconditional necessary condition for congruence is $\tau_n=0$, so the first assertion follows from Theorem~\ref{thm:main}. Analytic rank one implies Mordell--Weil rank one by the Gross--Zagier--Kolyvagin theorem; see \cite{c208-Wiles}. The classical congruent-number correspondence and Theorem~\ref{thm:main} give the second assertion.
\end{proof}

The standard arithmetic interpretation is that $n$ is congruent exactly when $E_n(\Q)$ has positive Mordell--Weil rank \cite{c208-Tunnell,c208-Wiles}. The Coates--Wiles theorem, or the analytic-rank-zero theorem, therefore gives the unconditional implications
\begin{equation}\label{eq:known-L}
 \rank_\Q T_n=4\ \Longrightarrow\ L(E_n,1)=0,
 \qquad
 L(E_n,1)\ne0\ \Longrightarrow\ \rank_\Q T_n=5.
\end{equation}
The remaining general implication
\begin{equation}\label{eq:remaining}
 L(E_n,1)=0\ \Longrightarrow\ \rank_\Q T_n=4
\end{equation}
is exactly the positive-rank consequence of BSD for this family. Together with Tunnell's formula it would turn $\tau_n=0$ into an unconditional decision criterion for congruence. Theorem~\ref{thm:main} gives an equivalent decomposition question; it does not establish \eqref{eq:remaining}. Equality of higher algebraic and analytic ranks, and the BSD leading-coefficient formula, are additional assertions.

The finite representation counts give checkable certificates when they are unequal. Their enumeration, and the size of such an enumerated certificate, have no asserted polynomial bound in the binary length $\log n$.

\begin{corollary}\label{entry73}\label{orig208-73}\label{cor:density}
Among positive squarefree integers $n\equiv1,2,3\pmod8$, the tensors $T_n$ have rational rank five with relative density one. In particular, the rank-five subfamily has lower density at least one half among all positive squarefree integers.
\end{corollary}

\begin{proof}
Burungale and Tian prove analytic rank zero for a relative-density-one subset of these residue classes \cite[Theorem~1.2]{c208-BT}. Apply \eqref{eq:known-L}. The indicated classes have relative density one half among positive squarefree integers.
\end{proof}

\subsection{Mordell--Weil computation from the cycle condition}
\begin{theorem}\label{entry74}\label{orig208-74}\label{thm:AR12}
Fix a number field $K$ and an elliptic curve $E_0/K$ with full rational
two-torsion. The following tasks are Turing-equivalent:
\begin{enumerate}
 \item computing the full Mordell--Weil rank of an arbitrary elliptic
 curve $E/K$;
 \item for a constructed pair $(X_C,R_T)$ with its source smooth plane
 cubic $C/K$ retained, deciding whether there exists an integral cycle
 $z\in\operatorname{CH}^2(X_C)$ with $\deg(R_T\cdot z)=-2$.
\end{enumerate}
Every threefold in the second task has $h^{1,1}=h^{2,1}=15$.
In the reduction from Mordell--Weil rank, every queried cycle condition
has a solution over every completion of $K$. No two-torsion assumption is
made on $E$, and all coefficient fields remain equal to $K$.
\end{theorem}

\begin{proof}
Given an arbitrary elliptic curve $E/K$, compute its complete labelled
$3$-Selmer group and its plane-cubic representatives $C_\alpha$.
For each label construct $(X_{C_\alpha},R_T)$ and query the cycle condition.
By Theorem~\ref{thm:bv-cycle-decision}, the number $B$ of affirmative labels is exactly
the cardinality of the Kummer image. Hence
\[
 B=3^{\operatorname{rank}E(K)}\#E(K)[3],\qquad
 \operatorname{rank}E(K)=\log_3\bigl(B/\#E(K)[3]\bigr).
\]
This formula holds in rank zero as well. The covering curves are everywhere
locally soluble, so Theorem~\ref{thm:bv-cycle-decision} also proves local solubility of
every queried cycle condition. Labels remain separate when two curves
are isomorphic.

Conversely, the retained source curve $C$ reduces the cycle condition to
$C(K)\ne\varnothing$. Decide local solubility first. If it holds, compute
$E=\operatorname{Jac}(C)$, the rank $r$ supplied by the Mordell--Weil
oracle, and the complete labelled $3$-Selmer group. Lemma
\ref{lem:AR-cover-recognition} identifies the class supplied by
$L=\mathcal O_C(1)$. Enumerate points on all covering representatives until
$3^r\#E(K)[3]$ labels have points. The Kummer exact sequence proves that
this process terminates and identifies precisely the soluble classes.
It therefore decides the required intersection condition.
The Hodge numbers are those of Theorem~\ref{thm:bv-transfer}.
\end{proof}

The second task has the construction data in its domain. The theorem does
not assert an algorithm that recovers a source cubic from an arbitrary
Calabi--Yau threefold presented without those data.

\begin{corollary}\label{entry75}\label{orig208-75}\label{cor:bsd-bb}
For the original family, let $\mathfrak M_d$ denote the specified Chow-motive
summand $h^1(E_d)(-1)^{\oplus4}$ of $h(X_d)$. Then
\[
L(\mathfrak M_d,s)=L(E_d,s-1)^4,\qquad
\CH^2_{\mathrm{hom}}(\mathfrak M_d)_{\mathbb Q}
\simeq(E_d(\mathbb Q)\otimes\mathbb Q)^{\oplus4}.
\]
Consequently the Beilinson--Bloch rank equality for this specified motive,
\[
\operatorname{ord}_{s=2}L(\mathfrak M_d,s)
=\dim_{\mathbb Q}\CH^2_{\mathrm{hom}}(\mathfrak M_d)_{\mathbb Q},
\]
is equivalent to the full BSD rank equality for $E_d/\mathbb Q$.
\end{corollary}
\begin{proof}
The four correspondences of Corollary~\ref{cor:bv-original-tensor},
composed with the degree-one Chow projector of the pointed elliptic
curve, identify the indicated motive and Chow group. Tate twist by
$-1$ changes $L(E_d,s)$ to $L(E_d,s-1)$. Both sides of the proposed
rank equality are therefore four times the respective BSD ranks.
The Beilinson--Bloch formulation for a specified motive is standard;
see \cite{c208-LiLiu}.
\end{proof}

\section{Further norm quotients and partial symmetry}

\subsection{The three degree-eight triality covers}

\begin{proposition}\label{entry76}\label{orig208-76}\label{prop:norm-triality}
In characteristic zero and degree four, suppose explicitly that $C=E$ is an elliptic curve
with origin $O$. The norm covers for $L$ and
$L\otimes\mathcal O_E(P-O)$ are the two degree-eight half-spin covers
of one $W(D_4)$-torsor over the common \'etale locus
$|L'|\setminus\Delta_{C'}$. Its third degree-eight, vector cover is
\[
 Z_E=\{(A,D')\in E\times|L'|:\pi(A)\in D'\}\longrightarrow|L'|.
\]
These form the trialitarian triple of the Clifford construction
for oriented eight-dimensional etale algebras. Each has the same
Galois closure. Over $|L'|\setminus\Delta_{C'}$, full splitting of a
fibre of any one is equivalent to full splitting of all three.

The two norm sources are $\mathbb P^3$; the incidence source is a
$\mathbb P^2$-bundle over $E$ and has irregularity one. Triality
therefore relates their associated Galois sets without identifying
the total spaces birationally.
\end{proposition}

\begin{proof}
Choosing a lift of each of four quotient points gives sixteen
sections of the incidence double cover. Their sum classes partition
them into two sets of eight, which are precisely the two norm fibres.
Even translations and permutations act as the vector and two
half-spin representations of $W(D_4)$. This is the Clifford
description of triality; see \cite{c208-KnusTignol}. All three actions are
faithful, so a specialized Galois subgroup acts trivially in one
exactly when it is trivial, proving the full-splitting assertion.
For fixed $A$, imposing $\pi(A)\in D'$ leaves a degree-three complete
linear system, giving the claimed projective bundle.
\end{proof}

The origin assumption ensures that $\mathcal O_E(P-O)$ is an actual
line bundle. For a general genus-one torsor a rational Picard class
can have a Brauer obstruction, so the assertion of two split
projective norm sources requires this additional hypothesis or an
actual degree-zero line bundle representing $P$.

For $E_d:y^2=x^3-d^2x$ and target basis $(X,Y,1,X^2)$ on
$E'_d:Y^2=X^3+4d^2X$, the two maps are explicitly
\[
\begin{split}
 [a:b:c:e]&\longmapsto
 [a(c-d^2e)+d^2b^2:b(c+d^2e):(c+d^2e)^2-d^2a^2:ce],\\
 [a:b:c:e]&\longmapsto
 [ac+d^2b^2-e^2:bc-ae:c^2-d^2a^2:-be].
\end{split}
\]
The respective source sections are $ax+by+c+ex^2$ of $\mathcal O(4O)$
and $ax+by+c+ey/x$ of $\mathcal O(3O+P)$. Multiplication by the
translate under $(x,y)\mapsto(-d^2/x,d^2y/x^2)$ gives the formulas.
Their central deck transformations are represented by
\[
 (a,b,c,e)\mapsto(-d^2a,d^2b,d^4e,c),\qquad
 (a,b,c,e)\mapsto(c,-e,-d^2a,d^2b).
\]
The squares are $d^4I$ and $-d^2I$. Over $\mathbb Q$, the first has
two rational fixed lines, while the second has fixed lines over
$\mathbb Q(i)$ and no rational fixed point. A target divisor
$DX^2+AX+BY+C=0$ has quartic intersection polynomial
\[
 (DX^2+AX+C)^2-B^2(X^3+4d^2X).
\]
Its discriminant divided by $B^4$ is the actual dual octic. It is
the divisor discriminant, distinct from the square discriminant of
either degree-eight norm algebra.

\subsection{Alternating quotients and the next elliptic Chow summand}

All fields in this section have characteristic zero.

\begin{proposition}\label{entry77}\label{orig208-77}\label{prop:alternating-symmetric-power}
Put $m=n-1$ and $E'=\operatorname{Jac}(C')$. The sign-isotypic cohomology of
$A_{L'}$, which is geometrically isomorphic to $E'^m$, occurs only in degree $m$ and is
$\operatorname{Sym}^mH^1(E')$. Consequently the rational cohomology
of $A_{L'}/A_n$ consists of the Tate classes of $\mathbb P^m$ and
this middle symmetric-power term. Its sign projector is the actual
algebraic correspondence
\[
 \frac1{n!}\sum_{\sigma\in S_n}\operatorname{sgn}(\sigma)[\Gamma_\sigma].
\]
\end{proposition}

\begin{proof}
Choose a geometric origin; translations do not affect cohomology.
Then $H^1(A_{L'})=H^1(E')\otimes W$, where $W$ is the standard
rank-$m$ representation of $S_n$. In Hodge bidegree $(p,q)$ the
representation is $\bigwedge^pW\otimes\bigwedge^qW$. The exterior
powers are pairwise distinct irreducible hook representations and
$\bigwedge^qW\otimes\operatorname{sgn}\simeq\bigwedge^{m-q}W$.
Thus sign occurs once exactly when $p+q=m$, and trivial invariants
occur once exactly when $p=q$. The natural $\mathrm{GL}_2$ action,
or the exterior Cauchy formula, identifies the sign part with
$\operatorname{Sym}^mH^1(E')$. Rational cohomology of a finite
quotient is the invariant cohomology, proving the assertion.
\end{proof}

\begin{proposition}\label{entry78}\label{orig208-78}\label{prop:pr-elliptic-chow}
For any elliptic curve $E/K$, the Paranjape--Ramakrishnan crepant
resolution $X$ of
\[
 \{(A_1,A_2,A_3,A_4)\in E^4:\sum_iA_i=0\}/A_4
\]
has $h^1(E)(-1)$ as an algebraic direct summand of its rational
Chow motive. It gives a specified split injection
$E(K)\otimes\mathbb Q\to\operatorname{CH}^2_{\mathrm{hom}}(X)_{\mathbb Q}$.
\end{proposition}

\begin{proof}
Use the explicit resolution in \cite[Section~2.2]{c208-ParanjapeRamakrishnan}.
The alternating quotient is a double $\mathbb P^3$ branched over the
dual octic of the elliptic quartic. First blow up the four disjoint
bitangent curves indexed by $E[2]$. Their union is defined over $K$;
each geometric component is rational. The strict transform of the
cusp curve is then smooth and isomorphic to $E$. Blowing it up gives
a smooth threefold $Z$, and the transformed double cover is a finite
flat map $f:X\to Z$ of degree two with smooth Calabi--Yau source.
Every centre and branch construction is defined over $K$, so the
construction descends from the geometric description.

Let $j:B\hookrightarrow Z$ be the exceptional divisor over the cusp
curve and $p:B\to E$ its projective-line bundle. Define
\[
 \Gamma=f^*j_*p^*,\qquad \rho=-\tfrac12p_*j^*f_*.
\]
Since $f_*f^*=2$ and $j^*j_*=-\xi$ on $B$, with
$p_*(\xi p^*a)=a$, we have $\rho\Gamma=1$. The same calculation after
products proves a split Chow correspondence. The origin projects
the curve motive to $h^1(E)$, giving the stated summand and its action
on degree-zero divisor classes.
\end{proof}

For $E=E'_d$ this already puts the original arithmetic into the
degree-four norm tower: its specified degree-zero cycle summand is
nonzero over $\mathbb Q$ exactly when $\operatorname{rank}_{\mathbb Q}T_d=4$.
The Borcea--Voisin construction above additionally retains the whole
unpointed curve motive over $\mathbb Z[1/2]$ and its index obstruction.

For completeness, the inherited symmetric cube in the original CM
family has a separate explicit elliptic projector. Let $I=[i]$ on
$H=H^1(E_d)$, so $I^2=-1$, and define on $\operatorname{Sym}^3H$
\[
 K=I\otimes I\otimes1+I\otimes1\otimes I+1\otimes I\otimes I,
 \qquad e_{\mathrm{ell}}=\frac{K+3}{4}.
\]
The eigenvalue of $K$ is $-3$ on the two pure CM characters and $1$
on the two mixed characters, so $e_{\mathrm{ell}}$ is a rank-two
idempotent. Each product of two $I$ factors descends to $\mathbb Q$,
because complex conjugation negates both. This is an algebraic
projector with image $H^1(E_d)(-1)$. In the basis
$X^3,X^2Y,XY^2,Y^3$ its matrix and an injection are
\[
 e_{\mathrm{ell}}=
 \begin{pmatrix}3/4&0&1/4&0\\0&1/4&0&3/4\\3/4&0&1/4&0\\0&1/4&0&3/4\end{pmatrix},
 \qquad j(v)=(X^2+Y^2)I(v).
\]
The map $j$ intertwines the whole CM normalizer with $H\otimes\det$;
the factor $I$ removes the component character. Its retained left
inverse is
\[
 \begin{pmatrix}0&1/4&0&3/4\\-3/4&0&-1/4&0\end{pmatrix}.
\]
This symmetric-cube splitting and the exceptional-curve splitting in
Proposition~\ref{prop:pr-elliptic-chow} have different geometric
sources. The latter holds for every elliptic curve.

\paragraph{The elliptic quotient.}
The norm-cover argument continues the original complete quartic
decomposition cover. The alternating quotients and their crepant
resolution are attributed to Paranjape--Ramakrishnan, abstract
triality to its standard Clifford construction and Knus--Tignol,
and the Calabi--Yau quotient construction to Borcea--Voisin. The
specific arithmetic transfer retains integral correspondences and
the original torsor, producing the exact intersection decision and
the displayed base-field cycle-map obstruction. No implication from
$L(E,1)=0$ to a rational point is established here. The elliptic
realizations recover $L(E,s)$ or its Tate-shifted factor
$L(E,s-1)$ inside these actual geometric constructions.

\subsection{Equality with partially symmetric rank for larger slice spans}
\label{sec:partial-symmetry}

Let $V$ have dimension three over an infinite field $K$ of characteristic
different from two. For $T\in U\otimes\operatorname{Sym}^2V$, partially
symmetric rank is the least number of summands $u\otimes v\otimes v$.
The slice space is the image $W\subset\operatorname{Sym}^2V$ of
$U^*\to\operatorname{Sym}^2V$.

\begin{theorem}\label{entry79}\label{orig208-79}\label{thm:partial-symmetry-large-span}
If $\dim W\ge3$, the ordinary and partially symmetric ranks of $T$ agree.
They also agree when $\dim W\le1$.
\end{theorem}

\begin{proof}
Write $s=\dim W$. The lower bound for either rank is $s$. A rank-$s$
ordinary decomposition gives a basis of $W$ consisting of rank-one
matrices. Each such matrix is symmetric and hence is a scalar multiple
of $vv^{\mathsf T}$.

Every symmetric $3\times3$ matrix is spanned by the six squares
$e_ie_i^{\mathsf T}$ and $(e_i+e_j)(e_i+e_j)^{\mathsf T}$ for $i<j$.
The uniform five-term bound improves this to five when $s\le4$.
Consequently equality follows immediately for $s=4,5,6$. The case
$s=3$ only requires consideration of an ordinary rank-four decomposition
\[
 T=\sum_{i=1}^4\ell_i\otimes a_i\otimes b_i.
\]
Minimality makes the four rank-one matrix factors linearly independent,
since a dependence would combine the decomposition into three terms.
The first flattening therefore shows that the four nonzero first factors
span a three-dimensional space. Let
$(c_i)$ generate their unique relation. Symmetry of $T$ implies
\[
 a_ib_i^{\mathsf T}-b_ia_i^{\mathsf T}=c_iA
\]
for one skew-symmetric matrix $A$. If $A=0$, all four terms are already
partially symmetric. Otherwise $A$ has rank two. Put $H=\operatorname{im}A$.
Whenever $c_i\ne0$, the vectors $a_i,b_i$ are independent and span $H$;
whenever $c_i=0$, their rank-one matrix is symmetric.

The relation has support of size at least two. If its support has size
two, the corresponding first factors are proportional. Combining those
two terms gives a symmetric matrix of rank at most two, which diagonalizes
over $K$ into at most two weighted squares. The other two terms are
already symmetric.

If the relation has support of size three, those three terms sum to a
tensor with matrix slices in $\operatorname{Sym}^2H$. Three squares span
that space, and the fourth term is already symmetric. If its support has
size four, the entire tensor has slices in $\operatorname{Sym}^2H$, so
three squares suffice, contradicting ordinary rank four. Thus partially
symmetric rank is at most four in every possible rank-four case.

Finally, when $s\le1$, ordinary matrix diagonalization proves the assertion.
\end{proof}

The case of a two-dimensional slice space over a general arithmetic field
is not needed by these arguments. Over the complex numbers, equality for
all symmetric matrix pencils is the theorem of Buczy\'nski and Landsberg,
\emph{Ranks of tensors and a generalization of secant varieties},
Linear Algebra Appl.\ 438 (2013), 668--689, Theorem~7.1 \cite{c208-BuczynskiLandsberg}.

\section{Arithmetic monodromy and reconstruction from the divisor-plane maps}
\label{sec:AM-monodromy}

The divisor-plane endomorphism carries both the elliptic division
representation and the polarized genus-one curve. We give the exact
arithmetic Galois closure, including its constants and its form over the
ground field. Cubic-web Latt\`es maps and their dual-sextic postcritical
curves are classical; see \cite[\S4.3]{c208-AMDabijaJonsson} and
\cite[\S2]{c208-McMullenMukamelWright}. The arguments below apply over the
ground field and to every degree at least three.

Let $K$ have characteristic zero, let $C/K$ be a smooth geometrically
integral genus-one curve, and put $E=\operatorname{Jac}(C)$. Let $L$ be an
actual line bundle of degree $n\geq3$. Set
\[
 A_L=\{(A_1,\ldots,A_n):\mathcal O_C(A_1+\cdots+A_n)\simeq L\},
 \qquad A=\ker(\Sigma:E^n\longrightarrow E).
\]
Then $A_L$ is a geometrically integral $A$-torsor and the permutation
quotient is $q:A_L\to |L|\simeq\mathbb P^{n-1}$. Choose an integer
$m\equiv1\pmod n$ with $|m|\geq2$. The origin-free morphism
\[
 \mu_m(Q)=\mathcal O_C(mQ)\otimes L^{-(m-1)/n}
             \in\operatorname{Pic}^1(C)\simeq C
\]
acts coordinatewise and descends to $F=F_{C,L,m}$ on $|L|$. For $k\geq1$
write $N=|m|^k$ and
\[
 M_N=A[N]=\ker(\Sigma:E[N]^n\to E[N]),\quad
 T_N=K(E[N]),\quad G_N=\operatorname{Gal}(T_N/K).
\]
In particular $(N,n)=1$. The group $G_N$ is the actual torsion image;
no maximal-image hypothesis is imposed.

\begin{theorem}[Arithmetic Galois closure]\label{entry80}\label{orig208-80}\label{thm:AM-closure}
The generic Galois closure of $F^k$ is the field
\[
 \mathcal L_k=K(A_L)T_N,
\]
with the target function field embedded through $q\circ\mu_m^k$.
Its geometric and arithmetic groups, in their affine permutation
actions on $M_N$, are
\begin{equation}\label{eq:AM-groups}
 G_k^{\rm geom}=M_N\rtimes S_n,\qquad
 G_k^{\rm arith}=M_N\rtimes(S_n\times G_N).
\end{equation}
The source-field stabilizer is $S_n\times G_N$, its geometric subgroup
is $S_n$, and the maximal field of constants is exactly $T_N$.
Thus their respective orders are
\[
 N^{2(n-1)}n!,\qquad N^{2(n-1)}n![T_N:K].
\]
These conclusions hold when $C(K)$ is empty.
\end{theorem}

\begin{proof}
Translations by $M_N$ preserve $q\mu_m^k$, as do coordinate
permutations. They give $M_N\rtimes S_n$ over an algebraic closure.
The degree of $q\mu_m^k$ is $N^{2(n-1)}n!$, so these are all geometric
deck transformations.

Geometric integrality makes $K(A_L)$ regular over $K$. Hence it is
linearly disjoint from $T_N$. The group $G_N$ acts on $K(A_L)T_N$ by
coefficient automorphisms fixing $K(A_L)$. Conjugation on the
translations is exactly the torsion action, and this action commutes
with $S_n$. The resulting group has the degree of the extension,
which is therefore Galois. Its source-field stabilizer is
$S_n\times G_N$.

We check that this stabilizer is core-free. Put $R=\mathbb Z/N$ and
$\Lambda_R=\ker(\Sigma:R^n\to R)$. There is an $S_n\times G_N$-equivariant
identification $M_N=\Lambda_R\otimes_R E[N]$. An element acting trivially
on the affine set $M_N$ has zero translation part. If its remaining
action $s\otimes g$ is the identity, the block-matrix equations imply
$s=aI$ and $g=a^{-1}I$ for a unit $a\in R$.

Since $n$ is invertible in $R$, the permutation module splits into its
constant line and $\Lambda_R$. A permutation acting by $aI$ on
$\Lambda_R$ has matrix
\[
 aI+\frac{1-a}{n}J
\]
on $R^n$, where $J$ is the all-ones matrix. All off-diagonal entries
in a row are equal. Because $n\geq3$, that row has an off-diagonal
zero, so all its off-diagonal entries vanish. The permutation is the
identity and $a=1$, which forces $g=1$. This proves core-freeness,
including the case $n=3$, $N=2$. Regularity over $T_N$ identifies the
constant field.
\end{proof}

The split arithmetic group does not require a point on $C$. For a
coordinate description choose a geometric $R_0$ with $nR_0=L$.
Its descent cocycle is diagonal $E[n]$-translation on $A_L$. It
commutes with $S_n$ and is fixed by multiplication by $m$, because
$m\equiv1\pmod n$. The actual regular field in
Theorem~\ref{thm:AM-closure} remains $K(A_L)$; replacing that field by
$K(E^{n-1})$ would discard the form over $K$.

\paragraph{Comparison with elliptic quotients by inversion.}
The classical map induced by $[m]$ on $E/\{\pm1\}$ identifies
quadratic twists. Indeed, write the twists as $d y^2=f(x)$.
Over $K(\sqrt d)$ the twist isomorphism $(x,y)\mapsto(x,\sqrt d\,y)$
commutes with $[m]$ and fixes the quotient coordinate $x$. All these
twists therefore induce the same rational map in $x$.
On a division module, the same loss appears because inversion and
the arithmetic scalar $-I$ have identical actions: whenever $-I$
lies in the torsion image, their diagonal pair acts trivially in
the affine action of $E[N]\rtimes(C_2\times G_N)$.
For the augmentation action with $n\geq3$ and $(n,N)=1$, the
scalar-kernel proof above shows that the permutation image has no
nonidentity scalar. Its arithmetic action retains the twist, and
the residual quartic recovers the actual $T_2E$ by
Theorem~\ref{thm:AM-tate}. This also separates its arithmetic
information from the geometric Hessian parameter tower, whose
quotient on the constant CM curve is by inversion. The arithmetic
forms and constant fields of that Hessian tower require a
separate descent calculation.

\begin{theorem}[Integral recovery of elliptic division]\label{entry81}\label{orig208-81}\label{thm:AM-tate}
There is a natural $G_K$-equivariant isomorphism
\begin{equation}\label{eq:AM-multiplicity}
 E[N]\xrightarrow{\ \sim\ }
 \operatorname{Hom}_{(\mathbb Z/N)[S_n]}(\Lambda_R,M_N),\qquad
 e\longmapsto(u\mapsto u\otimes e).
\end{equation}
These isomorphisms commute with the division transition maps. The
tower for a fixed $m$ therefore recovers $T_\ell E$ for every prime
$\ell\mid m$. All allowed $m$ together recover the prime-to-$n$ Tate
module. The residual quartic $n=3$, $m=-2$ recovers $T_2E$.
\end{theorem}

\begin{proof}
Extend an $S_n$-equivariant endomorphism of $\Lambda_R$ by zero on
the constant line in $R^n$. Its matrix has one common diagonal
coefficient and one common off-diagonal coefficient, so is $aI+bJ$.
Its restriction to $\Lambda_R$ is $aI$. Thus
$\operatorname{End}_{R[S_n]}(\Lambda_R)=R$. Since $E[N]$ is free of
rank two over $R$, this proves~\eqref{eq:AM-multiplicity}. The map is
natural in the coefficient ring. For any $\ell\nmid n$ choose a
power $\ell^a\equiv1\pmod n$ to obtain its complete Tate module.
\end{proof}

For the residual quartic the necessary geometric subgroup is
intrinsic to the permutation cover. The translation group is
$O_2(G_k^{\rm geom})$, because the quotient $S_3$ has no nontrivial
normal $2$-subgroup. Its geometric point stabilizer is $S_3$.
Inside the arithmetic point stabilizer $S_3\times G_N$, the
centralizer of this $S_3$ is exactly $G_N$, since $S_3$ has trivial
center. This recovers the commuting arithmetic action, up to the
conjugacies inherent in the cover. All automorphisms of $S_3$ are
inner, so its augmentation module is unambiguous up to isomorphism.

The retained integral calculation makes the recovery at $2$
explicit. In the ordered-divisor basis the generators are
\[
 R_3=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},\qquad
 S_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The complete integral intertwiner equations for $\Lambda$,
$\Lambda\otimes\mathbb Z^2$, and their Hom have only unit nonzero
Smith factors. The evaluation map
$\Lambda\otimes\operatorname{Hom}_{S_3}
(\Lambda,\Lambda\otimes\mathbb Z^2)\to\Lambda\otimes\mathbb Z^2$
is unimodular. Thus no division by $2$ occurs. For a universal
$B\in\operatorname{GL}_2$, the multiplicity action recovers the
whole matrix $B$ from $I_2\otimes B$; merely halving a trace would
not retain the same information modulo $2$.

\begin{corollary}[Hasse--Weil factors]\label{entry82}\label{orig208-82}\label{cor:AM-L-function}
Over a number field, the arithmetic residual-quartic tower determines
the $K$-isogeny class of $E$, and hence its Hasse--Weil $L$-function
and its Mordell--Weil rank over every finite extension of $K$.
At a good place $v\nmid2$, its labelled finite Frobenius action on
$E[2^k]$ determines the trace $a_v$ once $2^k>4\sqrt{q_v}$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:AM-tate} recovers $T_2E$. The Tate isogeny theorem
over number fields, proved by Faltings~\cite{c208-AMFaltings}, identifies
the isogeny class from its rational Tate representation. All local
$L$-factors and all ranks after finite base change are isogeny
invariants. At a good place away from $2$, arithmetic Frobenius on
$E[2^k]$ has trace $a_v$ modulo $2^k$. The Hasse interval
$[-2\sqrt{q_v},2\sqrt{q_v}]$ contains at most one integer in that
residue class when $2^k>4\sqrt{q_v}$. The Euler polynomial is
$1-a_vT+q_vT^2$.
\end{proof}

This is an isogeny-determination theorem, rather than a claimed
finite algorithm for Mordell--Weil rank. The finite-level assertion
assumes the labelled Frobenius element in the actual constant
extension. Abstract group isomorphism types and the geometric
groups alone do not specify the $G_K$-representation. At places
away from the Tate prime, the recovered inertia representation also
gives the Artin conductor and detects good reduction by the
N\'eron--Ogg--Shafarevich criterion. The statement at the Tate prime
uses isogeny determination; a direct finite-level extraction there
would require additional local input.

\begin{theorem}[Recovery of the polarized curve]\label{entry83}\label{orig208-83}\label{thm:AM-polarized}
Let $\Delta_L\subset |L|$ be the reduced discriminant hypersurface of
nonreduced divisors. The reduced critical-value locus of
$F_{C,L,m}$ is $\Delta_L$, and $F(\Delta_L)=\Delta_L$. Consequently
\[
 (C,L)\longmapsto F_{C,L,m}
\]
is fully faithful on the groupoid of degree-$n$ polarized genus-one
curves, with projective conjugacies as arrows on the dynamical side.
An arrow of polarized curves is a curve isomorphism $\alpha$ satisfying
$\alpha^*L'\simeq L$; line-bundle identifications are taken modulo scalars.
In particular projective conjugacy over $K$ is equivalent to
$K$-isomorphism of the polarized curves.
\end{theorem}

\begin{proof}
Over an algebraic closure choose $R_0$ with $nR_0=L$. The permutation
quotient has ramification divisor
$R_q=\sum_{i<j}\{A_i=A_j\}$. Multiplication by $m$ is \'{e}tale,
so the ramification formula for $Fq=q[m]$ gives
\begin{equation}\label{eq:AM-ramification}
 q^*R_F=[m]^*R_q-R_q
 =\sum_{i<j}\sum_{0\ne t\in E[m]}\{A_i-A_j=t\}.
\end{equation}
Every component on the right maps under $Fq$ into $\Delta_L$.
Its image is a divisor because $Fq$ is finite. The discriminant is
irreducible: it is the projective dual of the smooth nondegenerate
curve embedded by $L$, and its conormal incidence is irreducible.
Hence every component has image $\Delta_L$.
Formula~\eqref{eq:AM-ramification} exhausts the ramification locus.
The ordinary diagonals are preserved by $[m]$, giving
$F(\Delta_L)=\Delta_L$. These identities descend over $K$.

A projective conjugacy carries critical-value hypersurfaces to one
another. Projective biduality in characteristic zero recovers
$C\subset |L|^\vee$ from $\Delta_L$, including the complete hyperplane
line bundle. Conversely a polarized isomorphism commutes with the
origin-free formula for $\mu_m$ and induces a conjugacy. The complete
embedding spans its ambient projective space, so its restriction
determines that projectivity uniquely.
\end{proof}

This recovers $C$ as an actual $K$-curve, its canonical Jacobian, and
its torsor class. When classes are compared in $H^1(K,E)$ for an
externally fixed $E$, the Jacobian identification must be retained;
without it the comparison is up to $\operatorname{Aut}_K(E)$.
For $n=3$ the construction also retains the actual flex $E[3]$-torsor.
It does not turn local solubility of $C$ into local projective
conjugacy with the model $(E,3O)$.

Theorem~\ref{thm:AM-polarized} identifies the forms on a split
$\mathbb P^{n-1}$ of the map attached to $(E,nO)$ with the kernel of
\[
 H^1(K,\operatorname{Aut}(E,nO))
 \longrightarrow H^1(K,\operatorname{PGL}_n),
\]
for the indicated projective action. Over an algebraic closure
$\operatorname{Aut}(E,nO)=E[n]\rtimes\operatorname{Aut}(E,O)$.
The kernel retains the actual ambient projective space and actual
line bundle. The cubic case is an arithmetic consequence of the
classical dual-sextic geometry cited above; no new construction of
cubic-web Latt\`es maps is asserted.

\subsection{Faithfulness at the second division stage}

\begin{theorem}[Quadratic twists at a real place]\label{entry84}\label{orig208-84}\label{thm:AM-real-four}
Let $K$ be a number field with a real place $v$, and let $E/K$ have
full rational two-torsion. If $a,b\in K^\times$ have the same sign at
$v$, then
\[
 E^{(a)}[4]\simeq E^{(b)}[4]\quad\text{as }G_K\text{-modules}
 \quad\Longleftrightarrow\quad a/b\in K^{\times2}.
\]
Consequently the second level of the residual-quartic arithmetic
tower distinguishes the quadratic-twist parameter within a
prescribed sign at a real place.
\end{theorem}

\begin{proof}
Reduce to $E$ and $E^{(\delta)}$, with $\delta$ positive at $v$.
Write $\rho$ for the representation on $E[4]$ and $\chi$ for the
twisting character. Full rational two-torsion gives
$\rho(G_K)\subset\ker(\operatorname{GL}_2(\mathbb Z/4)
\to\operatorname{GL}_2(\mathbb F_2))$. All three nonzero two-torsion
points are real, so $E(\mathbb R)$ has two connected components and
$E(\mathbb R)[4]\simeq\mathbb Z/4\times\mathbb Z/2$.
Complex conjugation $c_v$ on $E[4]$ is conjugate to
$D=\operatorname{diag}(1,-1)$. For example write $\rho(c_v)=I+2B$.
Its fixed subgroup has order eight, so $B$ has rank one over
$\mathbb F_2$; its determinant $-1$ gives $\operatorname{tr}B=1$.
Thus $B$ is conjugate to $\operatorname{diag}(0,1)$.

An isomorphism of the two torsion representations is an invertible
$U$ satisfying $U\rho(\sigma)U^{-1}=\chi(\sigma)\rho(\sigma)$.
Because $\chi(c_v)=1$, the matrix $U$ commutes with $D$.
Its off-diagonal entries are even and its diagonal entries are odd,
so $U\equiv I\pmod2$. The principal congruence subgroup modulo four
is abelian, since
$(I+2A)(I+2B)=I+2(A+B)$. Hence $U$ commutes with every
$\rho(\sigma)$, which forces $\chi=1$. The converse is immediate.
\end{proof}

The real-place proof does not require complex multiplication.
For $K=\mathbb Q$ it is compatible with the known classification of
quadratic-twist congruences in \cite[Proposition~3.7 and
Table~3.1]{c208-AMFrengley}. We use it to identify the precise finite stage
at which this dynamical encoding distinguishes the twist.

\begin{proposition}[The congruent-number four-division field]\label{entry85}\label{orig208-85}
\label{prop:AM-four-field}
For $d\in\mathbb Q^\times$ and $E_d:y^2=x^3-d^2x$,
\[
 \mathbb Q(E_d[4])=\mathbb Q(i,\sqrt2,\sqrt d).
\]
If $d,e$ are positive squarefree integers, then
$E_d[4]\simeq E_e[4]$ as $G_{\mathbb Q}$-modules if and only if $d=e$.
\end{proposition}

\begin{proof}
Set $t=\sqrt2$ and $r=\sqrt d$. A basis of $E_d[4]$ is
\[
 P=(d(1+t),dr(2+t)),\qquad Q=(id,dr(1-i)),
\]
because $2P=(d,0)$ and $2Q=(0,0)$ are independent two-torsion points.
The twelve exact-order-four points are
\[
 \begin{split}
 &(d(1\pm t),\ \pm dr(2\pm t)),\\
 &(\pm id,\ \pm dr(1\mp i)),\\
 &(d(-1\pm t),\ \pm idr(2\mp t)).
 \end{split}
\]
The outer sign of each $y$-coordinate is independent; the inner
signs are paired. Substitution in the curve and doubling equations
verifies the list. Conversely
\[
 i=x(Q)/d,\qquad t=x(P)/d-1,\qquad r=y(P)/(d(2+t)),
\]
which proves equality of the fields. The final assertion follows
from Theorem~\ref{thm:AM-real-four}.
\end{proof}

Over the generic radical field, changing the signs of $i,t,r$ acts
on $(P,Q)$ by the following matrices modulo four:
\[
 \begin{pmatrix}1&2\\0&3\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\2&1\end{pmatrix},\qquad -I,
\]
respectively. The first follows from
$\sigma_i(Q)=-Q+2P$, the second from
$\sigma_t(P)=P+2Q$, and the third from negation of both points.
At special $d$ the signs obey the actual radical dependencies.
For instance $E_1[4]$ and $E_2[4]$ have the same division field
$\mathbb Q(i,\sqrt2)$ and different $G_{\mathbb Q}$-modules.

The second-iterate geometric group has order $1536$ and acts on
$256$ points. Its arithmetic group has order $6144$ for $d=1,2$
and $12288$ for positive squarefree $d>2$.
These numerical orders do not by themselves identify the parameter;
the faithful datum is the arithmetic action recovered by
Theorem~\ref{thm:AM-tate}.

\subsection{Norm compatibility and the scope of the BSD connection}

For a marked rational $P\in E[2]\setminus\{0\}$, the norm-target
endomorphism is attached to $C'=C/\langle P\rangle$,
$E'=E/\langle P\rangle$ and $L'=\operatorname{Nm}L$.
Its division tower therefore recovers $E'[N]$.
The actual norm semiconjugacy induces
$\Lambda\otimes T_\ell\phi$ on the translation modules, where
$\phi:E\to E'$ is the marked isogeny. At $\ell=2$, bases put
$T_2\phi$ in Smith form $\operatorname{diag}(1,2)$ and its dual in
$\operatorname{diag}(2,1)$, with composite $2I$.
For $n=3$ the translation comparison has Smith factors $(1,1,2,2)$
and index four. The rational Tate representations, and therefore
the Hasse--Weil functions, agree. The finite positive-twist
statement above applies directly to the source $E_d$, which has
full rational two-torsion; that hypothesis need not hold for $E'_d$.

The established target-height spectrum and this arithmetic tower
thus belong to the same norm-semiconjugate dynamical system. The
former records the Mordell--Weil lattice through its counting
exponent and residue, while the latter supplies the genuine
Hasse--Weil function. The decomposition-height Epstein zeta is a
different function.

For a torsion-centered degree-three line class and rank $r>0$, the
previously established height formula is
\[
 \operatorname*{Res}_{s=r}Z_{\rm dec}(s)=
 \frac{\tau^2\pi^r}
 {24\,\Gamma(r)\,12^{r/2}\operatorname{Reg}(E)}.
\]
Over $\mathbb Q$, the BSD leading-term formula is consequently
equivalent to
\[
 |\operatorname{Sha}(E/\mathbb Q)|=
 \frac{24\,\Gamma(r)\,12^{r/2}}{\pi^r}
 \frac{\operatorname*{Res}_{s=r}Z_{\rm dec}(s)\,L^*(E,1)}
      {\Omega_E\prod_p c_p},
\]
with the standard BSD real period and Tamagawa numbers.
This equality is conditional on the BSD leading-term statement;
the arithmetic-monodromy theorem identifies its geometric inputs
without proving their equality.

\subsection{Verification record}

\begin{researchquestion}\label{entry86}
Can the reduction from computing the Mordell--Weil rank of an arbitrary elliptic curve over $K$ to rank-four tests on smooth symmetric-sliced tensors be carried out with every tensor defined over $K$? In particular, can one eliminate the extension used to mark a nonzero point of order two?
\end{researchquestion}
\section{The rational Chow motive and conjectures on every power}
\label{sec:next-chow-motive}

Let $C/K$ be a smooth genus-one curve in characteristic zero, let
$\lambda\in\operatorname{Pic}^3_{C/K}(K)$, and let $X=X_{C,\lambda}$
be the canonically normalized threefold of
Proposition~\ref{prop:lead-s3-source}. An actual degree-three line bundle
is not required. Write $E=\operatorname{Jac}(C)$,
$Z=\{P:3[P]=\lambda\}$, and $E_0:y^2=x^3-x$.
All motives in this section have rational coefficients. Put
$H=h^1(E)$, $H_0=h^1(E_0)$, $\mathbb L=\mathbb Q(-1)$,
and $A_Z=h(Z)$. Let $\epsilon$ be the one-dimensional Artin motive
of the quadratic character of $K(\sqrt{-3})/K$.

There is a sign convention that matters for the middle summand. Define
\[
 M_E=\operatorname{im}\left\{\frac{1-\tau}{2}:H\otimes H\longrightarrow
 H\otimes H\right\},
\]
where $\tau$ is the geometric interchange of the two elliptic factors.
Because $H$ has cohomological degree one, the realization of $\tau$ on
$H^1(E)\otimes H^1(E)$ is minus the ordinary interchange of vectors.
Thus $M_E$ realizes $\operatorname{Sym}^2H^1(E)$ and has dimension three.
Equivalently, it is the alternating square of the odd Chow motive $H$.

\begin{lemma}\label{entry87}\label{orig208-86}\label{lem:next-equivariant-torsor-motive}
The morphism
\[
 \psi:C\longrightarrow E,\qquad P\longmapsto3[P]-\lambda
\]
has degree nine and induces an isomorphism of rational Chow motives.
Applied coordinatewise, it gives an $S_3$-equivariant isomorphism
\[
 h(A_\lambda)\simeq h(\ker(E^3\xrightarrow{\Sigma}E))\simeq h(E^2).
\]
The degree of the corresponding finite morphism of surfaces is $81$.
\end{lemma}

\begin{proof}
The expressions are morphisms of Picard schemes, hence are defined over
$K$ even when the Picard class $\lambda$ has a Brauer obstruction.
After choosing a geometric flex as origin, $\psi$ is multiplication
by three. Its degree is therefore nine. Translation by a torsion point
acts as the identity on the rational Chow motive of an abelian variety;
see \cite[Proposition~5.10]{c208-Kawabe2024}. The same assertion for a torsor
follows after a finite splitting extension, since restriction on rational
Chow groups is injective by restriction followed by corestriction.
Consequently
\[
 \psi_*\psi^*=9\,\mathrm{id},\qquad
 \psi^*\psi_*=\sum_{T\in E[3]}t_T^*=9\,\mathrm{id}.
\]
The second equality may be checked over a finite extension splitting
the cover and then descended. Thus $\psi^*$ has inverse $\psi_*/9$.
This is a specified instance of the general torsor-motive theorem of
\cite[Theorem~6.1]{c208-Kawabe2024}.

For $(P_1,P_2,P_3)\in A_\lambda$ one has
$\sum_i(3[P_i]-\lambda)=0$. The coordinatewise map therefore lands
in the sum-zero abelian surface and commutes with every permutation.
Under the residual-coordinate identifications of both surfaces with
products of two curves, it is $\psi\times\psi$. Taking exterior products
of its inverse correspondences proves the equivariant assertion.
\end{proof}

\begin{theorem}\label{entry88}\label{orig208-87}\label{thm:next-full-chow-motive}
There is an isomorphism of rational Chow motives over $K$
\[
\begin{split}
 h(X)\simeq{}&\mathbf1
 \oplus(\mathbf1^{\oplus6}\oplus A_Z)\otimes\mathbb L
 \oplus M_E\otimes H_0\\
 &\oplus A_Z\otimes\epsilon\otimes H_0\otimes\mathbb L
 \oplus(H\otimes\mathbb L)^{\oplus4}\\
 &\oplus(\mathbf1^{\oplus6}\oplus A_Z)\otimes\mathbb L^2
 \oplus\mathbb L^3.
\end{split}
\]
It is induced by algebraic correspondences, with the flex algebra and its
quadratic character retained. The motive is Kimura finite-dimensional,
with even and odd dimensions both equal to $32$.
The statement is an additive motivic decomposition; no multiplicative
Chow--K\"unneth decomposition is asserted.
\end{theorem}

\begin{proof}
First consider the resolution $S\to A_\lambda/A_3$.
A resolution of the rational map $A_\lambda\dashrightarrow S$ is obtained
by blowing up closed points of the smooth surface $A_\lambda$.
Its map to $S$ is generically finite of degree three. The graph and its
transpose split $h(S)$ from this blown-up surface with rational
coefficients. The blowup formula and the finite-dimensionality of curve
motives show that $h(S)$ is finite-dimensional. These standard properties
and the nilpotence theorem used below are due to Kimura
\cite{c208-Kimura2005}.

The two exceptional curves over each flex have intersection matrix
$\left(\begin{smallmatrix}-2&1\\1&-2\end{smallmatrix}\right)$.
Their sum and difference have squares $-2$ and $-6$ and are orthogonal.
The sums form $A_Z\otimes\mathbb L$, while the differences form
$A_Z\otimes\epsilon\otimes\mathbb L$. These descriptions follow from
the actual resolution $a^2+27b^2=4q^3$: the transposition fixes $q,a$
and negates $b$, and the two components are individually defined over
the quadratic extension with character $\epsilon$.
Inverting the two intersection numbers gives rational Chow projectors
onto these exceptional summands. They descend over $K$ by summing over
the finite component schemes. Choose an invariant rational zero-cycle
of degree one on $S$ to define its degree-zero and degree-four projectors.

The quotient graph identifies the complement of the exceptional
summands in degree two with $h^2(A_\lambda)^{A_3}$.
Here is a justification at the Chow level. Sandwich the graph by the
cyclic projector on the source and the exceptional-complement projector
on the target. Away from the exceptional curves the quotient has degree
three, so the transpose divided by three is inverse in cohomology.
The same identities hold on the complementary degree-two cohomology,
because all removed contributions are precisely the exceptional classes.
The two compositions minus their identity projectors are therefore
homologically trivial endomorphisms of finite-dimensional motives.
Kimura's nilpotence theorem makes each such error nilpotent. The finite
geometric series for $(1+u)^{-1}$ corrects the inverse correspondence,
and proves the claimed Chow isomorphism. The quotient graph, its
transpose and the source and exceptional-complement projectors commute
with the residual involution. The correction is a polynomial in their
composites, so the resulting isomorphism is equivariant as well.

By Lemma~\ref{lem:next-equivariant-torsor-motive}, the source can be
computed on the sum-zero abelian surface. Let $U$ be the standard
two-dimensional rational representation of $S_3$, considered as an
even sum of unit motives. The canonical Chow--K\"unneth decomposition
of an abelian variety gives
\[
 h^2(A_\lambda)\simeq\operatorname{Sym}^2(H\otimes U)
 \simeq (\operatorname{Sym}^2 H\otimes\operatorname{Sym}^2 U)
       \oplus(\bigwedge^2H\otimes\bigwedge^2U).
\]
Here $\operatorname{Sym}^2H=\mathbb L$ and $\bigwedge^2H=M_E$.
The cyclic invariants in $\operatorname{Sym}^2U$ form one trivial line;
$\bigwedge^2U$ is the sign representation. Consequently the involution
eigenspaces of the complete K3 motive are
\[
 \begin{split}
 h(S)^+&\simeq\mathbf1\oplus(\mathbf1\oplus A_Z)\otimes\mathbb L
                     \oplus\mathbb L^2,\\
 h(S)^-&\simeq M_E\oplus A_Z\otimes\epsilon\otimes\mathbb L.
 \end{split}
\]

Blow up $S\times E_0$ along the four fixed curves.
The equivariant blowup formula adds $h(C)\otimes\mathbb L$ four times.
The lifted involution acts trivially on these added motives, since it
acts as a scalar on the normal bundle and hence trivially on its
projectivization. The finite degree-two quotient onto $X$ identifies
$h(X)$ with the invariant summand: the quotient graph satisfies
$q_*q^*=2$ and $q^*q_*=1+\iota$ as rational Chow correspondences.
It follows that
\[
 h(X)\simeq h(S)^+\otimes(\mathbf1\oplus\mathbb L)
       \oplus h(S)^-\otimes H_0
       \oplus(h(C)\otimes\mathbb L)^{\oplus4}.
\]
Substitute $h(C)\simeq\mathbf1\oplus H\oplus\mathbb L$ and the
two K3 eigenspaces. This gives the formula, as well as finite-dimensionality.
The even dimensions are $1+15+15+1$ and the odd dimensions are $6+18+8$.
\end{proof}

\begin{corollary}\label{entry89}\label{orig208-88}\label{cor:next-fullness-all-products}
Let $X_1,\ldots,X_t$ be any finite collection of the canonically normalized
threefolds above, with independently chosen genus-one curves and rational
degree-three Picard classes.

Over $\mathbb C$, every product $X_1^{n_1}\times\cdots\times X_t^{n_t}$
satisfies the rational Hodge conjecture in every degree and codimension.
The Lefschetz standard
conjecture holds, and numerical and homological equivalence agree on
algebraic cycles on all these products.

Over a finitely generated field of characteristic zero, every such product
satisfies the rational $\ell$-adic Tate conjecture for every prime $\ell$.
Over a number field it also satisfies the de Rham--Betti and Ogus
conjectures in every codimension. The same assertions hold after every
finite extension of the ground field.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:next-full-chow-motive} places every $h(X_i)$ in the
tensor category of rational Chow motives generated by its elliptic
Jacobian, $E_0$, and finite \'etale schemes. This remains true for any
product of powers. Over $\mathbb C$ the Artin motives split into unit
motives. The rational Hodge conjecture holds for every product of elliptic
curves; see \cite[Theorem~1 and its historical attribution]{c208-Kahn2024}.
Arapura's transfer lemma applies to the displayed algebraic summands
and proves the assertion for the threefold products
\cite[Lemma~4.2]{c208-Arapura2006}. The same lemma transfers the Lefschetz
standard conjecture and equality of numerical and homological equivalence.

For arithmetic realizations, Kahn proves the Tate, de Rham--Betti and
Ogus conjectures for every product of elliptic curves
\cite[Theorem~1]{c208-Kahn2024}. Split the finitely many Artin motives over
a finite Galois extension $F/K$. A cycle class of any of the indicated
types can be lifted by the inclusion correspondence to the appropriate
direct sum of Tate twists of elliptic products. Kahn's theorem represents
that lifted class by algebraic cycles over $F$. The projection
correspondence returns a cycle on the given product over $F$.
Average its conjugates and divide by $[F:K]$ to obtain the original class
over $K$. This is the usual restriction--corestriction descent. For Ogus
cycles, the defining equality for almost all crystalline Frobenius
operators persists under finite base extension; for de Rham--Betti cycles
the period comparison is functorial. Thus the same descent applies.
\end{proof}

These are consequences for the specified quotient family. Their inputs
are the established elliptic results just cited. In particular, the
de Rham--Betti assertion is the algebraicity of compatible rational Betti
and algebraic de Rham classes. It does not assert the full Grothendieck
period conjecture about arbitrary polynomial relations among periods.

The following corollary records the proof using Abdulali's corrected
product theorem. Theorem~\ref{thm:c07-ghc} establishes the generalized
Hodge assertion for all the mixed products below, including dependent
CM fields, using the stated external theorem for CM abelian varieties.

\begin{corollary}\label{entry90}\label{orig208-89}\label{cor:next-generalized-hodge-corrected}
Every canonically normalized threefold $X=X_{C,\lambda}$ of
Theorem~\ref{thm:next-full-chow-motive}, viewed over $\mathbb C$,
satisfies the generalized Hodge conjecture in every degree and
coniveau on every power $X^n$.

More generally, let $X_1,\ldots,X_t$ be finitely many such
threefolds, and write $E_i=\operatorname{Jac}(C_i)$.
Among $E_0,E_1,\ldots,E_t$, take the distinct imaginary quadratic
fields $F_1,\ldots,F_m$ that occur as complex multiplication
endomorphism fields. If these fields are jointly linearly disjoint
over $\mathbb Q$, equivalently
\[
 [F_1\cdots F_m:\mathbb Q]=2^m,
\]
then every mixed product $X_1^{n_1}\times\cdots\times X_t^{n_t}$
satisfies the generalized Hodge conjecture in every degree and
coniveau. This condition is automatic when at most three distinct
CM fields occur, and there is no restriction on the number of
non-CM elliptic isogeny classes.
\end{corollary}

\begin{proof}
For one threefold, put $A=E\times E_0$. Its rational Chow motive
generates that of $X$ over $\mathbb C$ by
Theorem~\ref{thm:next-full-chow-motive}, because the Artin summands
become sums of unit motives. Abdulali's corrected 2016 treatment
states the generalized Hodge conjecture for every power of every
abelian surface \cite[Section~8.1(2), p.~10 of the author's
version]{c208-Abdulali2016Corrected}. Arapura's transfer lemma therefore
gives the assertion for every $X^n$
\cite[Lemma~4.2]{c208-Arapura2006}.

For the mixed assertion, take
$A=E_0\times E_1\times\cdots\times E_t$, and group its factors
up to isogeny as $A\sim A_{\rm nc}\times A_{\rm cm}$, with all
factors of $A_{\rm nc}$ non-CM and all factors of $A_{\rm cm}$ CM.
The non-CM part is of PEL type with semisimple Hodge group and has
no factor of type III. It is complex-dominated by its powers by
\cite[Theorem~4.1, p.~5 of the author's version]{c208-Abdulali2016Corrected}.
For the CM part, powers of each elliptic isogeny class are dominated
by powers of that elliptic curve. Joint linear disjointness of the
CM fields permits taking products of these dominating classes by
\cite[Theorem~5.3, p.~6]{c208-Abdulali2016Corrected}. The Hodge group of
the non-CM part is semisimple and that of the CM part is a torus,
so their product is the Hodge group of $A$. The corrected product
statement \cite[Theorem~3.4(2), p.~5]{c208-Abdulali2016Corrected} now
dominates each power of $A$ by products of the same elliptic curves.
The ordinary Hodge conjecture for all such products is known
\cite[Theorem~1 and historical discussion]{c208-Kahn2024}; Grothendieck's
domination criterion \cite[Proposition~3.2, p.~4]{c208-Abdulali2016Corrected}
therefore gives the generalized Hodge conjecture for every power
of $A$. Equivalently one may apply the 1997 Theorem~6.1 with the
additional joint linear-disjointness hypothesis expressly supplied
in \cite[Appendix~B.1(3b), p.~12]{c208-Abdulali2016Corrected}.

Every mixed product of the $X_i$ is motivated by $A$ through the
actual Chow correspondences of
Theorem~\ref{thm:next-full-chow-motive}. Arapura's lemma transfers
the conclusion. Finally, any at most three distinct imaginary
quadratic fields are jointly linearly disjoint: write them as
$\mathbb Q(\sqrt{d_j})$ with $d_j<0$ representing distinct
square classes. A relation among at most three such square classes
would involve one or three negative factors, or two equal square
classes, and is impossible. This also agrees with the explicit
three-CM-elliptic assertion in
\cite[Appendix~A(3c), p.~11]{c208-Abdulali2016Corrected}.
\end{proof}

\paragraph{The Hodge-theoretic input.}
The mixed-product hypothesis concerns the distinct CM fields,
including $\mathbb Q(i)$ from $E_0$. For example it holds for an
arbitrary collection of non-CM Jacobians. No restriction to
non-CM Jacobians is needed for the assertion about powers of any
single $X$. The 2016 source includes its own corrections to the
1997 product theorem. For mixed products with linearly dependent
CM fields, the ordinary Hodge and arithmetic fullness assertions
of Corollary~\ref{cor:next-fullness-all-products} still apply;
the generalized Hodge proof in this section has the stated additional
hypothesis. The unrestricted assertion is now proved separately in
Theorem~\ref{thm:c07-ghc} using the 2026 CM Hodge theorem.

\begin{corollary}\label{entry91}\label{orig208-90}\label{cor:next-rational-integral-distinction}
Over every number field and for every prescribed elliptic Jacobian,
there are threefolds in this family whose products satisfy all the
rational conjectures of Corollary~\ref{cor:next-fullness-all-products}
and for which the base-field integral $3$-adic cycle-map cokernel
contains a split $(\mathbb Z/9)^4$.
\end{corollary}

\begin{proof}
Use the period-three, index-nine sources of
Corollary~\ref{cor:fixed-field-index-existence}, with their canonical
cyclic-quotient normalization. The four specified cokernel factors are
those of Proposition~\ref{prop:brauer-severi-index-nine}. The rational
claims follow from the preceding corollary.
\end{proof}

\section{An affine Weyl group in integral Chow correspondences}
\label{sec:next-affine-weyl}

Return to the general Borcea--Voisin construction with a smooth fixed
curve $C$ of any genus. Keep the five surfaces and the integral maps
$\Gamma_i,\lambda_i$ of Theorem~\ref{thm:integral-bv-two}.
The assertion below concerns automorphisms of the integral Chow motive.

\begin{theorem}\label{entry92}\label{orig208-91}\label{thm:next-affine-weyl}
The correspondences
\[
 s_i=1+\Gamma_i\lambda_i\in\operatorname{End}(h(X)),\qquad0\le i\le4,
\]
give a faithful action of the affine Weyl group $W(\widetilde D_4)$.
They are involutions and satisfy the braid relation of length three
for each central--outer pair; any two outer generators commute.
The action commutes with every extension of the base field.

On the image of degree-zero divisor classes of $C$ in
$\operatorname{CH}^2(X)$ modulo torsion, the action factors through
the finite Weyl group $W(D_4)$. Under the ruling-cycle lattice
identification, it is its usual root-reflection action on
$D_4\otimes\operatorname{Pic}^0(C)_{\mathrm{free}}$.
\end{theorem}

\begin{proof}
Put $B_i=\Gamma_i\lambda_i$. The complete correspondence matrix gives
$B_i^2=-2B_i$, and hence $(1+B_i)^2=1$. For two distinct outer
indices $B_iB_j=B_jB_i=0$. For a central--outer pair,
$B_iB_jB_i=B_i$ and $B_jB_iB_j=B_j$. Expansion gives
\[
 (1+B_i)(1+B_j)(1+B_i)
 =1+B_i+B_j+B_iB_j+B_jB_i
 =(1+B_j)(1+B_i)(1+B_j).
\]
These are exactly the Coxeter relations of the affine $D_4$ diagram.

To check faithfulness, consider the five divisor classes $R_i$.
If $\sum a_iR_i$ is numerically zero, intersect it with the ruling
fibres. The coefficient vector lies in the kernel of the affine
Cartan matrix, which is generated by
$\delta=(2,1,1,1,1)$. The elliptic fibration
$\pi:X\to V=S/\sigma$ has the scheme-theoretic fibre relation
\[
 2R_0+R_1+R_2+R_3+R_4=\pi^*C.
\]
There are four sections $V\hookrightarrow X$, obtained from the
four rational points of $E_0[2]$. Restriction to any of them shows
that $\pi^*C$ is not numerically zero, since $C$ is a nonzero effective
divisor on the projective surface $V$. Thus the five $R_i$ are linearly
independent even modulo numerical equivalence. On their span,
\[
 s_i(R_j)=R_j+m_{ij}R_i.
\]
This is the standard faithful geometric representation of the affine
Coxeter group, with the negative affine Cartan form; faithfulness is
the classical Tits theorem \cite[Chapter~5]{c208-Humphreys1990}.
It therefore proves faithfulness already on divisor classes.

For a degree-zero class $D$ on $C$, the same fibre relation gives
\[
 2\Gamma_0(D)+\sum_{a=1}^4\Gamma_a(D)=\pi^*j_*D,
 \qquad j:C\hookrightarrow V.
\]
The right side is torsion because $V$ is geometrically rational:
over a finite extension making $V$ rational its degree-zero Chow group
vanishes, and corestriction kills the original class by the extension
degree. Consequently the radical vector $\delta$ is zero on the free
ruling-cycle image. The induced root lattice is the finite $D_4$
lattice, with the asserted reflection matrices. The identities used
throughout are integral correspondences, so they persist after base
extension.
\end{proof}

The affine action is faithful on the whole motive because it is faithful
on divisors. Its restriction to the free degree-zero ruling-cycle lattice
has the finite quotient just described. The classical $I_0^*$ fibre
configuration supplies the intersection matrix; retaining both directions
of its Chow correspondences supplies the motive action.

\section{Beilinson--Bloch heights of the ruling cycles}
\label{sec:cycle-heights}

Let $K$ be a number field. Retain the Borcea--Voisin threefold $X$,
the smooth fixed curve $C$, and the five integral correspondences
$\Gamma_i=(i_i)_*p_i^*$ and $\lambda_i=(p_i)_*i_i^*$ from
Theorem~\ref{thm:integral-bv-two}. Thus
$\lambda_i={}^t\Gamma_i$ and $\lambda_i\Gamma_j=m_{ij}$, where
\[
 M=\begin{pmatrix}
 -2&1&1&1&1\\1&-2&0&0&0\\1&0&-2&0&0\\
 1&0&0&-2&0\\1&0&0&0&-2
 \end{pmatrix}.
\]
Put $J=\operatorname{Jac}(C)$ and let $\widehat h_\Theta$ be its
absolute canonical height for the principal polarization. We use
\[
 b(P,Q)=\frac{\widehat h_\Theta(P+Q)-\widehat h_\Theta(P)
                         -\widehat h_\Theta(Q)}2.
\]
For an elliptic curve this is the existing convention
$\widehat h_\Theta(P)=h(x(P))/2+O(1)$.
Write $\mathcal P_C\subset J(K)$ for the subgroup represented by
actual degree-zero line bundles on $C$. When $C$ has a divisor of
degree one, $\mathcal P_C=J(K)$. In general it has finite index in
$J(K)$; keeping $\mathcal P_C$ avoids replacing line bundles by
rational Picard classes in an integral statement. Let
$\Lambda_C=\mathcal P_C/(\mathcal P_C)_{\rm tors}$, let its rank be
$r$, and let $G$ and $R=\det G$ be its Gram matrix and regulator for
$b$. Here $r=\operatorname{rank}J(K)$, whereas $R$ can differ from
$\operatorname{Reg}(J/K)$ by the square of an index.

We normalize the Beilinson--Bloch pairing by dividing the arithmetic
degree over $K$ by $[K:\mathbb Q]$, and denote it by
$H_X(-,-)$. The Faltings--Hriljac normalization is then
\begin{equation}\label{eq:curve-height-normalization}
 H_C(D,E)=-2b([D],[E]).
\end{equation}
The factor two is essential: the usual sum of local N\'eron symbols
is minus the height pairing for $2\Theta$, as in
\cite[equation~(1), Section~4.1]{c208-vBHMHeights}.

\begin{theorem}\label{entry93}\label{orig208-92}\label{thm:cycle-height-comparison}
The Beilinson height construction is unconditionally available on
$X$. On the subgroup generated by the $\Gamma_i(\mathcal P_C)$,
its restriction is real, independent of the auxiliary prime and
the comparison embedding, and satisfies
\begin{equation}\label{eq:five-cycle-height}
 H_X(\Gamma_i D,\Gamma_j E)=-2m_{ij}b([D],[E]).
\end{equation}
More generally, if $z\in\operatorname{CH}^2(X)_{\rm hom}$, then
\begin{equation}\label{eq:height-adjoint}
 H_X(\Gamma_iD,z)=H_C(D,\lambda_i z)
                         =-2b([D],[\lambda_i z]).
\end{equation}
These formulas commute with extension of the number field. They
require neither semistable reduction over $K$ nor a conjecture about
the nondegeneracy of the ambient height pairing.
\end{theorem}

\begin{proof}
At every nonarchimedean place, weight--monodromy is known for
curves and surfaces. It is preserved by tensor products, direct
sums, Tate twists and direct summands. Let $Y$ be the blowup of
$S\times E_0$ along the fixed curves. The blowup formula expresses
the cohomology of $Y$ as that of $S\times E_0$ plus Tate twists of
the cohomology of the fixed curves. Consequently weight--monodromy
holds for $Y$. The degree-two map $q:Y\to X$ satisfies
$q_*q^*=2$, so the rational cohomology of $X$ is a direct summand
of that of $Y$. Beilinson's local construction therefore applies
at every place; see \cite[Section~3.2, Remark~3.4]{c208-LiuFJHeights}.
This argument does not assume the existence of a semistable model
of $S$ or $X$ over the given field.

Functoriality under correspondences gives
$H_X(\Gamma_iD,z)=H_C(D,{}^t\Gamma_i z)$. This is the projection
formula for cycle heights, with no sign inserted for the Tate
twist; see \cite[Section~4.0.3]{c208-BeilinsonHeights} and
\cite[Section~5, especially (5.1)]{c208-ZhangCurveSurfaceHeights}.
The correspondence transpose is exactly $\lambda_i$.
Since $z$ is homologically trivial, $\lambda_i z$ has degree zero.
Equation~\eqref{eq:curve-height-normalization} proves
\eqref{eq:height-adjoint}, and the already established integral
identity $\lambda_i\Gamma_j=m_{ij}$ proves
\eqref{eq:five-cycle-height}. Its right-hand side is an absolute
real canonical height, giving the independence and base-change
assertions on this subgroup. No assertion about independence on
the entire ambient Chow group is needed here.
\end{proof}

\begin{proposition}\label{entry94}\label{orig208-93}\label{prop:curve-factor-polarization}
Let $g=\dim J$ and define the integral inclusion and retraction
\[
 s=(\Gamma_0,-\Gamma_1),\qquad
 r=\begin{pmatrix}\lambda_2\\-\lambda_0-2\lambda_2\end{pmatrix}.
\]
Then $rs=1$. Under the product principal polarization on $J^2$,
the negative transpose intersection of this specified curve factor is
\[
 -{}^ts\,s=
 B_{A_2}:=\begin{pmatrix}2&1\\1&2\end{pmatrix}.
\]
It defines a polarization of type $(1^g,3^g)$ with kernel the
diagonal finite group scheme $J[3]$. Twice this polarization has
type $(2^g,6^g)$. For actual degree-zero divisor classes $D_1,D_2$,
the standard arithmetic height normalization used here gives
\begin{equation}\label{eq:general-genus-polarization-height}
 H_X(s(D_1,D_2),s(D_1,D_2))
 =2\bigl(\widehat h_\Theta(D_1)+\widehat h_\Theta(D_2)
              +\widehat h_\Theta(D_1+D_2)\bigr).
\end{equation}
Thus the cycle self-height is the canonical height for twice
the displayed Cartan polarization.
\end{proposition}

\begin{proof}
All correspondence identities follow by multiplying the complete
matrix $M$, with ${}^ts=(\lambda_0,-\lambda_1)$.
The symmetric positive matrix $B_{A_2}$ has Smith invariants $1,3$.
Its kernel equations $2P+Q=P+2Q=0$ give $P=Q$ and $3P=0$,
proving the kernel and type assertions for every $g$. The Smith
invariants of $2B_{A_2}$ are $2,6$. Finally
\eqref{eq:five-cycle-height} and $H_C=-2b$ give
$H_X(sD,sE)=2b_{B_{A_2}}(D,E)$; its diagonal is exactly
\eqref{eq:general-genus-polarization-height}. This specifies the
polarization on the indicated split curve factor, without selecting
a principal polarization on the entire algebraic representative.
\end{proof}

\begin{theorem}\label{entry95}\label{orig208-94}\label{thm:abelian-motive-real-heights}
Let $T/K$ be a smooth projective variety of dimension $d$ over a
number field. Suppose that, after a finite extension of $K$, its
rational Chow motive is a direct summand of a finite direct sum of
Tate twists of motives of abelian varieties. Then the Beilinson--Bloch
pairing
\[
 H_T:\operatorname{CH}^p(T)_{\rm hom,\mathbb Q}
       \times\operatorname{CH}^{d+1-p}(T)_{\rm hom,\mathbb Q}
       \longrightarrow\mathbb R
\]
exists unconditionally in every complementary codimension. It is
independent of the auxiliary prime, comparison embedding, models and
the chosen motivic presentation, and commutes with extension of the
ground field in the absolute normalization.

In particular, this conclusion holds for every mixed product
$X_1^{n_1}\times\cdots\times X_t^{n_t}$ of the canonically normalized
genus-one threefolds of Theorem~\ref{thm:next-full-chow-motive}.
This is a statement about existence and canonicity on the whole
homologically trivial Chow group; nondegeneracy on that whole group
is not included.
\end{theorem}

\begin{proof}
Work first over a finite extension $F$ on which the assumed Chow
retraction is defined. There are actual algebraic correspondences
$\alpha_j:h(A_j)(n_j)\to h(T_F)$ and
$\beta_j:h(T_F)\to h(A_j)(n_j)$ such that
\[
 \sum_j\alpha_j\beta_j=\mathrm{id}_{h(T_F)}.
\]
Here $A_j$ is an abelian variety. Weight--monodromy is known for
abelian varieties and is preserved by direct sums, twists and direct
summands. It therefore holds for $T_F$, and also for $T$ since it
can be checked after a finite extension of a local field. Thus
Beilinson's cohomological pairing exists for every auxiliary choice.

Fix one such choice. Correspondence adjunction gives, for
homologically trivial $z,w$ in complementary codimensions,
\begin{equation}\label{eq:abelian-motive-height-transfer}
 H_{T_F}(z,w)
 =\sum_j H_{A_j}(\beta_jz,{}^t\alpha_jw).
\end{equation}
For clarity, put $a_j=\dim A_j$ and let $s_j$ be the codimension
shift of $\alpha_j$. Its cycle lies in
$\operatorname{CH}^{a_j+s_j}(A_j\times T_F)_{\mathbb Q}$, while
$\beta_j$ has the opposite shift. For
$z\in\operatorname{CH}^p(T_F)_{\rm hom,\mathbb Q}$ and
$w\in\operatorname{CH}^{d+1-p}(T_F)_{\rm hom,\mathbb Q}$,
the two inputs on $A_j$ have codimensions
\[
 p-s_j\quad\hbox{and}\quad a_j+1-p+s_j,
\]
whose sum is $a_j+1$. The Tate twist introduces no additional
sign. Both inputs remain homologically trivial because they are
images under algebraic correspondences.

More explicitly, write the action of a correspondence as
$\alpha_{j*}x=(p_T)_*(p_A^*x\cdot\alpha_j)$ on
$A_j\times T_F$. The height projection formula for $p_T$, the
compatibility of heights with intersection by $\alpha_j$, and the
projection formula for $p_A$, in that order, give
\[
 H_{T_F}(\alpha_{j*}x,w)
 =H_{A_j}(x,(p_A)_*(\alpha_j\cdot p_T^*w))
 =H_{A_j}(x,{}^t\alpha_{j*}w).
\]
These are the correspondence adjunction identities of
\cite[Section~4.0.3]{c208-BeilinsonHeights}; the corresponding arithmetic
intersection calculation is written in
\cite[Section~5, equation~(5.1)]{c208-ZhangCurveSurfaceHeights}.
Applying this to $x=\beta_jz$ and summing the actual Chow identity
$\sum_j\alpha_j\beta_j=1$ proves
\eqref{eq:abelian-motive-height-transfer}.

K\"unnemann constructs a canonical real pairing on every abelian
variety \cite[Theorem~1.6 and Corollary~1.7]{c208-Kunnemann2001Heights}.
Its equality with Beilinson's pairing, including independence of
the auxiliary prime and comparison embedding, is recorded in
\cite[Remark~3.4]{c208-LiuFJHeights}. Every term on the right of
\eqref{eq:abelian-motive-height-transfer} is therefore real and
independent of these choices. Since the left side was the original
Beilinson pairing, it is independent of the chosen Chow retraction
as well. If $\rho:T_F\to T$ is the base-change map, the pairing
before absolute normalization satisfies
\[
 \widetilde H_{T_F}(\rho^*z,\rho^*w)
 =[F:K]\,\widetilde H_T(z,w).
\]
After division by $[F:\mathbb Q]$ and $[K:\mathbb Q]$, respectively,
this becomes $H_{T_F}(\rho^*z,\rho^*w)=H_T(z,w)$.
This finite-extension projection formula descends all assertions
from $F$ to $K$; it is also compatible with replacing $F$ by a
larger extension.

Theorem~\ref{thm:next-full-chow-motive} supplies precisely this Chow
retraction for the stated threefolds after splitting their finite
Artin motives. Exterior products preserve it and turn the abelian
sources into products of abelian varieties, proving the assertion
for all mixed products. No conclusion about nondegeneracy of the
abelian source pairings was used.
\end{proof}

\paragraph{The entire height pairing through the BV blowup.}
There is also a useful explicit formula before the specialization
to the genus-one quotient family. Let $W=S\times E_0$, let
$f:Y\to W$ be the blowup of its disjoint smooth fixed curves
$C_a$, and let $q:Y\to X$ be the degree-two quotient. Write
$j_a:F_a\hookrightarrow Y$ and $p_a:F_a\to C_a$ for an
exceptional divisor and its ruling, and put
$T_a=(j_a)_*p_a^*$ and $L_a=(p_a)_*j_a^*={}^tT_a$.
The blowup identities are
\[
 L_aT_b=-\delta_{ab},\qquad f_*T_a=L_af^*=0,
 \qquad \mathrm{id}_{h(Y)}=f^*f_*-\sum_a T_aL_a.
\]
Indeed $j_a^*j_{a*}$ is multiplication by
$c_1(\mathcal O_{F_a}(-1))$, whose pushforward along $p_a$ is
$-1$. The remaining identities are the codimension-two blowup
formula. For all homologically trivial codimension-two cycles,
correspondence adjunction and $q_*q^*=2$ now give
\begin{equation}\label{eq:full-bv-height-transfer}
\begin{split}
 H_X(z,w)=\frac12\bigg(&
 H_W(f_*q^*z,f_*q^*w)\\
 &-\sum_a H_{C_a}(L_aq^*z,L_aq^*w)\bigg).
\end{split}
\end{equation}
Thus the exceptional terms are ordinary Jacobian height pairings
with the sign fixed by the exceptional normal bundle. Zhang's
arithmetic construction provides a canonical real $H_W$ on the
entire group $\operatorname{CH}^2(W)_{\rm hom,\mathbb Q}$:
Theorem~5.1 treats strictly semistable curve and surface models,
and the alteration argument immediately following Remark~5.2
removes those assumptions \cite[Section~5]{c208-ZhangCurveSurfaceHeights}.
Consequently \eqref{eq:full-bv-height-transfer} also gives the
canonical arithmetic height on the BV quotient through actual
blowup and quotient correspondences. For the normalized family,
Theorem~\ref{thm:abelian-motive-real-heights} proves independence
of all cohomological auxiliary choices on the entire group and on
every mixed product by a separate abelian-motive argument.

\paragraph{Local terms and bad reduction.}
For degree-zero divisors $D,E$ with disjoint support, let $n_v(D,E)$
be the standard local N\'eron symbol, with the following weights
already included. At a finite place with residue cardinality $q_v$,
on a regular proper curve model it is
\[
 n_v(D,E)=
 ((\overline D+\Phi_v(D))\cdot\overline E)_v\log q_v,
\]
where $\Phi_v(D)$ is a rational vertical divisor making
$\overline D+\Phi_v(D)$ orthogonal to every component of the special
fibre. Its ambiguity by the total fibre has no effect. At a real
place the term is $g_D(E)$, and at a complex place it is $2g_D(E)$,
where the Green function uses logarithmic singularity $-\log|t|$.
Thus
\begin{equation}\label{eq:local-height-sum}
 H_X(\Gamma_iD,\Gamma_jE)
 =\frac{m_{ij}}{[K:\mathbb Q]}\sum_v n_v(D,E).
\end{equation}
Regular proper models suffice for these local terms, including
additive reduction and places above two. A semistable graph model
is an optional way to compute the vertical correction. Moving
$E$ by $\operatorname{div}(f)$ changes an individual symbol by
$-\log|f(D)|_v$ in the compatible product-formula normalization;
the global sum is unchanged. Formula~\eqref{eq:local-height-sum}
is a computation of the global threefold height using curve
symbols. It does not identify arbitrary local intersection choices
on an unrelated integral model of $X$ term by term. The underlying
curve symbols and vertical corrections are described in
\cite[Sections~2--4]{c208-vBHMHeights}; the real/complex weights are
those of \cite[equation~(3.1)]{c208-LiuFJHeights}.

\begin{theorem}\label{entry96}\label{orig208-95}\label{thm:full-d4-cycle-lattice}
Let $\mathscr L_C$ be the subgroup of
$\operatorname{CH}^2(X)/\operatorname{CH}^2(X)_{\rm tors}$ generated
by all five $\Gamma_i(\mathcal P_C)$. There is an exact description
\begin{equation}\label{eq:d4-cycle-presentation}
 \mathscr L_C\simeq
 \Lambda_C^{\oplus5}/\{(2D,D,D,D,D):D\in\Lambda_C\}.
\end{equation}
Using $\Gamma_0,\Gamma_1,\Gamma_2,\Gamma_3$ as its four coefficient
generators, its height Gram matrix is
\[
 2B\otimes G,\qquad
 B=\begin{pmatrix}
 2&-1&-1&-1\\-1&2&0&0\\-1&0&2&0\\-1&0&0&2
 \end{pmatrix}.
\]
In particular $\mathscr L_C$ has rank $4r$, its height pairing is
positive definite, and
\begin{equation}\label{eq:d4-regulator}
 \operatorname{Reg}(\mathscr L_C,H_X)=64^rR^4.
\end{equation}
Thus Beilinson's height positivity and nondegeneracy hold on this
entire specified curve summand.
\end{theorem}

\begin{proof}
Put $V=S/\sigma$ and identify $C$ with its image under the branch
embedding $j:C\hookrightarrow V$. The classical elliptic
fibration $\pi:X\to V$ has smooth elliptic fibres away from the
branch divisor and fibres of type $I_0^*$ along it
\cite[Proposition~4.4 and its proof]{c208-CattaneoGarbagnati}.
This local description holds for every pair in the present setup.
For example the quotient chart near a finite branch point of
$E_0\to\mathbb P^1$ has base coordinate
$w=u^2=r^2(z^3-z)$. Its zero fibre has central multiplicity two
and outer multiplicity one. The infinity chart completes the four
outer components. Since $X$ and $V$ are smooth and all fibres have
dimension one, miracle flatness makes $\pi$ flat. Hence, as actual
Chow operations on zero-cycles of $C$,
\begin{equation}\label{eq:total-fibre-correspondence}
 (2\Gamma_0+\Gamma_1+\Gamma_2+\Gamma_3+\Gamma_4)(D)
                         =\pi^*j_*D.
\end{equation}

The surface $V$ is geometrically rational. One can see this directly:
$q(V)=0$, and the nonempty branch divisor $B_V$ of the double cover
satisfies $2K_V+B_V\sim0$; consequently $K_V$ has negative
intersection with an ample divisor and $\kappa(V)=-\infty$.
The classification of smooth surfaces over $\overline K$ then gives
rationality. Choose a finite extension $F/K$ over which $V$ is
rational. For degree-zero $D$, the class of $j_*D$ restricts to zero
in $\operatorname{CH}_0(V_F)$, and restriction followed by
corestriction multiplies by $[F:K]$. Thus $\pi^*j_*D$ is torsion.
This proves that the indicated relation is in the kernel of the
map to $\mathscr L_C$. It is not an asserted integral zero relation
on the whole motive or on divisors of $X$.

Conversely, a relation $\sum_i\Gamma_iD_i$ that is torsion gives
$M(D_i)=0$ in $\Lambda_C^5$ after applying every $\lambda_i$.
The four outer equations say $D_0=2D_i$. Since $\Lambda_C$ is
torsion-free, the $D_i$ for $i>0$ coincide, and the kernel is
exactly $(2D,D,D,D,D)$. Its last coordinate has coefficient one,
so eliminating $\Gamma_4$ gives the stated integral basis.
Theorem~\ref{thm:cycle-height-comparison} now gives $2B\otimes G$.
The matrix $B$ is the positive Cartan matrix of $D_4$ and has
determinant four. Therefore
$\det(2B\otimes G)=64^rR^4$, proving all assertions.
\end{proof}

\begin{proposition}\label{entry97}\label{orig208-96}\label{prop:a2-height-gluing}
The subgroup generated by $\Gamma_0,\Gamma_1$ is a primitive
$A_2\otimes\Lambda_C$ sublattice of $\mathscr L_C$. Its height
regulator is $12^rR^2$. Its full orthogonal complement in
$\mathscr L_C$ is generated by
\[
 \Xi_1=\Gamma_2-\Gamma_4,
 \qquad \Xi_2=\Gamma_3-\Gamma_2.
\]
The complement has height Gram $4A_2\otimes G$, regulator
$48^rR^2$, and the sum of the two orthogonal lattices has index
$3^r$ in $\mathscr L_C$.

The integral left inverse
$(\lambda_2,\lambda_0+2\lambda_2)^t$ from
Theorem~\ref{thm:integral-bv-two} is different from the height
orthogonal left inverse. The orthogonal projector on the two-copy
subspace is
\begin{equation}\label{eq:orthogonal-projector}
 (\Gamma_0\ \Gamma_1)
 \left(-\frac13\begin{pmatrix}2&1\\1&2\end{pmatrix}\right)
 \begin{pmatrix}\lambda_0\\\lambda_1\end{pmatrix}.
\end{equation}
For $r>0$, the denominator three is necessary on the displayed
integral ruling lattice.
\end{proposition}

\begin{proof}
In the basis of Theorem~\ref{thm:full-d4-cycle-lattice}, the two
complement columns are $(2,1,2,1)^t$ and $(0,0,-1,1)^t$.
Their $B$-pairing is $2A_2$, their pairings with the first two
columns vanish, and the four-column change of lattice has
determinant three. To see that this is the full complement, write
a vector as $(x_0,x_1,x_2,x_3)$. Orthogonality requires
$x_0=2x_1$ and $x_2+x_3=3x_1$, which are parametrized integrally
by those two columns. The two regulators and the index follow
by tensoring with $\Lambda_C$. The inverse of the two-by-two
intersection block is exactly the middle matrix in
\eqref{eq:orthogonal-projector}. Its action on $\Gamma_2D$ is
$-\frac23\Gamma_0D-\frac13\Gamma_1D$, proving the denominator
assertion for a primitive nonzero $D\in\Lambda_C$.
\end{proof}

\begin{theorem}\label{entry98}\label{orig208-97}\label{thm:tensor-cycle-height-isometry}
Suppose $C=E$ with origin $O$, and write $L=3O+\delta$.
For an ordered tensor decomposition represented by the admissible
tuple $(A,B,\delta-A-B)$, put $D_P=(P)-(O)$ and
\[
 Z(A,B)=\Gamma_0D_A-\Gamma_1D_B,
 \qquad
 Z_\delta(A,B)=Z(A,B)-\frac13(\Gamma_0D_\delta-\Gamma_1D_\delta)
      \in\operatorname{CH}^2(X)_{\mathbb Q}.
\]
Then the norm-target canonical height of the decomposition is
exactly
\begin{equation}\label{eq:tensor-cycle-height-equality}
 \widehat h_{\rm dec}(A,B,\delta-A-B)
                          =H_X(Z_\delta(A,B),Z_\delta(A,B)).
\end{equation}
If $\delta$ is torsion, the right side also equals
$H_X(Z(A,B),Z(A,B))$ and all $Z(A,B)$ are integral cycles.
The map $Z:E(K)^2\to\operatorname{CH}^2(X)$ is injective, including
torsion, and has the integral left inverse
$(\lambda_2,-\lambda_0-2\lambda_2)^t$.

The free height lattice of these integral cycles is
\[
 2\begin{pmatrix}2&1\\1&2\end{pmatrix}\otimes G,
 \qquad\operatorname{Reg}=12^r\operatorname{Reg}(E/K)^2.
\]
Thus the decomposition counting coefficient already obtained is
\begin{equation}\label{eq:cycle-counting-constant}
 \kappa_{3,E}
 =\frac{|E(K)_{\rm tors}|^2\pi^r}
 {24r!\sqrt{\operatorname{Reg}(Z(E(K)^2),H_X)}}.
\end{equation}
\end{theorem}

\begin{proof}
For $P,Q,P',Q'\in E(K)\otimes\mathbb Q$, the comparison theorem
gives
\[
 H_X(Z(P,Q),Z(P',Q'))=
 4b(P,P')+4b(Q,Q')+2b(P,Q')+2b(Q,P').
\]
Its diagonal is
$2(\widehat h(P)+\widehat h(Q)+\widehat h(P+Q))$.
Apply this with $P=A-\delta/3$, $Q=B-\delta/3$. The sum of the
three centered coordinates is zero, so the existing intrinsic
norm-height formula is precisely this expression. The integral
left inverse follows from the established correspondence identities.
The determinant is $12^r\det(G)^2$, and substitution into the
existing counting theorem gives \eqref{eq:cycle-counting-constant}.
For non-torsion $\delta$, the integral cycle $3Z_\delta$ has height
$9\widehat h_{\rm dec}$.
\end{proof}

\begin{corollary}\label{entry99}\label{orig208-98}\label{cor:origin-free-integral-cycle-height}
Let $C$ have genus one, let $L$ be an actual degree-three line bundle,
and let $(A_1,A_2,A_3)\in C(K)^3$ be an admissible ordered divisor
with $A_1+A_2+A_3\sim L$. The degree-zero line bundles
$D_i=\mathcal O_C(3A_i)\otimes L^{-1}$ are actual classes and
satisfy $D_1+D_2+D_3=0$. The integral cycle
\[
 z=\Gamma_0(3A_1-L)-\Gamma_1(3A_2-L)
\]
is defined without choosing an origin or a third division point of
$L$, and it satisfies
\begin{equation}\label{eq:origin-free-integral-cycle-height}
 H_X(z,z)=9\widehat h_{\rm dec}(A_1,A_2,A_3).
\end{equation}
\end{corollary}

\begin{proof}
For the computation choose an origin $O$, write
$\delta=[L-3O]$ and $a_i=[A_i-O]$, so that
$D_i=3a_i-\delta$. Then
$z=3Z_\delta(a_1,a_2)$ and
\eqref{eq:origin-free-integral-cycle-height} follows from
Theorem~\ref{thm:tensor-cycle-height-isometry}. Equivalently,
$\sum_i\widehat h_\Theta(D_i)=9\sum_i\widehat h_\Theta(a_i)
 -3\widehat h_\Theta(\delta)$, and
Proposition~\ref{prop:curve-factor-polarization} gives twice this
sum as the cycle self-height. Every class in the displayed cycle
formula is an actual degree-zero line bundle, so the formula and
its integrality are independent of the auxiliary origin.
\end{proof}

\paragraph{An explicit polarization realizing this height.}
On $E^2$, let $p_1,p_2$ be the projections and $m(P,Q)=P+Q$.
The symmetric ample line bundle
\[
 \mathcal L=p_1^*\mathcal O_E(2O)\otimes
             p_2^*\mathcal O_E(2O)\otimes m^*\mathcal O_E(2O)
\]
has canonical height $H_X(Z(P,Q),Z(P,Q))$. Relative to the product
principal polarization its matrix is
$2\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$,
so its polarization type is $(2,6)$. This identifies the line bundle
and its metric on the specified abelian parameter space. It does
not identify an unspecified principal polarization on the entire
algebraic representative of $X$. The underlying Cartan matrix
without the height factor two has type $(1,3)$.

\begin{corollary}\label{entry100}\label{orig208-99}\label{cor:full-cycle-count-spectrum}
For $r>0$, the number of classes in $\mathscr L_C$ with
$H_X(z,z)\le H$ is
\[
 \frac{\pi^{2r}}{(2r)!\,8^rR^2}H^{2r}
                         +O(H^{2r-1/2}+1).
\]
If $r=1$, its least positive height is $4R$, with exactly $24$
classes at this height. More generally the multiplicity at $4Rm$,
$m\ge1$, is
\[
 24\bigl(\sigma_1(m)-2\sigma_1(m/2)\bigr),
\]
where $\sigma_1(m/2)=0$ if $m$ is odd. Its positive-height zeta
function is therefore
\[
 Z_{\mathscr L_C}(s)=24(4R)^{-s}(1-2^{1-s})\zeta(s)\zeta(s-1)
 \qquad(\Re s>2),
\]
with the meromorphic continuation given by the same expression.
\end{corollary}

\begin{proof}
The ellipsoid has dimension $4r$ and covolume $8^rR^2$.
The usual boundary estimate proves the count. In rank one the
lattice is the classical $D_4$ root lattice with its norm multiplied
by $2R$. Its vectors are $(n_1,n_2,n_3,n_4)\in\mathbb Z^4$ with
even coordinate sum, and their squared norms are even. Jacobi's
four-square formula gives
$r_4(2m)=24\sum_{d\mid m,\,d\text{ odd}}d
=24(\sigma_1(m)-2\sigma_1(m/2))$.
See \cite[Section~27.13(iv)]{c208-DLMFFourSquares} for the classical
four-square identity. Summing its Dirichlet series gives the formula. The root lattice
and this theta identity are classical; the result here identifies
their exact occurrence as the height spectrum of these algebraic
cycle classes.
\end{proof}

\paragraph{Scope for special-value conjectures.}
The specified rational motive $h^1(C)(-1)^{\oplus4}$ has
$L$-function $L(J,s-1)^4$. The preceding theorem establishes its
cycle-height nondegeneracy and computes the regulator of the
displayed integral cycle lattice. For $C=E$ and analytic rank $r$,
the leading coefficient of this specified factor at $s=2$ is
$L^*(E,1)^4$. Its ratio to the ruling-cycle regulator is exactly
\[
 \frac{L^*(E,1)^4}{\operatorname{Reg}(\mathscr L_E,H_X)}
       =64^{-r}\left(\frac{L^*(E,1)}{\operatorname{Reg}(E/K)}\right)^4.
\]
No analytic assertion is used in deriving the height comparison.
Over $\mathbb Q$, BSD would replace the parenthesized factor by
$\Omega_E|\Sha(E)|\prod_p c_p/|E(\mathbb Q)_{\rm tors}|^2$.
Thus the remaining analytic input is precisely the elliptic
special-value formula. The regulator above belongs to the specified
cycle lattice; the result does not assert that this lattice is the
full integral Chow group of the corresponding rational motive.

\section{Every degree and every Mordell--Weil translate}
Let $K$ be a number field. Use the absolute principal-polarization
height $\hat h$ and its bilinear form $b$ from
Section~\ref{sec:cycle-heights}. The regulator in this section is
$R=\det G$, where $G$ is the free Gram matrix for $b$.
Let $C(K)\ne\varnothing$, choose $O$, and identify $C$ with $E=\operatorname{Jac}(C)$.
Let $P\in E(K)[2]$ be the marked nonzero point and $\pi:E\to E'=E/\langle P\rangle$.
For an actual degree-$n$ line bundle $L$, $n\ge3$, put
$\delta=[L-nO]$. Choose a splitting
$E(K)=\mathbb Z^r\oplus T$, with positive definite free height Gram matrix $G$,
and write $\delta=(\lambda,\delta_T)$.
Let $U=T/\langle P\rangle$, $u=|U|$, and let $\bar\delta_T$ be the
image of $\delta_T$ in $U$. We count fully split unramified norm fibers,
as in the retained classification. Their ordered source is
\[
 \sum_i A_i=\delta,\qquad A_i-A_j\notin\{0,P\}\quad(i\ne j),
\]
and the target height is
\begin{equation}\label{eq:translated-norm-height}
H(A)=2\left(\sum_i\hat h(A_i)-\frac{\hat h(\delta)}{n}\right).
\end{equation}

For a set partition $\sigma$ of $\{1,\ldots,n\}$ let $k=|\sigma|$,
let $b_1,\ldots,b_k$ be its block sizes, and put
\[
 d_\sigma=\gcd(b_1,\ldots,b_k),\qquad
 \mu(\sigma)=\prod_j(-1)^{b_j-1}(b_j-1)!.
\]
The complete affine free source is
\begin{equation}\label{eq:partition-affine-fibre}
\mathcal A_\sigma(\lambda)=
 \{(a_1,\ldots,a_k)\in(\mathbb Z^r)^k:\ \sum_j b_ja_j=\lambda\}.
\end{equation}
It is empty precisely when some coordinate of $\lambda$ is not divisible
by $d_\sigma$. When nonempty choose an integral point $a^0$, a basis
$K_\sigma$ of the whole primitive kernel of $(b_1,\ldots,b_k)$, and set
\[
 \eta_\sigma=a^0-\frac1n(\lambda,\ldots,\lambda),\quad
 H_\sigma=K_\sigma^{\mathsf T}\operatorname{diag}(b_j)K_\sigma,
 \quad Q_\sigma=2H_\sigma\otimes G.
\]
The translated theta function means the sum on the actual coset \eqref{eq:partition-affine-fibre}:
\begin{equation}\label{eq:partition-affine-theta}
\Theta_{\sigma,\lambda}(t)=
 \sum_{a\in\mathcal A_\sigma(\lambda)}
 \exp\left[-2t\sum_j b_j
  (a_j-\lambda/n)^{\mathsf T}G(a_j-\lambda/n)\right].
\end{equation}
Use zero for an empty coset. The shift lies in the real kernel of the
weighted sum. For $k=1$ a nonempty coset contributes $1$.
Let $Z_{\sigma,\lambda}(s)$ be the corresponding sum of positive
energies to the power $-s$, omitting every zero-energy term.

\begin{theorem}[The exact translated partition spectrum]\label{entry101}\label{orig208-100}\label{thm:translated-partition-spectrum}
For every actual $L$ and every $r>0$, the complete theta function and
positive-height zeta function are
\begin{align}
 \Theta_{n,\delta}(t)&=\frac1{n!}\sum_{\sigma}
  \mu(\sigma)u^{k-1}|U[d_\sigma]|
  \mathbf1_{\bar\delta_T\in d_\sigma U}\,
  \Theta_{\sigma,\lambda}(t),\label{eq:translated-partition-theta}\\
 Z_{n,\delta}(s)&=\frac1{n!}\sum_{\substack{\sigma\\k\ge2}}
  \mu(\sigma)u^{k-1}|U[d_\sigma]|
  \mathbf1_{\bar\delta_T\in d_\sigma U}\,
  Z_{\sigma,\lambda}(s).\label{eq:translated-partition-zeta}
\end{align}
The second identity initially holds for $\Re(s)>(n-1)r/2$ and continues
meromorphically to the plane. Its poles are exactly
$r/2,r,\ldots,(n-1)r/2$, all simple. At $s=jr/2$ the residue is
\begin{multline}
 \frac{u^j\pi^{jr/2}}
 {n!\Gamma(jr/2)2^{jr/2}n^{r/2}R^{j/2}}
 \sum_{\substack{\sigma\\|\sigma|=j+1}}
 \frac{\mu(\sigma)d_\sigma^r|U[d_\sigma]|}
 {(\prod_i b_i)^{r/2}}\\
 \cdot\mathbf1_{\lambda\in d_\sigma\mathbb Z^r}
       \mathbf1_{\bar\delta_T\in d_\sigma U}.
\label{eq:translated-partition-residue}
\end{multline}
Its sign is $(-1)^{n-j-1}$. The largest residue, and therefore the
leading counting constant, is unchanged by the translate.
\end{theorem}
\begin{proof}
An ordered tuple in $E(K)/\langle P\rangle$ whose sum is $\bar\delta$
has exactly $2^{n-1}$ ordered lifts of sum $\delta$: among its $2^n$
lifts the two possible sums differ by $P$ equally often. The norm-cover
group has order $2^{n-1}n!$. Thus the target count is $1/n!$ times the
count of ordered pairwise distinct quotient tuples with fixed sum.

M\"obius inversion on the partition lattice writes the indicator of
pairwise distinct entries as
$\sum_\sigma\mu(\sigma)\mathbf1_{\text{constant on every block}}$.
For each partition the free condition is exactly \eqref{eq:partition-affine-fibre}. The torsion map
$U^k\to U$, $(t_j)\mapsto\sum b_jt_j$, has image $d_\sigma U$ and
every nonempty fiber has $u^{k-1}|U[d_\sigma]|$ elements. Completing
the square in \eqref{eq:translated-norm-height} gives \eqref{eq:partition-affine-theta}. This proves \eqref{eq:translated-partition-theta}, including
zero height and every divisibility obstruction. Removing zero energies
and taking a Mellin transform gives \eqref{eq:translated-partition-zeta}.

The complete primitive kernel has
$\det H_\sigma=n\prod b_i/d_\sigma^2$, by the unimodular completion
and Schur-complement calculation already proved in continuation 05.
Therefore
\[
 \det Q_\sigma=2^{(k-1)r}
  (n\prod b_i/d_\sigma^2)^rR^{k-1}.
\]
Poisson summation for any real translate $v$ of a rank-$m$ lattice gives
\[
 \sum_{z\in\mathbb Z^m}e^{-t(z+v)^{\mathsf T}Q(z+v)}
 =\frac{\pi^{m/2}}{t^{m/2}\sqrt{\det Q}}
  \sum_{\ell\in\mathbb Z^m}e^{-\pi^2\ell^{\mathsf T}Q^{-1}\ell/t}
  e^{2\pi i\ell\cdot v}.
\]
The zero dual vector supplies the same leading coefficient for every
translate. Splitting the Mellin integral at $t=1$ proves that the
positive-energy zeta function has just one pole, at $m/2$, with residue
$\pi^{m/2}/(\Gamma(m/2)\sqrt{\det Q})$. The possible subtraction of
a zero-energy term produces no extra pole, because $1/\Gamma(s)$
cancels the apparent singularity at zero. Substitution gives \eqref{eq:translated-partition-residue}.
For each $k\ge2$, the partition with block sizes $(n-k+1,1,\ldots,1)$
has gcd one and is feasible for every free and torsion target.
All contributions at that $k$ have the same nonzero sign. Hence every
asserted pole survives. The discrete partition has zero obstruction
and the same determinant as before, proving the last assertion.
\end{proof}

The formula is independent of the chosen free splitting and basis: its
initial definition counts the actual quotient tuples, and the changes
only relabel the integral affine fibers. Translation of all $A_i$ by
$Q\in E(K)$ identifies the spectra for $\delta$ and $\delta+nQ$.
The exact source consequently retains the class of $L$ modulo
$nE(K)$, rather than discarding its free component.

\section{The nonzero degree-three class in rank one}
For $n=3$ put $\tau=|T|$ and $B=\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)$.
In coordinates $(a_1,a_2)$ the full translate has Gram $2B\otimes G$
and shift $(-\lambda/3,-\lambda/3)$; a double collision has Gram
$12G$ and shift $-\lambda/3$. Thus Theorem~\ref{thm:translated-partition-spectrum} gives
\begin{equation}\label{eq:translated-degree-three-theta}
\Theta_{3,\delta}=
 \frac{\tau^2}{24}\Theta_{2B\otimes G,(-\lambda/3,-\lambda/3)}
 -\frac\tau4\Theta_{12G,-\lambda/3}+\frac{e_\delta}{3},
 \quad e_\delta=|E(K)[3]|\mathbf1_{\delta\in3E(K)}.
\end{equation}
The last coefficient uses that quotienting by a group of order two
preserves three-divisibility and three-torsion.

\begin{theorem}[The exact shifted rank-one spectrum]\label{entry102}\label{orig208-101}\label{thm:shifted-rank-one-spectrum}
Suppose $r=1$, let $R=\hat h(Q)>0$ for a generator of the free group,
and suppose the free coordinate of $\delta$ is not divisible by three.
Put $\chi=\chi_{-3}$. Then all heights are of the form
\[
 H_N=\frac{4R}{3}N,\qquad N\equiv1\pmod3,
\]
and their multiplicities are exactly
\begin{equation}\label{eq:shifted-rank-one-multiplicity}
m_N=\frac{\tau^2}{8}\sum_{d\mid N}\chi(d)
       -\frac\tau4\mathbf1_{N\text{ a square}}.
\end{equation}
Consequently
\begin{multline}
 Z_{3,\delta}(s)=\left(\frac{4R}{3}\right)^{-s}
 \left[\frac{\tau^2}{8}(1-3^{-s})\zeta(s)L(s,\chi)\right.\\
 \left.\hspace{35mm}-\frac\tau4(1-3^{-2s})\zeta(2s)\right].
\label{eq:shifted-rank-one-zeta}
\end{multline}
For $T\simeq(\mathbb Z/2)^2$ the least height is $4R/3$, with multiplicity
one. For $|T|=2$ the least height is $28R/3$, with multiplicity one.
\end{theorem}
\begin{proof}
Translation and negation reduce the free class to $\lambda=1$.
The two-dimensional term in \eqref{eq:translated-degree-three-theta} has height
\[
 \frac{4R}{3}\{3(a^2+ab+b^2-a-b)+1\}.
\]
Let $\omega^2+\omega+1=0$ and define
\begin{equation}\label{eq:shifted-eisenstein-bijection}
\beta=(1-a-2b)+(1-2a-b)\omega.
\end{equation}
Its norm is $N=3(a^2+ab+b^2-a-b)+1$. The map \eqref{eq:shifted-eisenstein-bijection} is an integral
bijection from $\mathbb Z^2$ to the Eisenstein integers $A+B\omega$ satisfying
$A+B\equiv-1\pmod3$, since its inverse is
\[
 a=(A-2B+1)/3,\qquad b=(-2A+B+1)/3.
\]
The Eisenstein ring is Euclidean. Its ideals of norm $N$ number
$a_N=\sum_{d\mid N}\chi(d)$. For $3\nmid N$, each principal ideal
has exactly three generators in the residue class in \eqref{eq:shifted-eisenstein-bijection}, among its
six unit multiples. Thus the theta coefficient is $3a_N$.
The unary term in \eqref{eq:translated-degree-three-theta} has heights $(4R/3)(3a-1)^2$; for a positive
square $N\equiv1\pmod3$ it contributes exactly once. This proves
\eqref{eq:shifted-rank-one-multiplicity}. These are the classical cubic theta cosets of \cite{c208-BorweinBorweinGarvan}, with
the specified torsion and collision coefficients from the norm cover.

In the Euler product for $\zeta(s)L(s,\chi)$, a nonzero coefficient
away from three occurs only at $N\equiv1\pmod3$. Removing the factor
at three gives $(1-3^{-s})\zeta(s)L(s,\chi)$; removing multiples of
three from square norms gives $(1-3^{-2s})\zeta(2s)$. This proves
\eqref{eq:shifted-rank-one-zeta}. If $\tau=4$, $m_1=1$. If $\tau=2$, $m_1=m_4=0$ and
$m_7=1$, proving the two minimum assertions.
\end{proof}

\section{The full Clifford character nilradical}
\label{sec:NT-clifford-reconstruction}

Let $K$ have characteristic zero, let
$M(X)=X_0M_0+X_1M_1+X_2M_2$ be a symmetric $3\times3$ matrix of
linear forms, and suppose that $C=\{\det M=0\}\subset\PP^2_K$
is smooth. We use the relative scheme of two-dimensional
representations of the Clifford algebra over its coefficient space.
Its full character ring is, by definition,
\begin{equation}\label{eq:NT-character-definition}
 R_M=\left(K[X,A_1,A_2,A_3]/
       (A_iA_j+A_jA_i-2M_{ij}(X)I_2)_{\rm entries}\right)^{\mathrm{GL}_2}.
\end{equation}
Here each $A_i$ is a complete $2\times2$ matrix of variables,
$\mathrm{GL}_2$ acts by simultaneous conjugation, and the
coefficients $X_j$ act by their specified scalar coordinates.
The invariant coordinate ring retains its nilpotents. Give
matrix entries weight one and the coefficients $X_j$ weight two.

\begin{lemma}\label{entry103}\label{orig208-102}\label{lem:NT-universal-character}
For an independent symmetric matrix $Q=(Q_{ij})$, the corresponding
universal character ring has the presentation
\begin{equation}\label{eq:NT-universal-fiber-product}
 \mathcal S
 =K[t_i,g_{ij},w]/(t_ig_{jk},\ t_iw,\ w^2+4\det g)
 \simeq K[t_1,t_2,t_3]\times_K\mathcal O,
 \quad
 \mathcal O=K[g_{ij},w]/(w^2+4\det g),
\end{equation}
with coefficient map $Q=g+tt^{\mathsf T}/4$. The weights of
$t_i,g_{ij},w$ are respectively $1,2,3$. Moreover,
$R_M=\mathcal S\otimes_{K[Q]}K[X]$ under $Q\mapsto M(X)$.
\end{lemma}

\begin{proof}
Put $t_i=\operatorname{tr}(A_i)$ and
$u_i=A_i-(t_i/2)I_2$. For traceless two-by-two matrices,
$u_iu_j+u_ju_i=\operatorname{tr}(u_iu_j)I_2$. Eliminating $Q$
therefore gives exactly the vector equations
\[
 t_iu_i=0,\qquad t_iu_j+t_ju_i=0,
 \qquad Q_{ij}=g_{ij}+t_it_j/4,
\]
where $g_{ij}=\tfrac12\operatorname{tr}(u_iu_j)$ and
$w=\operatorname{tr}(u_1u_2u_3)$.
The adjoint representation of $\mathrm{PGL}_2$ on
$\mathfrak{sl}_2$ is the three-dimensional special orthogonal
representation. Its invariants on three vectors are the six Gram
entries and the volume, with relation $w^2=-4\det g$.
Its vector covariants are generated over those invariants by the
vectors $u_i$ and their cross products; this follows by applying
the first fundamental theorem to an additional vector and taking
the part linear in it; see \cite[Sections~10.2 and~10.4]{c208-KraftProcesi}.

Exactness of invariants in characteristic zero consequently
identifies the entire invariant relation ideal with the dot and
cross contractions of the displayed vector equations.
The dot contractions imply every $t_ig_{jk}=0$; for three
distinct indices the identity is
\[
 t_ig_{jk}=-t_jg_{ik}=t_kg_{ij}=-t_ig_{kj}.
\]
Repeated indices follow directly from the same contractions.
The cross contractions give $t_iw=0$ for each $i$.
Conversely these relations contain every contraction, proving the
full presentation. The fiber-product description follows at once.
Finally the coefficient relations are invariant. A Reynolds
projection is linear over invariant coefficients, so imposing
$Q=M(X)$ commutes with the invariant quotient, including its
scheme structure. This proves the asserted base change.
\end{proof}

\begin{theorem}[Clifford nilradical reconstruction]\label{entry104}\label{orig208-103}
\label{thm:NT-clifford-reconstruction}
Let $N$ be the nilradical of \eqref{eq:NT-character-definition}.
It is supported at the coefficient vertex and satisfies
\[
 \operatorname{Hilb}(N)=3z+6z^2+z^3,
 \qquad \dim_KN=10,\qquad N^4=0,\qquad \dim_KN^3=1.
\]
Multiplication induces an isomorphism
$\operatorname{Sym}^2(N/N^2)\simeq N^2/N^3$.
Its intrinsic triple multiplication
\[
 f:\operatorname{Sym}^3(N/N^2)\longrightarrow N^3
\]
recovers the original symmetric net up to changes of its two
bases. Consequently it recovers the smooth plane cubic $C$,
its actual plane line bundle $L=\OO_C(1)$, and the nonzero
two-torsion line bundle $P$ represented by the symmetric resolution.

More precisely, let $\ell_1,\ell_2,\ell_3$ be the linear equations
of the coefficient net inside the six-dimensional space of symmetric
matrices, and put
\[
 T=K[t_1,t_2,t_3]/(\ell_j(tt^{\mathsf T}/4))_{j=1}^3,
 \qquad B=K[X,w]/(w^2+4\det M).
\]
There is an exact sequence
\begin{equation}\label{eq:NT-tor-extension}
 0\longrightarrow K^3(-2)\longrightarrow R_M
 \longrightarrow T\times_KB\longrightarrow0.
\end{equation}
The kernel is annihilated by the positive augmentation ideal.
It is the degree-two socle of $N$, and the quotient of $K\oplus N$
by this socle is the complete intersection $T$ of length eight.
\end{theorem}

\begin{proof}
The three matrices $M_i$ are linearly independent, since otherwise
their plane determinant would be a binary cubic and would be
singular. No nonzero geometric coefficient point has rank at most
one: its adjugate would vanish, forcing all three partial derivatives
of $\det M$ to vanish there. Thus the three quadrics
$\ell_j(tt^{\mathsf T}/4)$ have only the origin as a geometric
common zero. They form a regular sequence, and
\[
 \operatorname{Hilb}(T)=1+3z+3z^2+z^3.
\]

Let $A=K[Q_{ij}]$ and $I=(\ell_1,\ell_2,\ell_3)$.
The ring $\mathcal O$ in \eqref{eq:NT-universal-fiber-product}
is Cohen--Macaulay of dimension six, and its quotient by $I$
is $B$ of dimension three. Hence this same sequence is regular
on $\mathcal O$ as well as on $K[t]$. Apply
$-\otimes_A A/I$ to the fiber-product exact sequence
\[
 0\longrightarrow\mathcal S\longrightarrow K[t]\oplus\mathcal O
 \longrightarrow K\longrightarrow0.
\]
The middle terms have vanishing positive Tor by those regular
sequences. Since the $\ell_j$ act as zero on $K$, the Koszul
resolution gives $\operatorname{Tor}_1^A(K,A/I)=K^3(-2)$.
This proves \eqref{eq:NT-tor-extension}. Its connecting map is
$\mathcal S$-linear through the augmentation on that Tor module,
which proves the stated annihilation of the kernel.

The smooth cubic $\det M$ is not a square in $K(X)$, so $B$ is
a domain. The nilradical of $T\times_KB$ is $T_+$, and the kernel
in \eqref{eq:NT-tor-extension} is square-zero. Thus $N$ is its
full inverse image, with Hilbert series $3z+6z^2+z^3$.
Setting all $t_i$ to zero in the complete character presentation
gives $B$. Hence $N=(t_1,t_2,t_3)$. Moreover $t_ig_{jk}=t_iw=0$
shows that, as a nonunital $K$-algebra, $N$ is generated by its
degree-one part. Its six quadratic products are consequently
independent, and its fourth power vanishes by the Hilbert series.

The quotient $T$ is Gorenstein, with perfect multiplication pairing
$T_1\times T_2\to T_3$. It follows that the degree-two socle
of $N$ is exactly the three-dimensional kernel in
\eqref{eq:NT-tor-extension}. For $V=N/N^2$, choose a generator
of $N^3$ and write $F\in\operatorname{Sym}^3V^*$ for its cubic
multiplication form. Macaulay duality gives
$T\simeq\operatorname{Sym}(V)/\operatorname{Ann}(F)$ and
\[
 \operatorname{Ann}(F)_2
   =\langle\ell_1(tt^{\mathsf T}/4),
                 \ell_2(tt^{\mathsf T}/4),
                 \ell_3(tt^{\mathsf T}/4)\rangle.
\]
Under the perfect quadratic pairing, its orthogonal complement is
the original coefficient net. It is also the three-dimensional
space spanned by the first partial derivatives of $F$.
This recovers that net over $K$ directly from $f$.

Writing $i:C\hookrightarrow\PP^2$, the recovered matrix supplies
the full resolution
\[
 0\longrightarrow\OO_{\PP^2}(-2)^3
 \xrightarrow{M}\OO_{\PP^2}(-1)^3
 \longrightarrow i_*P\longrightarrow0.
\]
Symmetry gives $P^{\otimes2}\simeq\OO_C$, and the resolution
gives $H^0(C,P)=0$, so $P$ is nontrivial. Both this actual line
bundle and $L=\OO_C(1)$ are retained by changes of the net's
bases. The polar-net reconstruction and its fixed-point-free
involution have classical antecedents
\cite[Propositions~4.3 and~4.5]{c208-AbdallahEmsalemIarrobino}.
The character-ring calculation above identifies their inverse-system
input intrinsically inside the full relative character nilradical.
\end{proof}

The recovered cubic $F=0$ is smooth and has smooth Hessian; this
also follows from the cited polar-net classification. Conversely,
every smooth ternary cubic with smooth Hessian supplies such a net.
Thus the next section applies to precisely this open part of the
Hilbert stratum $(1,3,6,1)$.

\section{The quadratic socle and the Fricke involution}
\label{sec:NT-socle-fricke}

The full relative Clifford character nilradical contains a second symmetric
determinant net. Its quadratic socle produces the marked two-isogenous
quotient, and its cubic multiplication realizes the associated-form
involution. We establish this comparison over the ground field,
including the degree-three torsor and its plane line bundle.

Throughout this section the ground field $K$ has characteristic zero.
For the ten-dimensional nilradical $N$ of
Theorem~\ref{thm:NT-clifford-reconstruction}, put
\[
 V=N/N^2,\qquad S=N^3,\qquad
 f:\operatorname{Sym}^3V\longrightarrow S.
\]
Here $\dim V=3$, $\dim S=1$, $N^4=0$, and
$\operatorname{Sym}^2V\simeq N^2/N^3$.

\subsection{Classification and automorphisms}

\begin{proposition}\label{entry105}\label{orig208-104}\label{prop:NT-classification}
Every commutative local finite-dimensional $K$-algebra with residue
field $K$ and Hilbert function $(1,3,6,1)$ is isomorphic to
\[
 A_f=\operatorname{Sym}(V)/
 \bigl(\ker(f:\operatorname{Sym}^3V\to S),
             \operatorname{Sym}^{\ge4}V\bigr).
\]
Its isomorphism class is determined by the projective
$\operatorname{GL}(V)$-orbit of the nonzero cubic $f$. In particular,
every algebra in this Hilbert stratum admits a grading.

After choosing a grading and a generator $s$ of $S$, its automorphism
group is $U_f\rtimes G_f$, where
\[
 G_f=\{g\in\operatorname{GL}(V): f(gv)=\chi(g)f(v),\ 
                                  \chi(g)\in K^*\}
\]
and $U_f$ is a twenty-one-dimensional two-step unipotent group.
Writing its elements as
$v\mapsto v+B(v)+c(v)s$, with
$B\in\operatorname{Hom}(V,\operatorname{Sym}^2V)$ and $c\in V^*$,
define
\[
 L_B(uv)=f(uB(v))+f(vB(u)).
\]
Then its entire group law and inverse are
\begin{align*}
 (B,c)(D,e)&=(B+D,c+e+L_BD),\\
 (B,c)^{-1}&=(-B,-c+L_BB).
\end{align*}
Its commutator is $(0,L_BD-L_DB)$, and there is an exact sequence
\[
 1\longrightarrow\mathbb G_a^3\longrightarrow U_f
 \longrightarrow\mathbb G_a^{18}\longrightarrow1.
\]
\end{proposition}

\begin{proof}
Choose lifts of a basis of the maximal ideal modulo its square.
They generate the algebra by Nakayama's lemma. Their six quadratic
products form a basis modulo the cube of the maximal ideal, since
the natural multiplication map is a surjection between spaces of
dimension six. Their cubic products give $f$, and products of four
generators vanish. The resulting surjection from $A_f$ is an
isomorphism because both sides have dimension eleven. Isomorphisms
induce invertible maps on $V$ and $S$ preserving $f$, and every such
pair extends through the displayed presentation.

For an automorphism, the relations of degree three depend only on
its linear part $g$. Once $g$ is a cubic similitude, all coefficients
of the degree-two and degree-three corrections are free. There are
eighteen and three such coefficients. Substitution in a quadratic
product gives the correction $L_B$, proving the group law, inverse,
and central commutator formulas. The chosen grading splits the
linear-part map.
\end{proof}

The classification also applies locally over a coefficient base if
the successive augmentation quotients are locally free of the stated
ranks. Thus within this Hilbert stratum the ungraded algebra has no
additional filtered isomorphism parameters beyond cubic multiplication.
For a smooth cubic, the projective similitude group is finite. After
choosing a geometric flex, it is
$\Jac(F)[3]\rtimes\operatorname{Aut}(\Jac(F),O)$, since a translation
preserves $3O$ precisely when its translating point is three-torsion.
It has order eighteen in the general case and thirty-six when
$j(F)=1728$; the $j(F)=0$ case lies outside the smooth-Hessian locus.
The full automorphism group therefore
has dimension twenty-two on the smooth-Hessian locus. Its group
scheme over $K$ retains the descent of the cubic and its flex torsor.

\subsection{The quadratic socle represents the quotient isogeny}

The intrinsic three-dimensional space
\begin{equation}\label{eq:NT-intrinsic-socle}
 K_N=\operatorname{Soc}(N)/N^3
 =\ker\bigl(\operatorname{Sym}^2V\longrightarrow
                         \operatorname{Hom}(V,S)\bigr)
\end{equation}
is a net of quadrics on $V^*$. Choose a generator of $S$ and denote
the cubic of triple multiplication by $F$. The net
$K_N=\operatorname{Ann}(F)_2$ is dual to the original polar net.
The \emph{associated form} of $F$ is the Macaulay inverse system of
its Jacobian algebra. The equivariant associated-form involution on
ternary cubics with nonzero $j$ is established in
\cite[Section~3.2]{c208-AlperIsaevKruzhilin}.

\begin{theorem}\label{entry106}\label{orig208-105}\label{thm:NT-socle-fricke}
Let $N$ be the full relative Clifford character nilradical of a symmetric
ternary determinant net with smooth determinant cubic. Suppose its
recovered data are $(C,L,P)$, where $L$ is the actual degree-three
plane line bundle and $P\in\Jac(C)(K)[2]\setminus\{0\}$.
The net $K_N$ in \eqref{eq:NT-intrinsic-socle} has smooth determinant.
If $N'$ is its full relative Clifford character nilradical, then its recovered
marked polarized curve is isomorphic over $K$ to
\[
 \bigl(C/\langle P\rangle,\Nm_\pi L,P'\bigr),
 \qquad \pi:C\longrightarrow C/\langle P\rangle,
\]
where $P'$ is the nonzero point in the dual-isogeny kernel.
The operation $N\mapsto N'$ is involutive on isomorphism classes.
Its action on cubic multiplication is the associated-form involution.
The two determinant curves have rational points over exactly the
same field extensions of $K$.
\end{theorem}

\begin{proof}
We first give the coefficient comparison, retaining all scalars.
Put $c=a^2-4b$ and work over $\Q[a,b,1/(bc)]$. The original family is
\[
 M_{a,b}(x,y,z)=
 \begin{pmatrix}x&0&y\\0&-z&x\\y&x&ax+bz\end{pmatrix},
 \qquad E_{a,b}:y^2z=x^3+ax^2z+bxz^2,
\]
with marked point $(0,0)$. Its cubic multiplication is
\[
 F_{a,b}(U,V,W)=3bU^2W-V^3+3bVW^2+abW^3.
\]
The quadratic socle is
\[
 \langle pq,\ qr-p^2,\ r^2-ap^2+bq^2\rangle,
\]
whose symmetric net has matrix
\begin{equation}\label{eq:NT-dual-net}
 \widetilde M(\alpha,\beta,\gamma)=
 \begin{pmatrix}
 -\beta-a\gamma&\alpha/2&0\\
 \alpha/2&b\gamma&\beta/2\\
 0&\beta/2&\gamma
 \end{pmatrix}.
\end{equation}
For $(X,Y,Z)=(\beta+a\gamma,\alpha,\gamma)$, its determinant is
\[
 4\det\widetilde M
 =-\bigl(Y^2Z-X^3+2aX^2Z-cXZ^2\bigr).
\]
This is the marked two-isogenous curve $E'_{a,b}$.

The Jacobian ideal of $F_{a,b}$ is generated, up to units, by
$UW$, $V^2-bW^2$, and $U^2+2VW+aW^2$. Their simultaneous
differential kernel on dual cubics is generated by
\begin{equation}\label{eq:NT-associated-form}
 G(p,q,r)=3cp^2q-abq^3+6bq^2r-3aqr^2+2r^3.
\end{equation}
Its polar net is the quadratic socle because
\[
 \begin{pmatrix}G_p\\G_q\\G_r\end{pmatrix}
 =\begin{pmatrix}6c&0&0\\0&12b&-3a\\0&-6a&6\end{pmatrix}
   \begin{pmatrix}pq\\qr-p^2\\r^2-ap^2+bq^2\end{pmatrix},
\]
and the matrix determinant is $-108c^2$. The exact identities
\begin{align}
 F_{-2a,c}(2p,aq-2r,q)&=4G(p,q,r),
                                      \label{eq:NT-marked-comparison}\\
 F_{4a,16b}(2U,4V,W)&=64F_{a,b}(U,V,W)
                                      \label{eq:NT-involution-scaling}
\end{align}
identify the marked symmetric presentations and the double quotient.
The scalar factors act on the one-dimensional space $N^3$, so these
are algebra isomorphisms without any cube-root extension. In
particular, the new marked point is the dual kernel point $P'=(0,0)$.

For the full torsor statement, the kernel of the original Hessian
matrix on its smooth determinant cubic gives the fixed-point-free
involution $Q\mapsto Q+P$. Joining those two points gives the
classical Cayleyan quotient $q:C\to C_{\rm Cay}$; see
\cite[Proposition~2.8 and Section~3]{c208-KuwataCayleyan}.
The calculations above identify the Hessian of the associated form
with that quotient and identify its marked net. They extend to all
smooth marked cubics by equivariance: over an algebraic closure one
chooses a flex and the Weierstrass form with marked point $(0,0)$.

Let $L_{\rm Cay}$ be the plane line bundle of the Cayleyan. The
polarization comparison is
\begin{equation}\label{eq:NT-norm-correction}
 \Nm_qL\simeq L_{\rm Cay}\otimes P'.
\end{equation}
Indeed, in the displayed family a Hessian-plane point and its kernel
vector are $(y/b,z,x/b)$ and $(-yz,x^2,xz)$. Their joining line has
dual coordinates
\[
 [p:q:r]=[x(bz^2-x^2):-2xyz:y(x^2+bz^2)].
\]
The target determinant coordinates are
\[
 (X:Y:Z)=(-cq:2cp:-aq+2r).
\]
Substitution gives the standard two-isogeny followed by translation
by $P'$. Hence $q(O)=P'$, while $L=3O$ and $L_{\rm Cay}=3O'$;
this proves \eqref{eq:NT-norm-correction} geometrically. The line
bundles in that identity are defined over $K$, and the injection
from the Picard group into the geometric Picard group proves its
descent. Replacing $q$ by $\tau_{P'}q$ removes the correction:
translation of a degree-three line bundle by $P'$ changes its
degree-zero class by $3P'=P'$. Thus the new plane bundle is the
actual norm of $L$.

Quotienting twice gives $C/\Jac(C)[2]$. The intrinsic residual map
\[
 \mu_L:C\longrightarrow C\simeq\Pic^1(C),
 \qquad Q\longmapsto L\otimes\OO_C(-2Q)
\]
has linear part $[-2]$, has degree four, and is constant on full
two-torsion orbits. It induces an isomorphism of this double quotient
with $C$. If $L\sim A_1+A_2+A_3$ geometrically, the sum of the
three residual images is $3L-2(A_1+A_2+A_3)\sim L$.
Therefore $\Nm_{\mu_L}L\simeq L$. The marked point also returns
to $P$, since inversion acts trivially on two-torsion.

Finally, $3[C]=0$ because $L$ is an actual degree-three line bundle.
If the quotient torsor is soluble, applying the dual isogeny to
its class gives $2[C]=0$, hence $[C]=0$. A point on $C$ maps to
a point on its quotient. The same argument applies after every
extension of the ground field.
\end{proof}

\subsection{The reciprocal Clifford algebra over the ground field}

The apolar quotient recovered in
Theorem~\ref{thm:NT-clifford-reconstruction} also has a quadratic dual
as an associative algebra. The following comparison identifies its
full Clifford family with the quadratic-socle construction over $K$.

\begin{proposition}\label{entry107}\label{orig208-106}\label{prop:NT-ground-field-clifford}
Put $c=a^2-4b$ and assume $bc\ne0$. The quadratic dual of
$\operatorname{Apol}(F_{a,b})$ is
\[
 A'=K\langle u,v,w\rangle/
 (uw+wu,\ v^2-bw^2,\ u^2+vw+wv+aw^2).
\]
It is isomorphic over $K$ to the graded Clifford algebra of
$M_{-2a,c}$. With standard Clifford generators $e_1,e_2,e_3$
and coefficient coordinates $x',y',z'$, the full map is
\begin{align*}
 (e_1,e_2,e_3)&\longmapsto(u,w,-2v-aw),\\
 (x',y',z')&\longmapsto\bigl(u^2,-(uv+vu),-w^2\bigr).
\end{align*}
Its inverse on generators is
\[
 (u,v,w)\longmapsto
 \bigl(e_1,-(e_3+ae_2)/2,e_2\bigr).
\]
For the corrected central volumes, this map sends
$\Omega_{\rm standard}$ to $2\Omega_{A'}$.
Its induced full relative character nilradical is the associated
nilradical $N'$ in Theorem~\ref{thm:NT-socle-fricke}.
\end{proposition}

\begin{proof}
Taking the orthogonal complement of the full quadratic relation
space of the commutative apolar algebra gives the displayed three
noncommutative relations. For $A'$, set
\[
 A_0=u^2,\qquad B_0=w^2,\qquad C_0=(uv+vu)/2.
\]
Its Clifford matrix is
\[
 M'=\begin{pmatrix}
 A_0&C_0&0\\
 C_0&bB_0&-(A_0+aB_0)/2\\
 0&-(A_0+aB_0)/2&B_0
 \end{pmatrix}.
\]
This is literally \eqref{eq:NT-dual-net} under
\[
 (\alpha,\beta,\gamma)=(2C_0,-A_0-aB_0,B_0).
\]
For
\[
 S_0=\begin{pmatrix}1&0&0\\0&0&-2\\0&1&-a\end{pmatrix},
 \qquad \det S_0=2,
\]
one has the exact ground-field identity
\begin{equation}\label{eq:NT-ground-field-congruence}
 S_0^{\mathsf T}M'S_0=M_{-2a,c}(A_0,-2C_0,-B_0).
\end{equation}
Equivalently, the images of $e_1,e_2,e_3$ satisfy
\[
 e_1e_2+e_2e_1=0,\quad
 e_2e_3+e_3e_2=2e_1^2,\quad
 e_3^2+2ae_1^2+ce_2^2=0.
\]
These quadratic relations imply that $e_1^2,e_2^2$ and
$(e_1e_3+e_3e_1)/2$ are central. For example, commuting the
second relation with $e_3$ and using the third gives
$[e_1^2,e_3]=0$; the other commutators follow from the same
relations. They therefore give the entire coefficient elimination
of the standard Clifford presentation. Substituting the displayed
inverse recovers exactly the three relations of $A'$, proving both
algebra maps. The alternating corrected volume transforms by
$\det S_0=2$. Finally, the literal identity with the intrinsic
socle net identifies the full relative character nilradicals.
\end{proof}

The alternative coordinates $(-A_0,2C_0,B_0)$ use the congruence $iS_0$ after adjoining $i^2=-1$. Equation~\eqref{eq:NT-ground-field-congruence} simultaneously
negates those three affine coordinates and uses $S_0$ over $K$.
The sign acts trivially on the projective coefficient plane, so
the marked determinant curve and its plane line bundle agree.

This gives an intrinsic description of the full operation. For
$V=N/N^2$ and $K_N\subset\operatorname{Sym}^2V$ from
\eqref{eq:NT-intrinsic-socle}, form the canonical graded complete
intersection $T_N=\operatorname{Sym}(V)/(K_N)$ and its quadratic
dual $T_N^!$. Its central degree-two subspace is the coefficient
space of the Clifford family represented by the socle net.
Consequently
\[
 N'\simeq
 \operatorname{Nil}\!\left(\operatorname{Char}^{\rm rel}_2(T_N^!)\right),
\]
where $\operatorname{Char}^{\rm rel}_2$ denotes the full invariant
coordinate ring of relative two-dimensional representations over
those scalar coefficients. The relation-space construction commutes
with linear changes of coordinates, so the identity descends from
the displayed family to every ground-field form in
Theorem~\ref{thm:NT-socle-fricke}. This description uses the canonical
graded apolar construction from $V$ and $K_N$.

\subsection{Modular coordinate and arithmetic fixed classes}

\begin{corollary}\label{entry108}\label{orig208-107}\label{cor:NT-modular-coordinate}
Let $z=j(F)$ for the cubic of triple multiplication. Then
\[
 z=-\frac{6912b}{a^2-4b},\qquad
 j(E)=\frac{(6912-z)^3}{27z^2},\qquad
 j(E')=\frac{(z-432)^3}{729z}.
\]
The quadratic-socle operation acts by $z\mapsto1728^2/z$.
The geometric coarse moduli of this open Hilbert stratum is therefore
$Y_0(2)$, and the operation is its Fricke involution. These coarse
coordinates classify geometric classes; the ground-field algebra
continues to retain its actual marked degree-three torsor and line bundle.

Its two geometric fixed classes have $j(F)=1728,-1728$, with
determinant invariants $j(E)=1728,8000$, respectively. In the
pointed family $M_{a,b}$, the algebra is fixed over $K$ precisely
when either $a=0$ and $i\in K$, or $a^2=8b$ and $\sqrt{-2}\in K$.
There are no fixed algebras in this smooth-Hessian locus over any
field admitting a real embedding.
\end{corollary}

\begin{proof}
The affine cubic $F=0$ is a quadratic twist of
$y^2=x^3-3bx-ab$, yielding the displayed value of $z$.
The usual Weierstrass invariants give the remaining two formulas.
Put $t=-z/27$. Then
\[
 j(E)=\frac{(t+256)^3}{t^2},\qquad
 j(E')=\frac{(t+16)^3}{t},\qquad t\longmapsto\frac{4096}{t},
\]
which is the standard Fricke action; compare \cite{c208-ElkiesX02}.
The two fixed values of $z$ give the stated determinant invariants.

An isomorphism of the marked Weierstrass pairs requires a scalar
$u\in K^*$ satisfying $-2a=u^2a$ and $a^2-4b=u^4b$.
For $a\ne0$, these are $u^2=-2$ and $a^2=8b$. For $a=0$, they
require $u^4=-4$, whose roots are $\pm1\pm i$. These scalings
preserve the origin and its degree-three bundle, proving sufficiency.
Necessity for an unpointed polarized isomorphism follows by passing
to the marked Jacobians.

More generally, a fixed algebra over a real field would give a
degree-two endomorphism of its real determinant Jacobian.
The endomorphisms defined over a real ground field form $\Z$,
and their nonzero degrees are squares.
\end{proof}

\begin{example}\label{ex:NT-rank-switch}
For $(a,b)=(5,4)$, the marked quotient pair is
\[
 E:y^2=x(x+1)(x+4),\qquad
 E':y^2=x(x-1)(x-9).
\]
The substitutions $x=u-2$ and $x=u+3$ give the minimal models
$y^2=u^3-u^2-4u+4$ and $y^2=u^3-u^2-24u-36$.
These are Cremona curves $24a1$ and $24a2$, both of rank zero,
with rational torsion groups $\Z/2\oplus\Z/4$ and $(\Z/2)^2$;
see \cite{c208-LMFDB24}. For the respective line bundles $3O,3O'$,
the exact finite-count formula gives
\[
 \frac{8^2-6\cdot8+8}{24}=1,
 \qquad \frac{4^2-6\cdot4+8}{24}=0.
\]
Thus the original tensor has exactly one unordered rational
four-term decomposition and rank four, while the associated tensor
has rank five. Each has rank four over every completion of $\Q$.
An explicit admissible ordered divisor on the source is
$(2,6),(-2,2),(-4,0)$, lying on the line $y=x+4$.
Its pairwise differences avoid $O$ and the mark $(0,0)$, so the
complete-quadrilateral construction gives a four-term witness.
\end{example}

\subsection{The isogeny Kummer quotient from decomposition growth}

\begin{theorem}\label{entry109}\label{orig208-108}\label{thm:NT-isogeny-density}
Let $K$ be a number field, let the determinant torsor $C$ be soluble,
and suppose its Jacobian $E$ has rank $r>0$. Let
$\phi:E\to E'$ be the marked two-isogeny and put
\[
 q_\phi=|E'(K)/\phi E(K)|,\qquad
 q_{\widehat\phi}=|E(K)/\widehat\phi E'(K)|.
\]
For the canonical degree-three decomposition leading coefficients of the
intrinsically associated pair, with the same norm-target height
convention on both sides,
\begin{equation}\label{eq:NT-density}
 q_\phi q_{\widehat\phi}=2^{r+2},\qquad
 \frac{\kappa_{3,E'}}{\kappa_{3,E}}
 =\frac{q_\phi^2}{2^{r+2}}
 =\frac{q_\phi}{q_{\widehat\phi}}.
\end{equation}
For the fully split norm-fiber counts in every degree $n\ge3$ one has
\[
 \frac{\kappa_{n,E'}}{\kappa_{n,E}}
 =\left(\frac{q_\phi}{q_{\widehat\phi}}\right)^{(n-1)/2}.
\]
Together with the finite isogeny Selmer groups, these coefficients
determine the finite isogeny Tate--Shafarevich kernels:
\begin{equation}\label{eq:NT-sha-kernel}
 |\Sha(E/K)[\phi]|
 =\frac{|\Sel^\phi(E/K)|}
 {\sqrt{2^{r+2}\kappa_{3,E'}/\kappa_{3,E}}},
\end{equation}
and similarly for the dual. Finiteness of the full Tate--Shafarevich
group is unnecessary.
\end{theorem}

\begin{proof}
Write $\tau=|E(K)_{\rm tors}|$, $\tau'=|E'(K)_{\rm tors}|$, and
\[
 i=[E'(K)_{\rm free}:\phi E(K)_{\rm free}].
\]
Canonical-height functoriality gives
$\widehat h_{E'}(\phi Q)=2\widehat h_E(Q)$; see
\cite[Sections~4--5]{c208-SilvermanAWS}. Hence
\[
 \operatorname{Reg}(E')=\frac{2^r}{i^2}\operatorname{Reg}(E).
\]
The intersection of $\phi E(K)$ with the target torsion is
$\phi E(K)_{\rm tors}$, and the rational kernel has order two.
Thus $q_\phi=2i\tau'/\tau$. The free-lattice indices for the
two isogenies have product $2^r$, proving
$q_\phi q_{\widehat\phi}=2^{r+2}$. The retained exact coefficient
\[
 \kappa_{3,E}=\frac{\tau^2\pi^r}
 {24r!12^{r/2}\operatorname{Reg}(E)}
\]
now gives \eqref{eq:NT-density}. The general coefficient depends
on torsion and regulator through
$\tau^{n-1}\operatorname{Reg}(E)^{-(n-1)/2}$, proving the
all-degree formula.

The Galois cohomology sequence of
$0\to E[\phi]\to E\to E'\to0$, together with its local
counterparts, gives the standard exact sequence
\[
 0\longrightarrow E'(K)/\phi E(K)
 \longrightarrow\Sel^\phi(E/K)
 \longrightarrow\Sha(E/K)[\phi]\longrightarrow0.
\]
Taking cardinalities and using \eqref{eq:NT-density} proves
\eqref{eq:NT-sha-kernel}.
\end{proof}

\begin{remark}\label{rem:NT-scope}
The polar-net reconstruction, associated-form involution, Cayleyan
quotient, Fricke formulas, canonical-height scaling, and Selmer exact
sequence retain their classical attribution. The Hilbert-stratum
classification and automorphism calculation are supplied directly
from the algebra presentation. The comparison here identifies
the intrinsic quadratic socle of the full Clifford nilradical with
the complete marked norm quotient and transports the exact
decomposition asymptotic through that operation. Its regulator is
the regulator of the determinant Jacobian $E$; the cubic $F=0$
has its separate elliptic Jacobian. The formulas determine exact
asymptotic invariants and give no finite numerical stopping bound
for extracting them from a truncated point enumeration.
The literature comparison specifies these established inputs;
publication priority for the character-scheme and marked arithmetic
comparison is not asserted here.
\end{remark}

\section{The determinant action on cycles of an elliptic cube}
\label{sec:c07-elliptic-cube-cycles}

Let $k$ be an algebraically closed field of characteristic zero, let $E/k$
be an elliptic curve, and let $\ell$ be an odd prime.  Matrices in
$\operatorname{GL}_3(\mathbb Z)$ act on $Y=E^3$ by homomorphisms of abelian
varieties.  Write
\[
 V_\ell(E)=\operatorname{CH}^2(E^3)/\ell.
\]
Every occurrence of finiteness below refers to a finite-dimensional
$\mathbb F_\ell$-vector space, equivalently to a finite group.  A finite-rank
operator means a linear operator with finite-dimensional image.

\begin{lemma}[The boundary groups that occur in dimension three]\label{entry110}\label{orig208-109}
\label{lem:c07-boundary-finite}
If $D$ is a projective $k$-scheme of dimension at most two, then
$\operatorname{CH}_1(D)/\ell$ is finite.  Consequently, if $W$ is a smooth
projective threefold and $U\subset W$ is a dense open subscheme, restriction
\[
 \operatorname{CH}^2(W)/\ell\longrightarrow\operatorname{CH}^2(U)/\ell
\]
is surjective and has finite kernel.
\end{lemma}

\begin{proof}
Chow groups are unchanged by reduction.  Treat the finitely many irreducible
components of $D$ by proper pushforward.  Components of dimension zero
contribute nothing, and a projective curve contributes its fundamental
classes in dimension one.  For an integral projective surface $D_0$, choose
a projective resolution $\widetilde D_0\to D_0$ which is an isomorphism over
a dense smooth open $D_0^\circ$.  The complement of that open has dimension
at most one.  Localization says that $\operatorname{CH}_1(D_0)$ is generated
by images of $\operatorname{CH}_1(\widetilde D_0)$ and the fundamental
classes of the finitely many one-dimensional components of
$D_0\setminus D_0^\circ$.  Indeed, a curve meeting $D_0^\circ$ has a strict
transform of generic degree one; a curve contained in the complement is one
of those finitely many components.  This argument also handles conductor
curves of nonnormal surfaces and makes no surjectivity assertion for their
normalizations alone.

Now $\operatorname{CH}_1(\widetilde D_0)=\operatorname{Pic}(\widetilde D_0)$.
Its subgroup $\operatorname{Pic}^0(k)$ is divisible, whereas its
N\'eron--Severi group is finitely generated.  Thus its quotient modulo
$\ell$ is finite.  The assertion for $D$ follows.  The localization sequence
for $D=W\setminus U$, followed by tensoring with $\mathbb Z/\ell$, proves
the last statement.  A dense open can always be replaced by one having
reduced closed complement; the complement is projective.
\end{proof}

\begin{lemma}[Integral reflections]\label{entry111}\label{orig208-110}
\label{lem:c07-integral-reflection}
Suppose $r\in\operatorname{GL}_3(\mathbb Z)$ satisfies $r^2=1$ and its
$(-1)$-eigenspace has dimension one.  Then $Q_r=E^3/\langle r\rangle$ is
smooth and projective, and
\[
 \operatorname{CH}^2(Q_r)/\ell\quad\hbox{is finite}.
\]
In particular, $r_*+1$ has finite rank on $V_\ell(E)$.
\end{lemma}

\begin{proof}
Let $\Lambda=\mathbb Z^3$ and
$\Lambda^\pm=\ker(r\mp1)$.  The direct sum
$\Lambda^+\oplus\Lambda^-\subset\Lambda$ has finite index a power of two,
since
\[
 2v=(v+rv)+(v-rv).
\]
Choosing integral bases gives an equivariant isogeny
\[
 \varphi:E^2\times E\longrightarrow E^3,
 \qquad (1,1,-1)\ \longmapsto\ r,
\]
of degree a power of two.  At a fixed point of $r$, the tangent action has
eigenvalues $(1,1,-1)$.  Its invariant completed local ring is a power-series
ring, obtained by replacing the last local parameter by its square.
Away from the fixed locus the quotient is etale.  Thus $Q_r$ is smooth.
The induced finite dominant map
\[
 \overline\varphi:E^2\times\mathbb P^1
       = (E^2\times E)/\langle(1,1,-1)\rangle\longrightarrow Q_r
\]
has the same degree as $\varphi$, hence a power-of-two degree.  A finite
surjective morphism between these smooth equidimensional varieties is flat.
Push-pull therefore injects $\operatorname{CH}^2(Q_r)/\ell$ into
$\operatorname{CH}^2(E^2\times\mathbb P^1)/\ell$.

The projective bundle formula identifies the latter with
\[
 \operatorname{CH}_0(E^2)/\ell\ \oplus\operatorname{Pic}(E^2)/\ell.
\]
Degree-zero zero-cycles over an algebraically closed field are divisible:
they can be obtained from degree-zero divisors on smooth projective curves,
whose Jacobians have divisible groups of $k$-points.  Hence the first
summand is $\mathbb Z/\ell$, and the second is finite by the
N\'eron--Severi theorem.  Finally, for the finite flat quotient map $q_r$,
\[
 q_r^*(q_r)_*=1+r_*,\qquad (q_r)_*q_r^*=2.
\]
The image of $1+r_*$ factors through the finite group just proved finite.
\end{proof}

\begin{remark}[A whole integral family of the splitting maps]
Every integral reflection in Lemma~\ref{lem:c07-integral-reflection} is
integrally conjugate to
\[
 R(a,b)=\begin{pmatrix}-1&a&b\\0&1&0\\0&0&1\end{pmatrix},
 \qquad a,b\in\mathbb Z.
\]
Indeed, write $r-1=u v^{\mathsf t}$ with $u$ primitive; then
$v^{\mathsf t}u=-2$, and extend $u$ to an integral basis.
The retained family of explicit splitting isogenies is
\[
 P(a,b)=\begin{pmatrix}a&b&1\\2&0&0\\0&2&0\end{pmatrix},
 \qquad R(a,b)P(a,b)=P(a,b)\operatorname{diag}(1,1,-1),
 \qquad \det P(a,b)=4.
\]
It supplies a degree-$16$ cover uniformly, without a choice of parity case.
The coefficients $a,b$ remain variables in the calculation.
\end{remark}

\begin{theorem}[The determinant action modulo finite-rank operators]\label{entry112}\label{orig208-111}
\label{thm:c07-determinant-action}
For every $g\in\operatorname{GL}_3(\mathbb Z)$,
\[
 g_*-\det(g)\,1\in
 \operatorname{Fin}_{\mathbb F_\ell}\bigl(V_\ell(E)\bigr).
\]
Thus the action in the quotient of the endomorphism algebra by its
two-sided ideal of finite-rank operators is the determinant character.
\end{theorem}

\begin{proof}
The group $\operatorname{GL}_3(\mathbb Z)$ is generated by integral
reflections of the preceding lemma.  To see this explicitly, coordinate
transpositions and a change of sign of one coordinate are such
reflections.  If $U_{ij}=1+e_{ij}$ is an elementary transvection and $D_i$
changes the sign of coordinate $i$, then
\[
 U_{ij}=(U_{ij}D_i)D_i,
\]
and both factors are involutions with a one-dimensional negative
eigenspace.  These matrices generate the elementary row operations, hence
$\operatorname{GL}_3(\mathbb Z)$.

Each reflection acts as $-1$ modulo finite-rank operators by
Lemma~\ref{lem:c07-integral-reflection}.  Finite-rank operators form a
two-sided ideal: composing one with an arbitrary linear map, on either
side, again has finite-dimensional image.  Multiplying the reflection
factorization proves the displayed identity, with the product of the
reflection signs equal to $\det(g)$.
\end{proof}

\begin{theorem}[Finite quotients of elliptic cubes]\label{entry113}\label{orig208-112}
\label{thm:c07-finite-quotient-transfer}
Let $G\subset\operatorname{GL}_3(\mathbb Z)$ be finite, let
$\ell\nmid2|G|$, and let $W$ be any smooth projective model of $E^3/G$.
There are comparison maps with finite-dimensional kernels and cokernels
between
\[
 \operatorname{CH}^2(W)/\ell
 \quad\hbox{and}\quad
 \bigl(\operatorname{CH}^2(E^3)/\ell\bigr)^G.
\]
More precisely, both groups surject, with finite kernels, onto the Chow
group modulo $\ell$ of a common dense quotient open.
If $G\subset\operatorname{SL}_3(\mathbb Z)$, then
\[
 \operatorname{CH}^2(W)/\ell\text{ is infinite}
 \quad\Longleftrightarrow\quad
 \operatorname{CH}^2(E^3)/\ell\text{ is infinite}.
\]
If $G$ contains an element of determinant $-1$, then
$\operatorname{CH}^2(W)/\ell$ is finite.
\end{theorem}

\begin{proof}
Choose a dense open $V\subset W$ which is also an open in the smooth free
quotient locus of $E^3/G$, and let $U\subset E^3$ be its inverse image.
The map $q:U\to V$ is a finite etale $G$-torsor.  Lemma
\ref{lem:c07-boundary-finite} gives surjections with finite kernels
\[
 \operatorname{CH}^2(E^3)/\ell\twoheadrightarrow
      \operatorname{CH}^2(U)/\ell,
 \qquad
 \operatorname{CH}^2(W)/\ell\twoheadrightarrow
      \operatorname{CH}^2(V)/\ell.
\]
Taking $G$-invariants in the first surjection is exact because $|G|$ is
invertible in $\mathbb F_\ell$.  The identities
\[
 q_*q^*=|G|,\qquad q^*q_*=\sum_{g\in G}g_*
\]
identify $\operatorname{CH}^2(V)/\ell$ with
$(\operatorname{CH}^2(U)/\ell)^G$.

On $V_\ell(E)$, put $e_G=|G|^{-1}\sum g_*$.  By the preceding theorem,
\[
 e_G=\left(|G|^{-1}\sum_{g\in G}\det(g)\right)1+F,
 \qquad \operatorname{rank}(F)<\infty.
\]
If every determinant is $1$, then $e_G-1$ has finite rank; since $e_G$ is
idempotent, its kernel is finite-dimensional and its image has finite
codimension.  If the determinant character is nontrivial, its sum is zero
and $e_G$ itself has finite rank.  The common-open comparison proves both
conclusions.
\end{proof}

\begin{remark}[The prime restriction and what the theorem proves]
A prime divisor $p$ of the order of a finite subgroup of
$\operatorname{GL}_3(\mathbb Z)$ gives an element of order $p$.  The
cyclotomic factor of its characteristic polynomial has degree $p-1\le3$.
Thus $p$ is $2$ or $3$.  In particular every prime $\ell>3$ satisfies the
group-order hypothesis for every such subgroup.  The theorem concerns
quotients modulo $\ell$, with explicit finite errors; it does not assert
an integral isomorphism of Chow groups or an integral Chow-motive splitting.
\end{remark}

\begin{corollary}[Finite affine groups]\label{entry114}\label{orig208-113}
\label{cor:c07-affine-quotients}
Theorem~\ref{thm:c07-finite-quotient-transfer} holds for a finite group of
affine automorphisms $x\mapsto M_gx+a_g$ of $E^3$, with
$M_g\in\operatorname{GL}_3(\mathbb Z)$, provided
$\ell\nmid2|G|$.  Its determinant character is $g\mapsto\det(M_g)$.
\end{corollary}
\begin{proof}
For any cycle $z$ and point $a$, the difference $\tau_{a*}z-z$ is
algebraically trivial, since translations form a connected algebraic
family.  The subgroup of algebraically trivial cycles is divisible over
$k$, so translations act identically on $\operatorname{CH}^2(E^3)/\ell$.
The averaging and common-open proof is therefore unchanged.  The possible
orders of translation subgroups explain the stated group-order exclusion;
the prime-divisor observation for origin-preserving integral matrices
alone does not remove it.
\end{proof}

\section{The arbitrary auxiliary elliptic curve and its Artin factors}
\label{sec:c07-arbitrary-auxiliary}

Let us use the smooth genus-one curve $C/K$, its rational
degree-three Picard class $\lambda$, the Jacobian $E$, the degree-nine flex
scheme $Z=\{P:3[P]=\lambda\}$, and the resolved K3 double cover $S$ with
residual involution $\iota$.  The characteristic of $K$ is zero.  Let $F/K$
now be an arbitrary elliptic curve with its origin.  Put
\begin{gather*}
 A=h(Z),\quad B=h(F[2]),\quad H=h^1(E),\quad J=h^1(F),
 \quad\mathbb L=\mathbb Q(-1),\\
 M_E=\operatorname{im}\left(\frac{1-\tau}{2}:H\otimes H\to H\otimes H\right).
\end{gather*}
Here $\tau$ is the geometric interchange of the two factors, so $M_E$
realizes as the ordinary symmetric square of $H^1(E)$.  Let $\epsilon$ be
the quadratic Artin motive of $K(\sqrt{-3})/K$.  All motives in this
section have rational coefficients.

\begin{theorem}[The full motive for every auxiliary elliptic curve]\label{entry115}\label{orig208-114}
\label{thm:c07-arbitrary-auxiliary-motive}
Let $X=X_{C,\lambda;F}$ be obtained by blowing up the fixed locus of
$\iota\times[-1]$ on $S\times F$ and taking its quotient.  Then
\begin{align*}
 h(X)\simeq{}&\mathbf1+(2\mathbf1+A+B)\mathbb L
       +M_E\otimes J+A\epsilon J\mathbb L+B H\mathbb L\\
       &+(2\mathbf1+A+B)\mathbb L^2+\mathbb L^3.
\end{align*}
This is an isomorphism of Chow motives over $K$, with the complete finite
etale scheme $F[2]$ retained.  It requires no splitting hypothesis on
two-torsion.  Its geometric Hodge numbers are $h^{1,1}=h^{2,1}=15$.
\end{theorem}

\begin{proof}
The full equivariant K3 splitting proved in continuation 06 is
\[
 h(S)^+=\mathbf1+(\mathbf1+A)\mathbb L+\mathbb L^2,
 \qquad h(S)^-=M_E+A\epsilon\mathbb L.
\]
The fixed locus of $\iota$ is $C$, hence the center of the product blowup
is $C\times F[2]$, as a $K$-scheme.  The codimension-two blowup formula
adds $h(C)B\mathbb L$.  The involution acts trivially on this exceptional
motive because it acts trivially on the center and by the scalar $-1$ on
its rank-two normal bundle.  Quotient push-pull, divided by two, gives
\[
 h(X)=h(S)^+(\mathbf1+\mathbb L)+h(S)^-J+h(C)B\mathbb L.
\]
Use $h(C)=\mathbf1+H+\mathbb L$ from the retained equivariant torsor
comparison and collect summands.  The graph maps, exceptional projectors,
and polynomial correction of the retained rational motive proof are
unchanged; only the center is now the whole finite etale scheme $F[2]$.
After algebraic closure, $A$ has rank nine and $B$ rank four.  Thus
$b_2=2+9+4=15$ and $b_3=6+18+8=32$.  Since $h^{3,0}=1$, the asserted
Hodge numbers follow.
\end{proof}

\section{An explicit arithmetic Calabi--Yau with nondivisible cycles}
\label{sec:c07-fermat-cy}

Take $C=E$, $\lambda=3[O]$, and $F=E$.  The ordered-collinear-triple
surface is
\[
 A_\lambda=\{(P,Q,R)\in E^3:P+Q+R=0\}\simeq E^2.
\]
The threefold is birational to
$(A_\lambda\times E)/S_3$, where the permutation action on the first
factor is accompanied by $[-1]$ on the auxiliary elliptic factor for odd
permutations.  On the multiplicity lattice this is
$\mathrm{Std}\oplus\mathrm{sgn}$, of determinant one.  Thus
Theorem~\ref{thm:c07-finite-quotient-transfer} applies directly.

The actual degree-$81$ isogeny to the signed permutation realization is
\[
 \Phi(P,Q,T)=(P+2Q+T,-2P-Q+T,P-Q+T).
\]
Its coefficient matrix has determinant $9$.  Writing $R=-P-Q$, the three
coordinates are $(Q-R+T,R-P+T,P-Q+T)$, from which equivariance is immediate:
the target action is $\sigma\mapsto\operatorname{sgn}(\sigma)\sigma$.

\begin{proposition}[Where the infinite part lies in the elliptic cube]\label{entry116}\label{orig208-115}
\label{prop:c07-alternating-projector}
For $\ell>3$, let $\pi_1=\Delta_E-[O\times E]-[E\times O]$ and let
\[
 e=\pi_1^{\otimes3}\circ\frac16
        \sum_{\sigma\in S_3}\operatorname{sgn}(\sigma)\Gamma_\sigma.
\]
Its image in $\operatorname{CH}^2(E^3)/\ell$ has finite codimension.
The signed permutation action fixes this image pointwise.
\end{proposition}

\begin{proof}
Use the integral splitting
$h(E)=\mathbf1\oplus h^1(E)\oplus\mathbb L$ coming from $O$.
Every term of $1-\pi_1^{\otimes3}$ factors through a surface $E^2$,
with or without a Tate twist.  In codimension two its Chow group is a
summand of $\operatorname{CH}_0(E^2)$, $\operatorname{Pic}(E^2)$ or
$\operatorname{CH}^0(E^2)$, each finite modulo $\ell$ by the proof above.

For an ordinary transposition $t$, the quotient is
$\operatorname{Sym}^2(E)\times E$.  The Abel map
$\operatorname{Sym}^2(E)\to E$ is a $\mathbb P^1$-bundle, so its product
has finite codimension-two Chow group modulo $\ell$.  Degree-two
push-pull makes the $t$-invariant subspace finite.  Since
$\mathbb F_\ell[S_3]$ is semisimple, every nonsign simple representation
has a transposition-invariant vector.  Consequently all nonsign
isotypic components are finite-dimensional.  Equivalently, if
$A_0=\sum_t(1+t)/2$, where the sum runs over the three transpositions,
then $1-e_{\rm sgn}=A_0-2A_0^2/9$, an explicit group-algebra identity.

The inversion of an elliptic curve acts by $-1$ on $h^1(E)$, integrally.
Thus global inversion acts by $-1$ on $\pi_1^{\otimes3}$, while an odd
permutation acts by $-1$ on its sign-isotypic part.  Their product fixes
the image of $e$; even permutations do also.
\end{proof}

\begin{theorem}[All integral matrix correspondences]\label{entry117}\label{orig208-116}
\label{thm:c07-all-integer-matrices}
Let $\ell$ be odd and let $M\in\operatorname{Mat}_{3\times3}(\mathbb Z)$,
including a singular matrix.  Let $f_M:E^3\to E^3$ be the corresponding
homomorphism.  Both
\[
 (f_M)_*-\det(M)\,1\qquad\text{and}\qquad f_M^*-\det(M)\,1
\]
have finite-dimensional image on $V_\ell(E)$.
\end{theorem}
\begin{proof}
The complement of $\pi_1^{\otimes3}$ has finite-dimensional Chow group
modulo $\ell$, as proved in
Proposition~\ref{prop:c07-alternating-projector}; that part of its proof
uses no inverse of three.  On $h^1(E)$, multiplication by an integer $n$
acts as $n$ for both pullback and pushforward, integrally.  This follows
from the pointed Picard motive, or the Poincare-bundle identity for
multiplication.  Thus $\operatorname{diag}(n,1,1)$ acts as $n$ modulo
finite-rank operators.  Smith normal form expresses every nonsingular
$M$ as a product of two unimodular matrices and such diagonal matrices.
The determinant theorem handles the unimodular factors for pushforward;
pullback gives the same sign because their inverse has the same
determinant.  The two-sided-ideal property of finite-rank operators
finishes the nonsingular case, even when $\ell$ divides $\det M$.

If $M$ has rank $r\le2$, Smith normal form factors $f_M$ through $E^r$.
Pushforward on codimension-two cycles factors through
$\operatorname{CH}_1(E^r)/\ell$, and pullback factors through
$\operatorname{CH}^2(E^r)/\ell$.  These groups are finite for $r\le2$.
Pullback here is the usual pullback between smooth varieties, defined by
the graph, so it is available also for the nonflat homomorphism.  This
proves the assertion with determinant zero.
\end{proof}

\begin{theorem}[The full CM matrix group for the Fermat elliptic curve]\label{entry118}\label{orig208-117}
\label{thm:c07-cm-matrix-quotients}
Suppose $j(E)=0$, so that
$\operatorname{End}(E)=\mathcal O=\mathbb Z[\zeta_3]$ over $k$.
Every element of $\operatorname{SL}_3(\mathcal O)$ acts identically on
$V_\ell(E)$ modulo finite-rank operators, for every odd $\ell$.
For a finite subgroup $G\subset\operatorname{GL}_3(\mathcal O)$ and
$\ell>3$, let $W$ be a smooth projective model of $E^3/G$.  If
$\det_{\mathcal O}(G)=\{1\}$, then its Chow group modulo $\ell$ is
infinite exactly when $V_\ell(E)$ is infinite.  If that determinant
character is nontrivial, its Chow group modulo $\ell$ is finite.
The same assertion holds for finite affine groups with these linear
parts when also $\ell\nmid|G|$.
\end{theorem}
\begin{proof}
The ring $\mathcal O$ is Euclidean, so its special linear group is
generated by elementary matrices.  For $a\in\mathcal O$, an elementary
matrix $U_{ij}(a)$ factors as $(U_{ij}(a)D_i)D_i$.  The first factor has
the same reflection matrix $R(a,0)$ as above, now with an actual CM
endomorphism as coefficient.  The displayed splitting map $P(a,0)$ is
an isogeny of degree $\operatorname{Norm}_{\mathcal O/\mathbb Z}(4)=16$.
The quotient by the reflection is again smooth and dominated by
$E^2\times\mathbb P^1$.  Thus each reflection acts as $-1$ modulo finite
rank, and each elementary matrix acts as $1$.

For a unit $u\in\mathcal O^\times=\mu_6$, let $D(u)$ be its action in
the first elliptic factor.  Every invertible CM matrix differs from
$D(\det M)$ by a special linear matrix.  In the quotient by finite-rank
operators, $D(-1)=-1$.  Moreover
\[
 1+D(\zeta_3)+D(\zeta_3)^2=0
\]
there: on the cofinite $\pi_1^{\otimes3}$ summand this is the exact
endomorphism identity $1+\zeta_3+\zeta_3^2=0$ of the Picard motive.
For pushforward the CM automorphism is dualized, which replaces
$\zeta_3$ by its inverse and preserves this identity.  Averaging any
nontrivial subgroup of $\mu_6$ therefore gives zero; averaging the
trivial subgroup gives one.  The common-open proof of the finite-quotient
theorem applies.

Finally, a prime-order element of $\operatorname{GL}_3(\mathcal O)$ of
order $p\ne3$ has a primitive $p$th root of unity as an eigenvalue.
For $p\ne3$ the fields $\mathbb Q(\zeta_3)$ and $\mathbb Q(\zeta_p)$
have trivial intersection, so its minimal polynomial over
$\mathbb Q(\zeta_3)$ has degree $p-1\le3$.  Hence the only prime
divisors of $|G|$ are two and three.  Translations act trivially as in
Corollary~\ref{cor:c07-affine-quotients}, proving the affine version.
\end{proof}

\begin{theorem}[Fixed arithmetic Calabi--Yau specialization]\label{entry119}\label{orig208-118}
\label{thm:c07-fermat-nondivisible}
Let $E/\mathbb Q$ be $y^2=x^3+1$, let $C=E$ and $\lambda=3[O]$, and let
$X=X_{E,3O;E}/\mathbb Q$ be the threefold above.  For every algebraically
closed extension $k/\mathbb Q$ of characteristic zero and every prime
$\ell>5$,
\[
 \operatorname{CH}^2(X_k)/\ell,
 \qquad \operatorname{Griff}^2(X_k)/\ell,
 \qquad H^3_{\rm nr}(k(X_k)/k,\mathbb Z/\ell(2))
\]
are infinite.  Moreover
$\operatorname{Griff}^2(X_k)\otimes\mathbb Q$ is infinite-dimensional.
The threefold is defined over $\mathbb Q$, is smooth projective
Calabi--Yau, and has $h^{1,1}=h^{2,1}=15$.
\end{theorem}

\begin{proof}
Scavia's Theorem 1.2 in \emph{Varieties over $\overline{\mathbb Q}$ with
infinite Chow groups modulo almost all primes}, arXiv:2307.05729v2,
proves that $\operatorname{CH}^2(E_{
\mathrm{Fermat},k}^3)/\ell$ is infinite for every prime $\ell>5$ and every
algebraically closed characteristic-zero field $k$.  Our elliptic curve
has $j=0$ and is isomorphic over $k$ to that Fermat cubic.  Apply
Theorem~\ref{thm:c07-finite-quotient-transfer} to the order-six subgroup
$\mathrm{Std}\oplus\mathrm{sgn}\subset\operatorname{SL}_3(\mathbb Z)$.

All construction maps are defined over $\mathbb Q$: the ordered-triple
surface, its cyclic quotient and minimal K3 resolution, the residual
involution, the product with $E$, the blowup along $C\times E[2]$, and
the final involution quotient.  The use of the entire finite etale
two-torsion scheme makes descent independent of rational individual
two-torsion points.  In this example
\[
 h(E[2])=3\mathbf1+\epsilon,
 \qquad\epsilon=h(\mathbb Q(\sqrt{-3}))-\mathbf1.
\]
Indeed, the nonzero two-torsion abscissae are the roots of
$(x+1)(x^2-x+1)$.  The geometric smoothness and Calabi--Yau property are
the established Borcea--Voisin construction, and the Hodge numbers were
computed in Theorem~\ref{thm:c07-arbitrary-auxiliary-motive}.

For clarity, the relation with the Griffiths group includes finite
errors, rather than an asserted integral isomorphism.  Let $A^2$ denote
algebraically trivial cycles, $\operatorname{CH}^2_{\rm hom}$ denote
homologically trivial cycles, and let $N^2$ be the image of the integral
cycle-class map.  The group $A^2$ is divisible and $N^2$ is finitely
generated.  Hence
\[
 N^2[\ell]\longrightarrow\operatorname{Griff}^2(X_k)/\ell
 \longrightarrow\operatorname{CH}^2(X_k)/\ell
 \longrightarrow N^2/\ell\longrightarrow0
\]
is exact, with finite end groups.  Over a complex field this uses the
finite integral Betti lattice.  For arbitrary algebraically closed
extensions of $\overline{\mathbb Q}$, cycles modulo algebraic equivalence
and their homological classes are unchanged by extension: the connected
components of the relevant Chow schemes are geometric and every such
component has a $\overline{\mathbb Q}$-point.  This also justifies the same
statement without a cardinality restriction on $k$.

The Merkurjev--Suslin theorem makes
$\operatorname{CH}^2(X_k)[\ell]$ finite.  Divisibility of $A^2$ shows that
$\operatorname{Griff}^2(X_k)[\ell]$ is a quotient of
$\operatorname{CH}^2_{\rm hom}(X_k)[\ell]$, hence finite.  A group of finite
rational rank with finite $\ell$-torsion has finite quotient modulo
$\ell$: its torsion-free quotient has modulo-$\ell$ dimension bounded
by its rational rank, and its torsion subgroup has modulo-$\ell$
dimension bounded by its $\ell$-torsion rank.  Thus the infinite quotient
just proved forces infinite rational rank of the Griffiths group.

Finally, the Bloch--Ogus spectral sequence and Merkurjev--Suslin identify
an exact segment
\[
 H^3_{\rm et}(X_k,\mathbb Z/\ell(2))
 \longrightarrow H^3_{\rm nr}(k(X_k)/k,\mathbb Z/\ell(2))
 \longrightarrow\operatorname{CH}^2(X_k)/\ell
 \longrightarrow H^4_{\rm et}(X_k,\mathbb Z/\ell(2)).
\]
The last group is finite, so the unramified group is infinite.
\end{proof}

\begin{corollary}[The same criterion for Griffiths and unramified groups]\label{entry120}\label{orig208-119}
\label{cor:c07-other-cycle-invariants}
In both the integral and CM finite-quotient theorems, the finiteness or
infinitude assertion for $\operatorname{CH}^2(W)/\ell$ is equivalent to
the corresponding assertion for each of
\[
 \operatorname{Griff}^2(W)/\ell,
 \qquad H^3_{\rm nr}(k(W)/k,\mathbb Z/\ell(2)).
\]
In particular a nontrivial determinant character forces all three groups
to be finite under the stated prime hypotheses.
\end{corollary}
\begin{proof}
The Griffiths comparison has finite kernel and cokernel as above.  In
the displayed Bloch--Ogus segment, both etale cohomology end groups are
finite.  Exactness proves the same equivalence for unramified cohomology.
\end{proof}

\begin{corollary}[All determinant-one finite quotients of the Fermat cube]\label{entry121}\label{orig208-120}
\label{cor:c07-all-kummer}
Let $E/k$ have $j=0$, let $G\subset\operatorname{SL}_3(\mathbb Z[\zeta_3])$ be
finite, and let $W$ be any smooth projective model of $E^3/G$.  For every
prime $\ell>5$, the three groups in
Theorem~\ref{thm:c07-fermat-nondivisible}, with $W$ in place of $X_k$,
are infinite, and $\operatorname{Griff}^2(W)\otimes\mathbb Q$ is
infinite-dimensional.  In particular this holds for every generalized
Kummer Calabi--Yau threefold obtained by a projective crepant resolution
of such a quotient.  The existence of a crepant resolution is not needed
for the cycle theorem; a smooth projective model suffices.
\end{corollary}

\begin{proof}
Every prime divisor of $|G|$ is two or three.  Apply the CM matrix
finite-quotient theorem and the same Chow, Griffiths and unramified
comparisons.  This includes the diagonal $\mu_3^2$ quotients as well as
the integral signed permutation quotients.
\end{proof}

\begin{remark}[General elliptic curves and the older prime range]
\label{remark:general-elliptic-curves}
Schoen's \emph{The Chow group modulo $\ell$ for the triple product of a
general elliptic curve}, Asian J. Math. 4 (2000), Theorem 0.1, treats an
algebraically closed extension of $\mathbb Q$ and an elliptic curve whose
$j$-invariant is transcendental over $\mathbb Q$, for
$\ell\in\{5,7,11,13,17\}$.  The same finite-quotient theorem transfers
each of those precise primes to every determinant-one finite quotient.
This statement keeps that theorem's transcendence and prime hypotheses;
it is separate from Scavia's fixed arithmetic example.
\end{remark}

\section{The rational Griffiths summand and the arithmetic scope}
\label{sec:c07-griffiths-summand}

\begin{proposition}[The full rational Griffiths group in the repeated-curve case]\label{entry122}\label{orig208-121}
\label{prop:c07-rational-griffiths}
Over an algebraically closed characteristic-zero field, put
$N_E=\bigwedge^3 h^1(E)$ in the tensor category of Chow motives.  Its
realization is the ordinary $\operatorname{Sym}^3H^1(E)$ because
$h^1(E)$ is odd.  The explicit sign projector above realizes $N_E$.
For the threefold $X_{E,3O;E}$, the retained motive correspondences induce
\[
 \operatorname{Griff}^2(X_{E,3O;E})_{\mathbb Q}
 \simeq\operatorname{Griff}^2(N_E)
 \simeq\operatorname{Griff}^2(E^3)_{\mathbb Q}.
\]
\end{proposition}

\begin{proof}
The standard Schur identities for the odd two-dimensional elliptic
motive give
\[
 H^{\otimes3}=N_E\oplus2H\mathbb L,
 \qquad M_E\otimes H=N_E\oplus H\mathbb L.
\]
These identities are used here with rational coefficients.  For example,
$\operatorname{Sym}^2 H=\mathbb L$ and
$\operatorname{Sym}^3H=0$ in the categorical convention, and the
Littlewood--Richardson decomposition gives the formulas.
Every remaining summand of $h(E^3)$ factors through a surface in
codimension two, or through its Picard group after a Tate twist.  Its
homologically trivial cycles are algebraically trivial: for zero-cycles
on a connected surface this is the degree-zero group, and for divisors
it is $\operatorname{Pic}^0$.  Its Griffiths group therefore vanishes.
The same is true of the Tate and elliptic summands in
Theorem~\ref{thm:c07-arbitrary-auxiliary-motive}.  Algebraic and homological
equivalence are preserved by correspondences, proving both isomorphisms.
\end{proof}

If $j(E)=0$, the CM automorphism $\alpha$ of order three yields the rational
projector $(1+\alpha^{\otimes3}+\alpha^{2\otimes3})/3$ on $N_E$.  Its image
$T_E$ has rank two and Hodge types $(3,0)$ and $(0,3)$; the complementary
summand is $H\mathbb L$.  To see the latter assertion with its actual
projectors, extend the coefficient field to $\mathbb Q(\zeta_3)$ and
write $H=U\oplus\overline U$ using the two eigenprojectors of $\alpha$.
The polarization identifies $U\otimes\overline U=\mathbb L$.  The four
summands of $N_E$ are $U^3$, $U^2\overline U$, $U\overline U^2$, and
$\overline U^3$.  The displayed projector keeps the first and last; the
middle pair is $H\mathbb L$.  Both pairs descend under conjugation of
the coefficient field.  Consequently all of the rational Griffiths group
just exhibited lies in this rank-two CM Chow motive.  This is a rational
motivic conclusion.  The all-prime-$\ell>5$ nondivisibility statement was
proved by the geometric finite-quotient argument and does not depend on
an unproved integral upgrade of this CM decomposition.

The arithmetic theorem asserts infinitude after algebraic closure, already
over $\overline{\mathbb Q}$.  It makes no finite-generation assertion for
cycles over one fixed number field.  It concerns $\operatorname{CH}^2/\ell$,
not $\operatorname{CH}^2[\ell]$, which is finite here.  Scavia's construction
uses CM cycles and arithmetic Abel--Jacobi maps.  Graph correspondences,
the explicit projectors, and the quotient maps commute with Abel--Jacobi
realizations, but a chosen individual CM cycle's nonvanishing on $X$
requires checking its surviving projected class.  The present argument
proves that infinitely many independent projected classes survive, with
at most finite-dimensional errors at each fixed prime.

\begin{researchquestion}\label{entry123}
For the very general threefold in the genus-one construction, which integral correspondences split off the entire curve-generated summand of middle cohomology? Determine the least denominator for a Chow projector onto it.
\end{researchquestion}
\section{Brauer classes and twisted noncommutative crepant resolutions}
\label{sec:c07-brauer-classification}

Throughout this section the ground field is $\mathbb C$.
Let $C=V(f_3)\subset\mathbb P^2$ be a smooth plane cubic, and set
\[
 R_m=\mathbb C[x,y,z,w]/(w^m+f_3(x,y,z)),\qquad
 U_m=\operatorname{Spec}R_m\setminus\{0\},\qquad m\ge2.
\]
A twisted noncommutative crepant resolution (twisted NCCR) is a finite
reflexive order over its normal Gorenstein centre which is Azumaya in
codimension one, is maximal Cohen--Macaulay over the centre, and has finite
global dimension; see \cite[Definitions 2.1--2.2]{c208-BRVdBoverview}.
Its generic Brauer class is allowed to be nonzero.
Every centre and residue character in the results below is prescribed.

\begin{theorem}[Classification and the ordinary case]\label{entry124}\label{orig208-122}\label{thm:c07-brauer-main}
Put $n=m/\gcd(m,3)$.  Then
\[
 \operatorname{Br}(U_m)\simeq(\mathbb Z/n)^2.
\]
If a class admits a twisted NCCR over $R_m$, its exact order is $n$.
If $3\nmid m$, the converse holds: precisely the
\[
 J_2(m)=m^2\prod_{p\mid m}(1-p^{-2})
\]
classes of exact order $m$ admit twisted NCCRs, and each has a
degree-$m$ Sklyanin representative.  This classification includes
ungraded orders.  For every $m\ge2$,
\[
 R_m\text{ admits an ordinary NCCR}\quad\Longleftrightarrow\quad m=3.
\]
The primitive classes with $m=3k>3$ are constructed separately in
Theorem~\ref{thm:primitive-cubic-nccr} below.
\end{theorem}

The proof separates the classical positive constructions from the
obstruction for all other classes.  The obstruction uses the full
elliptic residue cover and applies to arbitrary orders through a
connected graded reference algebra.

\subsection{The quotient stacks and their Brauer groups}

\begin{proposition}\label{entry125}\label{orig208-123}\label{prop:c07-root-brauer}
If $3\nmid m$, use weights $(m,m,m,3)$ and put
$\mathcal X_m=[U_m/\mathbb G_m]$.  Then
\[
 \mathcal X_m\simeq\sqrt[m]{(\mathbb P^2,C)},\qquad
 \operatorname{Pic}(U_m)=0,\qquad
 \operatorname{Br}(U_m)\simeq
 \operatorname{Br}(\mathcal X_m)\simeq H^1(C,\mathbb Z/m).
\]
If $m=3k$, use the effective weights $(k,k,k,1)$ and define
\[
 S=\{t^3+f_3(x,y,z)=0\}\subset\mathbb P^3,\qquad D=\{t=0\}\subset S.
\]
The surface $S$ is a smooth cubic del Pezzo surface and $D\simeq C$.
The map $t=w^k$ identifies
\[
 [U_{3k}/\mathbb G_m]\simeq\mathcal Y_k:=\sqrt[k]{(S,D)}.
\]
Moreover,
\[
 \operatorname{Pic}(U_{3k})\simeq\mathbb Z^6,\qquad
 \operatorname{Br}(U_{3k})\simeq
 \operatorname{Br}(\mathcal Y_k)\simeq H^1(D,\mathbb Z/k).
\]
These identifications of Brauer groups are the residue identifications.
\end{proposition}

\begin{proof}
For the first root stack write $H$ for the plane hyperplane class and
$\Delta$ for the root divisor.  Its Picard group is
\[
 (\mathbb ZH\oplus\mathbb Z\Delta)/(m\Delta-3H)=\mathbb ZL,
 \qquad H=mL,\quad\Delta=3L,
\]
because $\gcd(m,3)=1$.  The punctured cone is the complement of the zero
section in the line bundle associated to $L$, up to the dual convention.
Picard homotopy invariance and localization give
$\operatorname{Pic}(U_m)=\operatorname{Pic}(\mathcal X_m)/\mathbb ZL=0$.

For $m=3k$, the coordinate $w$ supplies a $k$-th root of the hyperplane
section $t$, which proves the displayed quotient-stack identification.
The partial derivatives of the equation of $S$ show that it is smooth.
Put $H=-K_S=\mathcal O_S(1)$.  The standard cubic-surface calculation gives
$\operatorname{Pic}(S)\simeq\mathbb Z^7$, with $H$ primitive.  Hence
\[
 \operatorname{Pic}(\mathcal Y_k)
 =(\operatorname{Pic}(S)\oplus\mathbb Z\Delta)/(k\Delta-H).
\]
Here the cone line bundle is $L=\Delta$.  Quotienting by $\mathbb ZL$
gives $\operatorname{Pic}(S)/\mathbb ZH\simeq\mathbb Z^6$.

For either coarse map $\pi:\mathcal Z\to V$, with root order $r$ and
branch curve $C_V$, the cyclic geometric stabilizer has
\[
 R^1\pi_*\mathbb G_m=i_*\mathbb Z/r,\qquad
 R^2\pi_*\mathbb G_m=0.
\]
Here $V$ is $\mathbb P^2$ or $S$, both rational surfaces, so
$\operatorname{Br}(V)=0$ and $H^3(V,\mu_r)=0$.
Kummer shows that $H^3(V,\mathbb G_m)$ has no $r$-torsion.
Thus Leray gives
$\operatorname{Br}(\mathcal Z)=H^1(C_V,\mathbb Z/r)$.
Its identification with the residue is the root-stack residue
description in \cite[Theorem 1 and Proposition 5]{c208-BROesinghaus}.

Each $U_m$ is the punctured cone of an isolated three-dimensional
hypersurface singularity.  Milnor's connectivity theorem
\cite{c208-BRMilnor}, together with weighted radial contraction, gives
$\pi_1(U_m)=0$.  The long exact sequence of its $\mathbb C^*$-torsor
therefore gives $\pi_1(\mathcal Z)=0$.
Apply Kummer and localization to the zero section of the cone line bundle.
The possible Brauer residue lands in $H^1(\mathcal Z,\mathbb Z/q)=0$
for every $q$, while the preceding Gysin term is the Picard class of
that line bundle.  Homotopy invariance and the already computed Picard
quotient then give
$\operatorname{Br}(\mathcal Z)\simeq\operatorname{Br}(U_m)$.

All the torsion classes just computed have Azumaya representatives.
Indeed a Kummer lift is represented by a $\mu_q$-gerbe, again a smooth
Deligne--Mumford surface with projective coarse space.  The dimension-two
case of \cite[Theorem 2.2 and Remark 2.3]{c208-BRKreschVistoli} gives its
quotient-stack property, hence a vector bundle faithful on stabilizers.
Its central character summands, tensor products and duals supply a
nonzero bundle of central weight one.  Its endomorphism algebra descends
to the required Azumaya representative.
\end{proof}

\subsection{Every primitive class in the coprime case}

\begin{proposition}[Exact-centre Sklyanin realization]\label{entry126}\label{orig208-124}\label{prop:c07-sklyanin}
Suppose $\gcd(m,3)=1$.  Every exact-order-$m$ character
$\gamma\in H^1(C,\mathbb Z/m)$ has a Sklyanin twisted NCCR with centre
identified with the displayed $R_m$ and residue character exactly
$\gamma$.  Every class of order $e\mid m$ has generic period and index $e$.
\end{proposition}

\begin{proof}
The character $\gamma$ defines a connected cyclic etale cover
$\pi:E\to C$ of degree $m$, with specified deck generator $\tau$.
Riemann--Hurwitz makes $E$ elliptic.  Choose origins so that $\pi$ is
an isogeny.  Choose the translation $\sigma$ satisfying
$\sigma^{-3}=\tau$; multiplication by $-3$ is invertible modulo $m$.
Choose a line bundle $L$ of degree three with
\[
 \operatorname{Nm}_\pi L=\mathcal O_C(1).
\]
Such a bundle exists because the norm on $\operatorname{Pic}^0$ is an
isogeny and hence is surjective over $\mathbb C$.
The norm linearization identifies the product of the $m$ translates
of $L$ with $\pi^*\mathcal O_C(1)$.  Thus the descended degree-three
polarization is the prescribed plane embedding.

The geometric Sklyanin construction takes the kernel of
\[
 H^0(E,L)\otimes H^0(E,L)\longrightarrow
 H^0(E,L\otimes\sigma^*L)
\]
as its quadratic relations.  Since $\sigma$ is a translation of order
$m$ and is not a three-torsion translation, the resulting algebra
$S(E,L,\sigma)$ is a noetherian AS-regular domain of global dimension
three.  It has a central regular element $g$ of degree three and
$S/(g)=B(E,L,\sigma)$.
The centre theorem of Smith--Tate, with its descended polarization,
and its PI formulation in Walton--Wang--Yakimov give
\[
 Z(S)=\mathbb C[z_1,z_2,z_3,g]/(g^m+f_3(z_1,z_2,z_3)),
 \qquad \deg z_i=m,\quad\deg g=3,
\]
after linear coordinates and a scalar rescaling of $g$.
See \cite[\S2, Theorems 3.7 and 4.6--4.8]{c208-BRSmithTate} and
\cite[Proposition 2.31(3)]{c208-BRWWY}.
The norm condition is what fixes the actual central cubic.

We identify the character, including its generator.
Let $D_0$ be the degree-zero part of the graded division ring of $S$,
and put $F=\mathbb C(z_1/z_3,z_2/z_3)$.
Choose integers $a,b$ with $3a+mb=1$ and put $T=g^az_3^b$.
It is central of degree one, and
\[
 Q_{\mathrm{gr}}(S)=D_0[T,T^{-1}],\qquad
 \operatorname{Frac}(S)=D_0(T),\qquad Z(D_0)=F.
\]
If $f_0=f_3(z_1/z_3,z_2/z_3,1)$, the inverse coordinate maps are
$z_3=(-f_0)^{-a}T^m$ and $g=(-f_0)^bT^3$.
The division algebra $D_0$ has degree $m$.

The $g$-adic valuation has residue field $\mathbb C(E)$ on its
degree-zero valuation ring.  For nonzero $s\in S_1$, the element
$v=gs^{-3}\in D_0$ has valuation one.  In the twisted homogeneous
coordinate ring, the degree-one quotient variable acts on
$\mathbb C(E)$ by $\sigma$, so
\[
 \overline{vav^{-1}}=\sigma^{-3}(a)=\tau(a)
 \quad(a\in\mathbb C(E)).
\]
The central element $g^m/z_3^3=-f_0$ has valuation $m$.
The residue extension and its distinguished generator are therefore
the prescribed cover and $\tau$.
The punctured Azumaya theorem
\cite[Theorem 1.3(1)]{c208-BRWWY} and descent to the root stack exclude any
additional plane divisorial ramification.  The residue identification
in Proposition~\ref{prop:c07-root-brauer} proves that the resulting
class is precisely $\gamma$.

For the depth condition, Sklyanin algebras are Auslander regular and
Cohen--Macaulay in the Gelfand--Kirillov sense
\cite[\S6]{c208-BRLevasseur}.  Finiteness over the centre and
\cite[Remark 4.3(ii), Theorems 4.8 and 3.7]{c208-BRBrownMacLeod}
make $S$ MCM over its centre and projective over
$P=\mathbb C[z_1,z_2,z_3]$.  Graded projectivity over $P$ is graded
freeness.  Its Hilbert series gives
\[
 H_{S/(z_1,z_2,z_3)}(t)=(1+t+\cdots+t^{m-1})^3,
\]
so $S$ has $P$-rank $m^3$ and central rank $m^2$.
The MCM assertion includes the vertex.  Global dimension is three,
and the algebra is Azumaya of degree $m$ throughout $U_m$ by the cited
Azumaya theorem.  This verifies every twisted-NCCR condition.

Finally, if $\gamma$ has order $e\mid m$ with $e>1$, repeat the construction
at order $e$ to obtain a degree-$e$ division algebra over the same plane
field $F$ with precisely that residue.  For $e=1$, use $F$ itself.
Its period is $e$, because
the residue has order $e$ and the degree is $e$.
Pullback to $\mathbb C(U_m)=F(T_m)$ gives the desired generic class.
A central division algebra remains division after adjoining a central
transcendental element: its polynomial algebra is a domain and so is
its central fraction localization.  Thus its index remains $e$.
\end{proof}

\subsection{The elliptic component of a nonprimitive class}

Let $V$ be either rational surface in Proposition~\ref{prop:c07-root-brauer},
let $C_V$ be its branch cubic, and write
$\mathcal Z_r=\sqrt[r]{(V,C_V)}$.
If a class $\beta_r$ has exact order $e\mid r$, let
$E_e\to C_V$ be its connected cyclic residue cover of degree $e$;
for $e=1$ put $E_1=C_V$.  Every $E_e$ is elliptic.

\begin{proposition}\label{entry127}\label{orig208-125}\label{prop:c07-elliptic-sod}
With $d=r/e$, there is a semiorthogonal decomposition
\[
 \operatorname{Perf}(\mathcal Z_r,\beta_r)
 =
 \left\langle
 \operatorname{Perf}(E_e)_{d-1},\ldots,
 \operatorname{Perf}(E_e)_1,
 \operatorname{Perf}(\mathcal Z_e,\beta_e)
 \right\rangle.
\]
Here $\beta_e$ is the class with the same character viewed in
$H^1(C_V,\mathbb Z/e)$, and its pullback is $\beta_r$.
\end{proposition}

\begin{proof}
If $\Delta_e$ denotes the root divisor, there is an actual factorization
\[
 \mathcal Z_r=\sqrt[d]{(\mathcal Z_e,\Delta_e)}
 \longrightarrow\mathcal Z_e.
\]
Residues identify its Brauer pullback with
$a\bmod e\mapsto da\bmod r$.
The root-stack decomposition
\cite[Theorem 4.7]{c208-BRBerghLuntsSchnuerer} is linear over the base and
applies with coefficients in an Azumaya representative of $\beta_e$.
Its functors are pullback and
$F\mapsto j_*(q^*F\otimes M^i)$, $i=d-1,\ldots,1$, where
$M$ is the universal root line and
$q:\Delta_r\to\Delta_e$.
The extra components are therefore copies of
$\operatorname{Perf}(\Delta_e,\beta_e|_{\Delta_e})$.

Etale locally on $C_V$, this last category has $e$ character summands,
indexed by $\widehat{\mu_e}$.  The residue cocycle translates these
labels; its transitivity follows from exact order $e$.
Their parameter space is exactly $E_e\to C_V$.
The remaining scalar descent cocycle is a Brauer class on $E_e$.
Tsen's theorem and purity make $\operatorname{Br}(E_e)=0$.
Choosing a splitting identifies the entire divisor category with
$\operatorname{Perf}(E_e)$.
This keeps both the actual residue cover and the specified root
embeddings.
\end{proof}

\begin{corollary}\label{entry128}\label{orig208-126}\label{cor:c07-brauer-additive}
Suppose $3\nmid m$, let $e$ be the order of the class, and put $d=m/e$.
For every additive invariant $I$ of smooth proper dg categories,
\[
 I(\operatorname{Perf}(\mathcal X_m,\beta_m))
 \simeq I(\mathbb C)^{\oplus3}\oplus I(E_e)^{\oplus(d-1)}.
\]
In particular
\[
 K_0(\mathcal X_m,\beta_m)
 \simeq\mathbb Z^3\oplus K_0(E_e)^{\oplus(d-1)},
\qquad
 \dim HH_i=
 \begin{cases}
 2d+1&i=0,\\
 d-1&i=1,-1,\\
 0&\text{otherwise}.
 \end{cases}
\]
Thus $e=m/(1+\dim HH_1)$.
\end{corollary}

\begin{proof}
The primitive category at order $e$ is the noncommutative projective
plane of its Sklyanin algebra and has the classical full strong
exceptional collection
$\mathcal O,\mathcal O(1),\mathcal O(2)$
\cite[Proposition 19]{c208-BRBelmans}.
Fullness follows from the sheafified Koszul resolution and finite
graded free resolutions; AS-Gorenstein duality of parameter three
gives the required cohomology vanishings among these shifts.
For $e=1$, use the ordinary Beilinson collection on $\mathbb P^2$.
Additivity gives the first assertion.  For an elliptic curve,
$K_0(E_e)=\mathbb Z\oplus\operatorname{Pic}(E_e)$ and the
Hochschild--Kostant--Rosenberg formula gives dimensions $1,2,1$
in degrees $-1,0,1$.
\end{proof}

\subsection{An obstruction for arbitrary orders on isolated cones}

\begin{theorem}[Grothendieck-group obstruction]\label{entry129}\label{orig208-127}\label{thm:c07-general-cone}
Let $R=\bigoplus_{i\ge0}R_i$ be a finitely generated normal
$\mathbb C$-domain with $R_0=\mathbb C$, dimension $d\ge3$, and regular
punctured spectrum $U$.  Put $\mathcal Z=[U/\mathbb G_m]$.
Let $\beta$ be an actual Azumaya Brauer class on $\mathcal Z$.
If its pullback to $U$ is represented by a finite reflexive $R$-order
which is Azumaya in codimension one, MCM over $R$, and of finite
global dimension, then
\[
 K_0(\operatorname{Perf}(\mathcal Z,\beta))
\]
is a finitely generated abelian group.
In particular an admissible positive-genus curve in this category
excludes every such order, including ungraded orders.
\end{theorem}

\begin{proof}
\emph{A connected reference order.}
Pull an Azumaya representative of $\beta$ to $U$ and extend it
reflexively across the vertex.  The resulting algebra $A_0$ is
finite over $R$ and inherits its equivariance, hence a
$\mathbb Z$-grading bounded below with finite-dimensional pieces.
Choose $N$ so that $R_+^NA_0$ has strictly positive degrees, and set
\[
 B=R+R_+^NA_0\subset A_0.
\]
It is a unital algebra since $(R_+^NA_0)^2\subset R_+^NA_0$.
It is finite over $R$, noetherian, and connected positively graded.
Moreover $B|_U=A_0|_U$, because $R_+\mathcal O_U=\mathcal O_U$.
Normality and generic central simplicity give $Z(B)=R$.
No MCM property of $B$ is required.

\emph{Rigidity.}
Let $A$ be a candidate order.  It is Azumaya on all of $U$:
over a regular local ring, MCM makes $A$ free; the multiplication map
$A\otimes A^{\mathrm{op}}\to\operatorname{End}_R(A)$ is then a square
matrix invertible in codimension one.  Its determinant is a unit,
since a nonzero nonunit has a height-one zero.
Choose a Morita bimodule on $U$ and extend it reflexively to a finite
$B$-module $M$.  Hartogs extension gives
$\operatorname{End}_B(M)=A$.
Since $d\ge3$,
\[
 H^1(U,A|_U)=H^2_{\{0\}}(A)=0.
\]
A self-extension of $M$ splits on $U$.  Its middle term is reflexive
by the depth lemma, so the splitting and its $B$-linearity extend.
Hence $\operatorname{Ext}^1_B(M,M)=0$.

\emph{Gradability while retaining the lift.}
The positive and central adic topologies on $B$ are equivalent.
Complete at the vertex.  The gradability theorem
\cite[Proposition 7.1 in the author preprint]{c208-BRKellerMurfetVdB}
provides a finite graded $B$-module $N$ with
$\widehat N\simeq\widehat M$.
Put $A^{\mathrm{gr}}=\operatorname{End}_B(N)$.
It is finite over $R$, with bounded-below grading, and
$\widehat{A^{\mathrm{gr}}}\simeq\widehat A$.

The module $N$ is reflexive and projective over $B$ on $U$.
To check this, localize at the vertex and then use faithful flat
completion.  A homogeneous failure component away from the vertex
has a nonvertex homogeneous generic prime contained in the vertex
ideal.  A prime above it in the completion is still nonclosed,
contradicting the corresponding property of $\widehat M$.
Equivalently, reflexivity is checked by the graded map $N\to N^{**}$;
completion is conservative on finite graded modules of a positive cone.
Thus $N|_U$ is an equivariant projective generator for $B|_U$.
Its Morita equivalence descends and retains the chosen $\beta$:
\[
 D^b(\operatorname{qgr}A^{\mathrm{gr}})
 \simeq\operatorname{Perf}(\mathcal Z,\beta).
\]
There is no use here of injectivity of a completed Brauer map.

\emph{Finite graded resolutions.}
We give the needed argument without assuming a general invariance
of global dimension under completion.
For any bounded-below algebra $G$ finite over the positive centre $R$,
let $J$ be the inverse image of
$\operatorname{rad}(G/R_+G)$.
The ideal $(R_+G)\cap G_0$ is nilpotent, since a long product has a
positive central factor whose opposite degree lies below the bound
for $G$.  Consequently $J\cap G_0$ is nilpotent.
The finite-dimensional graded semisimple quotient $G/J$ has finitely
many graded simple modules up to shift.  Its degree-zero primitive
idempotents lift to $G_0$, so graded Nakayama gives graded projective
covers and minimal graded projective resolutions.
Every finite graded projective is a sum of shifts of finitely many
such projectives.

Apply this to $G=A^{\mathrm{gr}}$.  Its graded simple modules remain
simple after forgetting the grading: a finite-dimensional
$\mathbb Z$-graded division algebra is concentrated in degree zero.
After completion they are simples of $\widehat A$, supported at the
vertex, hence already modules over the original $A$.
If $D$ bounds the right global dimension of $A$, tensoring their
finite $A$-resolutions with the flat central completion gives
completed resolutions of length at most $D$.
Completed minimal graded resolutions remain minimal, because
$\widehat J=\operatorname{rad}(\widehat G)$.
They therefore terminate by degree $D$, as do the original graded
resolutions by conservativity of completion.
Thus the right module $G/J$ has projective dimension at most $D$.
Tensoring it with a minimal graded left resolution makes all
differentials zero.  Tor vanishing above $D$ and graded Nakayama
then terminate every finite graded left resolution.

\emph{The Grothendieck group.}
It follows that $K_0(\operatorname{qgr}G)$ is generated by finitely
many projective classes as a $\mathbb Z[t,t^{-1}]$-module.
Choose a homogeneous system of parameters of degrees $a_1,\ldots,a_d$.
Its Koszul complex is exact on $U$, since its common zero is the
vertex, and hence
\[
 \prod_{i=1}^d(1-t^{a_i})\,K_0(\operatorname{qgr}G)=0.
\]
The polynomial has unit leading and constant coefficients, so its
Laurent quotient is finite free over $\mathbb Z$.
This proves the required finite generation.
An admissible positive-genus curve would contribute
$\mathbb Z\oplus\operatorname{Pic}(E)$ as a direct summand, which
is not finitely generated.
\end{proof}

\subsection{Completion of the classification}

\begin{proof}[Proof of Theorem~\ref{thm:c07-brauer-main}]
The Brauer group was computed in
Proposition~\ref{prop:c07-root-brauer}.
Let a class have order $e\mid n$.
If $e<n$, Proposition~\ref{prop:c07-elliptic-sod} supplies
$n/e-1$ admissible elliptic components.  The actual Azumaya lift
exists by Proposition~\ref{prop:c07-root-brauer}, so
Theorem~\ref{thm:c07-general-cone} excludes every twisted NCCR of
that class.  If $3\nmid m$ and $e=m$, the exact-centre construction
in Proposition~\ref{prop:c07-sklyanin} supplies one.
The number of primitive elements of $(\mathbb Z/m)^2$ is $J_2(m)$.

An ordinary NCCR has zero Brauer class, of order one.
The necessary condition therefore forces
$m/\gcd(m,3)=1$, hence $m=3$.
Conversely $R_3$ is the anticanonical section ring of the smooth
cubic del Pezzo surface $S$.
The corrected del Pezzo construction
\cite[Propositions 7.2--7.3]{c208-BRVdBoriginal} gives an ordinary NCCR:
a suitable full exceptional collection pulls back to a tilting bundle
on $\operatorname{Tot}(K_S)$, whose endomorphism algebra is MCM and
has finite global dimension.
The existence assertion is classical; its hypotheses and the
classification by geometric helices are also recorded in
\cite[\S1.1, Theorem 1.1]{c208-BRNordskovaVdB}.
\end{proof}

\begin{remark}\label{rem:c07-brauer-scope}
For $3\nmid m$, generic index $e<m$ and existence of a twisted
NCCR are now completely distinguished.
For instance the order-$e$ reference algebra
$S_e[w]/(w^{m/e}-g)$ preserves the fixed centre and residue and is
MCM and punctured Azumaya, yet necessarily has infinite global
dimension.  No alternative MCM order of that class repairs this.
For $m=3k>3$, exact order $k$ is necessary.
Theorem~\ref{thm:primitive-cubic-nccr} now proves sufficiency by
constructing the required tilting bundles on the actual twisted
cubic-surface root stack.
\end{remark}

\section{Scope and normalization}

Let $K$ be a number field and let $\phi:E\to E'$ be an isogeny of elliptic
curves over $K$, of degree $d\geq1$.  Its dual is $\widehat\phi:E'\to E$.
All Mordell--Weil groups are the full groups over $K$.  Set
\[
 r=\operatorname{rank}E(K)=\operatorname{rank}E'(K),\qquad
 \tau_E=|E(K)_{\Tor}|.
\]
We use the absolute canonical height $\widehat h_E$ associated with the
principal polarization and the bilinear form
\[
 b_E(P,Q)=\frac{\widehat h_E(P+Q)-\widehat h_E(P)-\widehat h_E(Q)}2.
\]
Thus $b_E(P,P)=\widehat h_E(P)$ and
$\widehat h_{E'}(\phi P)=d\widehat h_E(P)$.
Let $R_E$ be the determinant of $b_E$ in a basis of
$\Lambda_E=E(K)/E(K)_{\Tor}$.  We put $R_E=1$ if $r=0$ and write
\[
 \mathcal M(E)=\frac{\tau_E^2}{R_E},\qquad
 \Theta_E(t)=\sum_{P\in E(K)}e^{-\pi t\widehat h_E(P)}\quad(t>0).
\]
The translated-theta and relative isogeny-product formulas use only
finite isogeny kernels on $\Sha(E/K)$. These kernels are finite because
the corresponding Selmer groups are finite. Finiteness of the full
$\Sha(E/K)$ is not an assumption of these formulas.

The finite abelian presentation in the source archive is an algebraic
model of the isogeny-kernel statements, with explicit maps. Its metric
family has variable Gram coefficients, translations, isogeny matrices
and dual characters. The written proofs below establish the assertions
in arbitrary Mordell--Weil rank for the arithmetic groups specified there.

\section{The finite quotient recovered by the whole theta family}

We first prove a lattice statement that applies to every finite quotient,
independently of its arithmetic origin.  Let
\[
 A=\mathbb Z^r\oplus T,\qquad \delta:A\longrightarrow S,
\]
where $T$ and $S$ are finite abelian groups.  Put $W=\im\delta$ and let $G$
be a positive definite real $r\times r$ matrix.  For $u\in\mathbb R^r$ and
$s\in S$ define the complete translated family
\begin{equation}\label{eq:theta-components}
 \Theta_s(t,u)=\sum_{\substack{(n,a)\in\mathbb Z^r\oplus T\\
                       \delta(n,a)=s}}
              e^{-\pi t(n+u)^TG(n+u)},\qquad
 \mu_{t,u}(s)=\frac{\Theta_s(t,u)}{\sum_{z\in S}\Theta_z(t,u)}.
\end{equation}
The denominator is positive.  The support of $\mu_{t,u}$ is exactly $W$ for
every $t>0$ and every $u$.

\begin{theorem}[Exact fixed algebra and full Poisson transform]\label{entry130}\label{orig208-128}
\label{thm:theta-quotient}
Let $P_{t,u}$ act on $\Fun(S,\mathbb C)$ by
\[
 (P_{t,u}f)(s)=\sum_{w\in S}\mu_{t,u}(w)f(s+w).
\]
Then the following assertions hold.
\begin{enumerate}
\item For every $t>0$ and every $u$, the fixed algebra, with its pointwise
product, is canonically
\[
 \ker(P_{t,u}-1)=\Fun(S/W,\mathbb C).
\]
The actual quotient map $S\to S/W$ retains the group law, so the group
$S/W$ is recovered, not only the dimension of its function algebra.
\item Let $\chi\in\widehat S$ and set
$\widehat\Theta_\chi(t,u)=\sum_s\chi(s)\Theta_s(t,u)$.
If $\chi\delta|_T\ne1$, then $\widehat\Theta_\chi=0$ identically.
Otherwise choose $\alpha_\chi\in\mathbb Q^r/\mathbb Z^r$ so that
$\chi(\delta(n,0))=e^{2\pi i\alpha_\chi\cdot n}$.  One has the exact identity
\begin{equation}\label{eq:full-Poisson}
 \widehat\Theta_\chi(t,u)=
 \frac{|T|}{t^{r/2}\sqrt{\det G}}
 \sum_{m\in\mathbb Z^r}
 e^{-\pi(m-\alpha_\chi)^TG^{-1}(m-\alpha_\chi)/t}
 e^{2\pi i(m-\alpha_\chi)\cdot u}.
\end{equation}
\item Uniformly for all $u\in\mathbb R^r$, as $t\downarrow0$,
\begin{equation}\label{eq:uniform-limit}
 \mu_{t,u}(s)=\frac{\mathbf1_W(s)}{|W|}+O(e^{-\epsilon/t})
\end{equation}
for some $\epsilon>0$.  The constants can be chosen uniformly when $G$
ranges in a fixed compact subset of the positive definite cone.
The limit of $P_{t,u}$ is the orthogonal averaging projector $P_W$ and
\[
 \operatorname{rank}P_W=\Tr(P_W)=|S/W|.
\]
\item In the group algebra $\mathbb Q[S]$, put
$e_W=|W|^{-1}\sum_{w\in W}[w]$.  The maps
\[
 \mathbb Q[S/W]\longrightarrow e_W\mathbb Q[S],\quad
 [s+W]\longmapsto e_W[s],\qquad
 e_W[s]\longmapsto[s+W]
\]
are inverse algebra isomorphisms.  These actual maps and the quotient group
law determine the transported Hopf structure on the corner; the corner is
not being declared a subcoalgebra of the original group algebra.
\end{enumerate}
\end{theorem}

\begin{proof}
Every $s\in W$ is represented by some $(n,a)$, whose summand is strictly
positive.  No element outside $W$ is represented.  A character $\chi$ is an
eigenvector for $P_{t,u}$ with eigenvalue
$\widehat\mu_{t,u}(\chi)=\sum_w\mu_{t,u}(w)\chi(w)$.
This is an average with strictly positive weights on all of $W$ and contains
$\chi(0)=1$.  Equality $\widehat\mu_{t,u}(\chi)=1$ holds precisely when
$\chi|_W=1$; if $\chi|_W\ne1$, its modulus is strictly less than one.
The fixed characters therefore form exactly $W^\perp=\widehat{S/W}$.
Equivalently, the fixed functions are exactly the functions constant on
cosets of $W$.  Their pointwise product and the actual quotient give (1).

Sum first over $T$.  Character orthogonality gives zero unless
$\chi\delta|_T=1$, in which case the sum is
\[
 |T|\sum_{n\in\mathbb Z^r}
 e^{-\pi t(n+u)^TG(n+u)}e^{2\pi i\alpha_\chi\cdot n}.
\]
The Fourier transform of this translated and modulated Gaussian gives
\eqref{eq:full-Poisson}, including its displayed phase.  All series converge
absolutely.  The zero-frequency term exists exactly when
$\alpha_\chi=0$, which, together with the torsion condition, is equivalent
to $\chi|_W=1$.  Its value is $|T|/(t^{r/2}\sqrt{\det G})$.
For each of the finitely many other characters the dual translated lattice
has a strictly positive minimum norm.  Gaussian tail bounds give an
exponentially small remainder after factoring out $t^{-r/2}$.
The phase has modulus one, so the bound is uniform in $u$.  Compactness in
the positive definite cone gives the stated metric-uniform version.
Finite Fourier inversion proves (3).  For $r=0$ the normalized law is
already uniform on $W$, so the assertion is exact with zero remainder.

Finally, $e_W^2=e_W$, $e_W[s]=e_W[t]$ precisely when $s-t\in W$, and the
disjoint cosets have disjoint supports in the group basis.  Thus the stated
maps are well-defined inverse algebra maps, proving (4).
\end{proof}

\begin{corollary}[The isogeny obstruction as a fixed algebra]\label{entry131}\label{orig208-129}
\label{cor:sha-fixed}
Use the Kummer map
\[
 \delta_\phi:E'(K)\longrightarrow S_\phi=\Sel^\phi(E/K),\qquad
 W_\phi=\delta_\phi(E'(K)).
\]
Apply the theorem with the height lattice of $E'$.  At every positive time,
\begin{equation}\label{eq:sha-fixed}
 \ker(P_{\phi,t,u}-1)
    =\Fun(\Sha(E/K)[\phi],\mathbb C)
\end{equation}
canonically through the standard Kummer exact sequence.  Moreover,
\begin{equation}\label{eq:sha-trace}
 |\Sha(E/K)[\phi]|
   =\lim_{t\downarrow0}\Tr(P_{\phi,t,u})
   =\lim_{t\downarrow0}
     \frac{|S_\phi|\Theta_{0,\phi}(t,u)}{\Theta_{E'}(t,u)}.
\end{equation}
The full labelled family, its original addition law, and the fixed algebra
recover the finite group $\Sha(E/K)[\phi]$.
\end{corollary}

\begin{proof}
The exact sequence
\[
 0\longrightarrow E'(K)/\phi E(K)\longrightarrow\Sel^\phi(E/K)
 \longrightarrow\Sha(E/K)[\phi]\longrightarrow0
\]
identifies $S_\phi/W_\phi$ with the stated kernel.  The preceding theorem
applies.  Translation by a nonzero element of $S_\phi$ has zero regular
trace, and translation by zero has trace $|S_\phi|$.  Hence
$\Tr(P_{\phi,t,u})=|S_\phi|\mu_{t,u}(0)$ and the limit follows.
\end{proof}

\begin{remark}
This construction needs the exact Selmer-indexed global theta family.  Its
support contains the information about which Selmer classes have a rational
point.  The theorem supplies no effective finite stopping rule for finding
that support from unbounded point searches.  The finite Fourier transform
and the fixed-algebra description introduce no hidden proof of finiteness
of $\Sha$ or of a general rank algorithm.
\end{remark}

\begin{corollary}[All prime-power obstruction groups]\label{entry132}\label{orig208-130}
\label{cor:sha-prime-tower}
For every prime $p$, apply the preceding construction to $[p^n]$ for all
$n\geq1$, retaining the natural maps of Kummer exact sequences.  The resulting
fixed algebras with their labelled quotient maps recover the entire compatible
system $\Sha(E/K)[p^n]$ and hence $\Sha(E/K)[p^\infty]$ as a torsion group.
No finite stage is asserted to certify stabilization.
\end{corollary}

\begin{proof}
The Kummer exact sequences are functorial in the multiplication maps.
Their quotients therefore retain the actual inclusions
$\Sha[p^n]\to\Sha[p^{n+1}]$ and the multiplication maps in the reverse
direction.  Their direct limit under the inclusions is the $p$-primary
subgroup by definition.  The preceding theorem recovers each positioned
quotient, rather than only its abstract order.
\end{proof}

\section{An unconditional arithmetic product formula}

Write
\[
 c=|E(K)[\phi]|,\quad \widehat c=|E'(K)[\widehat\phi]|,\quad
 q=|E'(K)/\phi E(K)|,\quad
 \widehat q=|E(K)/\widehat\phi E'(K)|.
\]
For every place $v$ of $K$ put
\[
 c_v(\phi)=
 \frac{|E'(K_v)/\phi E(K_v)|}{|E(K_v)[\phi]|},\qquad
 c(\phi)=\prod_v c_v(\phi).
\]
All but finitely many local factors are one.  In this section $c(\phi)$ is a
local product, whereas the unadorned $c$ is the global kernel order.

\begin{lemma}\label{entry133}\label{orig208-131}\label{lem:mass}
For every degree-$d$ isogeny,
\[
 q\widehat q=d^r c\widehat c,\qquad
 \frac{\mathcal M(E')}{\mathcal M(E)}
    =\frac{q^2}{c^2d^r}
    =\frac{\widehat c}{c}\frac{q}{\widehat q}.
\]
Also
\[
 \lim_{t\downarrow0}t^{r/2}\Theta_E(t)=\frac{\tau_E}{\sqrt{R_E}},
 \qquad
 \frac{\mathcal M(E')}{\mathcal M(E)}
    =\left(\lim_{t\downarrow0}\frac{\Theta_{E'}(t)}{\Theta_E(t)}\right)^2.
\]
\end{lemma}

\begin{proof}
Let $i=[\Lambda_{E'}:\phi\Lambda_E]$.  In integral bases the induced free
map is a matrix $F$ with $|\det F|=i$, and height functoriality says
\[
 F^TG_{E'}F=dG_E.
\]
Consequently $R_{E'}=d^rR_E/i^2$.  Since the inverse image of torsion under
an isogeny is torsion, the torsion quotient has size $c\tau_{E'}/\tau_E$.
Thus $q=ci\tau_{E'}/\tau_E$.  The dual free matrix $\widehat F$ satisfies
$\widehat FF=dI$, so $i\widehat i=d^r$.  Multiplication of the two formulas
for $q$ and $\widehat q$ proves the first identity, and the regulator formula
gives the others.  The theta limit is ordinary Gaussian Poisson summation,
or Theorem~\ref{thm:theta-quotient} with the trivial finite quotient.
\end{proof}

\begin{theorem}[Local factors, heights, and finite isogeny kernels]\label{entry134}\label{orig208-132}
\label{thm:arithmetic-product}
For every isogeny $\phi:E\to E'$ over a number field,
\begin{equation}\label{eq:main-product}
 \boxed{\quad
 \frac{\mathcal M(E')}{\mathcal M(E)}
 \frac{|\Sha(E/K)[\phi]|}{|\Sha(E'/K)[\widehat\phi]|}
 =\prod_v c_v(\phi).\quad}
\end{equation}
This holds in every Mordell--Weil rank and does not require the full
Tate--Shafarevich groups to be finite.  In terms of the exact theta operators,
\begin{equation}\label{eq:height-trace-product}
 \left(\lim_{t\downarrow0}\frac{\Theta_{E'}(t)}{\Theta_E(t)}\right)^2
 \frac{\lim_{t\downarrow0}\Tr(P_{\phi,t,0})}
      {\lim_{t\downarrow0}\Tr(P_{\widehat\phi,t,0})}
 =\prod_v c_v(\phi).
\end{equation}
\end{theorem}

\begin{proof}
The Cassels isogeny formula, equivalently the finite-module
Poitou--Tate cardinality formula for the mutually annihilating local
Kummer conditions, is
\begin{equation}\label{eq:Cassels}
 \frac{|\Sel^\phi(E/K)|}{|\Sel^{\widehat\phi}(E'/K)|}
   =\frac{c}{\widehat c}\prod_v c_v(\phi).
\end{equation}
This statement concerns finite Selmer groups and imposes no finiteness
assumption on full $\Sha$.  Its normalization agrees with
\cite[Section 6]{c208-MillerStoll} and \cite[(9.2)]{c208-BKLOS2019}.  The finite
kernel form is also the identity (7.3.1) in \cite[Chapter I, Section 7]{c208-Milne};
the finite-module duality argument proving that identity uses only the
finite isogeny kernels.  The full-$\Sha$ finiteness hypothesis is needed
there for the subsequent interpretation as the complete BSD quotient.

The two Kummer exact sequences give
\[
 |\Sel^\phi(E/K)|=q|\Sha(E/K)[\phi]|,\qquad
 |\Sel^{\widehat\phi}(E'/K)|=
       \widehat q|\Sha(E'/K)[\widehat\phi]|.
\]
Substitute these into \eqref{eq:Cassels}, and then use
Lemma~\ref{lem:mass}.  This proves \eqref{eq:main-product}.
Corollary~\ref{cor:sha-fixed} and the same lemma prove
\eqref{eq:height-trace-product}.
\end{proof}

\begin{remark}[Normalization]
For the orientation of the kernel factors in \eqref{eq:Cassels}, see
\cite[Eq.~(9.2)]{c208-BKLOS2019}, \cite[Section~6]{c208-MillerStoll} and
\cite[Eq.~(7.3.1)]{c208-Milne}. For a rational two-isogeny the two global
kernels both have order two.
\end{remark}

\begin{proposition}[Local measure interpretation]\label{entry135}\label{orig208-133}\label{prop:measures}
Choose nonzero invariant differentials $\omega$ and $\omega'$ with
$\phi^*\omega'=a\omega$, $a\in K^\times$.  Let $\nu_v(E,\omega)$ denote
the total local Haar measure obtained from $|\omega|_v$ and a fixed additive
Haar measure on $K_v$.  Then
\[
 c_v(\phi)=\frac{\nu_v(E',\omega')}
 {|a|_v\nu_v(E,\omega)},\qquad
 \prod_vc_v(\phi)=\prod_v\frac{\nu_v(E',\omega')}{\nu_v(E,\omega)}.
\]
At a finite place where both differentials are N\'eron minimal,
\[
 c_v(\phi)=\frac{c_v(E')}{c_v(E)}\,|a|_v^{-1},
\]
where the two $c_v(E)$ in the last formula are Tamagawa numbers.
Over $\mathbb Q$, with global minimal differentials and the full real
period $\Omega_E=\int_{E(\mathbb R)}|\omega_E|$,
\begin{equation}\label{eq:period-product}
 \prod_vc_v(\phi)=\frac{\Omega_{E'}}{\Omega_E}
                    \prod_p\frac{c_p(E')}{c_p(E)}.
\end{equation}
\end{proposition}

\begin{proof}
An isogeny is locally a differential isomorphism, with local Jacobian
$|a|_v$, and every point in its image has $|E(K_v)[\phi]|$ inverse images.
Consequently
\[
 \nu_v(E',\omega')=[E'(K_v):\phi E(K_v)]
       \frac{|a|_v}{|E(K_v)[\phi]|}\nu_v(E,\omega).
\]
The product formula for $a$ proves the second assertion.  With minimal
differentials, the measure of the identity-reduction subgroup is
$\#\widetilde E_{\rm ns}(k_v)/\#k_v$.  This factor agrees for isogenous
elliptic curves: at good reduction by the common Frobenius polynomial,
and at bad reduction by the common split multiplicative, nonsplit
multiplicative, or additive type of the connected group.  The remaining
component counts are the Tamagawa numbers.  Over $\mathbb Q$ the global
minimal differentials exist, and the archimedean total measure is the full
real period, proving \eqref{eq:period-product}.  This is also the
local-measure argument in \cite[Chapter I, Section 7]{c208-Milne}.
\end{proof}

\section{Transport to the exact tensor and cycle objects}

Let $E$ have a nonzero rational two-torsion point, and take the actual
degree-three polarization $3O$.  In the preceding constructions the
admissible rank-four decompositions form a finite free quotient of the
ordered open subset of $E^2$, with the centered height
\[
 h_{\rm dec}(P,Q)=2\bigl(\widehat h_E(P)+\widehat h_E(Q)
                               +\widehat h_E(P+Q)\bigr).
\]
Its Gram matrix is $2\begin{pmatrix}2&1\\1&2\end{pmatrix}\otimes G_E$.
For $r>0$, the coefficient in the previously proved counting asymptotic is
\[
 \kappa_{3,E}=
 \frac{\tau_E^2\pi^r}{24r!\,12^{r/2}R_E}.
\]
The actual signed ruling correspondences identify this height with the
Beilinson--Bloch height on the $A_2$ cycle lattice.  Its regulator is
$12^rR_E^2$, and the full $D_4$ ruling lattice has regulator $64^rR_E^4$.
These normalizations are proved in
Theorems~\ref{thm:tensor-cycle-height-isometry}
and~\ref{thm:full-d4-cycle-lattice}.

\begin{corollary}[Arithmetic identity for the decomposition density]\label{entry136}\label{orig208-134}
\label{cor:density-product}
For the marked two-isogeny $\phi:E\to E'=E/\langle P\rangle$, if $r>0$,
\begin{equation}\label{eq:density-product}
 \boxed{\quad
 \frac{\kappa_{3,E'}}{\kappa_{3,E}}
 \frac{|\Sha(E/K)[\phi]|}{|\Sha(E'/K)[\widehat\phi]|}
 =\prod_v c_v(\phi).\quad}
\end{equation}
The same formula is an identity for the covolumes of the exact $A_2$
cycle-height lattices after including their torsion factors.
\end{corollary}

\begin{proof}
The ranks agree under an isogeny, so the common factors in the formula for
$\kappa_{3,E}$ cancel, leaving $\mathcal M(E')/\mathcal M(E)$.
Theorem~\ref{thm:arithmetic-product} proves the claim.  For the cycle version,
$\sqrt{12^rR_E^2}=12^{r/2}R_E$, and the same cancellation applies.
The retained actual height isometry, rather than an abstract determinant
comparison, identifies the relevant lattices.
\end{proof}

\begin{remark}
For rank zero, use $\mathcal M(E)$ or the exact finite theta mass.
An admissible decomposition set may be empty, so a positive-rank density
coefficient must not be substituted for it.  For an unpointed genus-one
curve $C$, the subgroup supplied by actual degree-zero line bundles may
have finite index in $\operatorname{Jac}(C)(K)$.  The present full-Selmer
statement uses the full elliptic Mordell--Weil group.  Applying it to a
proper Picard subgroup requires retaining that subgroup and its index.
\end{remark}

\section{The remaining absolute comparison}

\begin{proposition}[An undetermined scalar in the relative identities]\label{entry137}\label{orig208-135}
\label{prop:scalar}
Fix an isogeny class of elliptic curves of common positive rank, its finite
Selmer and local isogeny data, and all compatible free isogeny matrices.
Every metric system $G_E$ satisfying
$F_\phi^TG_{E'}F_\phi=(\deg\phi)G_E$ gives, for every $c_0>0$, another
system $c_0G_E$ satisfying all the same equations,
all ratios \eqref{eq:main-product}, and all finite fixed-algebra and
Fourier-support conclusions above.  The theta family is reparameterized by
$t\mapsto c_0t$, while
\[
 R_E\mapsto c_0^rR_E,\qquad \mathcal M(E)\mapsto c_0^{-r}\mathcal M(E).
\]
Thus these relative identities and transforms alone leave at least a common
absolute positive scalar on the isogeny class undetermined.
\end{proposition}

\begin{proof}
Each assertion follows by substitution.  In the Fourier formula, the dual
metric scales by $c_0^{-1}$, so the entire Poisson identity remains valid.
The local and finite-group terms are unchanged.  Every relative regulator
ratio cancels the common factor $c_0^r$.
\end{proof}

The canonical arithmetic height itself has a prescribed normalization;
the proposition concerns what the displayed system of identities can
force about that normalization in relation to an analytic $L$-value.
It is not a claim that the actual arithmetic height may be chosen freely.
The recovered Tate module determines $L(E/K,s)$ and this function is constant
on the isogeny class.  The exact local identity above therefore supplies
relative arithmetic compatibility, while an absolute leading-value
comparison still requires an additional global argument.

For example, over $\mathbb Q$, if full $\Sha$ is finite, the Cassels--Tate
pairing identifies the ratio of its orders with the ratio of the two
finite isogeny kernels.  Equations \eqref{eq:main-product} and
\eqref{eq:period-product} imply that
\[
 \frac{\Omega_E\prod_pc_p(E)\,|\Sha(E)|}{\mathcal M(E)}
\]
is constant on the isogeny class.  This is the arithmetic side of the
classical isogeny invariance of BSD; its equality with
$\lim_{s\to1}L(E,s)/(s-1)^r$ remains a separate assertion.
The present work uses no equality of those two absolute quantities.

\begin{proposition}[The rank-one $D_4$ cycle theta function]\label{entry138}\label{orig208-136}
\label{prop:D4}
Suppose the full Mordell--Weil lattice has rank one, generated by a class
of canonical height $h>0$.  On the free full ruling-cycle lattice, let
\[
 Z_{\rm cyc}(s)=\sum_{0\ne z}H_X(z,z)^{-s}\qquad(\Re s>2).
\]
Then
\begin{equation}\label{eq:D4-zeta}
 Z_{\rm cyc}(s)=
 24(4h)^{-s}(1-2^{1-s})\zeta(s)\zeta(s-1).
\end{equation}
Consequently the ordinary unweighted Mellin transform of this cycle theta
function is an explicitly scaled Eisenstein expression.  It does not
supply the elliptic Hasse--Weil $L$-function.
\end{proposition}

\begin{proof}
The retained height theorem gives Gram matrix $2hB_{D_4}$.  Identify
$D_4$ with $\{x\in\mathbb Z^4:\sum x_i\equiv0\pmod2\}$ with its
ordinary Euclidean norm.  Its norm $2n$ vectors are all four-square
representations of $2n$, because $x_i^2\equiv x_i\pmod2$.
Jacobi's four-square identity gives
\[
 r_4(2n)=24\sum_{a\mid n,\ a\ {
m odd}}a.
\]
Their cycle height is $2h(2n)=4hn$.  Summing the absolutely convergent
Dirichlet series yields
\[
 Z_{\rm cyc}(s)=24(4h)^{-s}
     \sum_{a\text{ odd}}a^{1-s}\sum_{b\geq1}b^{-s},
\]
which is \eqref{eq:D4-zeta}.  In particular this function has a pole at
$s=2$, whereas the elliptic $L$-function over $\mathbb Q$ is entire.
The whole shifted and Selmer-labelled families contain further data, but
this calculation closes the unweighted Mellin route explicitly.
\end{proof}

\section{The scope of the arithmetic product formula}

The proved conclusions are the complete translated finite-Fourier
description, the exact fixed algebra identifying finite $\Sha$ kernels,
the all-rank arithmetic product formula for height masses and decomposition
densities, and the explicit rank-one cycle Mellin transform.
Their classical inputs are Gaussian Poisson summation, the Kummer exact
sequence, the Cassels/Poitou--Tate isogeny formula, and Jacobi's identity.
The transport into the exact tensor and cycle objects uses the previously
proved actual height isometries.  No novelty claim is made for the
classical inputs or for BSD's isogeny invariance.

An absolute formula relating the recovered elliptic $L$-function to the
canonical cycle-height regulator in unrestricted rank remains open here.
The fixed-algebra construction specifies the finite arithmetic obstruction
that any such comparison must carry.  The local product identifies its
relative normalization, and Proposition~\ref{prop:scalar} identifies an
absolute normalization that the current relative system cannot fix.

\section{Unrestricted generalized Hodge support and exact CM coniveau}
\label{sec:c07-coniveau}

Van Hoften and Sempliner, following the October 2026 work of OpenAI,
prove the rational Hodge conjecture for every complex CM abelian variety
\cite[Theorem I]{c208-vHS26}. We combine their theorem with the
elliptic motive and with the actual character representations. In particular,
the field-independence hypothesis in the earlier generalized-Hodge result is
no longer needed. 

\begin{theorem}[Generalized Hodge support in the elliptic--CM category]\label{entry139}\label{orig208-137}
\label{thm:c07-ghc}
Let $A$ be a complex abelian variety isogenous to
\[
 A_{\rm CM}\times\prod_{i=1}^s E_i^{n_i},
\]
where $A_{\rm CM}$ is an arbitrary CM abelian variety and the $E_i$ are
pairwise nonisogenous elliptic curves without complex multiplication.
The rational generalized Hodge conjecture holds for $A$ and all its powers.
Consequently it holds for every finite mixed product of the Calabi--Yau
threefolds in this family, with arbitrary genus-one inputs and arbitrary
auxiliary elliptic curves. No independence assumption on CM fields is required.
\end{theorem}

\begin{proof}
We first establish the ordinary Hodge conjecture for every abelian variety in
the displayed class, including products with arbitrary additional CM factors.
Its Hodge group is the product of the CM Hodge torus and the groups
$\operatorname{SL}_2$ belonging to the distinct non-CM elliptic isogeny
classes. For the elliptic factors this is the usual product theorem; adding
the torus cannot create a common connected quotient with a semisimple factor.
Equivalently, Goursat's lemma applied to connected algebraic groups gives the
product. Invariant tensors therefore separate into CM invariant tensors and
invariant tensors for each $\operatorname{SL}_2$. The former are algebraic by
\cite[Theorem I]{c208-vHS26}; the latter are generated by the alternating pairings
and are algebraic divisor correspondences. K\"unneth projectors on abelian
varieties are algebraic, so this proves the ordinary Hodge conjecture for
every product required below.

Let $V$ be an irreducible rational Hodge substructure in the cohomology of
$A$. The representation theory of the split groups $\operatorname{SL}_2$
gives a factorization
\[
 V\simeq W\otimes\bigotimes_i\operatorname{Sym}^{a_i}H^1(E_i,\mathbb Q),
 \qquad a_i\geq0,
\]
where $W$ is a pure Hodge structure of CM type and incorporates every Tate
factor. This is the factorization used by Kahn in his proof for products of
elliptic curves \cite[pp.~27--28]{c208-KahnBanff}. Each symmetric power has nonzero
extreme Hodge pieces of types $(a_i,0)$ and $(0,a_i)$. Since the group factors
are independent, the least first and second Hodge indices of $V$ are exactly
the corresponding least indices of $W$.

Suppose $V$ has Hodge coniveau at least $c$. Then $W(c)$ is effective.
The effective-realization theorem of Hazama--Abdulali realizes $W(c)$ as a
direct summand of the cohomology of a CM abelian variety $B$, in its own
weight \cite{c208-AbdulaliCM}. The symmetric powers are summands of the
cohomology of the appropriate powers of the $E_i$. Thus $V(c)$ is a direct
summand of $H^{\deg V-2c}(Y,\mathbb Q)$ for an abelian variety $Y$ in the
same displayed class. The resulting Hodge map
\[
 H^{\deg V-2c}(Y,\mathbb Q)(-c)\longrightarrow H^{\deg V}(A,\mathbb Q)
\]
is algebraic by the ordinary Hodge theorem for $Y\times A$ proved above.
Its cycle lies in $\operatorname{CH}^{\dim Y+c}(Y\times A)$, so its
projection onto $A$ is supported in codimension at least $c$.
The correspondence formulation of coniveau therefore gives
$V\subseteq N^cH^{\deg V}(A,\mathbb Q)$. Semisimplicity of polarizable
Hodge structures completes the argument.

The explicit Chow motive of each threefold is a direct sum of
effective summands of products of elliptic curves, with nonnegative
Lefschetz twists. The same holds for every mixed product. Algebraic
correspondences transport coniveau with the indicated twist, so the theorem
for abelian sources proves the final assertion. This last step uses the
actual motive correspondences, rather than an equality of Hodge numbers.
\end{proof}

\begin{corollary}[Generalized Tate support]\label{entry140}\label{orig208-138}
\label{cor:c07-generalized-tate}
For any smooth members of the retained constructions over a finite field
of characteristic prime to the quotient orders, the generalized Tate
conjecture holds for all their finite mixed products. This applies in
particular to their compatible good reductions.
\end{corollary}

\begin{proof}
The retained quotient and blow-up correspondences give motives of abelian
type in these characteristics. Frobenius is semisimple on their
$\ell$-adic realizations. The CM Hodge theorem implies the Tate conjecture
for all finite-field abelian varieties, by Milne's theorem, as recorded in
\cite[Section~1.1.3]{c208-vHS26}. Hence the Tate conjecture holds for every product
of one of our motives with an arbitrary abelian variety. Kahn's
Honda--Tate correspondence criterion
\cite[Theorem~3]{c208-KahnBanff} now supplies the generalized Tate conjecture.
The assertion refers to geometric coniveau over the algebraic closure of
the finite field, as in that criterion.
\end{proof}

\subsection{The complete CM character formula}

Let $E_1,\ldots,E_t$ be elliptic curves with distinct imaginary quadratic
endomorphism fields $K_1,\ldots,K_t$. Put $L=K_1\cdots K_t$ and
$G=\operatorname{Gal}(L/\mathbb Q)$. For each $i$, let
$\chi_i:G\to\{1,-1\}$ be the character cutting out $K_i$. The map
\[
 G\longrightarrow\{1,-1\}^t,\qquad
 g\longmapsto(\chi_1(g),\ldots,\chi_t(g))
\]
is injective. After writing $1,-1$ as $0,1$, its image is a binary linear
code $C$. Complex conjugation gives the all-one word in $C$.

The Hodge group of $\prod_iE_i$ is the product of the norm-one tori of
the $K_i$, including when the fields are dependent. Indeed their rational
cocharacter spaces are pairwise distinct one-dimensional Galois characters
$\chi_i$. The Galois orbit of the Hodge cocharacter projects nontrivially
onto every constituent, and hence spans the direct sum. This verifies
that the character-orbit summand used next is irreducible over $\mathbb Q$.

For an integer vector $a=(a_1,\ldots,a_t)$, set $n=\sum_i|a_i|$.
Choose the extreme character $a_i$ in
$\operatorname{Sym}^{|a_i|}H^1(E_i)$. Its full Galois orbit defines a
rational irreducible CM Hodge summand $W_a$ in the tensor product of these
symmetric powers. The projector is algebraic: form the projectors onto
the CM embedding lines over $L$ and sum over the Galois orbit. They are
polynomials in the algebraic CM endomorphisms, followed by the usual
symmetrizing correspondences. Zero coordinates can be omitted.

\begin{theorem}[Exact coniveau from the squareclass code]\label{entry141}\label{orig208-139}
\label{thm:c07-code}
For every $b\geq0$, the geometric coniveau of the realization of
$W_a\otimes\mathbb L^b$ is exactly
\[
 b+\frac{\sum_i|a_i|-\max_{g\in G}\sum_i a_i\chi_i(g)}2
 =b+\min_{g\in G}\sum_{\chi_i(g)\ne\operatorname{sgn}(a_i)}|a_i|.
 \tag{\ensuremath{\ast}}
\]
Thus it is the weighted distance from the sign word of $a$ to the actual
squareclass code $C$, plus the Lefschetz twist. In particular the formula
determines the geometric coniveau of these summands inside mixed products
of these Calabi--Yau threefolds.
\end{theorem}

\begin{proof}
The circle weights in the orbit are $\sum_i a_i\chi_i(g)$. Its Hodge
types are consequently
\[
 \left(\frac{n+\sum_i a_i\chi_i(g)}2,
       \frac{n-\sum_i a_i\chi_i(g)}2\right).
\]
Complex conjugation negates every circle weight. The least Hodge index
is therefore the first expression in $(\ast)$ with $b=0$. For each $g$,
$|a_i|-a_i\chi_i(g)$ is zero when the signs agree and $2|a_i|$ when they
disagree, proving the distance expression. A Lefschetz twist raises both
indices by $b$. Theorem~\ref{thm:c07-ghc} identifies this Hodge coniveau
with geometric coniveau. The upper bound also follows directly from the
general inclusion of geometric coniveau into Hodge coniveau.

To place the summand in this family, use the retained
$h^1(E_i)\otimes\mathbb L$ summands in the threefold attached to $E_i$
and the standard auxiliary curve with split two-torsion. Their tensor
powers contain $W_a\otimes\mathbb L^n$. The projection and inclusion
maps are the actual ruling correspondences and CM idempotents.
\end{proof}

The independence assumption in the former proof has a precise meaning in
this formula. If the quadratic fields are jointly linearly disjoint,
$C=\mathbb F_2^t$, and every sign word has distance zero. If they are
dependent, a missing sign word has positive distance. Its effective Tate
twist cannot be realized in a smaller cohomological degree using powers of
the same elliptic curves: the corresponding torus character still requires
at least $\sum_i|a_i|$ copies of $H^1$. An auxiliary CM abelian variety
provides the effective realization used in the proof above.

The first example is already present in Kahn's 2014 notes
\cite[Theorem~9 and pp.~29--34]{c208-KahnBanff}. For
\[
 (K_1,K_2,K_3,K_4)
 =\bigl(\mathbb Q(i),\mathbb Q(\sqrt{-2}),
         \mathbb Q(\sqrt{-3}),\mathbb Q(\sqrt{-6})\bigr),
\]
$C$ is the even-parity code of length four. The odd sign orbit in
$\bigotimes_iH^1(E_i)$ has Hodge numbers $h^{3,1}=h^{1,3}=4$ and
coniveau one. Half its character weights form the CM type of Kahn's
auxiliary simple abelian fourfold. 

\subsection{A graph specialization}

The formula has a direct computational consequence whose input convention
must be specified. A \emph{compressed CM-character presentation} consists
of imaginary quadratic squareclasses given in an explicitly prime-factorized
binary basis, their complete relations obtained by row reduction, signed
integer multiplicities written in binary, and a Tate twist. Supplying
unfactored integers with an unverified relation matrix is not this encoding.
The presentation specifies
the preceding rational motive without expanding its Galois orbit or
writing equations for elliptic curves with those CM fields.

\begin{theorem}[A MAX CUT specialization]\label{entry142}\label{orig208-140}
\label{thm:c07-maxcut}
Let $\Gamma$ be a finite loopless graph with nonnegative integer edge weights and
total edge weight $W$. There is a compressed CM-character presentation
$M_\Gamma$, of weight $2W+1$, with
\[
 \operatorname{coniv}(M_\Gamma)=W-\operatorname{MaxCut}(\Gamma).
\]
The presentation is produced in time polynomial in the graph input.
Consequently, deciding whether this coniveau is at most a specified
integer is NP-complete for compressed CM-character presentations. The
statement concerns this stated encoding; it makes no polynomial-size
claim about expanded cohomology matrices, Hilbert class polynomials or
equations of the underlying CM elliptic curves.
\end{theorem}

\begin{proof}
Number the vertices $1,\ldots,v$ and choose distinct positive primes
$p_1,\ldots,p_v$. Use the anchor field $K_0=\mathbb Q(i)$ and the fields
$K_{ij}=\mathbb Q(\sqrt{-p_ip_j})$ for the edges of positive weight.
Give the anchor the signed multiplicity $W+1$ and edge $ij$ the signed
multiplicity $-w_{ij}$. All fields are imaginary quadratic, and their
squareclasses are distinct for a simple graph. Parallel edges may be
combined before this construction.

In the ambient multiquadratic extension
$\mathbb Q(i,\sqrt{p_1},\ldots,\sqrt{p_v})$, write a Galois element as
bits $(s_0,s_1,\ldots,s_v)$. The anchor character is $s_0$ and the edge
character is $s_0+s_i+s_j$. Restriction onto the compositum of the
displayed fields is surjective, so minimizing over these bits computes
the actual orbit minimum, even when the incidence presentation has a
kernel. Formula $(\ast)$ becomes
\[
 \min_{s_0,\ldots,s_v}
 \left((W+1)s_0+
       \sum_{ij}w_{ij}\,\mathbf 1_{s_0+s_i+s_j\ne1}\right).
\]
Every choice with $s_0=1$ has value at least $W+1$, while choices with
$s_0=0$ have value at most $W$. Thus $s_0=0$ in a minimizer. The remaining
sum is precisely the total weight of the uncut edges, proving the identity.
The field labels have polynomial bit size, and their relation matrix is
obtained by binary row reduction. Karp's MAX CUT decision problem
\cite{c208-Karp72} proves NP-hardness. Membership in NP follows by supplying
the Galois sign vector as a witness for the weighted-distance bound.
\end{proof}

The triangle has weight seven, maximum circle weight five and coniveau one.

\section{An arithmetic Calabi--Yau quotient with a constant elliptic summand}
\label{sec:c08-cm-quotient}

Throughout this section, $b,c\in\mathbb Q^\times$ and
\[
 E_a:y^2=x^3+a,\qquad H_a=h^1(E_a),\qquad
 \mathbb L=\mathbb Q(-1).
\]
All Chow motives have rational coefficients.  For $a\in\mathbb Q^\times$,
$\chi_a$ denotes the quadratic Artin motive of the squareclass of $a$;
when $a$ is a square, $\chi_a=\mathbf1$.  Put
\[
 \epsilon=\chi_{-3},\qquad
 D_a=\{O\}\amalg\operatorname{Spec}\mathbb Q[u]/(u^2-a).
\]
Thus $D_a$ is a degree-three finite etale scheme and
$h(D_a)=2\mathbf1+\chi_a$.  The group scheme $\mu_3$ acts on each $E_a$
by $(x,y)\mapsto(tx,y)$, with $t^3=1$.  Its fixed scheme is $D_a$.

Let
\[
 A_b=\{(P,Q,R)\in E_b^3:P+Q+R=0\}.
\]
The symmetric group $S_3$ permutes the three entries and acts on $E_c$
through its sign character.  The simultaneous $\mu_3$ action on
$A_b\times E_c$ commutes with $S_3$.  In coordinates $(P,Q;T)$, with
$R=-P-Q$, generators of $S_3$ are
\begin{equation}\label{eq:c08-integral-action}
 r=\begin{pmatrix}0&1&0\\-1&-1&0\\0&0&1\end{pmatrix},
 \qquad
 s=\begin{pmatrix}0&1&0\\1&0&0\\0&0&-1\end{pmatrix}.
\end{equation}
Both determinants are one.  The diagonal CM scalar has determinant
$\zeta^3=1$.  These are the actual integral endomorphisms of the product,
so their finite kernels retain the original integral lattice.

Set
\[
 M_b=\operatorname{im}\left(\frac{1-\tau}{2}:H_b\otimes H_b
                       \longrightarrow H_b\otimes H_b\right),
 \qquad
 T_{b,b,c}=(M_b\otimes H_c)^{\mu_3}.
\]
Here $\tau$ is geometric interchange.  The realization of $M_b$ is the
ordinary symmetric square of $H^1(E_b)$.  The averaging projector defining
$T_{b,b,c}$ is defined over $\mathbb Q$: over $\mathbb Q(\zeta)$ it is
$(1+\alpha+\alpha^2)/3$, and the sum descends.  It has rank two and Hodge
types $(3,0)$ and $(0,3)$.

\begin{theorem}[The full arithmetic quotient motive]\label{entry143}\label{orig208-141}
\label{thm:c08-full-quotient-motive}
There is a smooth projective crepant resolution over $\mathbb Q$
\[
 Y_{b,c}\longrightarrow (A_b\times E_c)/(S_3\times\mu_3).
\]
It is a simply connected Calabi--Yau threefold, with
\[
 (h^{1,1},h^{2,1})=(27,3),\qquad e(Y_{b,c})=48.
\]
Define the rank-$27$ Artin motive
\begin{equation}\label{eq:c08-even-artin}
 P_{b,c}=19\mathbf1+4\chi_b+\chi_{-3b}+2\chi_{-3c}+\chi_{bc}.
\end{equation}
Then its full Chow motive over $\mathbb Q$ is
\begin{align}
 h(Y_{b,c})\simeq{}&\mathbf1+P_{b,c}\mathbb L
       +T_{b,b,c}
       +H_{bc^2}\mathbb L+H_{16b^2c}\mathbb L
       +H_{16b^5c}\mathbb L\notag\\
       &+P_{b,c}\mathbb L^2+\mathbb L^3.
 \label{eq:c08-full-chow}
\end{align}
The splitting is supplied by quotient graphs, the exceptional divisor
correspondences, the explicit elliptic quotient maps below, and the
rational three-isogeny $E_a\to E_{-27a}$.  It commutes with extension of
the ground field.
\end{theorem}

\subsection{The existing smooth threefold and its equivariance}

Let $S_b$ be the minimal K3 resolution of $A_b/\langle r\rangle$,
and let $\iota$ be the involution induced by a transposition.  Its fixed
curve is $C_b\simeq E_b$, compatibly with the CM action.  The existing
threefold from continuation 07 is
\[
 X_{b,c}=\operatorname{Bl}_{C_b\times E_c[2]}(S_b\times E_c)
               /\langle\iota\times[-1]\rangle.
\]
It is a smooth projective crepant resolution of
$(A_b\times E_c)/S_3$.  The CM action extends to $S_b$, preserves its
fixed curve $C_b$, and therefore extends to $X_{b,c}$.  The construction
uses minimal surface resolution, invariant smooth centers and quotient
maps, so it is functorial for this action and is defined over $\mathbb Q$.

The full elliptic quotient motive, with its finite schemes retained, is
\begin{align}
 h(X_{b,c})\simeq{}&\mathbf1+(2\mathbf1+A+B)\mathbb L
          +M_b\otimes H_c+A\epsilon H_c\mathbb L+B H_b\mathbb L
          \notag\\
          &+(2\mathbf1+A+B)\mathbb L^2+\mathbb L^3,
 \qquad A=h(E_b[3]),\quad B=h(E_c[2]).
 \label{eq:c08-existing-X}
\end{align}
This decomposition is CM-equivariant.  Indeed, the quotient graphs and
their transposes commute with CM.  The exceptional projectors use the
inverse intersection matrix of each $A_2$ chain and the actual finite
component schemes.  CM transports these chains equivariantly and fixes
their divisor classes whenever it fixes their labels.  The degree-zero
projector can be formed from a CM-invariant rational zero-cycle of degree
one.  More explicitly, let $N$ denote the displayed right-hand motive,
with its geometric CM action, and let $f:N\to h(X_{b,c})$ and
$g:h(X_{b,c})\to N$ be the graph and exceptional correspondences before
the nilpotence correction.  Their cohomological realizations are mutually
inverse and commute with CM.  Over $\mathbb Q(\zeta)$ replace them by
\[
 \overline f=\frac13\sum_{j=0}^2\alpha_X^j f\alpha_N^{-j},\qquad
 \overline g=\frac13\sum_{j=0}^2\alpha_N^j g\alpha_X^{-j}.
\]
These sums descend to $\mathbb Q$ and commute with the group-scheme
action.  Finite dimensionality makes
$\overline g\overline f-1$ nilpotent, so its finite geometric-series
inverse gives
$g'=(\overline g\overline f)^{-1}\overline g$ and
$g'\overline f=1$.  The complementary idempotent
$1-\overline f g'$ is homologically trivial, hence nilpotent and therefore
zero.  All these corrections are polynomials in equivariant
correspondences.  Thus the Chow isomorphism itself is CM-equivariant;
equivariance is imposed before the correction, rather than inferred only
from its cohomological realization.

The factor $\epsilon$ in \eqref{eq:c08-existing-X} records a particular
geometric descent datum.  The two branches of the earlier constant
$C_3\subset S_3$ resolution are interchanged over
$\mathbb Q(\sqrt{-3})$.  Their difference contributes the Artin factor
$\epsilon$.  It remains present until the rational three-isogeny is
applied below.

\subsection{The complete fixed locus on the K3 surface}

Work first over $\overline{\mathbb Q}$ and write $\alpha$ for the CM
automorphism corresponding to $\zeta$.  A point of $A_b/\langle r\rangle$
fixed by $\alpha$ has a lift $a$ satisfying $\alpha a=r^j a$ for some
$j\in\{0,1,2\}$.  The two positive-dimensional sources are the eigengraphs
\[
 G_+=\{(P,\alpha P):P\in E_b\},\qquad
 G_-=\{(P,\alpha^2P):P\in E_b\}.
\]
The action of $r$ on either graph is a nontrivial order-three CM action.
Its quotient is $E_b/\mu_3\simeq\mathbb P^1$, with coordinate $y$.
The two strict transforms in $S_b$ are disjoint rational curves.  Galois
interchanges them by $\epsilon$, and $\iota$ interchanges them while
preserving the coordinate $y$.

The intersection of the two graphs in $A_b$ is indexed by $D_b$.
At each of these three points the constant $C_3$ quotient is an $A_2$
singularity.  To see the CM action after resolution, choose eigenvectors
$u,v$ for $r$ so that
\[
 r(u,v)=(\zeta u,\zeta^2v),\qquad
 \alpha(u,v)=(\zeta u,\zeta v).
\]
Its invariant coordinates are
\[
 x=u^3,\qquad y=v^3,\qquad z=uv,\qquad xy=z^3.
\]
CM fixes $x,y$ and multiplies $z$ by $\zeta^2$.  In the middle chart of
the minimal resolution, coordinates $a=x/z$ and $w=y/z$ satisfy $z=aw$;
CM acts by $(a,w)\mapsto(\zeta a,\zeta w)$.  Thus the intersection of
the two exceptional curves is one isolated fixed point.  The outer
charts show that each strict eigengraph is fixed and that neither
exceptional component is fixed pointwise.  The three intersection
points descend as the scheme $D_b$ and are individually fixed by $\iota$.

The remaining fixed points come from
$D_b^2\setminus\{(P,P):P\in D_b\}$ in $A_b$.  There are two $r$-orbits.
Their label is $P-Q\in D_b\setminus\{O\}$, because modulo three
\[
 (P,Q)\longmapsto(Q,-P-Q)
 \quad\Longrightarrow\quad Q-(-P-Q)=P-Q.
\]
These two smooth fixed points are interchanged by $\iota$ and their
Galois character is $\chi_b$.  Hence the CM fixed locus of $S_b$ consists
of the two rational curves above and five isolated points, with the
isolated-point scheme
\[
 D_b\amalg(D_b\setminus\{O\}).
\]
At every isolated point the tangent weights are $(1,1)$ modulo three.
The only points fixed by both $\alpha$ and $\iota$ are the three
exceptional-chain intersection points indexed by $D_b$.

\subsection{The fixed curves and points on the smooth threefold}

Put $\beta=\iota\times[-1]$ on $S_b\times E_c$.  Its CM fixed locus is
the product of the preceding locus with $D_c$.  A point of the quotient
fixed by CM lifts either to an $\alpha$-fixed point or to an
$\alpha\beta$-fixed point.  Since the commuting actions have coprime
orders three and two,
\[
 \operatorname{Fix}(\alpha\beta)
       =\operatorname{Fix}(\alpha)\cap\operatorname{Fix}(\beta).
\]
In particular no further fixed curves arise from the second case.

The six curves obtained from the two eigengraph quotients times $D_c$
are paired by $\beta$.  If one graph is chosen as label, changing it
negates the auxiliary label.  Galois changes the graph by $\epsilon$,
so the resulting three curve components are indexed by $D_{-3c}$.
Their coordinate $y$ is unchanged by both graph interchange and Galois;
their union is therefore $\mathbb P^1\times D_{-3c}$ over $\mathbb Q$.
These curves avoid the fixed curve of $\iota$, since the two eigengraph
curves are disjoint and interchanged by $\iota$.

Among the isolated points indexed by $D_b\times D_c$, the three with
auxiliary label $O$ lie in the blowup center.  Near such a point, take a
coordinate $a$ along $C_b$ and two normal coordinates $u,v$.  Then
\[
 \alpha(a,u,v)=(\zeta a,\zeta u,\zeta v),\qquad
 \beta(a,u,v)=(a,-u,-v).
\]
After blowing up $(u,v)$ and taking the $\beta$ quotient, a chart has
coordinates $(a,U,w)=(a,u^2,v/u)$.  Its CM weights are $(1,2,0)$.
The exceptional projective line over each of the three points is fixed
pointwise.  These three curves form $\mathbb P^1\times D_b$.

The six points of $D_b\times(D_c\setminus\{O\})$ are paired by
$\beta$ and yield the isolated-point scheme $D_b$.  The six points of
$(D_b\setminus\{O\})\times D_c$ are paired by simultaneous negation;
their quotient is $D_{bc}$.  Their local CM action is scalar of weight
one on all three tangent coordinates.  Thus, writing $F_1$ for the
curve part and $F_0$ for the zero-dimensional part, the full fixed locus
on $X_{b,c}$ is
\begin{equation}\label{eq:c08-fixed-locus}
 F_1\simeq\mathbb P^1\times(D_b\amalg D_{-3c}),\qquad
 F_0\simeq D_b\amalg D_{bc}.
\end{equation}
It has six geometrically rational curve components and six isolated
points.  The preceding descriptions also give their complete Galois
actions, including the simultaneous permutations.

\subsection{Crepant resolution and Chow comparison over the ground field}

The CM action on $X_{b,c}$ preserves its volume form.  At a fixed curve
the normal weights are $(1,2)$, and at an isolated point the three
weights are $(1,1,1)$.  The quotient $Z=X_{b,c}/\mu_3$ therefore has only
transverse $A_2$ singularities along $F_1$ and isolated singularities of
type $\frac13(1,1,1)$.  These assertions hold etale locally over the
component fields.  Finite linearly reductive actions in characteristic
zero admit equivariant formal coordinates, and smoothness and the
discrepancy calculation can be checked in these coordinates.

At a curve, the local quotient is $xy=z^3$ times the curve.  Blowing up
the reduced singular curve resolves it.  The outer $x$-chart is
\[
 x=a,\qquad z=aw,\qquad y=a^2w^3,
\]
and the middle $z$-chart is
\[
 x=a^2w,\qquad y=aw^2,\qquad z=aw.
\]
Both charts are smooth, and the $y$-chart is symmetric.  The exceptional
fiber is the $A_2$ chain.  The ambient blowup discrepancy is two and the
hypersurface multiplicity is two, so the resolution is crepant.
At an isolated point the quotient is the affine cone of the cubic
Veronese embedding of $\mathbb P^2$.  Its vertex blowup is locally the
total space of $\mathcal O_{\mathbb P^2}(-3)$, whose canonical bundle is
trivial.  This is the crepant resolution of
$\frac13(1,1,1)$.

These centers are disjoint smooth subschemes of the singular locus.
Consequently
\[
 Y_{b,c}=\operatorname{Bl}_{\operatorname{Sing}(Z)_{\rm red}} Z
\]
is smooth, projective and defined over $\mathbb Q$.  It resolves the
original quotient: the existing map from $X_{b,c}$ to the $S_3$ quotient
is CM-equivariant and crepant, and both threefold volume forms pull back
from the same invariant form on $A_b\times E_c$.  Thus the composite
resolution is crepant.  Its canonical bundle is trivial, and
$h^{1,0}=h^{2,0}=0$, because these groups inject into the corresponding
groups of $X_{b,c}$.

There is a useful difference between the two order-three quotient steps.
The new action is an action of the diagonalizable group scheme $\mu_3$.
Its normal bundles decompose over the component field into weight-one
and weight-two line bundles.  The two new $A_2$ branches are therefore
distinguished over that field.  The earlier constant $C_3$ quotient
produces the factor $\epsilon$ in \eqref{eq:c08-existing-X}; the new
resolution adds two copies of each fixed-curve component motive.

We now give a smooth-cover construction for the Chow comparison.
Blow up $X_{b,c}$ in $F_1$ and $F_0$, and then blow up the two fixed
sections over each component of $F_1$.  Call the result $\widehat X$.
At a curve, write the original normal action as
$(u,v)\mapsto(\zeta u,\zeta^2v)$.  In the first blowup chart $v=ut$,
the weights on $(u,t)$ are $(1,1)$.  Blowing up $(u,t)$ leaves only
pseudoreflection stabilizers.  The other chart treats the other section.
At an isolated point the first blowup already leaves only
pseudoreflection stabilizers.  Hence $\widehat Z=\widehat X/\mu_3$ is
smooth, and the quotient is finite of degree three.

The same chart computation shows that $\widehat Z$ is the blowup of
$Y_{b,c}$ along the intersection curve of the two $A_2$ exceptional
divisors.  For example, the chart $u=ta$ after the second blowup gives
quotient coordinates $(a,t^3)$ and maps to the middle resolution chart
by $(a,t^3)\mapsto(a,at^3)$, the blowup of its origin.  The symmetric
chart supplies its other affine chart.  This construction descends
because both normal weight subbundles and their sections are defined
over the component fields.

All centers in these modifications have Artin--Tate motives by
\eqref{eq:c08-fixed-locus}.  Quotient graph push--pull gives the exact
Chow identities
\[
 q_*q^*=3\operatorname{id},\qquad
 q^*q_*=\operatorname{id}+\alpha+\alpha^2
 \quad\text{for }q:\widehat X\longrightarrow\widehat Z.
\]
Thus $h(\widehat Z)\simeq h(\widehat X)^{\mu_3}$.  The equivariant
blowup formula now gives, in particular,
\begin{equation}\label{eq:c08-H3-invariants}
 h^3(Y_{b,c})\simeq h^3(X_{b,c})^{\mu_3}.
\end{equation}
There are two exceptional divisor classes per component of $F_1$ and
one per point of $F_0$.  They add
\begin{equation}\label{eq:c08-new-even}
 \bigl(3h(D_b)+2h(D_{-3c})+h(D_{bc})\bigr)
                  (\mathbb L+\mathbb L^2)
\end{equation}
to the invariant even motive.

For completeness, this last direct-sum assertion is at the Chow level.
The graph maps and exceptional divisors give all even cohomology classes;
their pairings with an invariant ample class give a nondegenerate
intersection matrix on each finite Galois component module.  Inverting
that matrix gives the projectors and dual correspondences.  Both smooth
varieties have finite-dimensional motives: $\widehat X$ is obtained
from the elliptic quotient motive by blowups in Artin--Tate centers, and
$h(\widehat Z)$ is a direct summand of $h(\widehat X)$; the blowup map
then splits $h(Y_{b,c})$ from $h(\widehat Z)$.  The inverse intersection
and graph correspondences are inverse in cohomology.  Kimura nilpotence
\cite{c208-Kimura2005},
applied to their two composition errors, corrects them by finite
polynomials to inverse Chow correspondences.  This is the same explicit
polynomial-correction mechanism used for the retained C06 splitting.
It also justifies cancellation of the single extra blowup summand if
one computes through $\widehat X$ and $\widehat Z$ instead.

Finally, $X_{b,c}(\mathbb C)$ is simply connected.  On the universal
cover $S_b\times\mathbb C$ of $S_b\times E_c$, every transformation
$(s,z)\mapsto(\iota s,-z+\lambda)$, with $\lambda$ in the elliptic
lattice, has a fixed point because $\operatorname{Fix}(\iota)$ is
nonempty.  These transformations generate the deck group together with
the lifted involution.  Armstrong's orbit-space theorem therefore
makes $(S_b\times E_c)/\beta$ simply connected
\cite{c208-C08Armstrong1968}.  Resolving its transverse $A_1$ singularities
does not alter the fundamental group: both local neighborhoods retract
onto the same base, with a simply connected exceptional fiber in the
resolution.  The same orbit-space argument applies to $X_{b,c}/\mu_3$
because the order-three action has fixed points.  The $A_2$ chains and
the isolated exceptional $\mathbb P^2$ fibers are simply connected, so
the local van Kampen comparison also preserves this group under the
last resolution.  Hence $Y_{b,c}$ is simply connected.

\subsection{The elliptic quotient maps and the Artin character}

Take invariants in the middle part of \eqref{eq:c08-existing-X}.
The bulk summand gives $T_{b,b,c}$.  To compute $(B H_b)^{\mu_3}$,
the origin component of $E_c[2]$ contributes zero because $H_b^{\mu_3}=0$.
The other three points have coordinate $r^3=-c$.  On
$E_b\times\{r:r^3=-c\}$ the simultaneous action multiplies both $x$
and $r$ by $\zeta$.  The actual quotient coordinates are
\begin{equation}\label{eq:c08-transposition-quotient}
 X=r^2x,\qquad Y=cy,
 \qquad Y^2=X^3+bc^2.
\end{equation}
After adjoining $r$, the inverse is $x=-rX/c$, $y=Y/c$.
These identities hold over the entire nonzero coefficient base.
The origin sections descend, so the smooth projective quotient is
$E_{bc^2}$.  Quotient graph push--pull gives
\[
 (B H_b)^{\mu_3}\simeq H_{bc^2}.
\]

The three points of $D_b\subset E_b[3]$ each have full CM stabilizer,
so their product with $H_c$ contributes zero.  The remaining six points
have coordinates
\[
 r^3=-4b,\qquad t^2=-3b.
\]
Their two CM orbits retain the quadratic label $t$.  For $(x,y)\in E_c$,
the quotient coordinates are
\begin{equation}\label{eq:c08-three-cycle-quotient}
 X=r^2x,\qquad Y=4by,
 \qquad Y^2=X^3+16b^2c.
\end{equation}
Their inverse after adjoining $r$ is $x=-rX/(4b)$, $y=Y/(4b)$.
Consequently the exact three-cycle contribution before simplifying
Artin twists is
\begin{equation}\label{eq:c08-epsilon-before-isogeny}
 \epsilon\,H_{16b^2c}(\mathbf1+\chi_{-3b})\mathbb L.
\end{equation}
This expression retains the branch character and the orbit-label
character separately.

For every $a\ne0$, the rational three-isogeny
\begin{equation}\label{eq:c08-rational-three-isogeny}
 E_a\longrightarrow E_{-27a},\qquad
 (x,y)\longmapsto
 \left(\frac{x^3+4a}{x^2},\frac{y(x^3-8a)}{x^3}\right)
\end{equation}
extends across $x=0$ and the origin.  Its kernel is the order-three
subgroup $D_a$.  The equation of the target follows by substitution,
and the inverse correspondence is its dual isogeny divided by three.
Since $E_{-27a}$ is the quadratic twist of $E_a$ by $-3$, it follows that
\[
 H_a\otimes\epsilon\simeq H_a.
\]
Moreover $\epsilon\chi_{-3b}=\chi_b$.  Thus
\eqref{eq:c08-epsilon-before-isogeny} is isomorphic to
\[
 \bigl(H_{16b^2c}+H_{16b^2c}\otimes\chi_b\bigr)\mathbb L
       =\bigl(H_{16b^2c}+H_{16b^5c}\bigr)\mathbb L.
\]
This proves the asserted middle motive by
\eqref{eq:c08-H3-invariants}.  It proves the isogeny-class simplification
without discarding either descent character from the source.

The even part of \eqref{eq:c08-existing-X} is just as explicit.  The
CM orbit scheme of $E_b[3]$ consists of the origin, the two points with
$y^2=b$, and the two nonkernel orbit labels with $y^2=-3b$.  The CM orbit
scheme of $E_c[2]$ consists of the origin and one orbit of length three.
Therefore
\[
 (2\mathbf1+A+B)^{\mu_3}=7\mathbf1+\chi_b+\chi_{-3b}.
\]
Adding \eqref{eq:c08-new-even} yields
$19\mathbf1+4\chi_b+\chi_{-3b}+2\chi_{-3c}+\chi_{bc}$, proving
\eqref{eq:c08-even-artin} and the full Chow decomposition.
The middle motive has dimension $2+2+2+2=8$, and only $T_{b,b,c}$
contributes to $H^{3,0}$.  Hence $h^{2,1}=3$.  The rank of the even
Artin motive is $27$, so $h^{1,1}=27$ and $e=2(27-3)=48$.

\subsection{Quadratic twists of the whole threefold}

\begin{theorem}[A constant elliptic summand throughout each twist family]\label{entry144}\label{orig208-142}
\label{thm:c08-constant-elliptic}
Put $c=bd$, and write $T_d=T_{1,1,d}$.  The threefold $Y_{b,bd}$ is the
quadratic twist of $Y_{1,d}$ by the involution induced by simultaneous
inversion on its three elliptic coordinates.  Its middle Chow motive is
\begin{equation}\label{eq:c08-constant-summand}
 h^3(Y_{b,bd})\simeq
 \bigl(T_d+H_{d^2}\mathbb L+H_{16d}\mathbb L\bigr)\otimes\chi_b
               \;\oplus\;H_{16d}\mathbb L.
\end{equation}
Its even Artin motive is
\[
 P_{b,bd}=19\mathbf1+\chi_d
              +\chi_b(4\mathbf1+\epsilon+2\epsilon\chi_d).
\]
The construction depends only on $d$ modulo sixth powers and on $b$
modulo squares.  In particular $Y_{b,c}\simeq Y_{be^2,ce^2}$ over
$\mathbb Q$ for every $e\in\mathbb Q^\times$.
\end{theorem}

\begin{proof}
Choose $u$ with $u^6=b$.  The changes
$(x,y)\mapsto(u^2x,u^3y)$ simultaneously identify $E_1$ with $E_b$
and $E_d$ with $E_{bd}$.  The resulting cocycle lies in the simultaneous
$\mu_6$.  Its $\mu_3$ subgroup acts trivially after the quotient, so
the remaining cocycle is $(\sigma u/u)^3=\chi_b(\sigma)$.  All centers
and resolutions used above are invariant under this larger action,
which proves the assertion for the varieties themselves.

The remaining parameter data can also be read from the group-scheme
isomorphism
\[
 \mu_6^2/\Delta\mu_3\simeq\mu_6\times\mu_2,
 \qquad (\xi,\eta)\longmapsto(\eta/\xi,\xi^3).
\]
This proves the asserted sufficiency of the two Kummer classes; it does
not claim that they classify all isomorphisms between the resulting
threefolds.  On the bulk CM invariant, simultaneous scalar action has
weight three, so $T_{b,b,bd}\simeq T_d\otimes\chi_b$.
The elliptic coefficients become
\[
 bc^2=b^3d^2,\qquad16b^2c=16b^3d,\qquad16b^5c=16b^6d.
\]
The first two are quadratic twists by $b$, and the last curve is
isomorphic to $E_{16d}$ by $(x,y)\mapsto(b^2x,b^3y)$.  This proves
\eqref{eq:c08-constant-summand}; substituting $c=bd$ proves the even
formula.  For simultaneous square multiplication, one can choose
$u^3=e$, so the remaining quadratic cocycle is trivial.
\end{proof}

For $d=1$, $E_{16}$ is rationally three-isogenous to $E_{-432}$ by
\eqref{eq:c08-rational-three-isogeny}.  Hence the original one-parameter
family has
\[
 h^3(Y_{b,b})\simeq
 T_1\otimes\chi_b+H_{b^3}\mathbb L+H_{16b^3}\mathbb L
                      +H_{-432}\mathbb L.
\]
The constant factor comes from the simultaneous exchange of the two
nonkernel three-torsion orbits and inversion on the auxiliary elliptic
factor.  It is the invariant part of the simultaneous-inversion
involution.  The other three rank-two summands are anti-invariant.

\subsection[Picard groups, rational cycles and the central L-function]{Picard groups, rational cycles and the central \texorpdfstring{$L$}{L}-function}

\begin{corollary}[Exact rational Picard numbers]\label{entry145}\label{orig208-143}
\label{cor:c08-picard-rank}
The geometric Picard number is $27$, and
\[
 \rho(Y_{b,c}/\mathbb Q)=19+4[\,b\in\mathbb Q^{\times2}\,]
       +[\,-3b\in\mathbb Q^{\times2}\,]
       +2[\,-3c\in\mathbb Q^{\times2}\,]
       +[\,bc\in\mathbb Q^{\times2}\,].
\]
The possible rational Picard numbers are
$19,20,21,23,24,25$.
\end{corollary}

\begin{proof}
All of $H^2$ is the algebraic Artin--Tate motive
$P_{b,c}\mathbb L$.  Taking the invariant part of its quadratic
characters gives the displayed formula.  Rational coefficients remove
the torsion descent obstruction from invariant geometric divisor
classes.  To list the values, separate the squareclasses of $b$ into
$1,-3$, and the remaining classes.  For $b=1$, the choices
$c=-3,1$, and other classes give $25,24,23$.  For $b=-3$, the choices
$c=-3$ and other classes give $23,20$.  For the remaining $b$, the
choices $c=-3$, $c=b$, and other classes give $21,20,19$.
All cases occur, for example using squareclasses among $1,-3,2,5$.
\end{proof}

\begin{corollary}[The complete codimension-two decomposition]\label{entry146}\label{orig208-144}
\label{cor:c08-chow-cycle-decomposition}
For every number field $F$, the Chow correspondences above give
\begin{align*}
 \operatorname{CH}^2(Y_{b,c,F})_{\rm hom,\mathbb Q}
 \simeq{}&\operatorname{CH}^2(T_{b,b,c,F})\\
 &\oplus E_{bc^2}(F)\otimes\mathbb Q
 \oplus E_{16b^2c}(F)\otimes\mathbb Q
 \oplus E_{16b^5c}(F)\otimes\mathbb Q.
\end{align*}
The elliptic summands consist of algebraically trivial cycles, and
\[
 \operatorname{Griff}^2(Y_{b,c,F})_{\mathbb Q}
        \simeq\operatorname{Griff}^2(T_{b,b,c,F})_{\mathbb Q}.
\]
In particular, for fixed $d$ the group
$E_{16d}(F)\otimes\mathbb Q$ is a specified split submodule of
$\operatorname{CH}^2(Y_{b,bd,F})_{\rm hom,\mathbb Q}$ for every $b$.
\end{corollary}

\begin{proof}
Apply $\operatorname{CH}^2$ to the full Chow decomposition.
Artin--Tate summands have no homologically trivial codimension-two
part.  For an elliptic curve with its origin,
$\operatorname{CH}^2(H_a\mathbb L)=\operatorname{Pic}^0(E_a)\otimes
\mathbb Q=E_a(F)\otimes\mathbb Q$.  These classes are algebraically
trivial, and correspondences preserve algebraic equivalence.
The realization of $T_{b,b,c}$ is concentrated in degree three, so
every class in its codimension-two Chow group is homologically trivial.
The asserted identities, including both-sided splitting maps, follow.
\end{proof}

For a concrete nonzero class over $\mathbb Q$, choose $d=1/8$.
The constant elliptic factor is then $E_2:y^2=x^3+2$.  Its point
$P=(-1,1)$ satisfies
\[
 [2]P=(17/4,-71/8).
\]
Nagell--Lutz integrality for rational torsion points
\cite[Corollary VIII.7.2]{c208-C08Silverman2009} shows that $P$ has infinite
order.  Thus every $Y_{b,b/8}$ contains the specified nonzero rational
Chow class obtained from $P$ through the constant elliptic projector.
It is algebraically trivial, and its rational correspondence retraction
is $P$.  This supplies an unconditional uniform class over $\mathbb Q$.

Let $K=\mathbb Q(\sqrt{-3})$, and choose compatible infinity-type-one
Hecke characters $\psi_b,\psi_c$ attached to $E_b,E_c$.  Over $K$, the
two characters of $T_{b,b,c}$ are $\psi_b^2\psi_c$ and its conjugate.
Hecke's construction therefore attaches a weight-four CM newform
$f_{b,b,c}$ to this rank-two motive.  Its coefficients are rational,
because the Hecke-character values lie in $K$ and the two conjugate
values have rational sum.  The Hecke--Shimura construction and its
weight and character conventions are stated in
\cite[Theorem 1.4 and Lemma 2.2]{c208-C08Schuett2009}.  Consequently
\begin{align*}
 L(h^3(Y_{b,c}),s)={}&L(f_{b,b,c},s)
      L(E_{bc^2},s-1)L(E_{16b^2c},s-1)L(E_{16b^5c},s-1),\\
 L(h^3(Y_{b,bd}),s)={}&L(T_d\otimes\chi_b,s)
      L(E_{d^2}^{(b)},s-1)L(E_{16d}^{(b)},s-1)L(E_{16d},s-1).
\end{align*}
These are equalities of the $L$-functions of the stated motivic
realizations, including their local representations.  No conductor
formula is being inferred from a finite sample of good primes.

At a prime $p$ of good reduction, put
$a_a(p)=p+1-\#E_a(\mathbb F_p)$ and let $t_{b,b,c}(p)$ be the Frobenius
trace on $T_{b,b,c}$.  The complete motive yields
\begin{align*}
 \#Y_{b,c}(\mathbb F_p)={}&1+p^3+(p+p^2)
  \bigl(19+4\chi_b(p)+\chi_{-3b}(p)+2\chi_{-3c}(p)+\chi_{bc}(p)\bigr)\\
 &-t_{b,b,c}(p)
       -p\bigl(a_{bc^2}(p)+a_{16b^2c}(p)+a_{16b^5c}(p)\bigr).
\end{align*}
Thus the central point $s=2$ of the weight-three motive separates into
the central value of a weight-four CM form and the three elliptic
central values at $s=1$.  The proved Chow decomposition separates the
same cycle groups.  Applying BSD to the elliptic summands and the
Beilinson--Bloch conjecture to the rank-two summand would identify the
corresponding orders of vanishing with their respective cycle ranks;
the decomposition itself is unconditional.

\subsection{Integral cycles and relation to the preceding constructions}

Over $\overline{\mathbb Q}$ all the elliptic factors are isomorphic to
$E_1$, and the group in \eqref{eq:c08-integral-action} with its diagonal
CM scalar is a subgroup of $\operatorname{SL}_3(\mathbb Z[\zeta])$
of order $18$.  The determinant-one transfer theorem proved above therefore
applies to every $Y_{b,c}$.  In its retained notation, the groups
$\operatorname{CH}^2/\ell$, $\operatorname{Griff}^2/\ell$, and the
corresponding unramified degree-three cohomology are infinite for each
prime $\ell>5$, and the rational Griffiths group is infinite-dimensional.
These integral statements use that separate theorem and its
prime-to-$18$ transfer argument.  The rational decomposition
\eqref{eq:c08-full-chow} places the rational Griffiths group entirely
in $T_{b,b,c}$.

For $b=c=1$, the actual bulk projector is the retained rank-two CM
projector $T_1\subset\operatorname{Sym}^3 H_1$.  Thus any specified
arithmetic subgroup already constructed inside
$\operatorname{Griff}^2(T_1)$ transfers through a split correspondence
to $Y_{1,1}$ over the same field of definition.  The three elliptic
Mordell--Weil summands of Corollary~\ref{cor:c08-chow-cycle-decomposition}
remain separately visible in the homologically trivial Chow group.

\subsection{Comparison with generalized Kummer constructions}

This construction lies within the established study of generalized
Kummer and Borcea--Voisin Calabi--Yau threefolds.  In particular,
Filippini--Garbagnati discuss finite determinant-one CM quotients of
the scalar-CM quotient of an elliptic cube
\cite[Section 4.1]{c208-C08FilippiniGarbagnati2011}; Burek computes Hodge
numbers and zeta functions for integral-lattice Kummer quotients
\cite{c208-Burek2024}.  The source search did not identify this complete
two-parameter rational Chow splitting, its fixed-locus descent, or its
constant elliptic factor as a previously stated formula.  That search
is a scope record rather than a proof of priority.  The theorem asserted
here is the full explicit construction and its arithmetic decomposition.

\section{CM cycles over one fixed abelian extension}
\label{sec:c08-fixed-field-cycles}

Put $B=\mathbb Q(\zeta_3)$ and let $E/\mathbb Q$ be $y^2=x^3+1$.
Write $T_E$ for the rank-two rational Chow summand constructed in the elliptic quotient calculation.
Its realizations have Hodge types $(3,0)$ and $(0,3)$.
The constructions below concern actual classes in the geometric Griffiths
group.  For an algebraic extension $F/\mathbb Q$ and a threefold $Z$, write
\[
 G_Z(F)=\operatorname{im}\left(CH^2_{\rm hom}(Z_F)_{\mathbb Q}
       \longrightarrow \operatorname{Griff}^2(Z_{\overline{\mathbb Q}})_{\mathbb Q}\right).
\]
Thus the asserted nonvanishing persists after passage to an algebraic closure.

\subsection{The cubic CM character and its conductor}

\begin{proposition}\label{entry147}\label{orig208-145}\label{prop:c08-cm-character}
Let $\mathcal O=\mathbb Z[\zeta_3]$ and $\delta=1+2\zeta_3$, so
$\delta^2=-3$.  The compatible Galois realization of $T_E$ is the
representation associated with
\[
 f_9(\tau)=\eta(3\tau)^8\in S_4(\Gamma_0(9)).
\]
Over $B$ it is the sum of the two conjugate characters associated with
the Hecke character
\[
 \vartheta(\mathfrak a)=\alpha^3,
 \qquad\mathfrak a=(\alpha),\quad \alpha\equiv1\pmod\delta.
 \tag{M.1}\label{eq:display-C08.1}
\]
The character $\vartheta$ has infinity type $3$ and exact conductor
$(\delta)$.  The definition is independent of the chosen generator.
\end{proposition}

\begin{proof}
The class number of $\mathcal O$ is one.  Its units congruent to $1$
modulo $\delta$ are precisely $\mu_3$, whose cubes are one.  This proves
that \eqref{eq:display-C08.1} is well defined.  It satisfies the required principal-ideal
rule for infinity type $3$.  Its conductor divides $(\delta)$ and cannot
be the unit ideal, since the unit $-1$ has cube $-1$.

Here is the normalization connecting it to this particular elliptic
curve.  The full $2$-torsion of $E$ and its $\delta$-torsion
$\{O,(0,1),(0,-1)\}$ are rational over $B$.  Away from $6$, the CM
Frobenius endomorphism therefore acts as $1$ modulo $2\delta$.
The units of $\mathcal O$ map bijectively to
$(\mathcal O/(2\delta))^\times$, of order six.  The CM Frobenius
generator is consequently the unique generator congruent to $1$
modulo $2\delta$, with the choice of prime fixed by the chosen CM
embedding.  This is the usual Frobenius characterization in the
main theorem of complex multiplication
\cite[Chapter II, Sections 8--10]{c208-C08Silverman}.  Cubing removes the condition
modulo $2$: the units congruent to $1$ modulo $\delta$ have order
dividing three.  Hence the two extreme characters in the third tensor
power are $\vartheta$ and $\bar\vartheta$.

By the Hecke theta-series theorem \cite[Section 3.4]{c208-C08SimardTheta},
the theta series of $\vartheta$ has weight four and level
$|D_B|\operatorname{Norm}(\delta)=9$.  Its nebentypus is trivial:
for a rational integer $m$ prime to $3$, \eqref{eq:display-C08.1} gives
$\vartheta((m))/m^3=\chi_{-3}(m)$, which cancels the quadratic
character of $B$.  The group $\Gamma_0(9)$ has projective index twelve,
four cusps, no elliptic fixed points, and genus zero.  The cusp-form
dimension formula gives $\dim S_4(\Gamma_0(9))=1$.
The eta-product criterion gives a cusp form $\eta(3\tau)^8$ in that
space, of order one at every cusp and first Fourier coefficient one.
It is therefore this theta
series.  The projector defining $T_E$ retains exactly the two extreme
characters, proving the assertion for every realization.
\end{proof}

The argument determines the normalization at all good primes rather
than matching a finite list of Fourier coefficients.  For example its
trace polynomial, retained over the whole CM coefficient algebra, is
$(\alpha+\bar\alpha)^3-3\alpha\bar\alpha(\alpha+\bar\alpha)$.
This example is an identity, not a prime-sampling criterion.

\subsection{An actual modular correspondence and descent}

Let $W$ denote the blow-up of the singular locus of the self-fibre
product of the Hesse elliptic surface, as in
\cite[Section 3]{c208-Scavia2024}.
Let $V$ be the Kuga--Sato threefold of level $\Gamma_1(9)$.
We use the blow-up model for $W$; the rank-two third cohomology is
unchanged on replacing it by the projective small resolution.

\begin{lemma}\label{entry148}\label{orig208-146}\label{lem:c08-level-map}
There is a generically finite rational map
$\rho:V_B\dashrightarrow W_B$, obtained from a degree-three isogeny
on each elliptic factor and a degree-three map of modular curves.
Its pullback on the holomorphic three-form is the line generated by
$f_9$ in $S_4(\Gamma_1(9))$.
\end{lemma}

\begin{proof}
For a pair $(A,P)$ with $P$ of order nine, put
$q:A\to A'=A/\langle3P\rangle$.
The point $q(P)$ has order three.  The dual kernel
$\ker\hat q$ has a distinguished generator after choosing $\zeta_3$,
using the perfect isogeny pairing with the generator $3P$ of
$\ker q$.  It and $q(P)$ are independent, since
$\hat q(q(P))=3P\ne0$.  Choosing the pairing orientation gives a
symplectic full level-three structure on $A'$.  This constructs the
map of fine moduli curves over $B$, together with its actual universal
isogeny.  The reverse construction leaves three choices of $P$, so the
base map has degree three.  Applying $q$ to both factors gives degree
$3\cdot3\cdot3=27$ on the threefolds.  Graph closures give
correspondences between the smooth projective models.

Analytically, take $A=\mathbb C/(\mathbb Z+\tau\mathbb Z)$ and
$P=1/9$.  The target is
$\mathbb C/(\mathbb Z+3\tau\mathbb Z)$ and the isogeny is $z\mapsto3z$.
The three base choices of $P$ are permuted by the diamond automorphism
$d_4:(A,P)\mapsto(A,4P)$.  Since $3(4P)=3P$ and
$q(4P)=q(P)$, the map $\rho$ is invariant under $d_4$.
The pullback holomorphic form is therefore a nonzero element of
$S_4(\Gamma_1(9))^{\langle d_4\rangle}=S_4(\Gamma_0(9))$.
The dimension calculation above identifies it with the line of $f_9$.
\end{proof}

\begin{lemma}\label{entry149}\label{orig208-147}\label{lem:c08-trace-descent}
There is a rational algebraic correspondence over $B$ from $W$ to
$E^3$, followed by the projector to $T_E$, which induces an isomorphism
from $H^3(W)$ to the realization of $T_E$.
\end{lemma}

\begin{proof}
Schoen's dominant rational map from the cube of the Fermat elliptic
curve to $W$ \cite[Proposition 10.2]{c208-C08Schoen}, used here through
its precise restatement in \cite[proof of Theorem 1.2]{c208-Scavia2024}, gives an
algebraic correspondence over $\overline{\mathbb Q}$.  Resolving its
graph and projecting to the extreme CM summand gives a nonzero map
of the rank-two Hodge structures.  Exceptional curve motives have
Hodge types $(2,1)$ and $(1,2)$ and do not affect this map.
The Fermat elliptic curve has a Weierstrass model $y^2=x^3-432$.
Since $-432=(12\delta)^2$ in $B$, it is a cubic twist of $E$ over $B$.
The diagonal cubic twist acts trivially on the extreme third-power
summand, which supplies the required geometric correspondence to $T_E$.

We justify descent by comparing the actual CM eigenspaces.
On the affine Hesse self-fibre product
\[
 x_0^3+x_1^3+1=\lambda x_0x_1,
 \qquad y_0^3+y_1^3+1=\lambda y_0y_1,
\]
the map
\[
 \sigma:(\lambda,x_0,x_1,y_0,y_1)
 \longmapsto(\zeta_3^2\lambda,\zeta_3x_0,x_1,\zeta_3y_0,y_1)
 \tag{M.2}\label{eq:display-C08.2}
\]
is defined over $B$, preserves the singular locus, and extends to $W$.
The residue three-form has eigenvalue $\zeta_3$, since the ambient
Jacobian is $\zeta_3^4=\zeta_3$ and both defining equations are fixed.
On $T_E$, multiplication by $\zeta_3$ on one elliptic factor has the
same two eigenspaces, labelled by these Hodge types.

The modularity identification for the Hesse threefold identifies its
third Galois representation with the representation of $f_9$
\cite[Theorem 2 and Table 1]{c208-C08LivneYui}; see also
\cite{c208-C08SaitoYui}.
Proposition \ref{prop:c08-cm-character} identifies the target with the
same representation.  The CM action already splits each
representation over $B$ into two one-dimensional representations,
so the comparison of semisimplifications here identifies the
representations themselves.  Over $B$ the two distinct characters are
$\vartheta$ and $\bar\vartheta$.  Their ordering agrees with the CM
actions just described: equivalently it is the ordering specified by
their distinct Hodge--Tate weights at the two embeddings of $B$.
Thus a map commuting with these CM actions preserves equal characters
in every $\ell$-adic realization, and is Galois invariant there.

If $u$ denotes the geometric correspondence, first replace it by
\[
 u_{\rm CM}=\frac13\sum_{j=0}^2\alpha_T^j\circ u\circ\sigma^{-j}.
 \tag{M.3}\label{eq:display-C08.3}
\]
Its nonzero holomorphic component is unchanged.  Choose a finite
Galois extension $L/B$ defining this cycle, and put
\[
 u_B=\frac{1}{[L:B]}\operatorname{Tr}_{L/B}(u_{\rm CM}).
 \tag{M.4}\label{eq:display-C08.4}
\]
The equality of the ordered CM characters proves that each conjugate
has the same cohomological map.  Consequently \eqref{eq:display-C08.4} retains the
nonzero rank-two map and is defined over $B$.  This uses an existing
algebraic correspondence and its trace; no converse to the Tate
conjecture is invoked.  Hodge compatibility by itself would not
justify this trace step.
\end{proof}

Compose these correspondences with the actual $T_E$ inclusion in
$X=X_{E,3O;E}$ from the elliptic quotient calculation.  The same construction applies to the smooth
crepant resolution $R$ of $E^3/\langle(\alpha,\alpha,\alpha)\rangle$,
and to any further threefold with the retained split
inclusion of $T_E$.  Denote the resulting correspondence by $\Gamma_Z$.
It is defined over $B$, and its map on the $f_9$ component of the
intermediate Jacobian is an isogeny onto the intermediate Jacobian of
$T_E$.  One fixed integer clears all its denominators.

\subsection{The input on Heegner cycles and the projector refinement}

We use the following precise inputs from \cite{c208-C08Lilienfeldt},
revision of 2 August 2022.  Sections 3 and 7 construct Heegner cycles
$\Delta_{p,q,\beta}$ over $F_{pq}=K_9H_{pq}$ and determine their Galois
permutations.  Lemma 8.2 gives a nonzero asymptotic separately at each
normalized Hecke eigenform.  Propositions 8.3--8.4 make the orders of
these Abel--Jacobi images, and their differences from the $\beta=\infty$
image, unbounded as $p/q$ grows.  Proposition 6.1 bounds the invariant
torsion cohomology over the squarefree ring-class compositum.  These
are the external analytic and arithmetic inputs; the following
specialization and transfer are the additional argument.

Fix an imaginary quadratic field $K$ in which $3$ splits, with
discriminant $-d_K$, and a cyclic ideal of norm nine.  Let $K_9$ be its
ray class field of modulus $9\mathcal O_K$, and let $H_n$ be its ring
class field of conductor $n$.  Define the explicit abelian extension
\[
 F_\infty=K_9\prod_{\substack{n\ {\rm squarefree}\\(n,9)=1}}H_n
       \ \subset K^{\rm ab}.
 \tag{M.5}\label{eq:display-C08.5}
\]
The cyclotomic extension $K(\zeta_3)/K$ has conductor dividing
$3\mathcal O_K$, so $B\subset K_9$.

The word admissible below means exactly the hypotheses of
\cite[Section 8, equation (42)]{c208-C08Lilienfeldt}.  Choose a CM elliptic
curve $A$ over the Hilbert class field of $K$, and a generator
$t=(c\tau+d)/9$ of the chosen cyclic $9$-ideal torsion, where
$\mathcal O_K=\mathbb Z+\tau\mathbb Z$ and $(c,d)=1$.
The primes satisfy
\[
 p>q,\qquad p,q\text{ odd},\qquad p,q\equiv1\pmod9,
 \qquad q\text{ inert in }K,\qquad
 (pq,cd_K|c\tau+d|^2)=1.
 \tag{M.5a}\label{eq:display-C08.5a}
\]
The integers $c,d$ may be changed by multiples of nine to arrange
coprimality, as in the cited construction.

\begin{lemma}\label{entry150}\label{orig208-148}\label{lem:c08-projected-heegner}
The Heegner-cycle proof of Lilienfeldt's Theorem 9.1 applies to the
$f_9$ component of $V$, and to the images of those cycles under
$\Gamma_Z$.  In particular, for a fixed admissible inert prime $q$
and all sufficiently large admissible primes $p$, every image cycle
and every image difference indexed by $\beta\ne\infty$ has infinite
order in the geometric Griffiths group.
\end{lemma}

\begin{proof}
Here the projector can be given without choosing a Hecke polynomial.
The diamond automorphism $d_4$ has exact order three, since
$4^3\equiv1\pmod9$.  It commutes with Scholl's projector $e_{\rm Sch}$.
We use the Chow projector of \cite{c208-C08Scholl}, in the
$\Gamma_1(9)$ construction recalled in
\cite[Section 2.1 and Proposition 2.1]{c208-C08Lilienfeldt}.
The actual rational Chow correspondence
\[
 e_f=e_{\rm Sch}\circ\frac{1+d_4+d_4^2}{3}
 \tag{M.6a}\label{eq:display-C08.6a}
\]
is idempotent.  Its holomorphic realization is
$S_4(\Gamma_1(9))^{\langle d_4\rangle}=S_4(\Gamma_0(9))$
and therefore is exactly the line spanned by $f_9$.
The diamond operator $-1$ acts trivially in even weight; this is why
the subgroup of order three accounts for the full quotient.
Thus \eqref{eq:display-C08.6a} isolates the required summand even though
$S_4(\Gamma_1(9))$ has additional nebentypus pieces.

The period lattice of the rational $f_9$ summand is a rank-two lattice
in $\mathbb C$, up to commensurability.  Evaluation at $f_9$ is exactly
one of the coordinates in \cite[Lemma 8.2]{c208-C08Lilienfeldt}.  Its nonzero leading
term and the distinct rates for $\beta$ and $\infty$ therefore remain
after this projection.  They remain after applying $\Gamma_Z$,
because a fixed isogeny of one-dimensional complex tori has finite
kernel.  Consequently the orders of the projected image points and
their differences become arbitrarily large.  This argument uses the
specific eigenform estimate; infinitude on the whole level-nine
Kuga--Sato variety would not imply the assertion.

For completeness, the torsion step also survives projection and
transfer.  \cite[Proposition 6.1]{c208-C08Lilienfeldt} says that
\[
 H^3_{\rm et}(V_{\overline{\mathbb Q}},\mathbb Q/\mathbb Z(2))^{G_{F_\infty}}
 \quad\hbox{is finite}.
 \tag{M.6}\label{eq:display-C08.6}
\]
Rational projectors and the cohomological isomorphism of
Lemma \ref{lem:c08-trace-descent} identify the relevant $T_E$ lattices
up to fixed finite-index maps.  Maps in both directions have a fixed
nonzero integer as their composite.  Applying these maps to invariant
torsion shows that the corresponding group for the projected
$T_E$ realization is finite as well.  Let $M$ kill it, including the
fixed denominator factors of the correspondences.

The projected complex Abel--Jacobi map kills algebraically trivial
cycles, since $T_E$ has no Hodge types $(2,1)$ or $(1,2)$.
For a torsion Griffiths class, divisibility of the geometrically
algebraically trivial Chow group supplies a torsion Chow representative
with the same projected Abel--Jacobi image.  Compatibility of Bloch's
map on torsion cycles with the complex Abel--Jacobi map shows that
this image is killed by $M$ whenever the Griffiths class is defined
over a subfield of $F_\infty$.  The resulting projected Bloch class is
Galois invariant: changing the torsion representative by a Galois
automorphism changes it by an algebraically trivial torsion class,
which the projector kills.  This is the functorial argument in
\cite[Proposition 5.4]{c208-C08Lilienfeldt}, now on the specified summand.

Choose $p$ large enough that the orders of all the finitely many
relevant Abel--Jacobi images exceed $M$.  None of the corresponding
Griffiths classes can then be torsion.  The same reasoning applies to
every difference with $\beta=\infty$.
\end{proof}

\subsection{Actual cyclic submodules in the Griffiths group}

\begin{lemma}\label{entry151}\label{orig208-149}\label{lem:c08-augmentation}
Let $C_n=\langle s\rangle$.  In the regular basis
$e_0,\ldots,e_{n-1}$ of $\mathbb Q[C_n]$, define
\[
 \epsilon(v)=\sum_i v_i,\quad
 \iota(c)=c\sum_i e_i,\quad N=\iota\epsilon,\quad
 I_n=\ker\epsilon.
\]
The maps $A:\mathbb Q^{n-1}\to\mathbb Q^n$ and
$D:\mathbb Q^n\to\mathbb Q^{n-1}$ given by
\[
 A(e_j)=e_{j+1}-e_0,\qquad
 (Dv)_j=v_{j+1}-\epsilon(v)/n\quad(0\le j<n-1)
 \tag{M.7}\label{eq:display-C08.7}
\]
satisfy $DA=1$ and $AD=1-N/n$.  Thus these are explicit original-coordinate
inclusion and retraction maps for the complete augmentation module.
For prime $n=\ell$, the module $I_\ell$ is irreducible over
$\mathbb Q$ and is isomorphic to $\mathbb Q(\zeta_\ell)$ with $s$
acting by multiplication by $\zeta_\ell$.
\end{lemma}

\begin{proof}
The sum of the coordinates of $Av$ is zero, and its last $n-1$
coordinates recover $v$, proving $DA=1$.  The first coordinate of
$ADv$ is $v_0-\epsilon(v)/n$, as are the asserted formulas for the
other coordinates.  This proves the second identity.  For prime
$\ell$, the Chinese remainder decomposition
\[
 \mathbb Q[s]/(s^\ell-1)
   =\mathbb Q\oplus\mathbb Q[s]/(1+s+\cdots+s^{\ell-1})
\]
identifies the second factor with the augmentation ideal.  The
cyclotomic polynomial is irreducible, proving the final assertion.
\end{proof}

\begin{theorem}\label{entry152}\label{orig208-150}\label{thm:c08-fixed-abelian-griffiths}
For the threefold $X=X_{E,3O;E}$, the rigid quotient $R$,
and every recipient $Z$ with the retained split inclusion
of $T_E$, one has
\[
 \dim_{\mathbb Q}G_Z(F_\infty)=\infty.
 \tag{M.8}\label{eq:display-C08.8}
\]
More precisely, for every sufficiently large prime $\ell$ there are
distinct primes $p,q$, a cyclic subgroup
$C_\ell\subset\operatorname{Gal}(F_{pq}/K_9)$, and a cycle
$z\in CH^2_{\rm hom}(Z_{F_{pq}})_{\mathbb Q}$ such that
\[
 I_\ell\lhook\joinrel\longrightarrow G_Z(F_{pq}),
 \qquad \sum a_i s^i\longmapsto\sum a_i[z^{s^i}]
 \tag{M.9}\label{eq:display-C08.9}
\]
is an injective $\mathbb Q[C_\ell]$-module homomorphism.
Thus \eqref{eq:display-C08.9} supplies actual classes and Galois action, with finite-level
rank at least $\ell-1$.
\end{theorem}

\begin{proof}
The CM construction of the Heegner cycles gives
$\operatorname{Gal}(H_q/H)$ cyclic of order $(q+1)/u_K$ for inert $q$,
where $H$ is the Hilbert class field and $u_K=|\mathcal O_K^\times|/2$.
In the present hypotheses $u_K=1$: the only imaginary quadratic
fields with extra units are $\mathbb Q(i)$ and $\mathbb Q(\sqrt{-3})$,
and $3$ does not split in either.
Choose $q\equiv1\pmod9$, inert in $K$, with
$q\equiv-1\pmod\ell$, avoiding the finite set of excluded primes.
Dirichlet's theorem provides such a prime when $\ell$ is prime to
$9d_K$ and larger than the fixed exceptional bound.
An auxiliary prime $p\equiv1\pmod9$ can be taken arbitrarily large
while satisfying all the conditions in \eqref{eq:display-C08.5a}.
The exact subgroup transfer is as follows.  Since $u_K=1$, the ring
class field formulas and the conductor argument give
$H_{pq}=H_pH_q$ and $H_p\cap H_q=H$.
Moreover $H_q\cap(K_9H_p)=H$, since any common subextension is
unramified at every finite prime and therefore lies in $H$.
Consequently restriction is an isomorphism
\[
 \operatorname{Gal}(F_{pq}/F_p)
   \xrightarrow{\ \sim\ }\operatorname{Gal}(H_q/H),
 \tag{M.8a}\label{eq:display-C08.8a}
\]
as in \cite[Proposition 7.13 and Section 9]{c208-C08Lilienfeldt}.
Take the inverse image under this isomorphism of the unique subgroup
of order $\ell$.  Its order is exactly $\ell$; this is not the
arbitrary lifting of an element through a nontrivial kernel.

Let $z$ be the image under $\Gamma_Z$ of the cycle indexed by
$\beta=\infty$.  Because $\Gamma_Z$ is defined over
$B\subset K_9$, it commutes with the indicated Galois action.
The explicit CM reciprocity law permutes the conjugates as in
\cite[Propositions 7.13 and 7.15]{c208-C08Lilienfeldt}.  In particular a generator
$s$ of $C_\ell$ carries $z$ to a cycle indexed by
$\beta\ne\infty$.  Lemma \ref{lem:c08-projected-heegner} shows that
$[z^s-z]\ne0$ in the rational geometric Griffiths group.
The kernel of the orbit map on $I_\ell$ is a submodule.  The module
is irreducible by Lemma \ref{lem:c08-augmentation}, and the image of
$s-1$ is nonzero.  The kernel is therefore zero, proving \eqref{eq:display-C08.9}.
Taking arbitrarily large $\ell$ proves \eqref{eq:display-C08.8}.
\end{proof}

\begin{corollary}\label{entry153}\label{orig208-151}\label{cor:c08-minus-two}
One may take $K=\mathbb Q(\sqrt{-2})$ throughout.  It has class number
one, $3$ splits, and $[K_9:K]=18$.  For odd distinct primes $p,q$ away
from $3$, with $q$ inert, the fields used above satisfy
\[
 [F_{pq}:K]=18\bigl(p-\chi_{-8}(p)\bigr)(q+1).
 \tag{M.10}\label{eq:display-C08.10}
\]
For every prime $\ell>432$, choose $q\equiv5\pmod8$,
$q\equiv1\pmod9$, and $q\equiv-1\pmod\ell$, and then a prime
$p\equiv1\pmod9$ sufficiently large.  This gives the injection \eqref{eq:display-C08.9}.
\end{corollary}

\begin{proof}
The ray class degree is
$|(\mathcal O_K/9)^\times|/|\mathcal O_K^\times|=6^2/2=18$.
The ring class number formula gives
$[H_{pq}:K]=(p-\chi_{-8}(p))(q+1)$.
The ray and ring class extensions are disjoint over the Hilbert
class field, since their finite conductors are coprime; here that
field is $K$.  This proves \eqref{eq:display-C08.10}.  The congruences have a reduced
solution by the Chinese remainder theorem.  The bound $432=6\cdot9\cdot8$
is the convenient bound used in the source argument; it is not
claimed optimal.

One can make the level choice in \eqref{eq:display-C08.5a} literal here.  Put
$s=\sqrt{-2}$ and $\tau=-4+s$, so $\mathcal O_K=\mathbb Z+\tau\mathbb Z$.
The ideal $\mathfrak N=(-1+2s)$ has norm nine and cyclic quotient.
The point $t=\tau/9$ generates $A[\mathfrak N]$, since
$(-1+2s)\tau=-9s$, and it has exact order nine.
Thus take $c=1,d=0$ and $|c\tau+d|^2=18$.
Condition \eqref{eq:display-C08.5a} then excludes only the primes $2,3$, already
excluded by the displayed prime congruences.
\end{proof}

\subsection{Scope and consequences}

The constructions yield nonzero complex Abel--Jacobi images with
unbounded order.  Their possible finite orders are not ruled out by
this argument.  It proves neither injectivity of an Abel--Jacobi map
nor non-torsion of an individual arithmetic Abel--Jacobi image.
The finite number fields $F_{pq}$ vary.  No infinite-rank statement
over a single number field is asserted.

The conclusion strengthens the field of definition of the rational
Griffiths classes from $\overline{\mathbb Q}$ to the explicit extension
\eqref{eq:display-C08.5}, and identifies unbounded cyclotomic Galois submodules in the
same rank-two motive.  The all-prime nondivisibility theorem proved above
continues to hold over $\overline{\mathbb Q}$; this section does not
identify its mod-$\ell$ classes with the present fixed-field classes.

The relevant named conjecture is Beilinson--Bloch for the weight-four
motive: its central point is $s=2$.  Establishing a height or
arithmetic Abel--Jacobi nonvanishing for the projected finite-level
Heegner cycles would connect these explicit cycle submodules with
central derivatives of twists of $L(f_9,s)$.  The present theorem
already isolates the precise motive and actual Galois representations
of cycles to which such a formula would apply.  It supplies no new
implication between elliptic rank and $L(E,1)$.

\section{An explicit nonzero central derivative}
\label{sec:c08-central-derivative}

The rank-two summand $T_E$ has the modular form
$f=f_9=\eta(3\tau)^8$ by Proposition~\ref{prop:c08-cm-character}.
We use the motivic normalization, in which its central point is $s=2$.
Let $\chi_{-8}$ be the primitive quadratic Dirichlet character of
conductor $8$, associated with $K=\mathbb Q(\sqrt{-2})$.

\begin{theorem}\label{entry154}\label{orig208-152}\label{thm:c08-positive-central-derivative}
The newform $g=f\otimes\chi_{-8}$ has weight four, conductor $576$
and functional-equation sign $-1$.  Its central derivative satisfies
\[
 L'(g,2)>\frac14.
\]
Moreover $L(f,2)>0$.  Consequently
\[
 \operatorname{ord}_{s=2}L(f/K,s)=1,
 \qquad L'(f/K,2)=L(f,2)L'(g,2)>0.
\]
These inequalities follow from an exact rational bound; a numerical
evaluation of the $L$-function is unnecessary.
\end{theorem}

\begin{proof}
The eta transformation gives
\[
 f\!\left(-\frac1{9\tau}\right)=81\tau^4 f(\tau),
\]
so $f$ has Fricke eigenvalue $+1$.  The primitive quadratic-twist
formula for a conductor coprime to the level gives level
$9\cdot8^2=576$ and sign
$\chi_{-8}(-9)= -1$; this is the coprime-conductor case of
\cite{c208-C08AtkinLi}.  Exactness of the conductor also follows locally:
at $2$ the unramified two-dimensional representation is twisted by
a character of conductor exponent three, giving exponent six, while
the conductor exponent at $3$ remains two.

Write $f(\tau)=\sum_{n\geq1}a_nq^n$, put $b_n=a_n\chi_{-8}(n)$,
and set $\alpha=\pi/12$.  The completed $L$-function is
\[
 \Lambda(g,s)=576^{s/2}(2\pi)^{-s}\Gamma(s)L(g,s),
 \qquad\Lambda(g,s)=-\Lambda(g,4-s).
\]
Splitting its Mellin integral at $1/24$ and differentiating at $2$
therefore gives
\begin{align}
 L'(g,2)
 &=8\pi^2\int_{1/24}^{\infty}g(iy)y\log(24y)\,dy \notag\\
 &=2\sum_{n\geq1}\frac{b_n}{n^2}
       \left(e^{-\alpha n}+E_1(\alpha n)\right),
 \label{eq:c08-central-mellin}
\end{align}
where $E_1(x)=\int_x^\infty e^{-t}\,dt/t$ for $x>0$.
For the second equality one uses
\[
 \int_1^\infty t e^{-xt}\log t\,dt
       =\frac{e^{-x}+E_1(x)}{x^2}.
\]
All exchanges of summation, integration and differentiation are
justified by exponential decay on this half-line.

The product expansion
\[
 f=q\prod_{j\geq1}(1-q^{3j})^8
\]
shows that $a_n=0$ unless $n\equiv1\pmod3$; the character kills
even indices.  Thus $b_1=1$ and the remaining possibly nonzero
indices are $n=7+6j$, $j\geq0$.
The CM character in Proposition~\ref{prop:c08-cm-character} has
unramified local roots of absolute value $p^{3/2}$.  The Hecke
recursion, multiplicativity, and the vanishing local factor at $3$
give the elementary estimate
\[
 |a_n|\leq d(n)n^{3/2}\leq2n^2,
\]
where $d(n)$ is the number of positive divisors of $n$.
Since $0<E_1(x)\leq e^{-x}/x$, equation
\eqref{eq:c08-central-mellin} yields
\begin{equation}\label{eq:c08-central-lower-bound}
 L'(g,2)\geq
 2e^{-\alpha}
 -4\left(1+\frac1{7\alpha}\right)
       \frac{e^{-7\alpha}}{1-e^{-6\alpha}}.
\end{equation}

Here is an entirely rational certificate for the desired strict
inequality.  Put $u=157/600$, $v=11/42$, so that
$u<\alpha<v$, and write
$P_j(x)=\sum_{i=0}^j x^i/i!$.
Taylor's formula gives $P_{11}(-x)<e^{-x}<P_{20}(-x)$ for $x>0$.
The right-hand side of \eqref{eq:c08-central-lower-bound} is strictly
larger than the rational number
\begin{equation}\label{eq:c08-rational-certificate}
 B_0=2P_{11}(-v)
 -4\left(1+\frac1{7u}\right)
       \frac{P_{20}(-7u)}{1-P_{20}(-6u)}>\frac14.
\end{equation}
The denominator is positive.  Exact integer arithmetic verifies the
last inequality; the complete fraction and its positive difference
from $1/4$ are retained by
\path{central_derivative_certificate.py}.
For scale only, $B_0=0.2887007308\ldots$.

Finally $f(iy)>0$ for every $y>0$, directly from its eta product.
Its convergent Mellin integral at $2$ is therefore positive.
The quadratic base-change factorization
$L(f/K,s)=L(f,s)L(g,s)$ proves the final assertions.
\end{proof}

\begin{remark}\label{rem:c08-central-tail}
The same argument gives a controlled truncation of
\eqref{eq:c08-central-mellin}.  If $n_0$ is the first integer exceeding
a cutoff $M$ with $n_0\equiv1\pmod6$, then the absolute tail is at most
\[
 4\left(1+\frac1{\alpha n_0}\right)
       \frac{e^{-\alpha n_0}}{1-e^{-6\alpha}}.
\]
Numerical evaluations are optional diagnostics.  The theorem uses
only the exact certificate \eqref{eq:c08-rational-certificate}.
\end{remark}

\section{A Chow isomorphism and a nonzero cycle over a number field}
\label{sec:c08-chow-height}

The geometric correspondence above upgrades to an isomorphism of
Chow motives over $\mathbb Q$. We apply Qiu's arbitrary-level height
formula directly to the Hesse Kuga--Sato threefold.

\begin{theorem}\label{entry155}\label{orig208-153}\label{thm:c08-hesse-chow}
The Hesse threefold $W$ has a self-dual rational Chow projector
$\pi_3$ over $\mathbb Q$ realizing exactly $H^3(W)$, and
\[
 (W,\pi_3)\simeq T_E,\qquad E:y^2=x^3+1
 \tag{M.11}\label{eq:display-C08.11}
\]
as rational Chow motives over $\mathbb Q$.
Both sides are odd finite-dimensional of Kimura dimension two.
The isomorphism and its inverse act on all rational Chow groups
after every field extension and preserve homological and algebraic
equivalence.
\end{theorem}
\begin{proof}
The Hesse model has $H^1=H^5=0$, rank-two $H^3$, and algebraic
$H^2,H^4$ \cite[Section 3]{c208-Scavia2024}.
Over a finite Galois extension defining a basis $D_1,\ldots,D_b$ of
its geometric Neron--Severi space, choose an ample divisor $h$ over
$\mathbb Q$ and put
\[
 A_{ij}=\deg(D_iD_jh),\qquad
 C_i=\sum_j(A^{-1})_{ij}D_jh.
\]
Hard Lefschetz makes $A$ invertible, so $\deg(D_iC_j)=\delta_{ij}$.
For a rational zero-cycle $o$ of degree one, put
\[
 \pi_0=o\times W,\quad \pi_2=\sum_iC_i\times D_i,\quad
 \pi_4={}^t\pi_2,\quad \pi_6={}^t\pi_0,\quad
 \pi_3=\Delta_W-\pi_0-\pi_2-\pi_4-\pi_6.
 \tag{M.12}\label{eq:display-C08.12}
\]
The even projectors are mutually orthogonal in the Chow ring of
correspondences, by the dual intersection identities and dimension.
There is no $\operatorname{Pic}^0$, so the Galois action on the $D_i$
is the same linear action in $CH^1_{\mathbb Q}$ as on the
Neron--Severi space. The inverse pairing is Galois invariant.
Consequently the projectors descend by normalized trace.
Rational restriction is injective for finite extensions, verifying
the identities after descent. The construction is self-dual.
If a finite automorphism group is present, average $h,o$ over it;
then $\pi_3$ commutes with the group.

Resolve Schoen's generically finite rational map from a Fermat
elliptic cube to $W$ over a finite extension. The source resolution
uses blowups of points and smooth curves. The blowup formula,
finite-dimensionality of curve motives, and the degree push-pull
identity make $h(W)$ finite-dimensional after that extension
\cite{c208-Kimura2005}. Its $\pi_3$ summand has only odd cohomology of
dimension two, so its third symmetric power is zero.
Injectivity of rational restriction descends this identity to
$\mathbb Q$. Thus $(W,\pi_3)$ is odd finite-dimensional.

Sandwich the correspondence $u_B$ of
Lemma~\ref{lem:c08-trace-descent} by the source and target projectors.
On $T_E$ let $\alpha$ be multiplication by $\zeta_3$ on one elliptic
factor, and set
\[
 d=1+2\alpha,\qquad d^2=-3,\qquad {}^td\,d=3.
 \tag{M.13}\label{eq:display-C08.13}
\]
These are exact Chow identities: $1+\alpha+\alpha^2=0$ on elliptic
$h^1$, the extreme projector commutes with $\alpha$, and
$\,{}^t\alpha=\alpha^{-1}$. The nontrivial element of
$\operatorname{Gal}(B/\mathbb Q)$ sends $d$ to $-d$.
At least one of
\[
 u_0=\tfrac12\operatorname{Tr}_{B/\mathbb Q}(u_B),\qquad
 u_1=\tfrac12\operatorname{Tr}_{B/\mathbb Q}(d\,u_B)
 \tag{M.14}\label{eq:display-C08.14}
\]
has nonzero realization: otherwise both the sum and difference of
$u_B$ and its conjugate vanish. Both sides realize the same
irreducible representation of $f_9$ over $\mathbb Q$, so the
nonzero choice $u$ is a cohomological isomorphism.

Both projectors are self-dual. On two-dimensional alternating
spaces $\,{}^tu\,u=c\,1$ for a nonzero rational scalar $c$.
Put $v=c^{-1}{}^tu$ and $N=vu-1$.
Kimura's theorem makes this homologically trivial endomorphism
nilpotent. The finite geometric series $v'=(1+N)^{-1}v$
therefore defines a correspondence over $\mathbb Q$ with $v'u=1$.
The complementary idempotent $1-uv'$ on $T_E$ is homologically
trivial; nilpotence makes it zero. Thus $uv'=1$ as well.
\end{proof}

\begin{lemma}\label{entry156}\label{orig208-154}\label{lem:c08-height-griffiths}
Let $M=(Z,p)$ be a self-dual summand of the third motive of a smooth
projective threefold over a number field, with Hodge types only
$(3,0)$ and $(0,3)$. Wherever the Beilinson--Bloch height pairing is
defined, an algebraically trivial cycle in $p_*CH^2_{\rm hom}$
pairs to zero with every cycle in this summand.
Thus a cycle with nonzero height pairing has nonzero rational
geometric Griffiths class.
\end{lemma}
\begin{proof}
After a finite extension an algebraically trivial cycle is a sum of
$p_*\Gamma_*D$, where $C$ is a smooth projective curve,
$D\in\operatorname{Pic}^0(C)_{\mathbb Q}$, and
$\Gamma\in CH^2(C\times Z)_{\mathbb Q}$.
For $w\in p_*CH^2_{\rm hom}(Z)_{\mathbb Q}$, the projection formula
for heights \cite[Section 1.3]{c208-C08Zhang} gives
\[
 \langle p_*\Gamma_*D,w\rangle_Z
   =\langle D,{}^t\Gamma_*p_*w\rangle_C.
 \tag{M.15}\label{eq:display-C08.15}
\]
The second divisor has degree zero. Its complex Abel--Jacobi image
is induced from that of $w$ by
\[
 H^3(M)\longrightarrow H^1(C)(-1).
 \tag{M.16}\label{eq:display-C08.16}
\]
This map is zero by Hodge types. The divisor Abel--Jacobi map
identifies $\operatorname{Pic}^0(C)$ injectively with its Jacobian,
so $\,{}^t\Gamma_*p_*w=0$ in
$CH^1(C_{\overline{\mathbb Q}})_{\mathbb Q}$.
Rational restriction is injective, so the divisor is already zero
over the chosen number field. Equation \eqref{eq:display-C08.15} vanishes.
Unnormalized heights scale by extension degree under finite base
change; the normalized heights used here, divided by the degree
over $\mathbb Q$, remain unchanged. This proves the assertion also
for geometric algebraic equivalence.
This argument makes no assertion that $CH^2_{\rm alg}(M)$ vanishes.
\end{proof}

\subsection{The arbitrary-level height formula and its field}

Put $K=\mathbb Q(\sqrt{-2})$, $B=\mathbb Q(\sqrt{-3})$, and $L=KB$.
Let $\mathcal Y(3)/\mathbb Q$ be the full-level-three Kuga--Sato
variety, including both geometric components. Its Weil-pairing map
factors through $\operatorname{Spec} B$; choosing a primitive cube
root identifies it with $W_B$, viewed as a $\mathbb Q$-variety.
After base change to $K$, this is $W_L$ viewed as a $K$-variety.
After further base change to $L$, it is the disjoint union of two
conjugate copies of $W_L$. A $K$-defined cycle on $\mathcal Y(3)$
therefore corresponds to its cycle over $L$ on one component and
the conjugate cycle on the other. After this common base change
to $L$, the full height is the sum of the two equal component
heights. Thus the full height is twice the component height,
whether both are normalized over $L$ or both are unnormalized.
This comparison preserves nonvanishing.
For completeness the family identification holds over the smooth
open itself. The nine Hesse flexes are sections over $B$; choose
$[1:-1:0]$ as origin and a symplectic pair among the remaining
sections. This defines a fine full-level-three moduli map.
The Hesse $j$-map
\[
 j(\lambda)=
 \frac{\lambda^3(\lambda^3+216)^3}{(\lambda^3-27)^3}
\]
has degree twelve, equal to the degree of the full-level-three
component over the $j$-line. The moduli map therefore has degree
one, and fine representability identifies the universal elliptic
curves themselves. No unspecified quadratic twist remains.
If compactification conventions differ at the cusps, a common
resolution identifies their third motives; the extra boundary
pieces are Tate motives and all the CM cycles are on the common
smooth open.
Its weight-four cusp representation is that of $f_9$ with its two
full-level-three vectors, by
Lemma~\ref{lem:c08-level-map} and the dimension-one cusp space on
each geometric component.

The ray class field $K_3$ of modulus $3\mathcal O_K$ equals $L$:
its degree is $2^2/2=2$ and it contains $K(\zeta_3)$.
The main theorem of complex multiplication places maximal-order
CM points of full level three in this field.
On a corresponding fibre $A\times A$, with $s=\sqrt{-2}$, put
\[
 Q_A=\tfrac12\left(\Gamma_s-A\times\{0\}
                     -2\{0\}\times A\right).
 \tag{M.17}\label{eq:display-C08.17}
\]
The primitive divisor in parentheses has square $-4$ and its
transpose is its negative in $CH^1(A\times A)_{\mathbb Q}$.
Thus $Q_A^2=-1$ and this is precisely Qiu's normalized weight-four
CM cycle \cite[Sections 2.2.1--2.2.2]{c208-C08Qiu}. Its coefficients
are rational.
For an explicit geometric model one can use
\[
 A_0:\ y^2=x^3+4x^2+2x,\qquad j(A_0)=8000.
\]
The endomorphism with differential $s=\sqrt{-2}$ is
\[
 (x,y)\longmapsto
 \left(-\frac{x^2+4x+2}{2x},
       \frac{s\,y(x^2-2)}{4x^2}\right).
 \tag{M.17a}\label{eq:display-C08.17a}
\]
It is the usual degree-two quotient by $(0,0)$, followed by the
inverse of the isomorphism
$(x,y)\mapsto(-2x,-2sy)$ to
$y^2=x^3-8x^2+8x$.
The displayed rational map extends uniquely to the smooth
projective curve, squares to $[-2]$, and gives the graph used in
\eqref{eq:display-C08.17} after transport to the chosen fine-level fibre.

\begin{theorem}\label{entry157}\label{orig208-155}\label{thm:c08-finite-field-height}
There is a cycle $z\in CH^2_{\rm hom}(W_L)_{\mathbb Q}$, obtained
by the finite normalized CM trace from \eqref{eq:display-C08.17}, whose
Beilinson--Bloch height pairing is nonzero.
Its rational geometric Griffiths class is nonzero.
Every recipient of $T_E$ therefore has such a nonzero
Griffiths class represented over $L$.
\end{theorem}
\begin{proof}
Apply \cite[Theorems 1.2.1--1.2.2 and Corollary 2.4.7]{c208-C08Qiu}
with weight four, trivial class-field character, and full level
three. The source explicitly permits arbitrary fine levels;
Section 2.2.5 defines their heights by auxiliary-level pullback
and normalized degree. Take its auxiliary prime set to contain
$2,3$ and one further prime.
At $3$ the field $K$ splits, and at every other finite prime the
automorphic representation is unramified. All finite local signs
in \cite[Corollary 2.4.9]{c208-C08Qiu} are therefore positive.

Qiu averages a CM cycle over $\operatorname{Gal}(K^{\rm ab}/K)$.
Here the initial cycle is over $K_3=L$, so this is a finite
normalized trace. Theorem~\ref{thm:c08-positive-central-derivative}
gives $L(f_9/K,2)=0$ and $L'(f_9/K,2)>0$.
The arbitrary-level formula consequently gives a nonzero
self-height on the $f_9$ component of the average.
The shift from Qiu's unitary center $1/2$ to the motivic center $2$
preserves the derivative's nonvanishing.

In fact the averaged cycle itself is its $f_9$ component modulo
the height radical. The full level-three third motive is
finite-dimensional: over $B$ it is the direct sum of the two
conjugate motives \eqref{eq:display-C08.11}. Every unramified Hecke operator acts
on its realization by its rational $f_9$ eigenvalue.
Sandwiching that operator by $\pi_3$, its difference from the
scalar is therefore nilpotent by Kimura's theorem.
On the other hand, Qiu's unramified-Hecke module modulo the height
radical is semisimple. A scalar plus a nilpotent operator can act
semisimply only with that scalar eigenvalue.
Applying this to all unramified Hecke operators, strong
multiplicity one shows that only the $f_9$ component occurs.
Thus the original finite rational average already has the
nonzero height furnished by Qiu's formula.
It remains over $K$ on $\mathcal Y(3)$, equivalently over $L$ on $W$.
The normalized full height is unchanged by base change from
$K$ to $L$, and the disjoint-component calculation above makes
it twice the chosen component's normalized height. Hence the
component height is nonzero.

The CM cycles are homologically trivial
\cite[Section 2.2.4]{c208-C08Qiu}.
The even projectors \eqref{eq:display-C08.12} kill $CH^2_{\rm hom}(W)$:
their coefficients vanish by dimension or are intersection
numbers of homologically trivial cycles. Hence $\pi_3z=z$.
Lemma~\ref{lem:c08-height-griffiths} proves Griffiths nonvanishing,
and the Chow isomorphism \eqref{eq:display-C08.11} and this construction split
inclusions preserve it with the same field.
\end{proof}

\subsection{Descent in the two quadratic directions}

Write $\sigma_K,\sigma_B$ for the commuting elements of
$\operatorname{Gal}(L/\mathbb Q)$ nontrivial on the indicated
quadratic field and trivial on the other.

\begin{lemma}\label{entry158}\label{orig208-156}\label{lem:c08-cm-conjugation}
The cycle $z$ above may be chosen with
\[
 z^{\sigma_K}=-z\quad\hbox{in }CH^2((W,\pi_3)_L)_{\mathbb Q}.
 \tag{M.18}\label{eq:display-C08.18}
\]
\end{lemma}
\begin{proof}
Use a full-level-three basis diagonalizing
$\mathcal O_K/3\simeq\mathbb F_3\times\mathbb F_3$ on the initial
maximal-order CM fibre. Its $j$-invariant is rational since $K$
has class number one. Choose an isomorphism of its conjugate
elliptic curve with the original curve.
The matrix $J$ describing the conjugated level basis interchanges
the two CM eigenspaces. It preserves the Weil pairing because
$\sigma_K$ fixes $B$. Therefore
\[
 J=\begin{pmatrix}0&a\\b&0\end{pmatrix},\qquad
 -ab=1,\qquad J^2=-I
 \quad\hbox{in }SL_2(\mathbb F_3).
 \tag{M.19}\label{eq:display-C08.19}
\]
Changing the isomorphism by $-1$ changes $J$ by the central $-I$.

The $SL_2(\mathbb F_3)$ level action commutes with a group-averaged
choice of $\pi_3$. Its central $-I$ is simultaneous inversion on
the two elliptic factors and acts as $+1$ on $H^3(W)$.
The holomorphic part is a line, so the remaining action is a
character of $PSL_2(\mathbb F_3)\simeq A_4$.
Its abelianization has order three. The image of $J$ has order
two, hence acts trivially on $H^3(W)$.
Finite-dimensionality makes central inversion the identity on
$(W,\pi_3)$: its complementary idempotent has zero cohomology and
is nilpotent. Thus $J^2=1$ on this motive, and applying the same
argument to $(1-J)/2$ gives $J=1$ at the Chow level.

Conjugation sends $s$ to $-s$. The primitive graph divisors satisfy
$Q_{A,-s}=-Q_{A,s}$ by the polarization identity for graphs,
equivalently the Poincare-bundle description of
$\operatorname{Hom}(A,A^\vee)$ in $CH^1(A\times A)$.
Consequently $Q_A^{\sigma_K}=-J_*Q_A$, which gives the sign
after projection to $\pi_3$.
The finite trace commutes with $\sigma_K$, so the sign persists
for the averaged cycle used above.
\end{proof}

\begin{theorem}\label{entry159}\label{orig208-157}\label{thm:c08-rational-twisted-cycle}
The motive $T_E\otimes\chi_{-8}$ has a rational homologically
trivial codimension-two Chow class over $\mathbb Q$ whose geometric
Griffiths class is nonzero. The quotient-family threefold
$Y_{-2,-2}$ consequently has such a class over $\mathbb Q$.
The corresponding rank-two summand has a simple zero at $s=2$.
\end{theorem}
\begin{proof}
Transport $z$ to $T_{E,L}$ by \eqref{eq:display-C08.11}, and write
$z=z_++z_-$ for its $\sigma_B$ eigenspaces.
At least one of their geometric Griffiths classes is nonzero.
If $[z_+]\ne0$, descend $z_+$ to $K$ by normalized trace.
Otherwise $d z_-$ is invariant under $\sigma_B$ and descends to
$K$, because both $d$ and $z_-$ change sign.
It remains nonzero since $d^2=-3$.
Both choices are anti-invariant under $K/\mathbb Q$ by \eqref{eq:display-C08.18},
since $\sigma_K$ fixes $d$.

The anti-invariant projector on
$h(\operatorname{Spec} K)=\mathbf1\oplus\chi_{-8}$ identifies this
with an actual rational Chow class over $\mathbb Q$ in
$T_E\otimes\chi_{-8}$. Restriction and trace preserve its nonzero
geometric Griffiths class. The quotient-family decomposition
includes this motive as a split summand of $Y_{-2,-2}$.
The simple zero is
Theorem~\ref{thm:c08-positive-central-derivative}.
\end{proof}

The height argument establishes nonvanishing of these particular
Chow and Griffiths classes. It proves neither injectivity of an
arithmetic Abel--Jacobi map nor non-torsion of its value here,
and makes no claim that the full Chow group over the displayed
number field has rank one.

\section{Primitive classes over the cyclic cubic surface}
\label{sec:primitive-cubic}

Throughout this section the ground field is $\mathbb C$.  Let $f_3$ be a
homogeneous cubic defining a smooth plane curve, and put
\[
 R_{3k}=\mathbb C[x,y,z,w]/(w^{3k}+f_3(x,y,z)),\qquad k\geq2.
\]
Its effective grading is $(k,k,k,1)$.  Write
\[
 S=\{t^3+f_3(x,y,z)=0\}\subset\mathbb P^3,
 \quad D=\{t=0\}\subset S,
 \quad \mathcal Y=\sqrt[k]{(S,D)}.
\]
Thus $S$ is the fixed smooth cubic surface, $D\in|-K_S|$, and the quotient
map is the actual map $t=w^k$.  If $\Delta$ is the root divisor, set
$L=\mathcal O_{\mathcal Y}(\Delta)$.  The canonical bundle formula gives
\begin{equation}\label{eq:primitive-cone-line}
 \omega_{\mathcal Y}=L^{-1},\qquad L^k=\pi^*\mathcal O_S(D).
\end{equation}
The Brauer group is $H^1(D,\mathbb Z/k)$, with its residue identification
as established in the preceding section.  The character, not merely its
order, will be retained throughout.

\begin{theorem}[Primitive cubic-surface classes; B01]\label{entry160}\label{orig208-158}
\label{thm:primitive-cubic-nccr}
Let $\beta\in\operatorname{Br}(\mathcal Y)$ have exact order $k$.
There is a $\beta$-twisted vector bundle $T$ on $\mathcal Y$ which generates
$\operatorname{Perf}(\mathcal Y,\beta)$ and satisfies
\begin{equation}\label{eq:all-cone-powers}
 \operatorname{Ext}^i_{\mathcal Y}
 (T,T\otimes L^n)=0\quad(i\neq0,\ n\geq0).
\end{equation}
It can be chosen with nine indecomposable exceptional summands, each of
twisted rank $k$.  Here twisted rank means rank as a weight-one sheaf
on a chosen $\mu_k$-gerbe representing a Kummer lift of $\beta$,
or equivalently the rank after local Brauer splitting with simple-module
Morita normalization.  Consequently
\[
 \Lambda_\beta=\bigoplus_{n\geq0}
 \operatorname{Hom}_{\mathcal Y}(T,T\otimes L^n)
\]
is a twisted noncommutative crepant resolution with centre exactly $R_{3k}$
and with the prescribed Brauer class on its puncture.  Its generic
central-simple degree is $9k$ and its rank over the centre is $81k^2$.
In particular every primitive class occurs, including when $3\mid k$.
\end{theorem}

The proof separates a root-stack blowup, the elliptic restrictions of an
exceptional collection, and the passage to the actual cone line.

\subsection{A blowup on the ramification divisor}

\begin{lemma}[Root-stack blowup; B02]\label{entry161}\label{orig208-159}\label{lem:root-stack-blowup}
Let $V$ be a smooth surface, let $C\subset V$ be a smooth curve, and let
$b:V'\to V$ blow up a closed point $p\in C$.  Denote the strict transform by
$C'$ and the exceptional curve by $E$.  Put
\[
 \mathcal X=\sqrt[k]{(V,C)},\quad
 \mathcal X'=\sqrt[k]{(V',C')},\quad
 \mathcal W=\sqrt[k]{(V';C',E)}.
\]
Suppose $\alpha$ is a Brauer class on $\mathcal X$ whose residue is unramified
at $p$.  Its function-field class extends uniquely to a class $\alpha'$ on
$\mathcal X'$.  There are a fully faithful functor $\Phi$ and an exceptional
object $Q$, supported on the inverse image of $E$, such that
\begin{equation}\label{eq:root-blowup-sod}
 \operatorname{Perf}(\mathcal X',\alpha')
 =\langle Q,\Phi\operatorname{Perf}(\mathcal X,\alpha)\rangle.
\end{equation}
Restriction to the root divisors commutes with $\Phi$ through an equivalence
of their twisted categories.  If the residue has order $k$, identify these
divisor categories with the category of the actual cyclic cover
$\rho:\widetilde C\to C$.  Under compatible identifications, $Q$ restricts
to $\mathcal O_q$ for a point $q\in\rho^{-1}(p)$.  The choices of the local
character window give the $k$ possible points $q$.
\end{lemma}

\begin{proof}
The new exceptional valuation has zero residue.  Indeed the cover defining
the original residue is etale at $p$ and has trivial residue-field extension
at this complex closed point.  The residue criterion on the smooth surface
$V'$ therefore extends the class across $E$.  The root construction along
$C'$ absorbs its remaining ramification.  Purity gives uniqueness.

There are maps $a:\mathcal W\to\mathcal X'$ and
$c:\mathcal W\to\mathcal X$.  The second uses the product of the two root
sections, since $b^*C=C'+E$.  The two pulled-back Brauer classes agree:
they have the same generic class, and the Brauer group of this smooth
root stack injects into the Brauer group of its function field.  Choose a
Morita identification $M$ between them, normalized to the identity away
from $E$.  This normalization is possible because a line bundle on the
complement of a Cartier divisor in a regular stack extends across that
divisor.  Changing its weight on the root of $E$ chooses a cyclic character
window.  Define
\[
 \Phi(F)=Ra_*(M\otimes^L Lc^*F).
\]
All assertions about this functor can be checked etale locally at $p$ and
then descended: the unit of the adjunction, its cone, and the objects in
the complement are supported on the exceptional locus.  The Brauer class
splits etale locally, so Morita equivalence reduces the calculation to the
following explicit root-stack model.

Take parameters $(u,v)$ on $V$, with $C=\{u=0\}$.  Let $\mathbb G_m$ act
on $\mathbb A^3_{a,b,c}$ with weights $(k,1,-k)$ and use the invariant map
\begin{equation}\label{eq:weighted-master-map}
 u=b^kc,\qquad v=ac.
\end{equation}
The chamber $c\neq0$ is $[\mathbb A^2/\mu_k]$, with $\mu_k$ acting with
weights $(1,0)$, and is $\mathcal X$.  The chamber $(a,b)\neq(0,0)$ is
$\mathcal X'$.  Its $a\neq0$ chart is
$[\mathbb A^2_{r,v}/\mu_k]$, where $u=r^kv$ and $\mu_k$ acts on $r$;
its $b\neq0$ chart is the scheme with $u=c$ and $v=ac$.  These are precisely
the two blowup charts with a root only on the strict transform.

Choose the source character range $0,\ldots,k-1$.  The functor $\Phi$ maps
the character bundle $j$ to the character bundle $j$ on the positive
chamber.  One can also check this on $\mathcal W$: the root line of $C$
pulls back to the tensor product of the root lines of $C'$ and $E$, and
$a_*\mathcal O(jE_{\rm root})=\mathcal O$ for $0\leq j<k$.
For differences $d$ of two characters in this range, pushdown from
$\mathcal X'$ to $V'$ is $\mathcal O_{V'}$ when $d\geq0$ and
$\mathcal O_{V'}(-C')$ when $d<0$.  Since
$\mathcal O(-C')=b^*\mathcal O(-C)\otimes\mathcal O(E)$, the Hom
comparison and all higher vanishings reduce to
\[
 Rb_*\mathcal O_{V'}=\mathcal O_V,
 \qquad Rb_*\mathcal O_{V'}(E)=\mathcal O_V.
\]
This proves full faithfulness on a generator of the local source category.

The exceptional curve in $\mathcal X'$ is
$\mathcal E=\sqrt[k]{(\mathbb P^1,p)}\simeq\mathbb P(k,1)$.
Its Brauer group is zero: the root-stack residue sequence has
$\operatorname{Br}(\mathbb P^1)=0$ and
$H^1(\operatorname{Spec}\mathbb C,\mathbb Z/k)=0$.
Consequently the restricted twist splits on all of $\mathcal E$,
so the exceptional twisted line in the local calculation extends
globally.  Normalize this splitting by its chosen character at the
unique stacky point.
Its normal bundle is the pullback of $\mathcal O_{\mathbb P^1}(-1)$.
In this notation the missing object is
\[
 Q=i_*\mathcal O_{\mathbb P(k,1)}(-1).
\]
Its endomorphism complex is $\mathbb C$: the normal contribution has
zero cohomology.  Furthermore, for $0\leq j<k$,
\[
 R\Gamma\bigl(\mathbb P(k,1),\mathcal O(-1-j)\bigr)=0.
\]
Thus $Q$ has the required semiorthogonality.  The character bundles in
the range $-1,\ldots,k-1$ generate the positive chamber.  This can be seen
by its presentation as the total space of
$\mathcal O_{\mathbb P(k,1)}(-k)$ and the usual weighted-projective-line
generator.  The exact sequence of the exceptional divisor produces the
missing character $-1$ from $Q$ and character $k-1$.  This proves local
fullness, which descends together with full faithfulness and the normalized
kernel.  A different normalization shifts the cut in the cyclic range.

Restriction to $C'$ is base change for $a$, whose pushforward is exact
because it is a tame root construction.  The restricted kernel is the
correspondence between the two root gerbes on $C$, with a root added at
$p$.  Locally it is the wall crossing for weights $(k,-k)$, so its source
and target windows both have length $k$ and it is an equivalence.  It is
the identity away from $p$.  On the actual character cover it can therefore
be normalized to the identity by a line-bundle Morita identification.
The intersection of $\mathcal E$ with the root divisor is $B\mu_k$.
The restriction of $Q$ is its simple sheaf of the chosen character, hence
is the skyscraper at the corresponding point of $\widetilde C$.  No cover
of the same degree is substituted in this argument.
\end{proof}

\subsection{The projective Sklyanin starting category}

Choose a blowdown $b:S\to\mathbb P^2$ contracting six disjoint lines.
The curve $D$ maps isomorphically to a smooth plane cubic $C_0$, and the
six centres $p_1,\ldots,p_6\in C_0$ are in general position.  This is a
description of the already fixed $S$, so the choice changes no centre.
Transport the prescribed residue character to $C_0$ and let
\[
 \rho:E_0\longrightarrow C_0
\]
be its actual connected cyclic cover, of degree $k$.  Denote its prescribed
deck generator by $\tau$.  Choose a translation $\sigma$ of $E_0$ such that
$\sigma^{-3}=\tau$.  This is always possible.  When $3\mid k$, such a
translation has order $3k$, whereas its cube has order $k$.

Let $H_0=\mathcal O_{C_0}(1)$.  Choose a degree-three line bundle $L_0$ on
$E_0$ with $\operatorname{Nm}_\rho L_0=H_0$, and set
$L_1=\sigma^*L_0$.  The norm is surjective on these Picard torsors.  The
projective Sklyanin-order construction identifies
\begin{equation}\label{eq:plane-Sklyanin-category}
 \operatorname{Perf}\bigl(\sqrt[k]{(\mathbb P^2,C_0)},\beta_0\bigr)
 \simeq D^b\operatorname{qgr} A(E_0,L_0,\sigma),
\end{equation}
with the residue character fixed by $\sigma^{-3}=\tau$.  Here $\beta_0$
is the unique class with the transported residue.  The assertion is about
the projective order.  For $3\mid\operatorname{ord}(\sigma)$, the centre
of the sheafification must be taken before identifying its base with
$\mathbb P^2$.  Belmans--Presotto \cite{c208-BR08BelmansPresotto}, Proposition 16 and Section 3.1,
especially Lemmas 20 and 22, record this distinction and the order degree
$\operatorname{ord}(\sigma^3)$; Chan--Lynch \cite{c208-BR08ChanLynch}, Example 5.3, records realization
of any prescribed cyclic etale cover of a smooth plane cubic.  The
polarization identification required here is the following exact statement.

\begin{lemma}[The projective norm polarization; B04]\label{entry162}\label{orig208-160}
\label{lem:projective-norm-polarization}
Let $A=A(E_0,L_0,\sigma)$ be the three-dimensional Sklyanin algebra,
let $k=\operatorname{ord}(\sigma^3)$, and let
$\rho:E_0\to E_0/\langle\sigma^3\rangle$ be the quotient.
The degree-three line bundle defining the ramification cubic in the
plane centre of the projective order is exactly
$\operatorname{Nm}_{\rho}L_0$.
The statement holds also when $\operatorname{ord}(\sigma)=3k$ and
$3\mid k$.
\end{lemma}

\begin{proof}
Use Smith--Tate \cite{c208-BRSmithTate}, Propositions 2.6 and 2.12,
Proposition 4.2, and Theorem 5.3.  If $\operatorname{ord}(\sigma)=k$
is prime to three, their descended line bundle is the usual norm: the
factors $\sigma^{j*}L_0$, $0\leq j<k$, run over the deck group.

For the other case write $\sigma=t_u$, where $u$ has order $3k$.
Smith--Tate's parameters are $r=3$, $s=k$, and their projective plane is
$\mathbb P(H^0(C_0,H')^*)$, where $H'$ is their specific descent of
$\bigotimes_{j=0}^{k-1}\sigma^{j*}L_0$ to
$C_0=E_0/\langle\sigma^3\rangle$.  Choose a good degree-one
eigenvector $x$ as in their Proposition 2.12.  Its zero divisor is
\[
 D_x=(q)+(q+ku)+(q+2ku)
\]
for some $q\in E_0$: it is a reduced degree-three divisor invariant under
the order-three translation $\sigma^k$.  The element $x^k$ is an actual
section of the descended bundle $H'$, by Proposition 2.6 and
Corollary 2.13.  Its pullback divisor consists of all $3k$ points in the
$\langle\sigma\rangle$-orbit of $q$.  Thus, writing
$c=\rho(q)$ and $v=\rho(u)$, its divisor on $C_0$ is
\[
 (c)+(c+v)+(c+2v),\qquad 3v=0.
\]
On the other hand, the norm of $L_0=\mathcal O_{E_0}(D_x)$ is the
line bundle of the actual pushforward divisor
\[
 (c)+(c+kv)+(c+2kv).
\]
Both degree-three divisors have sum $3c$ in the elliptic curve group
law, so they are linearly equivalent.  This identifies $H'$ itself
with $\operatorname{Nm}_{\rho}L_0$; it does not infer equality merely
from equality after pullback by $\rho$.  Changing pullback conventions
replaces $v$ by $-v$ and gives the same conclusion.
\end{proof}

The lemma fixes the indicated plane embedding.  To retain the exact
residue character, take a nonzero degree-one element $s$ and the central
cubic $g$ in the graded quotient division algebra of $A$.  In its
degree-zero division algebra, $g s^{-3}$ has valuation one at the
ramification curve.  The residue field is $\mathbb C(E_0)$, since the
degree-zero graded quotient of $A/(g)=B(E_0,L_0,\sigma)$ is that field.
Conjugation by $g s^{-3}$ induces $\sigma^{-3}$ on this residue field.
This proves that the ramification character is the prescribed $\tau$
for every $k$; the calculation uses no central element of degree one.
The smooth ramification divisor has no crossing or secondary
ramification.  Locally at a point of it, after an etale splitting of
the residue cover and the Brauer class, the projective order is the
full-character hereditary order: in a cyclic ordering its matrix
entries are the local ring above the diagonal and the ramification
ideal below it.
This is the pushforward of the endomorphism algebra of the sum of
all $k$ character lines on the local root stack.  That sum is a
relative generator, so the pushforward description is a Morita
equivalence of coherent categories, and these equivalences descend
with the original Brauer cocycle.  It follows that the maximal
projective order is Morita equivalent to the Azumaya model on its
$k$th root stack.  This gives
\eqref{eq:plane-Sklyanin-category} with the prescribed class and centre.

The exceptional collection $\mathcal O(-2),\mathcal O(-1),\mathcal O$
in this category restricts on $E_0$ to
\begin{equation}\label{eq:plane-elliptic-restrictions}
 L_0^{-5}L_1^3,\quad L_0^{-2}L_1,\quad\mathcal O_{E_0}.
\end{equation}
These are the standard geometric-triple shift conventions; equivalently
they are the initial restrictions in \cite{c208-BR08AOU}, equation (9.47).
The translation induced by $\sigma$ on $C_0$ is a three-torsion
translation.  Since it preserves every degree-three line-bundle class,
\begin{equation}\label{eq:equal-norm-polarizations}
 \operatorname{Nm}_\rho L_0=\operatorname{Nm}_\rho L_1=H_0.
\end{equation}
This equality is the point which permits the same proof when $3\mid k$.

\subsection{Nine objects and the actual anticanonical powers}

Apply Lemma~\ref{lem:root-stack-blowup} at the six points.  Choose the
normalizations so that the boundary identifications are compatible at
each step, and denote the resulting points of the actual cover by
$q_i\in\rho^{-1}(p_i)$.  This gives a full exceptional collection on
$\operatorname{Perf}(\mathcal Y,\beta)$ whose boundary restrictions are
\[
 \mathcal O_{q_1},\ldots,\mathcal O_{q_6},
 L_0^{-5}L_1^3,L_0^{-2}L_1,\mathcal O.
\]
The six exceptional objects are mutually orthogonal, because the six
exceptional curves are disjoint.

If $(F,G)$ is any exceptional pair in this category, restriction to the
anticanonical root divisor gives an isomorphism
\begin{equation}\label{eq:exceptional-restriction}
 R\operatorname{Hom}_{\mathcal Y}(F,G)
 \simeq R\operatorname{Hom}_{E_0}(F|_{\Delta},G|_{\Delta}).
\end{equation}
Indeed the restriction triangle has first term
$R\operatorname{Hom}(F,G\otimes L^{-1})$, which is
$R\operatorname{Hom}(G,F)^*[-2]$ by
\eqref{eq:primitive-cone-line} and hence is zero.  Thus mutations of
exceptional pairs commute with the elliptic restriction.  This is the
argument of \cite{c208-BR08AOU}, Proposition 9.3, and it applies to these twisted sheaves
with the actual line $L$.

Use the mutation sequence in \cite{c208-BR08AOU}, equations (9.29), (9.31), (9.34),
(9.37), (9.40), and (9.43).  It transforms the collection above into a
full exceptional collection $(T_1,\ldots,T_9)$ whose restrictions,
in consecutive blocks, are
\begin{align}\label{eq:nine-restrictions}
 &\mathcal O,\quad
 A=L_0^{-5}L_1^3(q_1+\cdots+q_6),\quad
 B=L_0^{-2}L_1(q_1+q_2+q_3);\nonumber\\
 &\mathcal O(q_1),\quad\mathcal O(q_2),\quad\mathcal O(q_3);\\
 &L_0^2L_1^{-1}(-q_4),\quad
 L_0^2L_1^{-1}(-q_5),\quad
 L_0^2L_1^{-1}(-q_6).\nonumber
\end{align}
The displayed calculation is \cite{c208-BR08AOU}, equations (9.47)--(9.53), applied
through \eqref{eq:exceptional-restriction}; it requires only the exceptional
collection and its displayed restrictions.  It invokes no generic
recognition theorem for noncommutative cubic hypersurfaces.

These line bundles have degrees $0,0,0,1,1,1,2,2,2$, respectively.
The degree-one and degree-two blocks consist of pairwise distinct line
bundles, since their points lie over distinct $p_i$.  For the degree-zero
block, \eqref{eq:equal-norm-polarizations} gives
\[
 \operatorname{Nm}B=H_0^{-1}(p_1+p_2+p_3),\qquad
 \operatorname{Nm}A=H_0^{-2}(p_1+\cdots+p_6),
\]
and
\[
 \operatorname{Nm}(A B^{-1})=H_0^{-1}(p_4+p_5+p_6).
\]
Each is nontrivial: three of the blowup points are never collinear and
the six never lie on a conic.  Consequently the line bundles in the first
block also are pairwise distinct.  In AOU's terminology this is an
admissible elliptic decuple, with its admissibility proved by the norms
of the actual six chosen points.

For an elliptic curve a positive-degree line bundle has no higher
cohomology, and a nontrivial degree-zero line bundle has no cohomology.
Equation~\eqref{eq:exceptional-restriction} therefore proves that
$T=\bigoplus_iT_i$ is a strong exceptional generator.

Tensoring by $L$ on the twisted root divisor corresponds on $E_0$ to
an autoequivalence
\[
 B_{\Delta}=\eta^*(-)\otimes N
\]
where $\eta$ is the generator induced by the root character and $N$ is
a line bundle.  The $k$th power is tensoring by
$\rho^*\mathcal O_D(D)$.  Taking degrees and using $D^2=3$ proves
\begin{equation}\label{eq:boundary-degree-three}
 \deg N=3.
\end{equation}
In particular $B_{\Delta}$ preserves ranks and raises the degree of a
line bundle by exactly three.  It also preserves distinctness of line
bundles.  This identifies the actual cone-line action; no replacement
ample line is being used.

\begin{lemma}[The exact boundary norm; B09]\label{entry163}\label{orig208-161}
\label{lem:exact-boundary-norm}
For a primitive class on $\sqrt[k]{(S,D)}$, normalize the boundary
Morita equivalence by weight-one gerbe sheaves and write tensoring
by $L=\mathcal O(\Delta)$ on the actual residue cover as
$B_\Delta=\eta^*(-)\otimes N$.  Then
\[
 \operatorname{Nm}_\rho N=\mathcal O_D(D),\qquad
 \operatorname{Nm}_\rho(B_\Delta M)
   =\operatorname{Nm}_\rho M\otimes\mathcal O_D(D)
\]
for every line bundle $M$ on the cover.
\end{lemma}

\begin{proof}
Let $\pi_\Delta:\Delta\to D$ be the root gerbe and let $F(M)$
denote the twisted bundle corresponding to $M$.  Put $F_0=F(\mathcal O)$.
These bundles have rank $k$.  On a $\mu_k$-gerbe representing a
Kummer lift of the twist, their determinants have weight zero and
therefore descend to $\Delta$.  Locally the cover has $k$ labels,
and $F(M)$ tensors the corresponding one-dimensional summands of
$F_0$ by the $k$ local branches of $M$.  Taking determinants gives
\[
 \det F(M)\otimes(\det F_0)^{-1}
       =\pi_\Delta^*\operatorname{Nm}_\rho M.
\]
The permutation signs and the original Morita descent factors cancel
in this ratio, so the identity holds with its descent data.
Since $F(N)=F_0\otimes L$, the same ratio for $M=N$ equals
$L^k=\pi_\Delta^*\mathcal O_D(D)$.  Pullback from $D$ to its
root gerbe is injective on Picard groups, by
$(\pi_\Delta)_*\mathcal O_\Delta=\mathcal O_D$ and the projection
formula.  This proves the first equality exactly on $D$.
Finally $\eta$ is a deck transformation of $\rho$, so
$\operatorname{Nm}_\rho\eta^*M=\operatorname{Nm}_\rho M$.
Changing the Morita normalization alters $N$ by a deck coboundary,
whose norm is trivial, and does not change the conclusion.
\end{proof}

We prove \eqref{eq:all-cone-powers} by induction on $n$.  The case $n=0$
is strongness.  For $n\geq1$, the root-divisor restriction triangle is
\[
 T_j\otimes L^{n-1}\longrightarrow T_j\otimes L^n
 \longrightarrow i_*\bigl((T_j\otimes L^n)|_\Delta\bigr)
 \longrightarrow.
\]
After applying $R\operatorname{Hom}(T_i,-)$, the first term has
cohomology only in degree zero by induction.  The third term is the
cohomology of a line bundle on $E_0$ whose degree is
\[
 3n+\deg(T_j|_\Delta)-\deg(T_i|_\Delta)\geq3n-2>0.
\]
It too has cohomology only in degree zero.  The middle term consequently
has that property.  This proves acyclicity for every nonnegative power
of $L$.

At this stage the $T_i$ have been constructed as perfect complexes.
They are in fact vector bundles up to one common shift.  To see this,
consider the cohomology sheaves of
$R\mathcal Hom(T,T)$.  Apply Serre vanishing separately in each residue
class $n=kq+r$, $0\leq r<k$, using
$L^k=\pi^*\mathcal O_S(D)$ and \eqref{eq:all-cone-powers}.
For every nonzero cohomological degree $i$ this gives
$\pi_*(\mathcal H^i(R\mathcal Hom(T,T))\otimes L^r)=0$ for every $r$.
The powers $1,L,\ldots,L^{k-1}$ contain all inertia characters, so these
equalities force $\mathcal H^i(R\mathcal Hom(T,T))=0$.
Using only multiples of $k$ would not detect sheaves with nontrivial
inertia character.
On an etale atlas, split the Brauer class and pass to a local ring.  A
minimal bounded complex of finite free modules with nonzero terms in
two extreme degrees has a nonzero extreme cohomology group in its
endomorphism complex: the differential into that extreme term has all
entries in the maximal ideal.  Thus a perfect complex whose derived
endomorphism sheaf is concentrated in degree zero is locally a free
module in one degree.  Since $T$ is a generator, its fibre never vanishes;
the degree is locally constant and therefore constant on the connected
stack.  Shift $T$ once to place it in degree zero.  This supplies the
vector bundle in Theorem~\ref{thm:primitive-cubic-nccr}.

Each summand has rank $k$.  Indeed its restriction corresponds to a
line bundle on the connected degree-$k$ cover $E_0$.  Etale locally on
$D$, that line bundle gives one one-dimensional space in each of the
$k$ inertia-character summands, using a weight-one gerbe sheaf and
simple-module Morita normalization.  An arbitrary Azumaya
representative of degree $N$ would instead present the same sheaf
as an Azumaya module of ordinary rank $N$ times its twisted rank;
that presentation factor is not included here.  The underlying twisted bundle
therefore has rank $k$ on the boundary, and its rank is constant on
$\mathcal Y$.  The total bundle has rank $9k$.

\subsection{The rolled-up algebra and its centre}

Let $p:\mathcal Z=\operatorname{Tot}(L^{-1})\to\mathcal Y$ be the total
space and pull back $\beta$.  Equation~\eqref{eq:all-cone-powers} says that
$p^*T$ is a tilting generator.  The stack $\mathcal Z$ is smooth and tame;
the endomorphism algebra of this generator consequently has finite global
dimension.  The contraction of its zero section to the vertex of the
section ring is proper, and the endomorphism algebra is finite over that
ring.  These are the stack and Azumaya versions of the elementary cone
argument in the corrected Van den Bergh \cite{c208-BRVdBoriginal}, Proposition 7.2.

In the present case the section ring is exactly the prescribed ring.
Indeed
\[
 \pi_*L^n=\mathcal O_S(\lfloor n/k\rfloor D),\qquad
 \bigoplus_{q\geq0}H^0(S,\mathcal O_S(qD))
 =\mathbb C[x,y,z,t]/(t^3+f_3).
\]
Adjoining the root section $w$ with $w^k=t$ gives
\begin{equation}\label{eq:exact-centre-section-ring}
 \bigoplus_{n\geq0}H^0(\mathcal Y,L^n)
 =\mathbb C[x,y,z,w]/(w^{3k}+f_3),
\end{equation}
with degrees $(k,k,k,1)$.

Set $\mathcal A=\mathcal End(T)$.  Positive-twist higher cohomology
vanishes.  For $n<0$, Serre duality and $\mathcal A\simeq\mathcal A^*$
give
\[
 H^i(\mathcal Y,\mathcal A\otimes L^n)
 \simeq H^{2-i}(\mathcal Y,\mathcal A\otimes L^{-n-1})^*.
\]
It follows that $H^1(\mathcal A\otimes L^n)=0$ for every integer $n$ and
$H^0(\mathcal A\otimes L^n)=0$ for $n<0$.  The local-cohomology
description of a saturated section module now shows that
$\Lambda_\beta$ is maximal Cohen--Macaulay over the ring in
\eqref{eq:exact-centre-section-ring}.  In particular it is reflexive.

The complement of the zero section in $\mathcal Z$ is the actual puncture
$U_{3k}$.  There the algebra is $\mathcal End(p^*T)$ in the prescribed
twisted category, hence is Azumaya with Brauer class $\beta|_{U_{3k}}$.
Its generic centre is $\operatorname{Frac}(R_{3k})$.  A central element of
the finite $R_{3k}$-algebra is integral over $R_{3k}$; normality then gives
$Z(\Lambda_\beta)=R_{3k}$.  This proves the theorem, with the fixed
coefficient cubic and exact residue character retained.

\begin{corollary}[Complete cubic classification; B03]\label{entry164}\label{orig208-162}
\label{cor:complete-cubic-classification}
For every $m\geq2$, set $n=m/\gcd(m,3)$.  A class on the puncture of
$\mathbb C[x,y,z,w]/(w^m+f_3)$ admits a twisted NCCR if and only if it
has exact order $n$.  There are $J_2(n)$ such classes for $n>1$; for
$n=1$ the unique class occurs at $m=3$.  For $m=3k$, the primitive
twisted root-stack category has a full strong exceptional collection
of length nine, so its additive noncommutative motive is
$9U(\mathbb C)$, its $K_0$ is $\mathbb Z^9$, and its Hochschild homology
is concentrated in degree zero with dimension nine.
\end{corollary}

\begin{corollary}[All additive invariants in the cubic family; B06]\label{entry165}\label{orig208-163}
\label{cor:all-cubic-additive}
For $m\geq2$, put $n=m/\gcd(m,3)$ and
\[
 q_m=\begin{cases}3,&3\nmid m,\\9,&3\mid m.\end{cases}
\]
Let $\beta$ have exact order $e\mid n$, let
$E_e\to C$ be its actual connected cyclic residue cover, and put
$r=n/e$.  For every additive invariant $I$ of smooth proper dg
categories, the quotient stack $\mathcal X_m=[U_m/\mathbb G_m]$
satisfies
\[
 I\bigl(\operatorname{Perf}(\mathcal X_m,\beta)\bigr)
 =I(\mathbb C)^{\oplus q_m}\oplus
   I(E_e)^{\oplus(r-1)}.
\]
In particular
\[
 K_0\bigl(\operatorname{Perf}(\mathcal X_m,\beta)\bigr)
 \simeq\mathbb Z^{q_m}\oplus K_0(E_e)^{\oplus(r-1)},
\]
and
\[
 \dim HH_0=q_m+2(r-1),\qquad
 \dim HH_1=\dim HH_{-1}=r-1,
\]
with all other Hochschild homology groups zero.
Throughout this family the following conditions are equivalent:
the residue is primitive; the prescribed class admits a twisted NCCR;
the twisted quotient category admits a full strong exceptional
collection; and its $HH_1$ vanishes.
The exact Brauer period is recovered by
$e=n/(1+\dim HH_1)$.
\end{corollary}

\begin{proof}
Apply the root-factorization semiorthogonal decomposition of
Proposition~\ref{prop:c07-elliptic-sod}.  It contributes $r-1$ copies
of the category of the actual cover $E_e$, together with the
primitive category on the root stack of order $e$.  The latter has
the three-object Sklyanin collection when the coarse surface is
$\mathbb P^2$, and the nine-object collection above when it is the
cubic surface.  At $e=1$ these are the classical exceptional
collections on the respective rational surfaces.  Additivity and
the elliptic-curve Hochschild--Kostant--Rosenberg formula give all
displayed identities.  A full exceptional collection forces
$HH_1=0$, and the positive constructions give full strong
collections for every primitive class.  The NCCR equivalence is
the complete classification.
\end{proof}

\begin{corollary}[Arbitrary smooth cubic surfaces; B07]\label{entry166}\label{orig208-164}
\label{cor:arbitrary-cubic-surface}
Let $F_3(x,y,z,t)$ be any homogeneous cubic such that
\[
 S=\{F_3=0\}\subset\mathbb P^3,
 \qquad D=S\cap\{t=0\}
\]
are smooth, and let $k\geq2$.  Put
\[
 R_{F,k}=\mathbb C[x,y,z,w]/\bigl(F_3(x,y,z,w^k)\bigr),
 \qquad \deg(x,y,z,w)=(k,k,k,1).
\]
Then the punctured Brauer group is $H^1(D,\mathbb Z/k)$, and a
class admits a twisted NCCR if and only if it has exact order $k$.
For every prescribed primitive class there is a resolution of generic
central-simple degree $9k$ obtained from nine exceptional twisted
bundles on $\sqrt[k]{(S,D)}$, with acyclicity for every nonnegative
power of the actual cone line.  In particular the conclusion permits
all mixed terms in $F_3$.
Writing
\[
 F_3=a_0t^3+a_1(x,y,z)t^2+a_2(x,y,z)t+a_3(x,y,z),
\]
where $a_j$ has degree $j$, the centre is the full twenty-coefficient
family
\[
 a_0w^{3k}+a_1(x,y,z)w^{2k}
       +a_2(x,y,z)w^k+a_3(x,y,z)=0,
\]
subject only to the stated smoothness of $S$ and $D$.
\end{corollary}

\begin{proof}
The blowdown to six points in a plane, the root-stack blowup,
the norm argument, and all subsequent mutations use only that $S$
is a smooth cubic surface and $D$ a smooth anticanonical member.
They therefore give the same nine bundles on this root stack.
Its line $L=\mathcal O(\Delta)$ has $L^k=\pi^*\mathcal O_S(1)$
and $K_{\mathcal Y}=-L$.  Its section ring is exactly
\[
 \left(\mathbb C[x,y,z,t]/(F_3)\right)[w]/(w^k-t)
 \simeq R_{F,k},
\]
with the displayed grading.  The original cubic-surface Brauer
calculation uses rationality, the primitive anticanonical class,
and the smooth boundary, so it applies without change.  The
proper-order obstruction applies through the same root-factorization
semiorthogonal decomposition and the general ungraded cone theorem.
This proves both directions for the specified centre.
\end{proof}

\begin{corollary}[Plane blowups of degrees nine through two; B08]\label{entry167}\label{orig208-165}
\label{cor:small-del-pezzo-roots}
Let $S$ be the blowup of $\mathbb P^2$ at $0\leq r\leq7$ distinct
points in general position on a smooth plane cubic, let $D$ be its strict transform, and
let $k\geq2$.  For every primitive class $\beta$ on
$\mathcal Y=\sqrt[k]{(S,D)}$, there is a full strong exceptional
collection of $3+r$ twisted bundles $T_i$, satisfying
\[
 \operatorname{Ext}^j\left(\bigoplus_iT_i,
       \bigoplus_iT_i\otimes\mathcal O(n\Delta)\right)=0
       \quad(j\neq0,\ n\geq0).
\]
For $r\leq6$, every summand has rank $k$ and the resulting twisted
NCCR has generic central-simple degree $(3+r)k$.  For $r=7$, nine
summands have rank $k$ and one has rank $3k$, giving degree $12k$.
The exact centre is the section ring
\[
 R_{S,D,k}=
 \left(\bigoplus_{q\geq0}H^0(S,\mathcal O_S(qD))\right)[w]
       /(w^k-s_D),
\]
where the old degree-$q$ sections have degree $kq$, $w$ has degree
one, and $s_D$ is the actual section defining $D$.
Among classes pulled back from this root stack, primitivity is also
necessary.  The degree-eight surface here is
$\operatorname{Bl}_p\mathbb P^2$.
\end{corollary}

\begin{proof}
For $r\leq2$, start with the projective Sklyanin collection
$(\mathcal O,\mathcal O(1),\mathcal O(2))$.  Apply the root-stack
blowup lemma $r$ times and right-mutate each exceptional point object
through $\mathcal O$.  On the actual elliptic residue cover the
resulting restrictions are
\[
 \mathcal O,\quad \mathcal O(q_1),\ldots,\mathcal O(q_r),
 \quad M_3,\quad M_6,
\]
where $\deg M_3=3$ and $\deg M_6=6$.  The mutation assertion follows
from the divisor sequence
$0\to\mathcal O\to\mathcal O(q_i)\to\mathcal O_{q_i}\to0$
and \eqref{eq:exceptional-restriction}.  Distinct points give distinct
degree-one bundles, so the collection is strong by elliptic cohomology.
The actual cone line raises boundary degree by $D^2=9-r$.
The displayed degree spread is six and $9-r>6$, so
every boundary term in the positive-power induction has positive
degree.

For $3\leq r\leq7$, instead begin with the restrictions
$(\mathcal O_{q_1},\ldots,\mathcal O_{q_r},M_{-2},M_{-1},\mathcal O)$,
where
\[
 M_{-2}=L_0^{-5}L_1^3,\qquad M_{-1}=L_0^{-2}L_1.
\]
Use the same elementary mutations as in the nine-object calculation:
move $M_{-2}$ left through all $r$ point objects; move the point
objects $4,\ldots,r$ right through $M_{-1}$ and then through
$\mathcal O$; move $M_{-1}$ left through the first three point
objects; and move those three point objects right through
$\mathcal O$.  Each individual calculation is one of
\cite{c208-BR08AOU}, equations (9.29)--(9.53), and uses only the indicated
point object and line bundle.  Equivalently these are the divisor
sequences and the evaluation sequence for a degree-two line bundle
on an elliptic curve.  They give the ordered restrictions
\begin{equation}\label{eq:truncated-del-pezzo-restrictions}
 A,\ B,\ \mathcal O,\ \mathcal O(q_1),\mathcal O(q_2),
 \mathcal O(q_3),\ C_4,\ldots,C_r,
\end{equation}
where
\[
 A=M_{-2}(q_1+\cdots+q_r),\quad
 B=M_{-1}(q_1+q_2+q_3),\quad
 C_j=M_{-1}^{-1}(-q_j).
\]
Their degrees are $r-6,0,0,1,1,1,2,\ldots,2$.
Put $H_0=\mathcal O_{C_0}(1)$.  The degree-zero line $B$ is
nontrivial because its norm is $H_0^{-1}(p_1+p_2+p_3)$.
For $r=6$, the additional degree-zero line $A$ is separated from
$B$ and $\mathcal O$ by the same norms as in
\eqref{eq:nine-restrictions}.  The other equal-degree line bundles
are distinct because the underlying $p_i$ are distinct.
For $3\leq r\leq6$ this proves strongness, and the degree spreads
are respectively $4,4,3,2$, each strictly less than $9-r$.
The all-power induction therefore applies directly.

It remains to treat $r=7$, where $A$ has degree one.
Right-mutate its object through $B$ and then through $\mathcal O$.
Choose the shifts so that the boundary restrictions are the
corresponding extension bundles.  Since $B$ is a nontrivial
degree-zero line bundle, the resulting restriction is a bundle $V$
in the exact sequence
\begin{equation}\label{eq:degree-two-stable-extension}
 0\longrightarrow B\oplus\mathcal O\longrightarrow V
   \longrightarrow A\longrightarrow0,
\end{equation}
with both extension components nonzero.  Indeed both required
$\operatorname{Ext}^1$ spaces have dimension one, and
$\operatorname{Ext}^*(B,\mathcal O)=0$ shows that the second
mutation preserves the first component and gives a nonzero second
component.  Thus $V$ has rank three and degree one.

The bundle $V$ is stable.  A destabilizing saturated subbundle $W$
of rank one or two would have degree at least one.  Its map to $A$
must be nonzero, since $B\oplus\mathcal O$ is semistable of degree
zero.  The kernel has degree at most zero and the image has degree
at most one, so $\deg W=1$ and the map onto $A$ is surjective.
For rank one this splits \eqref{eq:degree-two-stable-extension}.
For rank two the kernel is a degree-zero line subbundle of
$B\oplus\mathcal O$, hence is one of its two distinct summands.
The induced section in the quotient by that summand splits the
other extension component.  Both conclusions contradict the
nonzero components.  This proves stability.

The final restrictions are
\[
 B,\ \mathcal O,\ V,\ \mathcal O(q_1),\mathcal O(q_2),
 \mathcal O(q_3),\ C_4,C_5,C_6,C_7,
\]
with slopes $0,0,1/3,1,1,1,2,2,2,2$.  Here slope is degree divided
by rank.  Stability, the distinct equal-degree lines, and Serre
duality on the elliptic curve prove strongness.  Tensoring by the
actual root line preserves stability and raises slope by two.
For positive cone powers, the only possible equal-slope Hom terms
occur at $n=1$, from $C_j$ to $B_\Delta\mathcal O$ or
$B_\Delta B$.  Their degree-zero differences have exact norms
\[
 H_0^2\left(-\sum_{i\neq j}p_i\right),\qquad
 H_0\left(-\sum_{\ell\in\{4,5,6,7\}\setminus\{j\}}p_\ell\right),
\]
respectively, by Lemma~\ref{lem:exact-boundary-norm} and
$\mathcal O_D(D)=H_0^3(-p_1-\cdots-p_7)$.
They are nontrivial because six of the blowup points lie on no
conic and three lie on no line.  The corresponding line bundles
have zero cohomology.  Every other target has larger slope than
the source, so its higher Hom vanishes by elliptic Serre duality
and stability.  The restriction-triangle induction now proves
all-power acyclicity also for $r=7$.

The vector-bundle and cone arguments above apply in every case.
A rank-one or rank-three boundary bundle gives twisted rank $k$
or $3k$, respectively, which proves the stated degree bounds.
The exact
section ring follows by adjoining the specified root section, and
the proper-order Prym or elliptic-component obstruction proves
necessity for classes on this root stack.
\end{proof}

\paragraph{Comparison with earlier constructions.}
The use of projective Sklyanin orders is valid for all residue orders;
the affine Sklyanin centre formula with four generators used previously
was restricted to the coprime case.  The root-stack blowup uses a chosen
maximal root-stack model, rather than the ordinary pullback order on the
coarse blowup; Belmans--Presotto \cite{c208-BR08BelmansPresotto}, Remarks 34--35, explain why the latter
can have infinite global dimension and why the point on the covering
curve records the choice.  AOU's explicit mutations and their elliptic
restriction calculation are used, while a generic blowdown-recognition
claim is not used.  The final acyclicity and vector-bundle steps have
been proved above.  

\subsection{Primitive root classes on degree-one del Pezzo surfaces}
\label{sec:c08-degree-one-roots}

\begin{theorem}[Degree-one del Pezzo root cones; B10]\label{entry168}\label{orig208-166}
\label{thm:c08-degree-one-roots}
Let $S$ be a smooth complex del Pezzo surface of degree one and let
$D\in|-K_S|$ be smooth.  For $k\geq2$ put
\[
 \mathcal Y=\sqrt[k]{(S,D)},\qquad
 L=\mathcal O_{\mathcal Y}(\Delta).
\]
Every Brauer class $\beta$ with primitive residue of order $k$ admits
a full strong exceptional collection of eleven twisted vector bundles
on $\mathcal Y$.  Their twisted ranks, in order, can be taken to be
\[
 5k,\quad k,k,k,k,k,\quad 3k,3k,3k,3k,3k.
 \tag{B10.1}
\]
If $T$ is their sum, then
\[
 \operatorname{Ext}^i_{\mathcal Y}(T,T\otimes L^n)=0
       \quad(i\ne0,\ n\geq0).
 \tag{B10.2}
\]
Consequently the rolled-up algebra is a twisted NCCR, of generic
central-simple degree $25k$ and rank $625k^2$, of the exact ring
\[
 R_{S,D,k}=
 \left(\bigoplus_{q\geq0}H^0(S,\mathcal O_S(qD))\right)[w]
       /(w^k-s_D),
 \tag{B10.3}
\]
where the original degree-$q$ sections have degree $kq$ and $w$ has
degree one.  Its puncture is smooth.  Among classes pulled back from
this root stack, primitivity is necessary for a twisted NCCR as well.
\end{theorem}

\begin{proof}
Choose a blowdown of $S$ to eight points $p_1,\ldots,p_8$ in the
plane.  The image $C$ of $D$ is a smooth plane cubic and the restriction
$D\to C$ is an isomorphism.  Indeed, each contracted exceptional curve
meets $D$ in one transverse point.  Let $H=\mathcal O_C(1)$ and let
$\rho:E\to C$ be the actual connected degree-$k$ residue cover, with
its prescribed generator.  All boundary identifications below are
the compatible ones furnished by Lemma~\ref{lem:root-stack-blowup}.
Let $L_0,L_1$ be the Sklyanin line bundles with
$\operatorname{Nm}L_0=\operatorname{Nm}L_1=H$, and set
\[
 U=L_0^{-5}L_1^3,\qquad V=L_0^{-2}L_1.
\]
Thus $\deg U=-6$, $\deg V=-3$, and their norms are $H^{-2}$ and
$H^{-1}$.  The eight blowups supply actual points
$q_i\in\rho^{-1}(p_i)$ and a full exceptional collection with
restrictions
\[
 \mathcal O_{q_1},\ldots,\mathcal O_{q_8},U,V,\mathcal O_E.
\]

Perform the same first five operations as in the cubic-surface
mutation calculation, allowing five indices $4,\ldots,8$ in place
of three.  Move $U$ to the left of all point objects; move $V$ to
the left of the last five point objects; move $\mathcal O_E$ to
the left of the resulting five degree-minus-two objects; move $V$
to the left of the first three point objects; finally move
$\mathcal O_E$ to the left of those three point objects.
The restrictions of the resulting full exceptional collection are
\[
 A,\ B,\ \mathcal O_E,\ P_1,P_2,P_3,\ C_4,\ldots,C_8,
 \tag{B10.4}
\]
where
\[
 A=U(q_1+\cdots+q_8),\quad
 B=V(q_1+q_2+q_3),\quad P_i=\mathcal O_E(q_i),\quad
 C_j=V^{-1}(-q_j).
\]
Their degrees are $2,0,0,1,1,1,2,2,2,2,2$.
This is an actual mutation calculation on the fixed residue cover.
The divisor sequences $0\to M\to M(q)\to\mathcal O_q\to0$
and the dual evaluation sequence
\[
 0\longrightarrow M\longrightarrow
 H^0(M^{-1})^*\otimes\mathcal O_E
 \longrightarrow M^{-1}\longrightarrow0\qquad(\deg M=-2)
\]
give its steps.  The latter sequence is exact because a degree-two
line bundle on an elliptic curve is generated by its sections.
Individual cohomological shifts in a mutation are chosen so that
the displayed restrictions lie in degree zero; such shifts preserve
fullness and exceptionality.  Restriction commutes with these
mutations by \eqref{eq:exceptional-restriction}.  These are also the
local computations underlying \cite[equations (9.48)--(9.52)]{c208-BR08AOU}.

We record the stability argument used in the two further operations.
For a line bundle $M$ on $E$, its inverse spherical twist is
\[
 \mathsf T_M^{-1}(F)=
 \operatorname{Cone}\bigl(F\longrightarrow
 R\operatorname{Hom}(F,M)^*\otimes M\bigr)[-1].
 \tag{B10.5}
\]
It is an autoequivalence by
\cite[Proposition 2.10]{c208-C08SeidelThomas}.  A line bundle is
$1$-spherical because its self-Ext groups are one-dimensional in
degrees zero and one and Serre duality gives the perfect pairing.
In particular this functor preserves simplicity and distinguishes
nonisomorphic objects.  A simple bundle on an elliptic curve is
semistable: a nontrivial Harder--Narasimhan filtration splits at its
first step, since the relevant extension is Serre-dual to a Hom from
the larger slope to the smaller slope.  Simplicity excludes that
splitting.  If its rank and degree are coprime, semistability implies
stability.  This also follows from Atiyah's classification
\cite[Theorems 6, 7 and 10]{c208-C08Atiyah1957}.

The line $B$ is nontrivial, since
$\operatorname{Nm}B=H^{-1}(p_1+p_2+p_3)$ and the three points are
not collinear.  Hence $B$ and $\mathcal O_E$ are orthogonal on $E$.
Right-mutate the object with restriction $A$ first through the
object restricting to $B$ and then through the object restricting
to $\mathcal O_E$.  Both mutations use (B10.5).  Their restrictions
are successive universal extensions
\[
 0\to B^{\oplus2}\to F_1\to A\to0,
 \qquad 0\to\mathcal O_E^{\oplus2}\to F\to F_1\to0.
 \tag{B10.6}
\]
Indeed $\operatorname{Hom}(A,B)=0$ and
$\dim\operatorname{Ext}^1(A,B)=2$; orthogonality of $B$ and
$\mathcal O_E$ then identifies
$R\operatorname{Hom}(F_1,\mathcal O_E)$ with
$R\operatorname{Hom}(A,\mathcal O_E)$, which again has only
two-dimensional $\operatorname{Ext}^1$.  Both cones are therefore
bundles.  As $F=\mathsf T_{\mathcal O_E}^{-1}\mathsf T_B^{-1}(A)$
is simple of rank five and degree two, it is stable.
The exceptional collection now has restrictions
$B,\mathcal O_E,F,P_1,P_2,P_3,C_4,\ldots,C_8$.

The Serre functor of the twisted surface category is
$(-)\otimes L^{-1}[2]$.  Move its first two objects to the end by
the anticanonical helix.  With the cohomological shifts chosen to
give the actual tensor products, their restrictions become
\[
 B'=B_\Delta B,\qquad O'=B_\Delta\mathcal O_E,
 \qquad B_\Delta=\eta^*(-)\otimes N.
\]
This uses the actual line $L$: the new objects on the surface are
the original two objects tensored by $L$.
For clarity, if $\langle E,\mathcal A\rangle$ is a full exceptional
decomposition, Serre duality gives
$\operatorname{Hom}(S^{-1}E,\mathcal A)=0$, and its right mutation
identifies the complementary component with
$\langle S^{-1}E\rangle$; shifting by two gives $E\otimes L$.
Applying this twice justifies this rotation without any replacement
polarization.  Lemma~\ref{lem:exact-boundary-norm} gives
\[
 \deg N=1,\quad \operatorname{Nm}N=H^3(-p_1-\cdots-p_8),
\]
so $B'$ and $O'$ have degree one and remain nonisomorphic.

Right-mutate each of the five $C_j$ objects through these last two
objects, placing $B',O'$ before them.  Their new restrictions are
\[
 G_j=\mathsf T_{O'}^{-1}\mathsf T_{B'}^{-1}(C_j),
       \qquad j=4,\ldots,8.
 \tag{B10.7}
\]
The same extension calculation, now with degree difference one,
gives bundles of rank three and degree four, with sequences
\[
 0\to B'\to G_{j,1}\to C_j\to0,
 \qquad 0\to O'\to G_j\to G_{j,1}\to0.
\]
They are simple by (B10.5), hence stable since $(3,4)=1$.
The $C_j$ are pairwise distinct, and the same autoequivalence is
applied to every $C_j$ in (B10.7), so the $G_j$ are pairwise
nonisomorphic.  The five objects form an orthogonal block on the
boundary; the block mutations preserve their order and apply this
same functor to each object.

The final restrictions, with ranks and degrees, are
\[
 \begin{array}{c|c|c|c}
 \text{objects}&\text{number}&\text{rank}&\text{degree}\\ \hline
 F&1&5&2\\
 P_1,P_2,P_3,B',O'&5&1&1\\
 G_4,\ldots,G_8&5&3&4
 \end{array}
 \tag{B10.8}
\]
All five middle line bundles are distinct.  The $P_i$ are distinct,
and $B'\not\simeq O'$ since $B\not\simeq\mathcal O_E$.  For
$1\leq i\leq3$, their remaining norm differences are exactly
\begin{align*}
 \operatorname{Nm}(B'P_i^{-1})
   &=H^2(-p_4-\cdots-p_8-p_i),\\
 \operatorname{Nm}(O'P_i^{-1})
   &=H^3(-p_1-\cdots-p_8-p_i).
\end{align*}
The first is nontrivial because no six centers lie on a conic.
If the second were trivial, its prescribed degree-nine divisor
would be cut on $C$ by a plane cubic $Q$ independent of the equation
of $C$.  The restriction map for plane cubics is surjective.
The intersection at $p_i$ has multiplicity at least two, so the
gradients of $Q$ and $C$ at $p_i$ are proportional.  Subtracting a
suitable multiple of $C$ from $Q$ produces a cubic through all eight
points and singular at $p_i$.  This contradicts ampleness of $-K_S$:
its strict transform would be an effective nonzero divisor with
anticanonical degree at most zero.  Thus all the stated norm
differences, and hence all the line-bundle differences, are nontrivial.

The slopes in (B10.8) are
$2/5,1,4/3$, in increasing order.  Stability and elliptic Serre
duality show that all forward higher Homs vanish; in an equal-slope
block, nonisomorphism gives vanishing of both Hom and Ext$^1$.
Equation~\eqref{eq:exceptional-restriction}, together with backwards
semiorthogonality and exceptionality, therefore makes the full
surface collection strong.

Pullback by $\eta$ and tensoring by $N$ preserve stability and raise
every slope by one.  For any two final restriction bundles $M_i,M_j$
and any $n\geq1$,
\[
 \mu(B_\Delta^nM_j)-\mu(M_i)
       \geq n+\frac25-\frac43
       =n-\frac{14}{15}>0.
 \tag{B10.9}
\]
Their higher Homs therefore vanish.  The actual root-divisor
restriction triangle proves (B10.2) by induction, exactly as in
\eqref{eq:all-cone-powers}.  The argument using Serre vanishing in
all $k$ inertia-character classes then makes the perfect objects
vector bundles.  Their nonzero boundary restrictions already lie
in degree zero, so the common shift is zero.  A boundary bundle
of rank $a$ has twisted surface rank $ak$, giving (B10.1).

The same cone proof now applies to $T$: it gives finite global
dimension, maximal Cohen--Macaulayness, the prescribed generic
Brauer class, and the exact center (B10.3).  The puncture is smooth
without requiring that the anticanonical linear system embed $S$.
For an ample line bundle, the punctured spectrum of its complete
section ring is its nonzero total-space bundle; this follows by
localizing at sections of sufficiently high powers.  Thus the
puncture of the anticanonical section ring is smooth, and its
divisor cut by $s_D$ is the smooth nonzero bundle over $D$.
The cyclic cover in (B10.3) is etale off that divisor and locally
has equation $w^k=u$ along it, with $u$ a smooth parameter, so is
smooth there as well.  Equivalently it is
$\operatorname{Tot}(L^{-1})\setminus0$; the root character is faithful
and kills its residual inertia.  The total rank of $T$ is $25k$.
Finally, a residue of smaller order leaves positive-genus boundary
components under the earlier root-factorization semiorthogonal
decomposition, so the established ungraded cone obstruction gives
the asserted necessity for classes pulled back from the root stack.
\end{proof}

\begin{corollary}[Complete weighted quartic and sextic classifications]\label{entry169}\label{orig208-167}
\label{cor:c08-weighted-quartic-sextic}
Let $k\geq2$.  Consider either of the following actual anticanonical
models, with both $S$ and $D=(x=0)$ smooth:
\[
 \begin{array}{c|c|c}
 K_S^2&S&\text{weights of the original coordinates}\\ \hline
 2&u^2=f_4(x,y,z)&(1,1,1,2)\\
 1&t^2=z^3+a_4(x,y)z+a_6(x,y)&(1,1,2,3).
 \end{array}
\]
Here $f_4,a_4,a_6$ are arbitrary homogeneous forms of their indicated
degrees, subject to these smoothness conditions.  Define
\begin{align*}
 R_{2,k}&=\mathbb C[y,z,u,w]/
             \bigl(u^2-f_4(w^k,y,z)\bigr),
       &\deg(y,z,u,w)&=(k,k,2k,1),\\
 R_{1,k}&=\mathbb C[y,z,t,w]/
             \bigl(t^2-z^3-a_4(w^k,y)z-a_6(w^k,y)\bigr),
       &\deg(y,z,t,w)&=(k,2k,3k,1).
\end{align*}
The equations have weighted degrees $4k$ and $6k$, respectively.
Let $U_{d,k}$ be the punctured spectrum of $R_{d,k}$.
For $d=1,2$ there are residue identifications
\[
 \operatorname{Br}(U_{d,k})
   \simeq\operatorname{Br}\bigl(\sqrt[k]{(S,D)}\bigr)
   \simeq H^1(D,\mathbb Z/k)
   \simeq(\mathbb Z/k)^2.
 \tag{B10.10}
\]
A class on $U_{d,k}$ admits a twisted NCCR if and only if its order
is exactly $k$.  Every such class has a resolution of generic
central-simple degree $12k$ for $d=2$ and $25k$ for $d=1$.
Thus the number of admitting classes in either family is exactly
$J_2(k)=k^2\prod_{p\mid k}(1-p^{-2})$.
All mixed coefficients in the displayed models are retained.
\end{corollary}

\begin{proof}
These are the complete anticanonical section rings of the indicated
del Pezzo surfaces, with $s_D=x$.  Substitution $x=w^k$ therefore
gives precisely (B10.3), and identifies
\[
 [U_{d,k}/\mathbb G_m]=\sqrt[k]{(S,D)}=\mathcal Y.
\]
The smooth-puncture argument just proved applies to both surfaces,
so the origin is an isolated three-dimensional hypersurface
singularity.  We spell out why the earlier Brauer calculation
applies to every punctured class here.

The surface $S$ is rational, and its anticanonical class is primitive
in its free Picard group: in the plane blowup basis it is
$3H-\sum_{i=1}^{9-d}E_i$.  Hence
\[
 \operatorname{Pic}(\mathcal Y)
  =(\operatorname{Pic}(S)\oplus\mathbb ZL)/(kL-D),\qquad
 \operatorname{Pic}(U_{d,k})
  =\operatorname{Pic}(S)/\mathbb ZD\simeq\mathbb Z^{9-d}.
\]
For the root map, its geometric cyclic stabilizer has
$R^1\pi_*\mathbb G_m=i_*\mathbb Z/k$ and
$R^2\pi_*\mathbb G_m=0$.  Since $\operatorname{Br}(S)=0$ and
$H^3(S,\mu_k)=0$, the same Leray and Kummer argument as in
Proposition~\ref{prop:c07-root-brauer} gives
$\operatorname{Br}(\mathcal Y)=H^1(D,\mathbb Z/k)$, with its
actual residue identification.

Milnor connectivity \cite{c208-BRMilnor} and weighted radial contraction
give $\pi_1(U_{d,k})=0$.  The $\mathbb C^*$-torsor
$U_{d,k}\to\mathcal Y$ then gives $\pi_1(\mathcal Y)=0$.
For every positive integer $n$, Kummer and the Gysin sequence of
the zero section have
$H^1(\mathcal Y,\mathbb Z/n)=0$; their preceding Gysin term is
exactly the Picard class of $L$.  Dividing by the computed Picard
quotient proves
$\operatorname{Br}(\mathcal Y)[n]\simeq
\operatorname{Br}(U_{d,k})[n]$.
Taking the union over $n$ proves (B10.10).

Thus every punctured class comes from the root stack.  The primitive
positive constructions are Corollary~\ref{cor:small-del-pezzo-roots}
in degree two and Theorem~\ref{thm:c08-degree-one-roots} in degree one;
their proper-order obstruction proves the converse for all classes.
The primitive-vector count in $(\mathbb Z/k)^2$ gives $J_2(k)$.
\end{proof}

\section{Prym varieties and twisted crepant resolutions}
\label{sec:c08-prym-obstruction}

The residue cover of a Brauer class supplies an obstruction even when
the residue has the full possible order.  The obstruction is the Prym
variety of that cover.  Its dimension distinguishes elliptic boundaries
from boundaries of higher genus.

Throughout this section the ground field is $\mathbb C$.  Let $S$ be a
smooth projective surface, let $D\subset S$ be a smooth connected curve
of genus $g$, and put
\[
 \mathcal X=\sqrt[n]{(S,D)},\qquad
 i:\mathcal D\hookrightarrow\mathcal X,\qquad n\geq1.
\]
Here $\mathcal D$ is the root gerbe over $D$.  Let $\beta$ be an Azumaya
Brauer class on $\mathcal X$.  Its residue is a class
$\gamma\in H^1(D,\mathbb Z/n)$; the residue interpretation is the one
in \cite{c208-BROesinghaus}.  Write $e$ for the order of $\gamma$, and
let
\[
 \pi:\widetilde D\longrightarrow D
\]
be the full degree-$n$ torsor, with chosen generator $\sigma$ of its
deck group.  Thus $\widetilde D$ has $r=n/e$ connected components,
each an etale cyclic cover of degree $e$.  Define
\[
 P=\ker\bigl(\operatorname{Nm}_\pi:
       \operatorname{Pic}^0(\widetilde D)\longrightarrow
       \operatorname{Pic}^0(D)\bigr)^0.
\]
The superscript $0$ denotes the identity component.  This definition
also applies to the disconnected torsor.

\begin{theorem}[The Prym obstruction]\label{entry170}\label{orig208-168}\label{thm:c08-prym-k0}
There is a homomorphism
\[
 \kappa:P(\mathbb C)\longrightarrow
       K_0\bigl(\operatorname{Perf}(\mathcal X,\beta)\bigr)
\]
whose kernel is contained in $P[n]$.  In particular
\[
 P(\mathbb C)\otimes_{\mathbb Z}\mathbb Q
 \lhook\joinrel\longrightarrow
 K_0\bigl(\operatorname{Perf}(\mathcal X,\beta)\bigr)
       \otimes_{\mathbb Z}\mathbb Q.
\]
The dimension is
\begin{equation}\label{eq:c08-prym-dimension}
 \dim P=(n-1)(g-1)+(n/e-1).
\end{equation}
Consequently the displayed Grothendieck group is not finitely
generated whenever this integer is positive.  In particular this
holds for every Brauer class if $g>1$ and $n>1$.  For $g=1$, the Prym
has positive dimension exactly when the residue is nonprimitive.
\end{theorem}

\begin{proof}
First identify the category on the gerbe.  Etale locally on $D$, an
Azumaya splitting and a trivialization of the root gerbe identify its
twisted coherent sheaves with the $n$ stabilizer-character categories.
The residue cocycle translates their labels.  Descent of the labels
therefore gives exactly the degree-$n$ torsor $\widetilde D$, including
all $n/e$ components.  The remaining descent datum is an Azumaya
twist on $\widetilde D$.  Each component is a smooth complex curve,
whose Brauer group vanishes by Tsen's theorem and purity.  Choosing
a Morita trivialization gives an exact equivalence
\begin{equation}\label{eq:c08-residual-category}
 \operatorname{Perf}(\mathcal D,i^*\beta)
       \simeq\operatorname{Perf}(\widetilde D).
\end{equation}
This is the same character descent used in
Proposition~\ref{prop:c07-elliptic-sod}, with the genus unrestricted.

Let $\mathcal N^*$ be the conormal line of $i$.  Tensoring by it shifts
the stabilizer character by one.  Under
\eqref{eq:c08-residual-category} this functor consequently has the form
\[
 F\longmapsto\sigma^*F\otimes M
\]
for a line bundle $M$ on $\widetilde D$, after choosing the deck
generator with the corresponding orientation.  The possible line
bundle factor records the Morita and root-line choices; it will have
no effect on the argument.

For a smooth curve, the rank-zero subgroup of $K_0$ is its Picard
group, by the map $L\mapsto[L]-[\mathcal O]$.  Products of two
rank-zero classes vanish.  Tensoring a rank-zero class by any line
bundle therefore fixes it.  These statements hold componentwise for
$\widetilde D$.  On its subgroup $\operatorname{Pic}^0(\widetilde D)$,
tensoring by $\mathcal N^*$ is consequently just $\sigma^*$.

The regular Cartier immersion has the derived self-intersection
identity
\[
 [Li^*i_*F]=[F]-[F\otimes\mathcal N^*]
 \quad\hbox{in }K_0(\mathcal D,i^*\beta).
\]
Apply $i_*$, after the chosen Morita equivalence, to the rank-zero
classes belonging to $P$.  This defines $\kappa$, and restriction
back to the gerbe gives
\begin{equation}\label{eq:c08-prym-self-intersection}
 Li^*\kappa(v)=(1-\sigma^*)v\qquad(v\in P(\mathbb C)).
\end{equation}
If $\kappa(v)=0$, then $\sigma^*v=v$.  On the Picard group of the
torsor one has
\[
 \sum_{j=0}^{n-1}(\sigma^*)^j=\pi^*\operatorname{Nm}_\pi.
\]
Since $\operatorname{Nm}_\pi(v)=0$, it follows that $nv=0$.
Thus $\ker\kappa\subseteq P[n]$, a finite subgroup.

Each connected component of $\widetilde D$ has genus
$e(g-1)+1$ by Riemann--Hurwitz.  The norm on Picard varieties is
surjective, because its composition with pullback is multiplication
by $n$.  Subtracting the dimension $g$ of its target gives
\[
 \dim P=(n/e)(e(g-1)+1)-g
       =(n-1)(g-1)+(n/e-1).
\]
When $P$ has positive dimension, $P(\mathbb C)$ is uncountable and
$P[n]$ is finite.  Its image under $\kappa$ is thus uncountable,
whereas every finitely generated abelian group is countable.
The asserted cases follow from the dimension formula.  If $g=1$
and $e=n$, the assertion that this particular obstruction vanishes
means $P=0$; it makes no independent existence assertion.
\end{proof}

\begin{proposition}[The self-intersection isogeny]\label{entry171}\label{orig208-169}
\label{prop:c08-prym-isogeny}
The endomorphism $1-\sigma^*$ restricts to an isogeny of $P$,
annihilates its kernel by $n$, and has degree
\[
 \deg(1-\sigma^*\mid P)=n^{2g-2}(n/e)^2.
\]
For $g=0$ the only possible residue has $e=1$, and this expression
is $1$, as required for $P=0$.
\end{proposition}

\begin{proof}
The kernel calculation in the preceding proof applies directly to
$1-\sigma^*$, so its kernel on $P$ is finite.  The holomorphic
Lefschetz calculation can be made entirely in topological cohomology.
Every nonidentity deck transformation acts freely on the full torsor.
The action on its connected components is the regular permutation
representation of $C_r$, inflated to $C_n$.  The topological Lefschetz
formula and Riemann--Hurwitz give the character identity
\[
 H^1(\widetilde D,\mathbb Q)
  =2\,\mathbb Q[C_r]+(2g-2)\,\mathbb Q[C_n]
\]
in the rational representation ring.  The invariant subspace is
$\pi^*H^1(D,\mathbb Q)$, of dimension $2g$, and its complement is
$H^1(P,\mathbb Q)$ up to dual convention.  Removing all eigenvalues
$1$ leaves
\[
 \det(1-\sigma^*\mid H^1(P,\mathbb Q))
   =r^2n^{2g-2},
\]
since $\prod_{j=1}^{a-1}(1-\exp(2\pi ij/a))=a$.
For a complex abelian variety this determinant is the degree of the
isogeny.  The representation-ring identity also covers the genus-zero
case, where the two regular terms cancel.
\end{proof}

\begin{corollary}\label{entry172}\label{orig208-170}\label{cor:c08-prym-cone}
Let $R$ satisfy the hypotheses of
Theorem~\ref{thm:c07-general-cone}, and suppose its quotient stack
$[U/\mathbb G_m]$ is $\sqrt[n]{(S,D)}$ as above.  If
\[
 (n-1)(g-1)+(n/e-1)>0,
\]
the pullback of $\beta$ admits no twisted NCCR over $R$.
This excludes arbitrary ungraded orders of any degree.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:c08-prym-k0} contradicts the finite-generation
conclusion of Theorem~\ref{thm:c07-general-cone}.
\end{proof}

\subsection{All smooth plane branches of degree at least four}

\begin{theorem}\label{entry173}\label{orig208-171}\label{thm:c08-higher-degree-classification}
Let $f_d(x,y,z)$ be any homogeneous polynomial of degree $d\geq4$
whose zero locus in $\mathbb P^2$ is smooth, and let $m\geq2$.
Set
\[
 R_{d,m}=\mathbb C[x,y,z,w]/(w^m+f_d(x,y,z)).
\]
Then $R_{d,m}$ admits a twisted NCCR if and only if
\[
 (d,m)=(4,2).
\]
In that case the punctured spectrum has trivial Brauer group, and an
ordinary NCCR is supplied by the classical degree-two del Pezzo
construction.  The nonexistence assertion covers every generic
Brauer class, every order degree, and ungraded orders.
\end{theorem}

\begin{proof}
The hypersurface is a normal Gorenstein threefold with its only
singularity at the origin.  Indeed smoothness of the plane branch,
together with Euler's identity for $f_d$, makes the common zero of
its three partial derivatives just the origin of $\mathbb A^3$;
the derivative with respect to $w$ then gives the assertion.

Put
\[
 a=\gcd(m,d),\qquad n=m/a,\qquad h=d/a.
\]
Use the effective positive weights $(n,n,n,h)$.  Let
$S\to\mathbb P^2$ be the smooth cyclic degree-$a$ cover associated
to $\mathcal O_{\mathbb P^2}(h)$ and the branch section $-f_d$.
Its equation is $t^a+f_d=0$, and its ramification divisor
$D=(t=0)$ is isomorphic to the given plane curve.  When $a=1$,
$S$ is simply $\mathbb P^2$.  The substitution $t=w^n$ gives
\begin{equation}\label{eq:c08-general-root-stack}
 [U_{d,m}/\mathbb G_m]\simeq\sqrt[n]{(S,D)}.
\end{equation}
This can be checked on each plane coordinate chart: taking an
$n$-th root of its homogeneous coordinate leaves the stabilizer
$\mu_n$, and $w^n=t$ is the root equation.  Since $\gcd(n,h)=1$,
the effective stabilizer along $D$ has exactly order $n$.

Every Brauer class of $U_{d,m}$ has an Azumaya lift to the stack in
\eqref{eq:c08-general-root-stack}.  Here are the details, which do
not require $S$ to be rational.  The punctured isolated
three-dimensional hypersurface is simply connected by Milnor's
connectivity theorem \cite{c208-BRMilnor}.  The $\mathbb C^*$-torsor
therefore makes the quotient stack simply connected.  In particular
$H^1(\mathcal X,\mathbb Z/q)=0$ for every positive integer $q$.
For the cone line bundle $L$ with $L^\times=U_{d,m}$, Kummer and
the zero-section localization sequence identify
\[
 \operatorname{Br}(\mathcal X)[q]
       \simeq\operatorname{Br}(U_{d,m})[q].
\]
Explicitly, $H^2(\mathcal X,\mu_q)\to H^2(U_{d,m},\mu_q)$ is
surjective with kernel generated by $c_1(L)$, while
$\operatorname{Pic}(U_{d,m})=\operatorname{Pic}(\mathcal X)/\mathbb ZL$;
quotienting the Kummer sequences proves the assertion.  Torsion
Brauer classes on this smooth Deligne--Mumford surface have Azumaya
representatives by the dimension-two quotient-stack theorem
\cite[Theorem 2.2 and Remark 2.3]{c208-BRKreschVistoli}, applied to a
Kummer gerbe, as in Proposition~\ref{prop:c07-root-brauer}.

If $n>1$, the branch curve has genus
\[
 g(D)=\frac{(d-1)(d-2)}2\geq3.
\]
For every lifted class the Prym dimension is positive.  Thus
Corollary~\ref{cor:c08-prym-cone} excludes a twisted NCCR.

It remains to consider $n=1$, equivalently $m\mid d$.  Now
$\mathcal X=S$ is the smooth cyclic degree-$m$ cover and $h=d/m$.
The standard cyclic-cover decomposition and Serre duality on the
plane give
\[
 \pi_*\mathcal O_S=\bigoplus_{j=0}^{m-1}\mathcal O_{\mathbb P^2}(-jh),
 \qquad
 p_g(S)=\sum_{j=1}^{m-1}
       h^0\bigl(\mathbb P^2,\mathcal O_{\mathbb P^2}(jh-3)\bigr).
\]
Hence $p_g(S)=0$ exactly when $(m-1)h\leq2$.  Among $d=mh\geq4$
and $m\geq2$, this leaves only $(m,h)=(2,2)$.

In every other case $p_g(S)>0$.  Mumford's theorem
\cite{c208-C08Mumford} makes $\operatorname{CH}_0(S)\otimes\mathbb Q$
infinite-dimensional, so $K_0(S)\otimes\mathbb Q$ is
infinite-dimensional by the rational Chern character.  For every
Azumaya representative $\mathcal A$ of a class $\beta$, extension of
scalars gives an isomorphism
\[
 K_0(S)\otimes\mathbb Q\simeq K_0(S,\mathcal A)\otimes\mathbb Q;
\]
the kernel and cokernel before rationalization are rank-power torsion
by \cite{c208-C08HazratHoobler}.  Theorem~\ref{thm:c07-general-cone}
again excludes every candidate.

Finally, for $(d,m)=(4,2)$ the surface $S$ is a smooth del Pezzo
surface of degree two, with $-K_S=\pi^*\mathcal O_{\mathbb P^2}(1)$.
The ring $R_{4,2}$ is its anticanonical section ring.  The corrected
construction \cite[Propositions 7.2--7.3]{c208-BRVdBoriginal} supplies
an ordinary NCCR.  A smooth complex del Pezzo surface is rational,
so $\operatorname{Br}(S)=0$; the preceding Brauer comparison gives
$\operatorname{Br}(U_{4,2})=0$.
\end{proof}

\begin{remark}\label{rem:c08-rational-exceptions}
The obstruction includes two families whose centres have rational
singularities: the triple covers of smooth plane quartics and the
double covers of smooth plane quintics.  The effective weighted
$a$-invariant is
\[
 a(R_{d,m})=\frac{md-3m-d}{\gcd(m,d)}.
\]
It is $-1$ in both cases.  The standard rationality criterion for
normal positively graded Gorenstein isolated hypersurfaces
\cite{c208-C08Watanabe} therefore applies.  In the quartic triple-cover
case the primitive-residue Prym has dimension $4$; in the quintic
double-cover case it has dimension $5$.  Thus the Brauer obstruction
persists inside these rational Gorenstein families, where rationality
of the centre alone supplies no nonexistence argument.
\end{remark}

\subsection{The norm operator and its general identity}

The conormal operator in the proof is $1-\sigma$.  If
$N=\sum_{j=0}^{n-1}\sigma^j$, then
\[
 (1-\sigma)\sum_{j=0}^{n-1}j\sigma^j=N-n.
\]
On $\ker N$ this gives the exact inverse
\[
 (1-\sigma)^{-1}=-\frac1n\sum_{j=0}^{n-1}j\sigma^j.
\]
The identity explains both the rational injection and the integral
$n$-torsion bound.  It holds at every $n$ by coefficient comparison.

\subsection{The linear and conic cases}

\begin{proposition}[Classical low-degree cases; B05]\label{entry174}\label{orig208-172}
\label{prop:classical-low-degree}
Let $f_d$ define a smooth plane curve of degree $d\leq2$, and set
$R=\mathbb C[x,y,z,w]/(w^m+f_d)$, with $m\geq2$.
For $d=1$, the ring is a polynomial ring in three variables.
For $d=2$, its puncture has zero Brauer group, and $R$ admits a
noncommutative crepant resolution if and only if $m$ is even.
After a linear coordinate change, write
\[
 R=\mathbb C[u,v,z,w]/(uv-z^2-w^m).
\]
If $m=2h$, one such resolution is
\[
 \operatorname{End}_R(R\oplus I),\qquad I=(u,z+\mathrm i w^h).
\]
The NCCR criterion is the conic specialization of the
Iyama--Wemyss $cA$ results \cite{c208-BR08IyamaWemyss}; it is included here
to complete the degree range.
\end{proposition}

\begin{proof}
The assertion for $d=1$ follows by eliminating the variable occurring
linearly.  A nondegenerate ternary quadratic form has the displayed
form over $\mathbb C$.

For the Brauer assertion, if $m$ is odd the projective quotient is
$\sqrt[m]{(\mathbb P^2,C_2)}$, with $C_2\simeq\mathbb P^1$.
If $m=2h$ it is $\sqrt[h]{(Q,D)}$, where $Q\simeq
\mathbb P^1\times\mathbb P^1$ is the smooth double cover of
$\mathbb P^2$ branched over $C_2$, and $D$ has class $(1,1)$.
In both cases the coarse surface has zero Brauer group and the boundary
has zero $H^1(-,\mathbb Z/n)$, so purity gives zero Brauer group on
the root stack.  The associated puncture is the complement of the zero
section of the cone line.  Its Brauer group is also zero: the possible
extra term in the $\mathbb G_m$-bundle sequence is the first
$\mathbb Q/\mathbb Z$-cohomology of the root stack, which vanishes.
Indeed the meridian relation is multiplication by $2$ on $\mathbb Z/m$
in the odd case, and multiplication by the primitive divisor class
$(1,1)$ in the quadric case; both cokernels are zero.

Suppose first that $m$ is odd.  The polynomial $z^2+w^m$ is
irreducible, so $u$ is prime in $R$.  The localization
$R[u^{-1}]=\mathbb C[u,u^{-1},z,w]$ is factorial.  The divisor class
group localization sequence therefore shows that $R$ is factorial:
its class group is generated by the single principal height-one prime
$(u)$.  The ring is a normal three-dimensional Gorenstein ring with
one isolated hypersurface singularity.  Iyama--Wemyss,
Theorem 2.11, then says that every modifying $R$-module is projective.
Consequently an endomorphism algebra which is Cohen--Macaulay is
locally a matrix algebra over $R$ and cannot have finite global
dimension at the singular point.  This proves nonexistence directly
over the polynomial ring.  Since the punctured Brauer group is zero,
it also excludes twisted NCCRs.

Suppose $m=2h$, and put $a=z+\mathrm i w^h$ and
$b=z-\mathrm i w^h$.  Both irreducible factors of $ab=z^2+w^{2h}$
are smooth.  At the origin, the completion of $R\oplus(u,a)$ is the
two-factor module in Iyama--Wemyss, Corollary 5.4, and its
endomorphism algebra is an NCCR.  Away from the origin $I$ is an
invertible module, so the endomorphism algebra is locally a matrix
algebra over a regular ring.  Cohen--Macaulayness and the required
projective-dimension bound descend from completion at the origin
and are local on the central base.  Thus the displayed algebra is an
NCCR of the polynomial ring itself.  This use of completion is the
local detection of the CT/NCCR property explained in
\cite{c208-BR08IyamaWemyss}, Section 2.2 and Remark 5.6.

The geometry is explicit.  The incidence equations
\[
 ut=as,\qquad bt=vs
\]
in $\operatorname{Spec}R\times\mathbb P^1_{[s:t]}$ give a projective
small resolution.  On $s\neq0$, with $\lambda=t/s$, its affine
coordinates are $(u,w,\lambda)$ and
\[
 z=u\lambda-\mathrm i w^h,\qquad
 v=\lambda(u\lambda-2\mathrm i w^h).
\]
On $t\neq0$, with $\mu=s/t$, its affine coordinates are
$(v,w,\mu)$ and
\[
 z=v\mu+\mathrm i w^h,\qquad
 u=\mu(v\mu+2\mathrm i w^h).
\]
Both charts are $\mathbb A^3$.  The only exceptional fibre is
$\mathbb P^1$ over the origin, so the smooth small resolution is
crepant.
\end{proof}

\section{Scope of the cycle and root-cone results}

Theorem~\ref{thm:primitive-cubic-nccr} constructs every primitive cubic
root class, and the Prym obstruction completes the smooth-plane-branch
classification. The degree-one construction is
Theorem~\ref{thm:c08-degree-one-roots}. The following section includes
the smooth quadric and assembles the classification for every smooth
del Pezzo anticanonical root cone in
Theorem~\ref{thm:c09-all-del-pezzo-classification}.
The positive low-degree and ordinary del Pezzo constructions retain
their stated classical attributions.

The CM-cycle results specify an abelian extension with infinite rational
Griffiths rank, actual finite-level Galois modules, and a class over
$\mathbb Q$ on $Y_{-2,-2}$ associated with a simple central zero.
Qiu's height theorem is the external input. The derivative bound,
Chow comparison, algebraic-equivalence argument and descent are proved
here. Theorems~\ref{thm:c09-rational-height},
\ref{thm:c09-three-cycles} and~\ref{thm:c09-full-rank-three} give the
subsequent height and full-middle-motive conclusions. The upper bound
for the full rational Chow group of the rank-two CM summand remains
the rank question identified after
Theorem~\ref{thm:c09-full-rank-three}.

For elliptic BSD, the residual tower recovers the representation and
$L$-function, the decomposition height recovers the Mordell--Weil
lattice, and the Selmer theta family recovers the finite isogeny
obstruction. Cassels duality gives the relative identity.
The unrestricted absolute leading-value comparison still requires
a global argument. The weight-four central-derivative theorem concerns
the rank-two Calabi--Yau summand at $s=2$.

\section{Primitive root classes on every del Pezzo surface}
\label{sec:c09-all-del-pezzo}

The constructions for plane blowups are given in
Corollary~\ref{cor:small-del-pezzo-roots} and
Theorem~\ref{thm:c08-degree-one-roots}. For the smooth quadric,
the construction uses the two contractions of the same degree-seven
surface and the root-stack blowup argument already proved. Throughout,
the surface, anticanonical divisor, residue character and root line
are prescribed.

\begin{lemma}[The punctured Brauer group]\label{entry175}\label{orig208-173}
\label{lem:c09-root-brauer-puncture}
Let $S$ be a smooth connected projective complex variety with torsion-free
$\operatorname{Pic}(S)$, let $D\subset S$ be a smooth connected divisor,
and put
\[
 X=\sqrt[k]{(S,D)},\qquad L_0=\mathcal O_X(\Delta),\qquad k\geq1.
\]
Let $L$ be any line bundle on $X$ whose stabilizer character along $D$
is primitive. If $U=L^\times$ or $(L^{-1})^\times$, then pullback induces
\[
 \operatorname{Br}(X)\simeq\operatorname{Br}(U).
\]
The assertion is about torsion cohomological Brauer groups, and hence
about Azumaya classes whenever the usual Azumaya-representability
hypothesis holds. In particular Azumaya representability holds for the root surfaces
and punctured cones used below.
\end{lemma}

\begin{proof}
The root Picard presentation is
\[
 \operatorname{Pic}(X)=
 \bigl(\operatorname{Pic}(S)\oplus\mathbb Z[L_0]\bigr)/
       (k[L_0]-[D]).                                      \tag{G09.1}
\]
In particular $\operatorname{Pic}(X)_{\rm tors}$ injects into the
stabilizer-character group $\mathbb Z/k$: a line bundle of weight zero
comes from $S$, whose Picard group has no torsion.

Fix any positive integer $q$ and identify $\mu_q$ with the constant
group $\mathbb Z/q$ over $\mathbb C$. Since the units on $X$ are
$\mathbb C^\times$, the Kummer sequence identifies
$H^1(X,\mathbb Z/q)$ with $\operatorname{Pic}(X)[q]$.
At any geometric point of $D$, restriction to its residual gerbe
$B\mu_k$ is therefore injective in degree one. The Chern class of $L$
restricts to $a$ times the universal character class, with $(a,k)=1$.
Cup product with this class
is the degree-two periodicity isomorphism
\[
 H^1(B\mu_k,\mathbb Z/q)\xrightarrow{\ \smile c_1(L)\ }
 H^3(B\mu_k,\mu_q).                                    \tag{G09.2}
\]
Multiplication by $a$ is invertible on the positive cohomology of
$\mu_k$. The periodicity assertion follows from the two-periodic cyclic
resolution, whose maps on
the trivial coefficient module $\mathbb Z/q$ alternate between zero
and multiplication by $k$. It holds without a coprimality assumption
on $k$ and $q$. Restriction and cup product commute, so
\[
 H^1(X,\mathbb Z/q)\xrightarrow{\ \smile c_1(L)\ }
 H^3(X,\mu_q)
\]
is injective as well. For $k=1$ its source is already zero.

The Gysin sequence for the zero section of $L$ now shows that
$H^2(X,\mu_q)\to H^2(U,\mu_q)$ is surjective, with kernel generated
by $c_1(L)$. Moreover
$\operatorname{Pic}(U)=\operatorname{Pic}(X)/\mathbb Z[L]$.
Taking the quotient by the Picard terms in the two Kummer sequences
gives $\operatorname{Br}(X)[q]\simeq\operatorname{Br}(U)[q]$.
Take the union over $q$. Replacing $L$ by its inverse changes the
Gysin class by a sign and has no effect. Azumaya representability on
the root surface is the same dimension-two Kummer-gerbe application
of Kresch--Vistoli used in Proposition~\ref{prop:c07-root-brauer}; on
the puncture it is the usual smooth quasi-projective case.
\end{proof}

\begin{lemma}[Bundles from semistable boundary restrictions]\label{entry176}\label{orig208-174}
\label{lem:c09-exceptional-bundle}
Let $S$ be a smooth complex del Pezzo surface, let $D\in|-K_S|$ be
smooth, and let $\beta$ have primitive residue on
$X=\sqrt[k]{(S,D)}$. Use the Morita identification of the root-divisor
category with the actual connected elliptic residue cover $E\to D$.
An exceptional perfect complex whose restriction is a nonzero
semistable vector bundle on $E$ is a twisted vector bundle, with the
cohomological shift fixed by that restriction.
\end{lemma}

\begin{proof}
Set $L=\mathcal O_X(\Delta)$, so $\omega_X=L^{-1}$.
Tensoring by $L$ on $E$ is a translation followed by a line-bundle
twist of degree $D^2>0$. For the restricted semistable bundle $V$,
Serre duality on $E$ gives
\[
 \operatorname{Ext}^1_E(V,B_\Delta^nV)=0\qquad(n\geq1).
\]
The root-divisor restriction triangle, starting with exceptionality
at $n=0$, therefore proves
$\operatorname{Ext}^i_X(F,F\otimes L^n)=0$ for $i\ne0$ and every
$n\geq0$. Apply Serre vanishing to the cohomology sheaves of
$R\mathcal Hom(F,F)$ separately in all classes $n=kq+r$,
$0\leq r<k$. Since these powers detect every inertia character,
the derived endomorphism sheaf is concentrated in degree zero.
The minimal-complex argument in the proof of
Theorem~\ref{thm:primitive-cubic-nccr} makes $F$ locally a vector
bundle in one degree. Its nonzero rank and that degree are locally
constant; connectedness and its nonzero boundary restriction fix
both globally. The boundary is in degree zero, so the shift is zero.
\end{proof}

\begin{theorem}[The quadric anticanonical pair]\label{entry177}\label{orig208-175}
\label{thm:c09-quadric-roots}
Let $S=\mathbb P^1\times\mathbb P^1$ over $\mathbb C$, let
$D\subset S$ be any smooth divisor of bidegree $(2,2)$, and let
$k\geq2$. For every prescribed primitive Brauer class $\beta$ on
$X=\sqrt[k]{(S,D)}$, there is a full strong exceptional collection
of four twisted bundles of rank $k$. Their sum $T$ satisfies
\[
 \operatorname{Ext}^i_X(T,T\otimes L^n)=0
       \qquad(i\ne0,\ n\geq0),\qquad L=\mathcal O_X(\Delta).
\]
Its rolled-up algebra is a twisted NCCR of
\[
 R_{S,D,k}=
 \left(\bigoplus_{a\geq0}H^0(S,\mathcal O_S(aD))\right)[w]
       /(w^k-s_D),                                      \tag{G09.3}
\]
where old degree $a$ has degree $ka$ and $\deg w=1$.
The generic central-simple degree is $4k$ and the rank over the
centre is $16k^2$.
\end{theorem}

\begin{proof}
Choose $q\in D$ away from the ramification points of both degree-two
projections of $D$ to $\mathbb P^1$. Blow up $q$, and contract the
strict transforms of its two ruling fibres. The resulting diagram is
\[
 \operatorname{Bl}_{p_1,p_2}\mathbb P^2
       \simeq\operatorname{Bl}_q S.
\]
Write $H,E_1,E_2$ for the plane blowup basis and
$C=H-E_1-E_2$ for the exceptional curve of the contraction to $S$.
The strict anticanonical curve $D'$ maps isomorphically to $D$ and
to a smooth plane cubic $D_0$. The points $p_1,p_2$ and the third
intersection $p_0$ of their line with $D_0$ are distinct. The two
ruling classes pull back to $H-E_1,H-E_2$, and
\[
 D'=3H-E_1-E_2,
 \qquad \pi^*D=2(H-E_1)+2(H-E_2)=D'+C.                 \tag{G09.4}
\]

Transport the original residue character along these actual boundary
isomorphisms. Since all coarse surfaces are rational, the root Brauer
classes are uniquely determined by that character. Apply the plane
Sklyanin comparison and the two root-stack blowups from
Lemma~\ref{lem:root-stack-blowup}. On
$X'=\sqrt[k]{(\operatorname{Bl}_{p_1,p_2}\mathbb P^2,D')}$
this gives a full exceptional collection
\[
 (Q_1,Q_2,U,V,\mathcal O)
\]
whose restrictions to the actual elliptic cover are
\[
 \mathcal O_{q_1},\ \mathcal O_{q_2},\ U_E,\ V_E,\ \mathcal O_E,
 \quad \deg U_E=-6,\quad \deg V_E=-3,
\]
with $\rho(q_i)=p_i$ and
$\operatorname{Nm}(V_EU_E^{-1})=\mathcal O_{D_0}(1)$.
Here $\mathcal O$ denotes the last exceptional twisted object;
it need not be an untwisted structure sheaf.

Mutations commute with boundary restriction by
\eqref{eq:exceptional-restriction}. Left-mutate $U$ through both
point objects, then right-mutate both point objects through $V$.
The result is
\[
 (U',V,V_1,V_2,\mathcal O),
\]
with restrictions
\[
 U'_E=U_E(q_1+q_2),\quad V_E,\quad
 (V_1)_E=V_E(q_1),\quad(V_2)_E=V_E(q_2),\quad\mathcal O_E.
                                                               \tag{G09.5}
\]
These formulas are the divisor-sequence mutations on the elliptic
curve. Lemma~\ref{lem:c09-exceptional-bundle} shows that every
positive-rank object displayed here is a twisted bundle of rank $k$.
The line $V_E(U'_E)^{-1}$ has degree one, so
$\operatorname{Hom}(U',V)=\mathbb C$ and has no higher Ext.
Its nonzero evaluation map restricts to the section of
$\mathcal O_E(q_0)$ for a unique point $q_0$, and
\[
 \mathcal O_{D_0}(\rho(q_0))
   =\operatorname{Nm}\bigl(V_E(U'_E)^{-1}\bigr)
   =\mathcal O_{D_0}(1)(-p_1-p_2)
   =\mathcal O_{D_0}(p_0).
\]
Thus $\rho(q_0)=p_0$.

We identify the support of the cone on the surface itself.
The determinant ratio of the plane objects $V,U$ has trivial root
inertia, because their boundary fibres contain each character once.
It descends to the plane, where its boundary restriction is
$\mathcal O_{D_0}(1)$, so it is precisely $\mathcal O(H)$.
Under each root-blowup window, the determinant corrections for $U$
and $V$ coincide: both have the same single copy of every character
in the window. Their ratio therefore pulls back unchanged.
Left mutation through $Q_i$ adds its determinant $\mathcal O(E_i)$.
Consequently
\[
 \det V\otimes(\det U')^{-1}
       =\mathcal O(H-E_1-E_2)=\mathcal O(C).             \tag{G09.6}
\]
The determinant of the evaluation map is nonzero at a general point
of $D'$, so its divisor is the unique member $C$ of this linear system.
On a smooth atlas, a matrix with this smooth reduced determinant has
cokernel a line bundle on $C$: a rank drop of two would make the
determinant singular. This also applies at $C\cap D'$, where the
atlas has transverse parameters for $C$ and the root divisor.
Thus
$Q_0=\operatorname{Cone}(U'\to V)$ is an exceptional twisted line
supported on $\mathcal C\simeq\mathbb P(k,1)$.

Left-mutation of $V$ through $U'$ yields
\[
 (Q_0,U',V_1,V_2,\mathcal O).                           \tag{G09.7}
\]
Apply the root-blowup lemma to the contraction of $C$.
Let $Q_{\rm std}$ be the exceptional twisted line supplied by that
lemma. The ratio of its line on $\mathcal C$ with the line defining
$Q_0$ is an ordinary line bundle on $\mathcal C$. The restriction
$\mathcal O_{X'}(\Delta')|_{\mathcal C}$ is
$\mathcal O_{\mathbb P(k,1)}(1)$, because $D'$ meets $C$
transversely once. It generates $\operatorname{Pic}(\mathcal C)$,
so this ratio extends to a line bundle $N$ on $X'$. Tensor the entire
blowup decomposition by $N$, choosing its sign so that
$N\otimes Q_{\rm std}=Q_0$. This gives a fully faithful functor
from the same prescribed category $\operatorname{Perf}(X,\beta)$
whose image is precisely the left orthogonal ${}^\perp Q_0$.
Its boundary equivalence is the original one composed with tensoring
by $N|_{\Delta'}$, which becomes a common translation and line-bundle
twist on the actual cover.
The last four objects of (G09.7) therefore descend
to a full exceptional collection there. Their boundary lines have,
up to one common translation and line-bundle twist, degrees
\[
 -4,\ -2,\ -2,\ 0.                                   \tag{G09.8}
\]
The middle two are distinct, since $q_1\ne q_2$.
Elliptic cohomology proves strongness. The actual root line on $X$
raises boundary degree by $D^2=8$, so every positive-power term has
degree at least $8n-4>0$. The restriction-triangle induction proves
all the asserted vanishings. The same all-character argument makes
the descended objects bundles, each of twisted rank $k$.

Finally $\omega_X=L^{-1}$ and the section ring is exactly (G09.3).
The cone argument of Theorem~\ref{thm:primitive-cubic-nccr} gives
finite global dimension, the MCM property, the prescribed generic
Brauer class and the exact centre. The total twisted rank is $4k$.
\end{proof}

\begin{theorem}[All del Pezzo anticanonical root cones]\label{entry178}\label{orig208-176}
\label{thm:c09-all-del-pezzo-classification}
Let $S$ be any smooth complex del Pezzo surface, let $D\in|-K_S|$
be smooth, and let $k\geq2$. Let $R_{S,D,k}$ be (G09.3), let $U$
be its puncture, and put $X=\sqrt[k]{(S,D)}$.
Then
\[
 \operatorname{Br}(U)\simeq\operatorname{Br}(X)
       \simeq H^1(D,\mathbb Z/k)\simeq(\mathbb Z/k)^2.  \tag{G09.9}
\]
A class admits a twisted NCCR exactly when its order is $k$.
This includes arbitrary ungraded candidate orders, and exactly
$J_2(k)=k^2\prod_{p\mid k}(1-p^{-2})$ classes occur.

More precisely, let $e\mid k$ be the order of a class $\beta$, let
$E_e\to D$ be its actual connected residue cover, and set $r=k/e$.
For every additive invariant $I$ of smooth proper dg categories,
\[
 I\bigl(\operatorname{Perf}(X,\beta)\bigr)
   \simeq I(\mathbb C)^{\oplus(\rho(S)+2)}
           \oplus I(E_e)^{\oplus(r-1)}.                \tag{G09.10}
\]
Here $\rho(S)$ is the Picard rank. In particular
\[
 \dim HH_1=\dim HH_{-1}=r-1,
 \quad \dim HH_0=\rho(S)+2r,
 \quad HH_i=0\quad(|i|>1),                             \tag{G09.11}
\]
and the exact Brauer period is $e=k/(1+\dim HH_1)$.
Primitivity, existence of a twisted NCCR, existence of a full strong
exceptional collection, and vanishing of $HH_1$ are equivalent.

For a primitive class the collection has $\rho(S)+2$ members.
It gives generic central-simple degree $4k$ on the smooth quadric,
$(3+r_0)k$ on a blowup of the plane at $0\leq r_0\leq6$ points,
$12k$ in degree two, and $25k$ in degree one.
\end{theorem}

\begin{proof}
Every del Pezzo surface is rational with free Picard group. The root
residue sequence gives the second isomorphism of (G09.9):
$\operatorname{Br}(S)=0$ and $H^3(S,\mu_q)=0$ for every $q$.
Lemma~\ref{lem:c09-root-brauer-puncture} gives the first isomorphism,
including both nonprimitive anticanonical Picard classes, on the
plane and on the quadric.
The complete section ring of an ample line bundle has puncture its
nonzero total space. Adjoining the root of $s_D$ gives the nonzero
total space of the faithful root line, so $U$ is smooth. The ring is
normal and Gorenstein: del Pezzo vanishing gives the Cohen--Macaulay
section ring, and $\omega_X=L^{-1}$ gives its canonical module.

For primitive residue, Theorem~\ref{thm:c09-quadric-roots},
Corollary~\ref{cor:small-del-pezzo-roots}, and
Theorem~\ref{thm:c08-degree-one-roots} cover every del Pezzo surface.
They preserve the actual centre and class and give the displayed
ranks. For proper residue order, the Prym in
Theorem~\ref{thm:c08-prym-k0} has dimension $k/e-1>0$.
The general cone obstruction excludes all ungraded orders.

The root factorization $X_k\to X_e$ and its Azumaya-linear
semiorthogonal decomposition are the proof of
Proposition~\ref{prop:c07-elliptic-sod}; that proof uses rationality
and the smooth elliptic boundary, and applies to the present $S$.
It adds $r-1$ copies of $\operatorname{Perf}(E_e)$ to the primitive
category at order $e$. At $e=1$ use the ordinary exceptional collection
on $S$; the same displayed mutations, starting with the ordinary plane
or quadric collection, give it. Additivity proves (G09.10), and the
elliptic HKR calculation proves (G09.11). A full exceptional collection
forces $HH_1=0$, proving the remaining equivalences. The count is the
number of order-$k$ elements of $(\mathbb Z/k)^2$.
\end{proof}

\begin{corollary}[A double cover and the three nontrivial classes]\label{entry179}\label{orig208-177}
\label{cor:c09-quadric-quasietale}
Write the quadric cone as $B=\mathbb C[a,b,c,d]/(ad-bc)$, let $q$
be a quadratic form whose section cuts out the smooth $(2,2)$ curve,
and put
\[
 \widehat R=\mathbb C[a,b,c,d,w]/(ad-bc,w^2-q(a,b,c,d)).
\]
The involution $\iota(a,b,c,d,w)=(-a,-b,-c,-d,w)$ is free away
from the vertex, and
\[
 \widehat R^{\langle\iota\rangle}
    =B^{(2)}[w]/(w^2-q)=R_{S,D,2}.
\]
The covering ring is the anticanonical cone of a smooth degree-four
del Pezzo surface and admits an ordinary NCCR. The quotient admits
no ordinary NCCR, while each of its three nonzero punctured Brauer
classes admits a twisted NCCR of generic degree eight. All three
classes become trivial on the covering puncture.
\end{corollary}

\begin{proof}
The projective complete intersection is the double cover of the
smooth quadric branched over $D$, hence is a smooth degree-four
del Pezzo surface. The fixed equations force $a=b=c=d=w=0$,
so the punctured cover is finite etale of degree two. Taking invariants
gives the displayed ring because $q$ is even and $w$ is fixed.
Apply the classification at $k=2$ and the ordinary del Pezzo cone
construction to the two rings. The covering puncture is the nonzero
anticanonical line bundle of that degree-four surface; its Brauer
group is zero by the same Kummer--Gysin argument with $k=1$.
\end{proof}

\section{The Prym as a motivic summand}
\label{sec:c09-prym-motive}

The self-intersection calculation of
Theorem~\ref{thm:c08-prym-k0} retains more than an obstruction to
finite generation. Its actual restriction and pushforward functors
split off the first motive of the Prym. The line-bundle term in the
conormal action requires one correction. On a curve that correction
has square zero for dimension reasons, so its inverse is explicit.

Retain the notation of that theorem: $S$ is a smooth projective
complex surface, $D\subset S$ is a smooth connected curve of genus
$g$, $X=\sqrt[n]{(S,D)}$, and $\beta$ is an Azumaya Brauer class on
$X$. Its residue has order $e$. The full degree-$n$ torsor is
$\pi:\widetilde D\to D$, with chosen deck generator $\sigma$ and
$r=n/e$ connected components. Put
\[
 P=\ker(\operatorname{Nm}:\operatorname{Pic}^0(\widetilde D)
                     \longrightarrow\operatorname{Pic}^0(D))^0,
 \qquad p=\dim P=(n-1)(g-1)+(r-1).
\]

\begin{proposition}[The integral divisible summand]\label{entry180}\label{orig208-178}
\label{prop:c09-prym-divisible}
The image of the map $\kappa$ of Theorem~\ref{thm:c08-prym-k0} is a
divisible direct summand of $K_0(\operatorname{Perf}(X,\beta))$.
It is the group of complex points of an abelian variety isogenous
to $P$, and its torsion subgroup is
$(\mathbb Q/\mathbb Z)^{2p}$. For every prime $\ell\nmid n$,
the original map $\kappa$ itself is injective on $P[\ell^\infty]$.
If $p>0$, the rational Grothendieck group contains a direct summand
of dimension $2^{\aleph_0}$ over $\mathbb Q$.
\end{proposition}

\begin{proof}
The kernel $K$ of $\kappa$ is a subgroup of the finite group $P[n]$.
It is therefore a finite algebraic subgroup of $P$, and
$\kappa(P(\mathbb C))\simeq(P/K)(\mathbb C)$, since the isogeny
$P\to P/K$ is surjective on complex points. Multiplication by every
positive integer is surjective on this group, so it is divisible.
Divisible abelian groups are injective $\mathbb Z$-modules, hence
its inclusion into the Grothendieck group splits. The torsion group
of a complex abelian variety of dimension $p$ is
$(\mathbb Q/\mathbb Z)^{2p}$. The assertion about the original
$\ell$-primary torsion map follows from $K\subset P[n]$.
When $p>0$, its quotient by torsion is a rational vector space of
cardinality $2^{\aleph_0}$, and therefore has that dimension over
the countable field $\mathbb Q$.
\end{proof}

Let $U_{\mathbb Q}$ denote the rational noncommutative Chow motive
of a smooth proper dg category. Write $\Phi$ for the fully faithful
symmetric monoidal functor from rational Chow motives modulo Tate
twists into noncommutative Chow motives
\cite[Theorem 1.1]{c208-C09TabuadaChow}. In this notation the following
statement specifies both the category in which the splitting holds
and the piece of the abelian motive that it retains.

\begin{theorem}[A Prym motivic summand]\label{entry181}\label{orig208-179}
\label{thm:c09-prym-motivic-summand}
There are morphisms in rational noncommutative Chow motives
\[
 \Phi(h^1(P))\xrightarrow{\ a\ }
 U_{\mathbb Q}(\operatorname{Perf}(X,\beta))
       \xrightarrow{\ b\ }\Phi(h^1(P))
\]
with $ba=1$. The morphism $a$ is the actual boundary pushforward
restricted to the Prym projector. The retraction is an explicit
two-term correction of the cyclic inverse of $1-\sigma$.
Consequently
\[
 \dim HH_1(\operatorname{Perf}(X,\beta))\geq p,
 \qquad
 \dim HH_{-1}(\operatorname{Perf}(X,\beta))\geq p.       \tag{G09.12}
\]
The first Prym motive, and hence its realization in every rational
additive invariant, survives as a direct summand. No
finite-dimensionality assumption on the motive of $S$ is needed.
\end{theorem}

\begin{proof}
Choose a point of $D$. On each connected component of
$\widetilde D$, take its pullback divided by $e$ as a rational
degree-one zero-cycle. These cycles give curve Chow--Kunneth
projectors which are permuted compatibly by $\sigma$. Let $\pi_1$
be the sum of the first projectors. The idempotent
\[
 q=\pi_1\left(1-\frac1n\sum_{j=0}^{n-1}\sigma^j\right)
                                                               \tag{G09.13}
\]
cuts out the first Prym motive from $h(\widetilde D)$.
The standard Jacobian equivalence identifies its image with
$h^1(P)$ in the rational isogeny category. In particular $q$
commutes with $\sigma$ and the norm vanishes on its image.

Use the actual boundary Morita equivalence from
\eqref{eq:c08-residual-category}. Let $i$ be the immersion of the
root divisor. The perfect pushforward $i_*$ and derived restriction
$Li^*$ induce morphisms $f$ and $g$ between the two noncommutative
motives. Derived self-intersection gives the equality of maps
\[
 gf=1-T,\qquad T=\sigma^*(-)\otimes M,                 \tag{G09.14}
\]
where $M$ is the actual line bundle recording the conormal Morita
normalization. This is additivity for the two terms of the Cartier
self-intersection complex, rather than equality inferred only on
cohomology or on $K_0$.

Use the Chern-character comparison underlying $\Phi$ to express
endomorphisms of the curve motive in the Tate orbit category.
Concretely, the comparison sends a Fourier--Mukai kernel $K$ to
$\operatorname{ch}(K)p_2^*\operatorname{Td}(\widetilde D)$;
see \cite[Section 8]{c208-C09TabuadaChow}. Grothendieck--Riemann--Roch
therefore sends the kernel $\Delta_*M$ to
$[\Delta]+\Delta_*c_1(M)$. The graph of $\sigma$ is of
correspondence codimension one, and composing with this diagonal
line-bundle correspondence adds only codimension two. Hence
\[
 q(1-T)q=D_0+Z,\qquad
 D_0=1-\sigma\ \text{on }\operatorname{im}q,            \tag{G09.15}
\]
where $Z$ has correspondence codimension two on
$\widetilde D\times\widetilde D$. In particular the equation retains
the actual line-bundle correction, including its degree-zero part.

The norm identity already retained in continuation 08 gives the
actual inverse
\[
 D_0^{-1}=-\frac1n\sum_{j=0}^{n-1}j\sigma^j
          \quad\text{on }\operatorname{im}q.            \tag{G09.16}
\]
Both $D_0$ and its inverse have correspondence codimension one.
Composition of two codimension-two correspondences on curves has
codimension three and is zero. It follows that
$Z D_0^{-1}Z=0$, including the inserted Prym projectors. Therefore
\[
 (D_0+Z)^{-1}=D_0^{-1}-D_0^{-1}ZD_0^{-1}.              \tag{G09.17}
\]
Set $a=fq$ and
$b=(D_0+Z)^{-1}qg$. Equations (G09.14)--(G09.17) give $ba=q$,
the identity on the Prym summand. The idempotent $ab$ is the
promised projector on $U_{\mathbb Q}(\operatorname{Perf}(X,\beta))$.

Hochschild homology factors through this additive motive.
The curve summand $\Phi(h^1(P))$ has a $p$-dimensional component
in each of degrees $1$ and $-1$, by HKR and the Prym projector.
This proves (G09.12). The splitting used only curve correspondences
and their dimension filtration, so no nilpotence conjecture or
finiteness hypothesis on $S$ enters it.
\end{proof}

\begin{corollary}[Higher-genus root cones with every Brauer class]\label{entry182}\label{orig208-180}
\label{cor:c09-all-class-higher-genus}
Let $S$ be a smooth projective complex surface with torsion-free
Picard group, let $D\subset S$ be a smooth connected ample divisor
of genus at least two, and let $k\geq2$. For the actual root section
ring
\[
 R=\left(\bigoplus_{a\geq0}H^0(S,\mathcal O_S(aD))\right)[w]
       /(w^k-s_D),
\]
no punctured Brauer class is represented by a finite reflexive
$R$-order that is Azumaya in codimension one, MCM over $R$, and of
finite global dimension. In particular no twisted NCCR exists.
The exclusion includes all ungraded orders and all order degrees.
\end{corollary}

\begin{proof}
The complete ample section ring is normal, and its puncture is the
nonzero total space of the faithful root line on $\sqrt[k]{(S,D)}$,
so it is regular. Lemma~\ref{lem:c09-root-brauer-puncture} lifts every
punctured Brauer class to this stack, and the dimension-two theorem
gives an Azumaya representative. For every possible residue order
$e\mid k$, the Prym dimension is at least $(k-1)(g(D)-1)>0$.
Apply the general ungraded cone theorem
\ref{thm:c07-general-cone} and Theorem~\ref{thm:c08-prym-k0}.
The argument does not require $S$ to be rational or $R$ to be a
hypersurface. If the ring is not Cohen--Macaulay, the conclusion
still has its stated meaning for the proposed MCM orders.
\end{proof}

The motivic theorem above does not assert that the entire twisted
root motive splits as a base motive plus the Prym and Tate motives.
Its proof constructs the Prym projector itself. A virtual identity
from localization would require additional splitting data to give
such a full decomposition.

\begin{researchquestion}\label{entry183}
For two root cones over del Pezzo surfaces, does an equivalence of their twisted resolution categories determine the polarized residue Prym and the cyclic covering up to a change of generator?
\end{researchquestion}
\section{A constant CM motive and a three-dimensional height subspace}
\label{sec:c09-constant-cm}

We retain the notation of Theorem~\ref{thm:c08-full-quotient-motive}:
$E_a:y^2=x^3+a$, $H_a=h^1(E_a)$, and $\mathbb L=\mathbb Q(-1)$.
All Chow motives and Chow groups below have rational coefficients.
Let $T=T_E\otimes\chi_{-8}$, where $E=E_1$ and
$T_E$ is the extreme rank-two summand of $h^1(E)^{\otimes3}$.
For $b\in\mathbb Q^\times$ set
\[
 Z_b=Y_{b,-8/b^2}.
 \tag{H.1}\label{eq:display-C09.1}
\]
The new constraint $b^2c=-8$ keeps the CM motive fixed while retaining
the independent quadratic variation in the exceptional elliptic motives.

\begin{theorem}[The constant rank-two motive family]\label{entry184}\label{orig208-181}
\label{thm:c09-constant-family}
The threefold $Z_b$ is the quadratic twist of $Z_1$ by $\chi_b$ and
the involution induced by
\[
 \iota:(P,Q;R)\longmapsto(-P,-Q;R)
\]
on $A_1\times E_{-8}$.  This involution fixes the holomorphic
three-form.  The following are isomorphisms of Chow motives over
$\mathbb Q$, compatible with every extension of the ground field:
\begin{align}
 h^3(Z_b)&\simeq T\oplus H_{-2}\mathbb L
             \oplus (H_1\oplus H_{-2})\otimes\chi_b\,\mathbb L,
 \label{eq:c09-middle}\\
 P_b&=19\mathbf1+2\chi_6
              +\chi_b(4\mathbf1+\chi_{-3}+\chi_{-2}),
 \label{eq:c09-even}\\
 h(Z_b)&\simeq\mathbf1\oplus P_b\mathbb L\oplus h^3(Z_b)
                   \oplus P_b\mathbb L^2\oplus\mathbb L^3.
 \notag
\end{align}
Consequently the family depends only on the squareclass of $b$, and
\[
 \rho(Z_b/\mathbb Q)=
 \begin{cases}
 23,&b\in\mathbb Q^{\times2},\\
 20,&b\in-3\mathbb Q^{\times2}\ \text{or}\ -2\mathbb Q^{\times2},\\
 19,&\text{otherwise}.
 \end{cases}
 \tag{H.2}\label{eq:display-C09.2}
\]
\end{theorem}
\begin{proof}
Over the full sixth-root torsor $u^6=b$ the actual elliptic maps are
\[
 E_b\longrightarrow E_1:\ (x,y)\longmapsto(u^{-2}x,u^{-3}y),
 \qquad
 E_{-8/b^2}\longrightarrow E_{-8}:\
 (x,y)\longmapsto(u^4x,u^6y).
 \tag{H.3}\label{eq:display-C09.3}
\]
Their inverses use the reciprocal powers.  Each is an isomorphism of
pointed smooth projective curves.  Applying the first map to both
coordinates of $A_b$ makes their product equivariant for $S_3$ and
simultaneous $\mu_3$.  It therefore extends through the invariant
blowup centers and the functorial quotient resolutions in the preceding CM construction.

If $\xi=\sigma(u)/u\in\mu_6$, the cocycle of the inverse trivialization
is $(\xi,\xi,\xi^{-2})$ in the three elliptic scalar coordinates.
Multiplying it by the simultaneous element
$(\xi^2,\xi^2,\xi^2)\in\Delta\mu_3$ gives
$(\xi^3,\xi^3,1)$.  The latter is the indicated involution when
$\chi_b(\sigma)=-1$.  This proves the variety-level twist statement.
The differential has determinant $(-1)(-1)(1)=1$.

The cocycle acts identically on the extreme CM projector: its two
characters have weights $(1,1,1)$ and $(-1,-1,-1)$, and the scalar
product is $\xi^{1+1-2}=1$ in either character.  This identity is an
identity of the finite group algebra acting on the elliptic Chow
motives.  It can also be checked directly by writing the averaging
projector $(1+D+D^2)/3$ for simultaneous CM and observing that the
cocycle differs from simultaneous CM by two elliptic inversions.
Consequently the projector-restricted maps \eqref{eq:display-C09.3}, and their inverses,
descend by normalized trace to inverse rational Chow correspondences
\[
 T_{b,b,-8/b^2}\simeq T_{1,1,-8}=T_E\otimes\chi_{-8}.
 \tag{H.4}\label{eq:display-C09.4}
\]
The last equality is the quadratic twist on the third elliptic factor.
This establishes descent at the level of cycles and maps.

The three exceptional coefficients in the full CM formula become
\[
 bc^2=64b^{-3},\qquad16b^2c=-128,\qquad16b^5c=-128b^3.
\]
Multiplying or dividing coefficients by sixth powers gives respectively
$E_{b^3}$, $E_{-2}$, and $E_{-2b^3}$.  These are
$E_1^{(b)}$, $E_{-2}$, and $E_{-2}^{(b)}$.  For example
$E_{64/b^3}\to E_{b^3}$ is
$(x,y)\mapsto(b^2x/4,b^3y/8)$, while division of the coordinates by
$4,8$ identifies $E_{-128}$ with $E_{-2}$ and
$E_{-128b^3}$ with $E_{-2b^3}$.  Thus all the simplifications use
specified rational maps.  Substituting into the Artin formula gives
\eqref{eq:c09-even}; taking its invariant part proves \eqref{eq:display-C09.2}.
\end{proof}

\subsection{Preserving the height in the rational descent}

We use heights normalized by the degree of the field of definition over
$\mathbb Q$.  K\"unnemann's unconditional pairing on abelian varieties
\cite[Corollary 1.7]{c208-Kunnemann2001Heights} is compatible with rational
correspondences and their transposes \cite[Section 1.3]{c208-Kunnemann2001Heights},
and with normalized finite base change
\cite[Section 1.4 and Lemma 1.5]{c208-Kunnemann2001Heights}.  It therefore gives pairings on
self-dual Chow summands of abelian varieties, their Tate shifts and their
finite direct sums.  The extension to summands is literal: apply the
projector to both inputs and use its transpose on the second input.
A polarization transported through a Chow isomorphism then gives the
same pairing under a change of presentation, by the projection formula.
We use this construction for the abelian-motive presentation of
$h^3(Z_b)$ furnished by the CM calculation.  The CM factor is a summand of an actual
elliptic cube.  On $E_1^2$, the divisor
$D=E_1\times\{O\}+\{O\}\times E_1$ has $D^2=2$, so
$D\times D/2$ defines a self-dual Tate projector.
Tensoring it with $h^1(E_a)$ realizes $H_a\mathbb L$ as a self-dual
summand of the abelian threefold $E_a\times E_1^2$.
Hence the entire presentation uses abelian varieties.
The form transported is the Poincare form of $Z_b$.  We call this the motivic height of $Z_b$.  It agrees with the
geometric Beilinson--Bloch height wherever that pairing is defined.
The pairing is available unconditionally on the subspaces used below;
no general existence conjecture for arbitrary Calabi--Yau varieties is
being used.

For the Kuga--Sato CM cycle, the comparison with the abelian
presentation uses the following particular-cycle argument.  It requires
no height pairing on all homologically trivial cycles of the source.

\begin{lemma}[Comparison from an admissible CM extension]\label{entry185}\label{orig208-182}
\label{lem:c09-admissible-comparison}
Let $X$ and $A$ be smooth projective threefolds over a number field,
with $A$ abelian.  Suppose that, after a finite extension, $X$ has a
regular, flat, projective arithmetic model and
$z\in CH^2(X)_{\rm hom,\mathbb Q}$
has an extension $\widetilde z$ orthogonal to all vertical cycles.
Let $\Gamma\in CH^3(X\times A)_{\mathbb Q}$ satisfy
$\Gamma^t\Gamma z=c z$ in the generic-fibre Chow group, for
$c\in\mathbb Q$.  Then
\[
 \langle\Gamma z,\Gamma z\rangle_A
       =c\langle z,z\rangle_X,
 \tag{H.4a}\label{eq:display-C09.4a}
\]
where the source height is computed with the admissible extension.
\end{lemma}
\begin{proof}
Pass to one finite field over which both arithmetic models exist.
K\"unnemann's Theorem 1.6 supplies an admissible extension
$\widetilde w$ of $w=\Gamma z$ on an abelian model.  Close $\Gamma$
in the product of the two models.  The model class
$\Gamma_*\widetilde z$ is a lift of $w$, so its difference from
$\widetilde w$ is vertical.  Orthogonality of $\widetilde w$ therefore
gives
\[
 \langle w,w\rangle_A
  =\langle\Gamma_*\widetilde z,\widetilde w\rangle_A
  =\langle\widetilde z,\Gamma^t_*\widetilde w\rangle_X.
\]
The second equality is the arithmetic-correspondence projection
formula \cite[Lemma 4.1]{c208-C09KunnemannPicard}; it is valid for regular
source and target models and does not require their product to be
regular.  The last second input restricts to
$\Gamma^t w=c z$ on the generic fibre.  Its difference from
$c\widetilde z$ is therefore vertical, and orthogonality of
$\widetilde z$ proves \eqref{eq:display-C09.4a}.  Divide throughout by the field degree.
The normalized base-change compatibility is
\cite[Section 1.4 and Lemma 1.5]{c208-Kunnemann2001Heights}.
\end{proof}

Qiu proves precisely the required admissibility for integral CM cycles
in \cite[Section 2.2.4, equation (2.12)]{c208-C08Qiu}: their restrictions to
all irreducible components of the special fibres are cohomologically
trivial.  This implies orthogonality to vertical cycles.  The source
height in (2.12) has sign $(-1)^k=+1$ for our codimension $k=2$.
The source
regular model is constructed in Section 2.2.3 when the level is a
product of two coprime integers at least three.  At level three, take
an auxiliary level divisible by three satisfying this condition, as in
Section 2.2.5.  Write $q$ for the forgetful correspondence of degree
$\delta$ and $z_N=q^*z$.  These cycles are supported on the smooth
noncuspidal open, where the forgetful map is finite, so
$q_*q^*z=\delta z$ in Chow groups and
$\langle z_N,z_N\rangle=\delta\langle z,z\rangle$ by Qiu's level
compatibility.  For a correspondence $v$ with $v^tv=c\pi_3$ on $W$,
apply the lemma to $\Gamma=vq_*$ and $z_N$.  Then
\[
 \Gamma z_N=\delta vz,\qquad
 \Gamma^t\Gamma z_N=c\delta z_N.
\]
Both sides of \eqref{eq:display-C09.4a} acquire the factor $\delta^2$, giving
$\langle vz,vz\rangle=c\langle z,z\rangle$ on the level-three
component itself.  This is the exact comparison used below.

\begin{lemma}[Exact correction of a polarized Chow isomorphism]\label{entry186}\label{orig208-183}
\label{lem:c09-polarized-correction}
Let $M,N$ be self-dual, odd finite-dimensional Chow motives whose
realizations are two-dimensional alternating spaces.  Suppose that
$u:M\to N$ is a Chow isomorphism and its realization is nonzero.
There are $c\in\mathbb Q^\times$ and a Chow isomorphism $v:M\to N$
with the same realization as $u$ such that
\[
 v^t v=c\,1_M,
 \qquad v^{-1}=c^{-1}v^t.
 \tag{H.5}\label{eq:display-C09.5}
\]
For every defined functorial height pairing,
$\langle vx,vy\rangle_N=c\langle x,y\rangle_M$.
\end{lemma}
\begin{proof}
On alternating spaces of dimension two, the composite $u^tu$ is a
nonzero rational scalar $c$.  In Chow motives write
$u^tu=c(1+N_0)$.  Then $N_0$ is homologically trivial and self-adjoint.
Kimura nilpotence supplies $r$ with $N_0^r=0$.  Define the finite
rational binomial polynomial
\[
 S=\sum_{j=0}^{r-1}\binom{-1/2}{j}N_0^j.
\]
It is self-adjoint and satisfies $S^2(1+N_0)=1$ exactly.  For $v=uS$
one obtains $v^tv=c$.  Since $S$ and $u$ are isomorphisms this also
gives the stated inverse.  The final identity is the projection formula.
\end{proof}

\begin{theorem}[A rational CM cycle with nonzero self-height]\label{entry187}\label{orig208-184}
\label{thm:c09-rational-height}
There is $\xi\in CH^2(T_{\mathbb Q})$ with nonzero normalized
self-height and nonzero geometric Griffiths class.  It is obtained from
the finite preceding CM trace by one of two specified descent operators.
Both candidates are defined over $\mathbb Q$ and at least one has
nonzero self-height.  The constant-motive correspondences carry such a
class to every $Z_b$.
\end{theorem}
\begin{proof}
Let $K=\mathbb Q(\sqrt{-2})$, $B=\mathbb Q(\sqrt{-3})$, and $L=KB$.
Theorem~\ref{thm:c08-finite-field-height} supplies
$z\in CH^2((W,\pi_3)_L)$ with nonzero self-height.  The CM trace and
Lemma~\ref{lem:c08-cm-conjugation} give $z^{\sigma_K}=-z$ exactly.
Apply Lemma~\ref{lem:c09-polarized-correction} to the rational Chow
isomorphism $(W,\pi_3)\simeq T_E$ and set $w=vz$.  Its height is
$c\langle z,z\rangle\ne0$ and its $\sigma_K$ sign remains negative.
Write
\[
 w_+=\frac{w+w^{\sigma_B}}2,\qquad
 w_-=\frac{w-w^{\sigma_B}}2.
\]
Galois invariance of the normalized height gives
$\langle w_+,w_-\rangle=0$.  Consequently
\[
 \langle w,w\rangle
   =\langle w_+,w_+\rangle+\langle w_-,w_-\rangle\ne0.
 \tag{H.6}\label{eq:display-C09.6}
\]
The exact CM correspondence $d=1+2\alpha$ satisfies
$d^{\sigma_B}=-d$, $d^2=-3$, and $d^td=3$, by \eqref{eq:display-C08.13}.
Thus both $w_+$ and $dw_-$ descend to $K$, and
\[
 \langle dw_-,dw_-\rangle=3\langle w_-,w_-\rangle.
 \tag{H.7}\label{eq:display-C09.7}
\]
Both descended classes are anti-invariant under $K/\mathbb Q$.
The anti-invariant Artin projector therefore identifies them with
classes $\xi_+,\xi_-\in CH^2(T_{\mathbb Q})$.  Normalize the quadratic
Artin form so that trivialization over $K$ is an isometry.  Then
\[
 \langle\xi_+,\xi_+\rangle
       +\frac13\langle\xi_-,\xi_-\rangle
       =c\langle z,z\rangle\ne0.
 \tag{H.8}\label{eq:display-C09.8}
\]
Choose a candidate with nonzero self-height.  Its geometric Griffiths
class is nonzero by Lemma~\ref{lem:c08-height-griffiths}.  The actual
Chow maps \eqref{eq:display-C09.4} transport it to $Z_b$.  If one uses the Poincare form
on that summand, the transport differs by a nonzero rational scalar;
Lemma~\ref{lem:c09-polarized-correction} makes the similitude exact.
Hence self-height nonvanishing persists.
\end{proof}

Equation \eqref{eq:display-C09.8} is an exact polarization identity.  It specifies two
rational candidates and proves that one works.  Determining which
candidate works for a chosen CM trace requires its two component
heights; no such numerical choice is needed by the theorem.

\subsection{Rational cycles and nondegenerate subspaces}

\begin{theorem}[Uniform rational cycles and a rank-three height pairing]\label{entry188}\label{orig208-185}
\label{thm:c09-three-cycles}
Every $Z_b$ has a rational homologically trivial codimension-two cycle
with nonzero geometric Griffiths class, as well as a split rational
algebraically trivial class of infinite order.  More precisely, write
$r_a=\operatorname{rank}E_a(\mathbb Q)$.  The direct sum of the
elliptic Mordell--Weil part and one CM class gives a subspace of dimension
\[
 1+r_{-2}+r_{b^3}+r_{-2b^3}
 \tag{H.8a}\label{eq:display-C09.8a}
\]
with nondegenerate motivic height pairing after choosing orthogonal
representatives of the motive summands.  This dimension is at least two
for every $b$, and at least four whenever both varying elliptic curves
have positive rank.
For $b=1$ there is a three-dimensional subspace
\[
 V\subset CH^2(Z_1)_{\mathrm{hom},\mathbb Q}
\]
with nondegenerate motivic height pairing.  Its two-dimensional
elliptic part is algebraically trivial, and its remaining class has
nonzero geometric Griffiths class.
\end{theorem}
\begin{proof}
The constant elliptic summand is $H_{-2}\mathbb L$.  On $E_{-2}$ the
point $P=(3,5)$ satisfies
\[
 [2]P=(129/100,-383/1000).
\]
Nagell--Lutz integrality implies that $P$ has infinite order, so its
Neron--Tate height is positive.  The split Chow inclusion therefore
gives a nonzero algebraically trivial class on every $Z_b$.  Theorem
\ref{thm:c09-rational-height} gives the independent extreme class.

Here are the pairing details.  A split Chow inclusion $i:T\to h^3(Z_b)$
can be chosen with nondegenerate induced form: this holds in realization
because the extreme Hodge types $(3,0),(0,3)$ pair perfectly.  Then
$i^ti=c(1+N)$ with $N$ nilpotent, so
\[
 p_T=i(i^ti)^{-1}i^t
\]
is an exact self-adjoint Chow projector.  Replace each elliptic
inclusion by $(1-p_T)$ times that inclusion.  The remaining elliptic
motive is orthogonal to $T$.  Its pairing is determined by its
realization, since morphisms of elliptic $h^1$ motives are rational
homomorphisms of elliptic curves, and their realization is faithful.
On an isotypic block $(H_a\mathbb L)^{\oplus m}$, the pairing is a
nondegenerate symmetric rational matrix on the multiplicity space
times the elliptic pairing.  Here every $j=0$ elliptic curve has
$\operatorname{End}_{\mathbb Q}(E_a)=\mathbb Q$: its nonreal CM
endomorphisms are not defined over $\mathbb Q$.  The Mordell--Weil
height is positive definite on $E_a(\mathbb Q)\otimes\mathbb R$.
Thus the tensor product of its height matrix and the nonsingular
multiplicity matrix is nondegenerate on the full rational
Mordell--Weil block.  Distinct rational isogeny blocks are orthogonal,
because there are no homomorphisms between their elliptic motives.
This proves \eqref{eq:display-C09.8a}, including parameters where exceptional summands
become isogenous.  The uniform lower bound follows from $r_{-2}\ge1$.

At $b=1$, formula \eqref{eq:c09-middle} reads
\[
 h^3(Z_1)\simeq T\oplus H_1\mathbb L
                         \oplus H_{-2}^{\oplus2}\mathbb L.
 \tag{H.9}\label{eq:display-C09.9}
\]
The curves $E_1$ and $E_{-2}$ have different conductors $36,1728$, so
are not isogenous over $\mathbb Q$.  Their blocks are therefore
orthogonal.  On the two copies of $H_{-2}\mathbb L$ the induced
pairing is a nonsingular rational symmetric matrix $A$ times a fixed
elliptic pairing.  Applied to the two copies of $P$, its height matrix
is $\lambda\widehat h(P)A$ for a nonzero rational normalization
$\lambda$.  Its determinant is nonzero.  Adjoining the orthogonal
CM class $\xi$ gives the block matrix
\[
 \begin{pmatrix}
  \langle\xi,\xi\rangle&0\\
  0&\lambda\widehat h(P)A
 \end{pmatrix},
\]
whose determinant is nonzero.  The split projections prove that the
three cycles are linearly independent in the rational Chow group.
\end{proof}

The same argument gives an exact regulator transport statement for any
finite-dimensional cycle subspace on which the height is nondegenerate.
If $v^tv=c$ and $x_1,\ldots,x_r$ is a basis, then
\[
 \det\bigl(\langle vx_i,vx_j\rangle\bigr)
       =c^r\det\bigl(\langle x_i,x_j\rangle\bigr).
 \tag{H.10}\label{eq:display-C09.10}
\]
This concerns the displayed subspace and its specified basis.
Clearing the finitely many correspondence denominators gives integral
cycles spanning a free abelian subgroup of the same rank, with nonzero
height determinant; the extreme class has non-torsion geometric
Griffiths image.  The rank of the entire group $CH^2(T_{\mathbb Q})$
is not determined by nonvanishing of this regulator.

\begin{corollary}[The same Griffiths group throughout the family]\label{entry189}\label{orig208-186}
\label{cor:c09-griffiths-family}
For every field extension $F/\mathbb Q$, the maps above induce
\[
 CH^2(Z_{b,F})_{\mathrm{hom},\mathbb Q}
 \simeq CH^2(T_F)\oplus E_{-2}(F)\otimes\mathbb Q
     \oplus E_{b^3}(F)\otimes\mathbb Q
     \oplus E_{-2b^3}(F)\otimes\mathbb Q,
 \tag{H.11}\label{eq:display-C09.11}
\]
and identify the geometric Griffiths groups of all the $Z_b$.
For $K=\mathbb Q(\sqrt{-2})$, use the explicit abelian extension
\[
 F_\infty=K_9\prod_{\substack{n\ \text{squarefree}\\(n,9)=1}}H_n
\]
proved above.  Every $Z_b$ has infinite-dimensional rational Griffiths group
represented over $F_\infty$.  For every prime $\ell>432$, the finite
fields $F_{pq}$ and the actual $\mathbb Q[C_\ell]$ augmentation
submodules $I_\ell\simeq\mathbb Q(\zeta_\ell)$ constructed in
Corollary~\ref{cor:c08-minus-two} transfer to $Z_b$ over those same
fields, giving rank at least $\ell-1$ there.
\end{corollary}
\begin{proof}
Apply Chow groups and equivalence relations to \eqref{eq:c09-middle}.
The elliptic summands are algebraically trivial, while the Artin--Tate
summands have no homologically trivial part.  This gives \eqref{eq:display-C09.11} and
the Griffiths assertion.  Over $K$, the character $\chi_{-8}$ is
trivial, so $T_K\simeq T_{E,K}$.  The CM fixed-field cycles and their
Galois action therefore transfer through \eqref{eq:display-C09.4}.  These correspondences
are defined over the same fields and have rational retractions, which
preserve all the injections in question.
\end{proof}

\section{Exact analytic rank three for the complete middle motive}
\label{sec:c09-full-middle-rank}

Let $Z_1=Y_{1,-8}$ and let
$g=\eta(3\tau)^8\otimes\chi_{-8}$ be the weight-four form of $T$.
Theorem~\ref{thm:c08-positive-central-derivative} already proves
$L(g,2)=0$ and $L'(g,2)>1/4$ by an exact rational bound.
The two additional simple zeros in the full middle motive come from
its two copies of $E_{-2}$.

\begin{theorem}\label{entry190}\label{orig208-187}\label{thm:c09-elliptic-simple-zero}
For $E_{-2}:y^2=x^3-2$, the conductor is $1728$, the root number is
$-1$, and
\[
 \frac{29}{10}<L'(E_{-2},1)<\frac{293}{100}.
 \tag{H.12}\label{eq:display-C09.12}
\]
In particular its central zero is simple.  Moreover $L(E_1,1)>0$.
\end{theorem}
\begin{proof}
Martin--Ono's eta-product identification
\cite[Theorem 2]{c208-C09MartinOno} gives the weight-two forms
\[
 h_{27}=\eta(3\tau)^2\eta(9\tau)^2
      \quad\text{and}\quad h_{36}=\eta(6\tau)^4
\]
for the curves $y^2+y=x^3-7$ and $E_1$, respectively.
The coordinate change $(x,y)\mapsto(4x,8y+4)$ identifies the first
curve with $E_{-432}$.  The explicit rational three-isogeny
$E_{16}\to E_{-432}$ identifies their $L$-functions.  Twisting $E_{16}$
by $-2$ gives $E_{-128}$, which is isomorphic to $E_{-2}$ by division
of $x,y$ by $4,8$.  Thus the full modular form of $E_{-2}$ is
\[
 h=h_{27}\otimes\chi_{-8}.
 \tag{H.13}\label{eq:display-C09.13}
\]
This is an identification of the entire modular representation.

The eta transformation gives
$h_{27}(-1/(27\tau))=-27\tau^2h_{27}(\tau)$, hence the weight-two
root number of $h_{27}$ is $+1$.  Since the twist conductor $8$ is
coprime to $27$, the quadratic-twist theorem
\cite{c208-C08AtkinLi} gives conductor $27\cdot8^2=1728$ and root number
$\chi_{-8}(-27)=-1$.  Exactness of the conductor also follows from
local twisting: at $2$ the original representation is unramified and
the twist has conductor exponent three, so the new exponent is six;
at $3$ the exponent remains three.

Write $h=\sum_{n\ge1}a_nq^n$ and
$\alpha=2\pi/\sqrt{1728}=\pi/(12\sqrt3)$.  Split the completed
Mellin integral at $1/\sqrt{1728}$ and use its negative functional
equation.  Differentiation at the center gives
\begin{align}
 L'(E_{-2},1)
  &=4\pi\int_{1/\sqrt{1728}}^\infty
           h(iy)\log(\sqrt{1728}\,y)\,dy\notag\\
  &=2\sum_{n\ge1}\frac{a_n}{n}E_1(\alpha n),
 \qquad E_1(x)=\int_x^\infty\frac{e^{-t}}t\,dt.
 \label{eq:c09-elliptic-mellin}
\end{align}
The identity used in the second step is
$\int_1^\infty e^{-xt}\log t\,dt=E_1(x)/x$.
Exponential decay justifies differentiation and integration termwise.
The exact coefficients are obtained from
\[
 h_{27}=q\prod_{j\ge1}(1-q^{3j})^2(1-q^{9j})^2
\]
and multiplication by $\chi_{-8}(n)$.  Thus
$a_1=1$, $a_7=1$, $a_{13}=-5$, $a_{19}=-7$, and
$a_n=0$ unless $n\equiv1\pmod6$.
The elliptic local bounds and the Hecke recurrence give
$|a_n|\le d(n)\sqrt n\le2n$.  Since
$0<E_1(x)\le e^{-x}/x$, the absolute tail after $M$ is at most
\[
 \frac{4e^{-\alpha(M+1)}}{\alpha(M+1)(1-e^{-\alpha})}.
 \tag{H.14}\label{eq:display-C09.14}
\]

Here are the rational bounds used in the retained exact certificate.
Machin's identity and its alternating arctangent series prove
\[
 \frac{3141592653}{10^9}<\pi<\frac{3141592654}{10^9}.
\]
Squaring rational endpoints proves
\[
 \frac{1732050807}{10^9}<\sqrt3<\frac{1732050808}{10^9}.
\]
Let $u<\alpha<v$ be the corresponding quotient endpoints.  To enclose
$E_1$ at rational arguments, use the convergent identity
\[
 E_1(x)=-\gamma-\log x-\sum_{k\ge1}\frac{(-x)^k}{k\,k!}.
 \tag{H.15}\label{eq:display-C09.15}
\]
For $0<x<10$, the tail after $90$ terms lies between zero and the next
term.  For logarithms, write $x=2^m r$ with $1\le r<2$, and use
\[
 \log r=2\sum_{j=0}^{N-1}\frac{t^{2j+1}}{2j+1}+R_N,
 \quad t=\frac{r-1}{r+1},
 \quad0\le R_N\le\frac{2t^{2N+1}}{(2N+1)(1-t^2)}.
 \tag{H.16}\label{eq:display-C09.16}
\]
The same formula with $t=1/3$ encloses $\log2$.
Taking $N=48$ is sufficient.  Finally the Euler--Maclaurin bound is
\[
 A-\frac1{120\cdot100^4}<\gamma<A,
 \qquad A=H_{100}-\log100-\frac1{200}+\frac1{12\cdot100^2}.
 \tag{H.17}\label{eq:display-C09.17}
\]
The sign and size of this remainder follow from the usual alternating
remainder bound for the harmonic-number expansion.

Take $M=64$.  In each positive summand of
\eqref{eq:c09-elliptic-mellin}, use the lower enclosure for $E_1(vn)$;
in each negative summand, use the upper enclosure for $E_1(un)$.
Reversing these choices gives an upper bound.  The tail has the
following entirely rational majorant, where
$P_{64}(x)=\sum_{j=0}^{64}x^j/j!$:
\[
 R=\frac{4(1+u)}{u^2(M+1)P_{64}(u(M+1))}.
 \tag{H.18}\label{eq:display-C09.18}
\]
Indeed $e^x\ge P_{64}(x)$ and
$1-e^{-u}\ge u/(1+u)$.  Exact fraction arithmetic in
\path{elliptic_derivative_certificate.py} gives partial-sum bounds
$B_-<B_+$ with
\[
 B_--R>29/10,\qquad B_++R<293/100.
\]
The accompanying JSON certificate retains the complete fractions,
coefficients, and positive margins. For scale only, the enclosing
interval is
\[
 (2.9198869830\ldots,2.9202224597\ldots).
\]
All comparisons proving \eqref{eq:display-C09.12} use rational arithmetic.

For $E_1$, the eta product $h_{36}(iy)$ is positive for all $y>0$.
Its convergent Mellin integral at $s=1$ is therefore positive.
\end{proof}

\begin{theorem}[Analytic rank three and a nonzero three-cycle regulator]\label{entry191}\label{orig208-188}
\label{thm:c09-full-rank-three}
The complete middle $L$-function of $Y_{1,-8}$ has exact order three
at its central point:
\[
 \operatorname{ord}_{s=2}L(h^3(Y_{1,-8}),s)=3.
 \tag{H.19}\label{eq:display-C09.19}
\]
Its cubic leading coefficient is positive and equals
\[
 \frac{L^{(3)}(h^3(Y_{1,-8}),2)}{3!}
   =L'(g,2)L(E_1,1)L'(E_{-2},1)^2>0.
 \tag{H.20}\label{eq:display-C09.20}
\]
There is a three-dimensional rational subspace of its homologically
trivial codimension-two Chow group with nonzero motivic-height
regulator.  Two of these classes are algebraically trivial, while the
third has nonzero geometric Griffiths class.
\end{theorem}
\begin{proof}
The complete Chow decomposition \eqref{eq:display-C09.9} gives the full local
representation factorization
\[
 L(h^3(Y_{1,-8}),s)
     =L(g,s)L(E_1,s-1)L(E_{-2},s-1)^2.
\]
The strict derivative bound and
Theorem~\ref{thm:c09-elliptic-simple-zero} prove the asserted orders
and positive leading coefficient.  The nonzero regulator is precisely
the determinant in Theorem~\ref{thm:c09-three-cycles}.
\end{proof}

The classical Gross--Zagier--Kolyvagin rank-zero and rank-one theorem
\cite{c208-Wiles} consequently gives
$\operatorname{rank}E_1(\mathbb Q)=0$ and
$\operatorname{rank}E_{-2}(\mathbb Q)=1$.
Thus the elliptic part of \eqref{eq:display-C09.9} contributes exactly two dimensions
to the rational homologically trivial Chow group.
The analytic order and the exhibited regulator dimension now agree for
the entire middle motive.  Establishing that these cycles exhaust
$CH^2(Y_{1,-8})_{\mathrm{hom},\mathbb Q}$ requires an upper bound on
$CH^2(T_{\mathbb Q})$.  Such an upper bound is the remaining
Beilinson--Bloch rank question for the constant rank-two CM summand;
it is not supplied by the existence of a nonzero-height class.

\section{Simultaneous positive-rank twists and arithmetic classification}
\label{sec:c09-simultaneous-twists}

Write $E_a:y^2=x^3+a$, and use the quadratic-twist convention
$E_a^{(b)}:V^2=U^3+ab^3$.  Let
\[
 Z_b=Y_{b,-8/b^2},\qquad b\in\mathbb Q^\times,
\]
with the functorial smooth projective models and split rational Chow
correspondences constructed in the preceding CM construction.  All motives below have rational
coefficients.  A quadratic character $\chi_d$ means both its Artin motive
and its compatible Galois realizations, as appropriate.

\begin{theorem}[An explicit simultaneous-twist family]\label{entry192}\label{orig208-189}
\label{thm:c09-simultaneous-twists}
The smooth projective plane cubic
\[
 D:\quad9Y^3-25X^3=43Z^3
\]
has infinitely many rational points.  Every rational point is in the chart
$Z=1$.  Put $P=(2,3)$ and, for $(X,Y)\in D(\mathbb Q)$, put
$b=X^3+1$.  Then $b\ne0$, and the two points
\begin{equation}\label{eq:c09-twist-points}
 Q_1=(bX,b^2)\in E_1^{(b)}(\mathbb Q),\qquad
 Q_2=(bY,5b^2/3)\in E_{-2}^{(b)}(\mathbb Q)
\end{equation}
are both of infinite order whenever $(X,Y)\ne P$.  The values of $b$ on
$D(\mathbb Q)\setminus\{P\}$ represent infinitely many elements of
$\mathbb Q^\times/\mathbb Q^{\times2}$.

One explicit point is
\[
 R=(-572/443,-471/443),\qquad
 b_R=-100210941/86938307,
\]
whose squareclass has the squarefree representative
\[
 d_R=-4932605207=-31\cdot43\cdot8353\cdot443.
\]
In particular the two twists by $d_R$ have positive Mordell--Weil rank.
More explicitly, with $a=11134549$ and $d_R=-443a$, they contain
the infinite-order integral points
\[
 (572a,3a^2)\in E_{d_R^3}(\mathbb Q),\qquad
 (471a,5a^2)\in E_{-2d_R^3}(\mathbb Q).
\]
The points $P+n[R-P]$, with $n\in\mathbb Z\setminus\{0\}$ and group
origin $P$, give a specified infinite sequence to which the theorem applies.
\end{theorem}

\begin{proof}
The partial derivatives of the homogeneous cubic cannot vanish at a
projective point, so $D$ is smooth of genus one.  At infinity the equation
requires $(Y/X)^3=25/9$, which has no rational solution.  Likewise $b=0$
would imply $X=-1$ and $Y^3=2$.  Thus all rational points used in the
statement are affine and have $b\ne0$.

The tangent at $P=(2,3)$ is $-100X+81Y-43=0$, and substitution gives
\[
 9\left(\frac{100X+43}{81}\right)^3-25X^3-43
 =-\frac{1075}{59049}(X-2)^2(443X+572).
\]
Its third intersection is the displayed rational point $R\ne P$.
For a diagonal cubic $AX^3+BY^3+CZ^3=0$, the formula of
Artin--Rodriguez-Villegas--Tate gives
$a_1=a_2=a_4=0$, $a_3=9ABC$, and $a_6=-27(ABC)^2$
for its Jacobian \cite[Theorem~1 and (1.6)]{c208-c09-artin-rodriguez-tate}.
Here $ABC=9675$.  Completing the square, scaling by $(4,8)$, and then
scaling down by $(9,27)$ gives
\[
 J=\operatorname{Pic}^0(D):\quad v^2=u^3-55470000.
\]
Both $7$ and $11$ are primes of good reduction, and direct counts give
$\#J(\mathbb F_7)=9$ and $\#J(\mathbb F_{11})=12$.
Prime-to-residue-characteristic torsion injects under good reduction
\cite[VII, Proposition~3.1]{c208-C08Silverman2009};
the two counts therefore force $J(\mathbb Q)_{\rm tors}$ to have order
dividing $3$.  The $3$-division polynomial is
\[
 3u(u^3-221880000),\qquad
 221880000=2^6\cdot3\cdot5^4\cdot43^2.
\]
The nonzero factor has no rational root.  At $u=0$ the right side of the
Weierstrass equation is negative.  Hence $J(\mathbb Q)_{\rm tors}=0$.
The degree-one Abel map $D\longrightarrow\operatorname{Pic}^0(D)$ with
origin $P$ is injective, so $[R-P]\ne0$ and has infinite order.
Consequently $D(\mathbb Q)$ is infinite.

The identity
\begin{equation}\label{eq:c09-weighted-cubic}
 9(Y^3-2)=25(X^3+1)
\end{equation}
gives $(X,1)$ on $b u^2=x^3+1$ and $(Y,5/3)$ on $b v^2=y^3-2$.
The change $(x,u)\mapsto(bx,b^2u)$ proves
\eqref{eq:c09-twist-points}.

We determine the torsion exceptions explicitly.  Over every quadratic
field $K$, the torsion exponents of $E_1(K)$ and $E_{-2}(K)$ divide $6$
and $3$, respectively.  Indeed both reductions at $5$ have trace zero.
Their Frobenius endomorphism therefore satisfies $\pi_5^2=[-5]$
\cite[V, \S2]{c208-C08Silverman2009}, so
$E_a(\mathbb F_{25})$ is killed by $6$ for $a=1,-2$.
A residue field of $K$ at $5$ has degree at most two, and good reduction
injects all prime-to-$5$ torsion into this group.  At $7$ the counts are
\[
\begin{array}{c|rr}
 &\#E_a(\mathbb F_7)&\#E_a(\mathbb F_{49})\\\hline
 a=1&12&48\\
 a=-2&7&63
\end{array}
\]
so $5$-primary torsion vanishes for both curves, while $2$-primary torsion
also vanishes for $E_{-2}$.  The asserted exponents follow.

Under the splitting field $K=\mathbb Q(\sqrt b)$, the two displayed
points become $(X,\sqrt b)$ on $E_1$ and $(Y,5\sqrt b/3)$ on $E_{-2}$.
For $E_1$, a torsion point with rational first coordinate has first
coordinate in $\{-1,0,2\}$.  To see this, order two gives $X=-1$;
order three gives the rational roots of $3X(X^3+4)$, namely $X=0$;
and order six requires its double to have first coordinate zero.  The
doubling formula
\[
 x(2Q)=\frac{x(Q)(x(Q)^3-8a)}{4(x(Q)^3+a)}
\]
then gives $X=2$ in the order-six case.  Substitution into $D$ leaves
only $X=2,Y=3$: the other cases require $Y^3=2$ or $Y^3=43/9$.
For $E_{-2}$ the only possible torsion first coordinates are the rational
roots of $3Y(Y^3-8)$, namely $Y=0,2$; substitution into $D$ would give
$X^3=-43/25$ or $X^3=29/25$, neither a rational cube.  This proves the
pointwise infinite-order assertion, including the specific point $R$.

It remains to distinguish squareclasses.  On $D_{\overline{\mathbb Q}}$,
the rational function $b=X^3+1$ has nine distinct simple zeros, given by
$X^3=-1$ and $Y^3=2$, and has a pole of order three at each of the three
points at infinity.  For fixed $d\in\mathbb Q^\times$, let $C_d$ be the
smooth projective curve with function field
\[
 \mathbb Q(D)\bigl(\sqrt{(X^3+1)/d}\bigr).
\]
The odd valuations show that this double cover is geometrically connected
and has twelve branch points.  Riemann--Hurwitz gives
$2g(C_d)-2=12$, so $g(C_d)=7$.  By Faltings' theorem,
$C_d(\mathbb Q)$ is finite \cite[Theorem~7]{c208-AMFaltings}.
Every rational point of $D$ whose $b$-value belongs to
$d\mathbb Q^{\times2}$ lifts to $C_d(\mathbb Q)$.
Thus any one squareclass occurs only finitely often.  Infinitely many
rational points on $D$ therefore give infinitely many squareclasses.
Finally $b_R/d_R=(3/196249)^2$, which verifies the stated representative.
Dividing the twist coordinates by the square and cube of $3/196249$
gives the displayed integral points; their equations reduce to
$572^3-443^3=9a$ and $471^3+2\cdot443^3=25a$.
\end{proof}

\paragraph{Scope and relation to simultaneous-twist theorems.}
This family is parametrized by the positive-rank elliptic curve $D$.
The construction does not assert a rational parametrization by
$\mathbb P^1$.  The Kuwata--Wang result quoted in
\cite{c208-c09-alaa-sadek} excludes simultaneous $j=0$ or $1728$, and Wong's
Theorem~1 \cite{c208-c09-wong} still excludes the case where both invariants
are zero.  Wong's weighted-cubic discussion identifies the missing
rational point and infinite-order argument in that case.  The explicit
cubic above supplies both for the pair $(E_1,E_{-2})$; the double-cover
argument is the standard fiber-product method used there.  No rank-parity
statement or finiteness of a Tate--Shafarevich group enters the proof.
The squareclass infinitude uses Faltings and is ineffective, while the
maps and all individual infinite-order assertions are explicit.

\begin{corollary}[Rational points on the associated Kummer surface]\label{entry193}\label{orig208-190}
\label{cor:c09-kummer-density}
The rational points on the Kummer K3 surface
$\operatorname{Kum}(E_1\times E_{-2})$ are Zariski dense.  A specified
infinite collection of curves with infinitely many rational points is
obtained from $D$ by the maps induced by $[n]\times\mathrm{id}$.
\end{corollary}

\begin{proof}
The affine Kummer equation is
$W^2=(X^3+1)(Y^3-2)$.  Equation~\eqref{eq:c09-weighted-cubic} gives the
rational map
\[
 (X,Y)\longmapsto (X,Y,5(X^3+1)/3)
\]
from $D$ into this surface.  The product endomorphism
$[n]\times\mathrm{id}$ commutes with simultaneous inversion, so it
descends to a rational map over $\mathbb Q$ on the Kummer surface.
Let $D_n$ be the closure of the resulting image of $D$ and $e_n$ the
degree of $D\to D_n$ on normalizations.  The second-coordinate map
$D\to\mathbb P^1$ has degree $3$, so $1\le e_n\le3$.
Multiplication by $n$ on an elliptic curve induces a degree-$n^2$
Latt\`es map on its first coordinate.  Hence the first-coordinate map
from $D$ has degree $3n^2$, and the corresponding degree on $D_n$ is
$3n^2/e_n\ge n^2$.  Infinitely many image curves are therefore distinct.
Every $D_n$ has infinitely many rational points because its nonconstant
map from $D$ has finite fibers.  The rational maps and the birational
passage to the smooth Kummer model omit only finitely many points on
each relevant curve.  An infinite union of distinct curves is Zariski
dense in an irreducible surface, proving the assertion.
\end{proof}

\begin{theorem}[The degree-two Galois representation recovers the twist]\label{entry194}\label{orig208-191}
\label{thm:c09-artin-reconstruction}
The complete even Artin motive of $Z_b$ is
\[
 P_b=19\mathbf1+2\chi_6+(4\mathbf1+\chi_{-3}+\chi_{-2})\chi_b.
\]
In the rational representation ring of the absolute Galois group,
\begin{equation}\label{eq:c09-artin-inverse}
 \chi_b=\frac{7\mathbf1-2\chi_{-3}-2\chi_{-2}+\chi_6}{24}
       (P_b-19\mathbf1-2\chi_6).
\end{equation}
For $b,b'\in\mathbb Q^\times$ and every number field $K$, the following
conditions are equivalent:
\begin{enumerate}
\item $b'/b\in K^{\times2}$;
\item $Z_{b,K}$ and $Z_{b',K}$ are $K$-isomorphic;
\item $Z_{b,K}$ and $Z_{b',K}$ are $K$-birational;
\item $D^b(Z_{b,K})$ and $D^b(Z_{b',K})$ are $K$-linearly equivalent
as exact triangulated categories;
\item $H^2_{\mathrm{et}}(Z_{b,\overline K},\mathbb Q_\ell)$ and
$H^2_{\mathrm{et}}(Z_{b',\overline K},\mathbb Q_\ell)$ are isomorphic
as $\operatorname{Gal}(\overline K/K)$-representations.
\end{enumerate}
All the varieties $Z_b$ are isomorphic over $\overline{\mathbb Q}$.
\end{theorem}

\begin{proof}
Substituting $c=-8/b^2$ into the CM character
$19+4\chi_b+\chi_{-3b}+2\chi_{-3c}+\chi_{bc}$ gives $P_b$.
In any commutative ring with $u^2=v^2=1$,
\[
 (4+u+v)(7-2u-2v+uv)=24.
\]
Apply this identity to $u=\chi_{-3}$ and $v=\chi_{-2}$ to obtain
\eqref{eq:c09-artin-inverse}.  The identity remains valid after restricting
the characters to $\operatorname{Gal}(\overline K/K)$, including every
possible dependence among those characters.  The rational representation
ring has independent irreducible classes, so equality of the Artin
representations implies equality of the one-dimensional characters
$\chi_b$ and $\chi_{b'}$.  By Kummer theory, this is equivalent to (1).

The CM construction identifies $Y_{b,bd}$ by $b$ modulo squares and $d$ modulo sixth
powers.  Here $d=-8/b^3$.  Replacing $b$ by $bs^2$ replaces $d$ by
$d/s^6$ and gives a $K$-isomorphism, proving (1)$\Rightarrow$(2).
An isomorphism gives (3), (4), and (5).

For (3)$\Rightarrow$(5), a birational map between smooth projective
Calabi--Yau minimal models is an isomorphism in codimension one
\cite[Theorem~1 and its proof]{c208-c09-kawamata}.  After base change to
$\overline K$, strict transform gives a Galois-equivariant isomorphism
of Picard groups.  In this family all $H^2(1)$ is algebraic, with
realization $P_b$, by the CM Chow decomposition.  Hence the two
representations in (5) agree.

For (4)$\Rightarrow$(5), use the derived invariance of the individual
cohomology Galois representations of smooth projective threefolds
\cite[Proposition~1.3]{c208-c09-achter-casalaina-vial}.  In this particular
family one can also see the needed implication directly: a
Fourier--Mukai equivalence defined over $K$ preserves the normalized even
Mukai realization
\[
 \bigoplus_{i=0}^3 H^{2i}(Z_{b,\overline K},\mathbb Q_\ell(i))
 \cong 2\mathbf1\oplus2P_b.
\]
The cohomological transforms of the kernel and inverse kernel are inverse
by Grothendieck--Riemann--Roch.  Cancellation for finite-image rational
Galois representations then gives $P_b\cong P_{b'}$, which suffices.
Finally (5)$\Rightarrow$(1) follows from
\eqref{eq:c09-artin-inverse} after the common Tate twist is removed.
The geometric isomorphism follows either from the same form description
over $\overline{\mathbb Q}$ or from the sixth-root trivializations of the
original product and the functorial quotient resolution.
\end{proof}

\begin{corollary}[Infinitely many arithmetic forms with four independent cycles]\label{entry195}\label{orig208-192}
\label{cor:c09-infinite-four-cycles}
There are infinitely many pairwise non-$\mathbb Q$-birational and
pairwise non-$\mathbb Q$-linearly-derived-equivalent smooth projective
Calabi--Yau threefolds $Z_b$, all geometrically isomorphic, with the same
rank-two Chow motive $T_E\otimes\chi_{-8}$ and its nonzero rationally
defined Griffiths class.  Each has at least four independent classes in
$\operatorname{CH}^2_{\mathrm{hom}}(Z_b)_{\mathbb Q}$, one of which
survives in the geometric Griffiths group.
\end{corollary}

\begin{proof}
The constant-motive decomposition is
\[
 h^3(Z_b)\cong T_E\otimes\chi_{-8}\ \oplus
 h^1(E_{-2})\mathbb L\ \oplus
 \bigl(h^1(E_1)\oplus h^1(E_{-2})\bigr)\otimes\chi_b\,\mathbb L.
\]
The first summand carries the retained rationally defined nonzero
Griffiths class.  The constant elliptic summand carries the infinite-order
point $(3,5)\in E_{-2}(\mathbb Q)$, and the two moving elliptic summands
carry \eqref{eq:c09-twist-points}.  The actual rational Chow inclusion and
retraction correspondences make these four classes independent.
Theorem~\ref{thm:c09-simultaneous-twists} supplies infinitely many
squareclasses and Theorem~\ref{thm:c09-artin-reconstruction} distinguishes
all the resulting birational and derived classes.
The height theorem above strengthens
this to a nondegenerate motivic-height subspace of dimension at least four.
\end{proof}

\begin{corollary}[Infinitely many forms of middle analytic order at least five]\label{entry196}\label{orig208-193}
\label{cor:c09-analytic-order-five}
There are infinitely many negative squarefree integers $d\equiv1\pmod{24}$
such that both $E_1^{(d)}(\mathbb Q)$ and $E_{-2}^{(d)}(\mathbb Q)$ have
positive rank.  They may be obtained from the preceding elliptic base.
For all these parameters,
\[
 w(E_1^{(d)})=-1,\qquad w(E_{-2}^{(d)})=+1,
 \qquad \operatorname{ord}_{s=2}L(h^3(Z_d),s)\ge5.
\]
The associated threefolds retain the four independent cycle classes and
are pairwise non-$\mathbb Q$-birational and non-$\mathbb Q$-linearly
derived equivalent.
\end{corollary}

\begin{proof}
The displayed squarefree representative satisfies $d_R<0$ and
$d_R\equiv1\pmod{24}$.  Hence $b_R$ is negative over $\mathbb R$ and
is a square in both $\mathbb Q_2^\times$ and $\mathbb Q_3^\times$.
In the compact topological group
\[
 J(\mathbb R)\times J(\mathbb Q_2)\times J(\mathbb Q_3),
\]
every neighborhood of the identity contains infinitely many multiples of
the infinite-order point $[R-P]$.  For completeness, choose a smaller
identity neighborhood $V$ with $V-V$ contained in the prescribed one.
A finite collection of translates of $V$ covers the compact group.
One translate contains infinitely many points of the cyclic subgroup;
subtracting one of them produces the required infinitely many elements
in $V-V$.  Translating by $R$ shows that every simultaneous local
neighborhood of $R$ contains infinitely many rational points of $D$.

The function $b$ is nonzero and regular near $R$, and local squareclasses
are open.  Choose neighborhoods on which $b$ remains negative and locally
square at $2$ and $3$.  Their infinitely many rational points give
infinitely many squareclasses by the genus-seven argument.  The unique
squarefree integer representative $d$ of each class is negative, is odd,
satisfies $d\equiv1\pmod8$, and satisfies $d\equiv1\pmod3$.
Thus $d\equiv1\pmod{24}$.

The eta-product identifications and transformations established in
Section~\ref{sec:c09-full-middle-rank} give
\[
 (N(E_1),w(E_1))=(36,+1),\qquad
 (N(E_{-2}),w(E_{-2}))=(1728,-1).
\]
Since $d$ is a fundamental discriminant coprime to both conductors, the
quadratic-twist root-number formula
$w(E^{(d)})=w(E)\chi_d(-N(E))$
\cite[\S1]{c208-c09-radziwill-soundararajan} gives
\[
 w(E_1^{(d)})=\chi_d(-1)=-1,\qquad
 w(E_{-2}^{(d)})=-\chi_d(-3)=+1.
\]
Here $\chi_d(3)=1$ because $d\equiv1\pmod3$.
Coates--Wiles implies that positive Mordell--Weil rank for these CM
elliptic curves forces the central $L$-value to vanish
\cite{c208-c09-coates-wiles}.  Their functional equations therefore give
central orders at least $1$ and $2$, respectively.  The fixed extreme
CM factor and the fixed $E_{-2}$ factor each have a simple central zero,
as established in the two derivative calculations above.  The exact
factorization of $L(h^3(Z_d),s)$ consequently gives the lower bound
$1+1+1+2=5$.  The cycle and arithmetic-form assertions follow from the
preceding corollary.  This argument makes no assertion about
Mordell--Weil rank parity or finiteness of Tate--Shafarevich groups.
\end{proof}

\begin{corollary}[Identical middle motives with distinct arithmetic forms]\label{entry197}\label{orig208-194}
\label{cor:c09-middle-motive-pair}
For every $b\in\mathbb Q^\times$, the rational Chow motives
$h^3(Z_b)$ and $h^3(Z_{-3b})$ are isomorphic, although the threefolds are
neither $\mathbb Q$-birational nor $\mathbb Q$-linearly derived equivalent.
For $b=1$, their rational Picard numbers are respectively $23$ and $20$.
\end{corollary}

\begin{proof}
The rational degree-three isogeny $E_a\to E_{-27a}$ gives
$h^1(E_a)\otimes\chi_{-3}\cong h^1(E_a)$.  It identifies the two moving
elliptic summands in the preceding decomposition, while the constant
summands agree.  Since $-3$ is not a rational square,
Theorem~\ref{thm:c09-artin-reconstruction} gives both exclusions.
Taking invariant dimensions of $P_b$ gives $23$ at $b=1$ and $20$ at
$b=-3$.  The independently established analytic order at the middle
critical point is $3$ for both, because their middle motives agree.
\end{proof}

\section{Exact classification by the middle motive}
\label{sec:c09-middle-classification}

The middle motive identifies two arithmetic forms in each fibre of the
classification from Theorem~\ref{thm:c09-artin-reconstruction}.  The
identification is induced by the rational $3$-isogeny of a Mordell curve.
Throughout this section, isomorphisms of Chow motives use rational
coefficients and are defined over $\mathbb Q$.

\begin{lemma}[Quadratic self-twists of a Mordell curve]\label{entry198}\label{orig208-195}
\label{lem:c09-exact-selftwists}
For $a,d\in\mathbb Q^\times$, the curves $E_a$ and $E_a^{(d)}$ are
$\mathbb Q$-isogenous if and only if
\[
 d\in\mathbb Q^{\times2}\cup(-3)\mathbb Q^{\times2}.
\]
For every quadratic twist of $E_1$ the conductor exponent at $3$ is $2$;
for every quadratic twist of $E_{-2}$ it is $3$.  In particular no
quadratic twist of $E_1$ is $\mathbb Q$-isogenous to a quadratic twist of
$E_{-2}$.
\end{lemma}
\begin{proof}
The rational $3$-isogeny and its dual are
\begin{align}
 \phi_a:E_a&\longrightarrow E_{-27a}=E_a^{(-3)},&
 (x,y)&\longmapsto
 \left(\frac{x^3+4a}{x^2},\frac{y(x^3-8a)}{x^3}\right),
 \label{eq:c09-three-isogeny}\\
 \widehat\phi_a:E_{-27a}&\longrightarrow E_a,&
 (X,Y)&\longmapsto
 \left(\frac{X^3-108a}{9X^2},
       \frac{Y(X^3+216a)}{27X^3}\right).
 \notag
\end{align}
These are the standard Mordell-curve isogenies
\cite[Section~1]{c208-C09JhaMajumdarShingavekar}.  The formulas extend over
the smooth projective curves, with the origin and the two nonidentity
kernel points mapping to the origin.  Direct substitution verifies the
equations; the two compositions are multiplication by $3$.  They give
$H_a\simeq H_a\otimes\chi_{-3}$ as rational Chow motives, with inverse
given by one third of the dual isogeny.

For the converse, put $B=\mathbb Q(\sqrt{-3})$.  All geometric
endomorphisms of $E_a$ are defined over $B$, and
$\operatorname{End}_{\overline{\mathbb Q}}(E_a)\otimes\mathbb Q=B$.
If $f:E_a\to E_a^{(d)}$ is a rational isogeny, compose it with the
usual splitting isomorphism of the quadratic twist.  The resulting
nonzero element $\alpha\in B$ satisfies
\[
 \sigma(\alpha)=\chi_d(\sigma)\alpha
       \qquad(\sigma\in G_{\mathbb Q}).
\]
Every element of $G_B$ fixes $\alpha$, so $\chi_d|_{G_B}=1$.
Consequently $\chi_d$ is trivial or $\chi_{-3}$, as asserted.

The conductors of $E_1$ and $E_{-2}$ are $36$ and $1728$,
respectively; the exact eta-product identifications and the coprime
quadratic twist calculation are recorded in
Section~\ref{sec:c09-full-middle-rank}.  Over $\mathbb Q_3$ there is
one nontrivial unramified quadratic character, and the two ramified
quadratic characters differ by that unramified character.  One of the
ramified characters is $\chi_{-3}$, which is a self-twist by
\eqref{eq:c09-three-isogeny}.  Hence twisting either local
representation by any quadratic character is, up to this self-isomorphism,
an unramified twist.  An unramified twist leaves the Artin conductor
unchanged.  This proves the two asserted exponents.  An isogeny preserves
the conductor, proving the last assertion.
\end{proof}

\begin{theorem}[Middle Chow motives and middle $L$-functions]\label{entry199}\label{orig208-196}
\label{thm:c09-middle-classification}
For $b,b'\in\mathbb Q^\times$, the following conditions are equivalent:
\begin{enumerate}
\item $b'/b\in\mathbb Q^{\times2}\cup(-3)\mathbb Q^{\times2}$;
\item $h^3(Z_b)\simeq h^3(Z_{b'})$ as rational Chow motives over
$\mathbb Q$;
\item their $\ell$-adic middle cohomology representations are isomorphic;
\item their complete middle $L$-functions are equal.
\end{enumerate}
Equality of the Euler factors at all but finitely many primes already
implies these conditions.  Thus every middle-motive class contains
exactly two $\mathbb Q$-birational classes in this family, represented
by $Z_b$ and $Z_{-3b}$, and these two classes are also distinct under
$\mathbb Q$-linear derived equivalence.
\end{theorem}
\begin{proof}
The actual decomposition from Theorem~\ref{thm:c09-constant-family} is
\[
 h^3(Z_b)=T\oplus H_{-2}\mathbb L
       \oplus(H_1\oplus H_{-2})\otimes\chi_b\,\mathbb L.
\]
If $b'/b$ is a square, the varieties are already rationally isomorphic.
If it is $-3$ times a square, apply
\eqref{eq:c09-three-isogeny} to the two varying elliptic factors,
and the identity to the constant factors.  The dual maps divided by
$3$ give inverse Chow correspondences.  This proves (1)$\Rightarrow$(2).
Realization proves (2)$\Rightarrow$(3), and the complete compatible
realizations of the Chow isomorphism prove (2)$\Rightarrow$(4).

All the realizations here are semisimple: the elliptic factors are
semisimple by Faltings' theorem
\cite[Section~5, Theorems~3--4]{c208-AMFaltings}, and the rank-two
CM factor is induced from a one-dimensional CM character.  Equality of
the Euler factors outside a finite set therefore gives (3) by
Chebotarev density and the character criterion for semisimple
representations.  Equality of the $L$-functions gives the same Euler
factors by uniqueness of their absolutely convergent Dirichlet series.

For (3)$\Rightarrow$(1), cancel the common CM summand and the common
$H_{-2}\mathbb L$ summand, then remove $\mathbb L$.  The result is
\[
 V_1\chi_b\oplus V_{-2}\chi_b
       \simeq V_1\chi_{b'}\oplus V_{-2}\chi_{b'},
 \qquad V_a=H^1_{\mathrm{et}}(E_{a,\overline{\mathbb Q}},\mathbb Q_\ell).
\]
Each elliptic representation is irreducible, since Faltings identifies
its commutant with $\operatorname{End}_{\mathbb Q}(E_a)\otimes\mathbb Q_\ell
=\mathbb Q_\ell$.  The two constituents cannot be interchanged: their
conductor exponents at $3$ are different by
Lemma~\ref{lem:c09-exact-selftwists}.  It follows that
$V_1\chi_b\simeq V_1\chi_{b'}$.  Faltings' isogeny theorem then makes
$E_1^{(b)}$ and $E_1^{(b')}$ rationally isogenous, so the same lemma
forces (1).  Finally $-3$ is a nonsquare in $\mathbb Q$, and
Theorem~\ref{thm:c09-artin-reconstruction} separates the two rational
birational and derived-equivalence classes.
\end{proof}

\begin{corollary}[Two forms with analytic rank three]\label{entry200}\label{orig208-197}
\label{cor:c09-middle-pair-rank-three}
The Calabi--Yau threefolds
\[
 Z_1=Y_{1,-8},\qquad Z_{-3}=Y_{-3,-8/9}
\]
are geometrically isomorphic and have isomorphic complete rational
middle Chow motives over $\mathbb Q$.  Their complete middle
$L$-functions have a zero of exact order $3$ at $s=2$, and each has a
three-dimensional rational cycle subspace with nondegenerate motivic
height pairing.  Their rational Picard numbers are respectively
$23$ and $20$, so they are neither $\mathbb Q$-birational nor
$\mathbb Q$-linearly derived equivalent.
\end{corollary}
\begin{proof}
Apply Theorems~\ref{thm:c09-middle-classification},
\ref{thm:c09-constant-family}, and
\ref{thm:c09-full-rank-three}.  Isogeny preserves the ranks of the
two varying elliptic factors.  The general height-subspace result in
Theorem~\ref{thm:c09-three-cycles} therefore supplies the same
three-dimensional nondegenerate subspace for $b=-3$ as for $b=1$.
The Picard numbers follow from \eqref{eq:display-C09.2}.
\end{proof}

The equivalences above distinguish the information contained in the
complete middle motive from the information contained in the complete
Chow motive.  The even Artin summand recovers the full quadratic
character by \eqref{eq:c09-artin-inverse}, whereas the middle motive
recovers it modulo the rational $3$-isogeny self-twist.  The
classification concerns rational Chow motives; it makes no assertion
of an isomorphism of integral polarized cohomology.
\begin{researchquestion}\label{entry201}
Is the rational group of homologically trivial cycles on the constant rank-two CM summand generated by the nonzero-height class constructed here? A positive answer would identify its Chow rank with its analytic order of vanishing.
\end{researchquestion}

\end{document}